\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\ifdefined\pdfglyphtounicode\pdfglyphtounicode{Eth}{0110}\fi
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en},unicode=true,pdfauthor={Santiago Pineda Montoya; Vedran Menđušić}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[lemma]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}

\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Sha}{\mathrm{Sh}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\abcproof}[1]{\hfill\textup{\small\hyperref[#1]{Proof in Section~\ref*{#1}.}}}
\tikzset{block/.style={draw,rounded corners=2pt,inner sep=4pt,align=center,font=\small,text width=38mm,minimum height=11mm},ext/.style={block,dashed,draw=citeblue},hyp/.style={block,draw=urlgreen,densely dotted,thick},main/.style={block,thick,fill=black!5},arr/.style={-{Stealth[length=2mm]},line width=.55pt}}
\newcommand{\legendtext}{\par\smallskip{\footnotesize Blue dashes mark external results. Green dots mark hypotheses. Thin borders mark internal steps and heavy borders mark main results. Arrows point to consequences.\par}}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@setauthors}{\endtrivlist}{\par\smallskip{\normalfont\small Research manuscript\par}\endtrivlist}{}{\PackageError{common}{Author subtitle not inserted}{}}
\makeatother
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medellín, Colombia}
\author[V. Men\dj{}u\v{s}i\'{c}]{Vedran Men\dj{}u\v{s}i\'{c}}
\date{January 1, 2027.}
\allowdisplaybreaks[2]

\title[Strict Selmer and class group quotients]{Strict Selmer groups and uniform class group quotients in elliptic division fields}
\subjclass[2020]{Primary 11G05. Secondary 11R29, 11R34}
\keywords{Strict Selmer groups, localization, quadratic twists, class groups}
\hypersetup{pdftitle={Strict Selmer groups and uniform class group quotients in elliptic division fields},pdfsubject={Research manuscript}}
\begin{document}
\begin{abstract}
We present strict Selmer groups at every coefficient level
with both transition maps and compute their eventual elementary
divisors without assuming finiteness of the Tate--Shafarevich
group. For a fixed non-CM elliptic curve over a number field
we construct class group quotients uniformly in the division
level, prime and base field when the normal closures have
bounded exponent. For \(E:y^2=x^3+x+2\) and fields \(F\)
in two multiquadratic families of degree \(2^m\), the class
number of \(F(E[N])\) is divisible by
\((N/\gcd(N,4))^{2m}\) at every level \(N\).

For elliptic curves with good supersingular reduction at two
we give two local tests for the full Selmer modules over
multiquadratic fields. A congruence of modular symbols modulo
four allows the auxiliary Heegner field to vary. For curves
of conductors \(37,43,243\) we remove the auxiliary splitting
conditions and determine the ranks, integral point modules
and relative indices in the resulting towers, allowing
ramification at two. Their Tate--Shafarevich groups are
finite of odd order. For thirteen further curves we obtain
the rank formula and finiteness, without the parity assertion.
These conclusions use no Selmer converse.

For two infinite lists of geometrically nonisogenous curves
with opposite discriminant signs, we attain the sharp common
prime density \(1/9\) under the stated regularity and
localization conditions. For these varying geometric types
the rank and index conclusions retain a low-corank converse
hypothesis. We also describe an obstruction to the initial
Heegner logarithm test.

In biquadratic anticyclotomic towers we determine the first
splitting level of the negative ray class extension from
one obstruction in a power series quotient. Over
\(\Q(\sqrt{-43},\sqrt{2053})\) at three, a natural quotient
first splits at level four and the full negative extension
at level five.
\end{abstract}
\maketitle
{\small\tableofcontents}
\section{Introduction}
The fine Selmer group records the kernel of localization. Wuthrich \cite{wuth} discusses the role of fine Selmer groups for elliptic curves. Pineda Montoya's comparison in \cite[Proposition 4.1 and Section 10]{xib} retains a local index for elliptic curves of positive rank over \(\Q\) and obtains slopes for class-group quotients. In particular the fixed-base slopes and bounded elementary-divisor errors in \cite[Theorems 10.2, 10.3 and 10.5]{xib} precede the present work. The finite-level cokernel in that comparison suggests tracking how a fixed Tate--Shafarevich class changes its obstruction when the coefficient exponent increases.

We carry this out for ordinary Kummer local conditions with zero localization at all places above \(p\). We record separately two inputs from recent public manuscripts,
treating both as explicit hypotheses whenever used. Write (S) for finiteness of the \(p\)-primary Tate--Shafarevich group of the abelian variety over the specified field, as implied by \cite[Theorem 1.1]{sha}. Write (R) for the rank formula over \(\Q\) in \cite[Theorem 1.1]{bsd}. Of these, only (S) enters Theorem~\ref{ta}. Neither enters Theorem~\ref{td} or Corollary~\ref{te}. Corollary 30.1 of \cite{sha} describes the images in ordinary Selmer groups when descending through coefficient levels. The proof of its Corollary 1.8 records the upward Kummer transition. We use this latter transition on a localization cokernel to compute a constant term for the strict group.

\subsection{Main results}
Fix a prime \(p\). Use \(v_p(p)=1\) for the additive valuation. For an abelian group \(B\), put \(B^{\wedge p}=\varprojlim_n B/p^nB\). Let \(A/F\) be an abelian variety over a number field.
Use continuous Galois cohomology and write \(\Sha(A/F)\) for the
kernel of localization on \(H^1(F,A)\). For \(n\ge1\),
\(\Sel_{p^n}(A/F)\) is the subgroup of \(H^1(F,A[p^n])\)
whose localizations lie in the Kummer images of
\(A(F_v)/p^n A(F_v)\) at all places \(v\).
Write \(f\) for localization on completed points above \(p\). Put
\[
 M=A(F)^{\wedge p},\quad U=\prod_{v\mid p}A(F_v)^{\wedge p},\quad
 C=\operatorname{coker}(M\xrightarrow{f}U),\quad S=\Sha(A/F)[p^\infty].
\]
These completions are finite type over \(\Z_p\) by Mordell--Weil and the open formal subgroups at the places above \(p\). For a finite \(p\)-group put \(\ell(B)=\log_p\#B\) and let \(e(B)\) be the least nonnegative integer with \(p^{e(B)}B=0\). Write \(B_t\) for the torsion subgroup of a finite type \(\Z_p\)-module. Define
\[
 R_n(A/F)=\ker\left(\Sel_{p^n}(A/F)\to\prod_{v\mid p} H^1(F_v,A[p^n])\right).
\]
Write \(x_+=\max(x,0)\), and set \(r=\rk_{\Z_p}M\), \(\rho=\rk_{\Z_p}f(M)\), \(\overline C=C/C_t\). Under (S) put \(e=\max(1,e(S))\). The map \(\omega:S\to\overline C/p^e\overline C\) localizes a Selmer lift at level \(e\), then passes to this quotient.
\begin{introtheorem}[Exact eventual order]\label{ta}
Assume \textup{(S)}. For all
\[
 n\ge n_0=\max\{e(M_t),e(U_t),e+e(C_t)\}
\]
one has
\[
 \ell(R_n(A/F))=(r-\rho)n+\ell(M_t)-\ell(U_t)+\ell(C_t)+\ell(\ker\omega).
\]
\abcproof{level}
\end{introtheorem}

\begin{introtheorem}[Quadratic characters]\label{tb}
Let \(E/\Q\) be elliptic and \(F/\Q\) finite multiquadratic. Write \(D_F\) for the square classes defining quadratic subfields, together with 1, and let \(E^d\) be the corresponding quadratic twist with \(r_d=\rk E^d(\Q)\). The first equality below holds for every prime, including two. For the identification with the cohomological corank assume \textup{(S)} for \(E/F\). Then
\[
 r-\rho=\sum_{d\in D_F}(r_d-1)_+
 =\operatorname{corank}_{\Z_p}\ker\!\left(H^1(F,E[p^\infty])\to\prod_v H^1(F_v,E[p^\infty])\right).
\]
Under \textup{(R)} for these twists, independently of \textup{(S)}, the sum equals
\[
 \ord_{s=1}L(E/F,s)-\#\{d\in D_F:L(E^d,1)=0\}.
\]
\abcproof{char}
\end{introtheorem}

For the general abelian variety above write \(\mathcal S=\Sel_{p^\infty}(A/F)\), the direct limit with respect to the coefficient inclusions. Set
\[
 H=\ker(\mathcal S\to U\otimes_{\Z_p}\Q_p/\Z_p),\quad
 D=H/H_{\rm div},\qquad B=U_t/f(M_t).
\]
Here \(H_{\rm div}\) is the maximal divisible subgroup. The group \(D\) is finite, as shown below. The Tate module \(T_pH=\varprojlim_n H[p^n]\) uses multiplication by \(p\). For \((x_n)_n\in T_pH\), lift each \(x_n\) to \(\Sel_{p^n}(A/F)\).
Its localization comes from \(U_t/p^n U_t\), and changing the
lift changes this class only by the image of \(M_t\).
The compatible classes in \(B/p^n B\) define
\(\lambda:T_pH\to\varprojlim B/p^nB=B\).
Section~\ref{uncond} proves these assertions. Write \(h\) for the corank of \(H\).

For an elliptic curve \(E/F\) and \(m\ge n\ge1\) write \(F_m=F(E[p^m])\), \(G_m=\Gal(F_m/F)\) and
\(\mathcal A_{m,n}=\operatorname{Hom}_{G_m}(\operatorname{Cl}(F_m),E[p^n])\).
\begin{introcorollary}[Two consequences of the earlier comparison]\label{tc}
Let \(E,F\) be as in Theorem~\ref{tb}, without assuming \textup{(S)}. Under the comparison of \cite[Theorems 10.2 and 10.5]{xib}, uniformly in \(m\ge n\),
\[
 \ell(\mathcal A_{m,n})=hn+O_{E,F,p}(1),
\]
where \(h\) denotes the above corank for \(A=E\). Under \textup{(S)} this gives
\[
 \ell(\mathcal A_{m,n})=n\sum_{d\in D_F}(r_d-1)_++O_{E,F,p}(1).
\]
Over \(F=\Q\), assume \(p\ge5\) good, \(p\nmid\#E(\F_p)\), \(E(\Q_v)[p]=0\) at bad primes and the identification of \cite[Theorem 1.2]{xib}. Then \(\mathcal A_{m,n}\simeq H[p^n]\) for every \(m\ge n\), without \textup{(S)}, with \(H\) as above. If also \(r>0\) and \textup{(S)} holds, then for \(d_p=\ell(U/f(M))\) one obtains the exact formula
\[
 \ell(\mathcal A_{m,n})=(r-1)n+d_p+\ell(S)\qquad(m\ge n\ge e+d_p).
\]
\abcproof{application}
\end{introcorollary}

\subsection{Removing the finiteness assumption}
\begin{introtheorem}[Unconditional eventual order]\label{td}
For any \(A/F\) as above, and
\[
 n\ge n_*=\max\{1,e(U_t),e(B)+e(D)\},
\]
one has
\[
 \ell(R_n(A/F))=hn+\ell(D)-\ell(\im\lambda).
\]
In particular if \(U_t=f(M_t)\), then \(R_n(A/F)\simeq H[p^n]\) for \(n\ge\max(1,e(U_t))\).
More precisely, let \(\Lambda=\ker\lambda\subseteq T_pH\), and choose the integers \(0\le s_1\le\cdots\le s_h\) such that \(\im\lambda\simeq\bigoplus_{i=1}^h\Z/p^{s_i}\Z\), padding by zeros. For \(n\ge n_*\) there is a natural short exact sequence
\[
 0\longrightarrow \Lambda/p^n T_pH\longrightarrow R_n(A/F)\longrightarrow D\longrightarrow0.
\]
It splits noncanonically, giving
\[
 R_n(A/F)\simeq D\oplus\bigoplus_{i=1}^h\Z/p^{n-s_i}\Z .
\]
\abcproof{uncond}
\end{introtheorem}

Proposition~\ref{allstrict17} gives one presentation at all
levels, including those where global torsion can disappear on
localization modulo \(p^n\). It records both transition maps.
Proposition~\ref{twothresholds} distinguishes the first correct
order in the stable range from the first level admitting a section.

\paragraph{Two explicit families.}
Let \(E:y^2=f_E(x)=x^3+x+2\), with twist model
\(E^d:Y^2=X^3+d^2X+2d^3\). For \(m\ge1\) form
\(F=\Q(\sqrt{d_1},\ldots,\sqrt{d_m})\) by either prescription below.
In each prescription the product of the \(m\) indicated weights
must be squarefree.
\begin{enumerate}
\item In the cubic family take \(n_i\ge1\), \(t_n=112n+16\),
weight \(A(n)=f_E(t_n)/2\) and \(d_i=2A(n_i)\).
\item In the sextic family take \(u>4v>0\) integral with
\((u,v)\equiv(15,1)\pmod{128\cdot3\cdot7}\) for each pair.
Locally in this family put
\[
 B=u^2+4v^2,\quad C_\pm=B\pm3uv,\quad C=C_+C_-,\quad G=BC .
\]
The weight is \(A_*=G/16\), and \(d_i=3A_{*,i}\).
\end{enumerate}
Write \(w(B')\) for the global root number of an elliptic curve
\(B'/\Q\). For a fundamental discriminant \(a\), write
\(\chi_a\) for the associated quadratic character.

\begin{introcorollary}[Growth without a rank formula]\label{te}
For \(E/\Q\) and \(F/\Q\) finite multiquadratic, let \(s_d\) denote the full \(p^\infty\)-Selmer corank of \(E^d/\Q\) and \(u_d\) the corank of its local image at \(p\). Then
\[
 h=\sum_{d\in D_F}(s_d-u_d)\ \ge\ \sum_{d\in D_F}(s_d-1)_+ .
\]
For the two explicit families above, \([F:\Q]=2^m\),
\(w(E^d)=1\) for all \(d\in D_F\), and \(h\ge m\) for every \(p\).
These conclusions require neither a rank formula nor finiteness of the Tate--Shafarevich group.
\abcproof{uncond}
\end{introcorollary}

\subsection{Uniform quotients of class groups}
The elementary-divisor estimates of \cite[Theorem 10.3]{xib} fix the base field and the representation. Ohshita \cite[Theorem 1.1 and Remark 1.2]{ohshita} bounds class numbers for a fixed representation with absolutely irreducible residual module, and supplies a finite-level estimate as well. Garnek \cite[Theorem 1.1]{garnek} also obtains a lower bound from independent points for a fixed abelian variety and base. Dainobu \cite[Theorem A]{dainobu} uses rational point classes divisible over maximal unramified local extensions to bound the length of an equivariant Hom group and, with irreducibility, the class number. Here we keep the curve fixed, permit the base, prime and division conductor to vary together, and control individual cyclic factors even at reducible residual primes.

For a number field \(K\), an elliptic curve \(E/K\) and finite
extensions \(L/F/K\), let \(\Sigma_p\) be the set of places of
\(K\) over \(p\) or of bad reduction for \(E\). Let \(\operatorname{Cl}_{\Sigma_p}(L)\) be the ordinary ideal class group modulo the classes of primes above \(p\) and the places of bad reduction of the curve over the ground field \(K\). Put \(H(E/F,p)=H\) in the notation above. We say that \(F/K\) is admissible for \(d\) if the exponent of the Galois group of its normal closure over \(K\) divides \(d\). The field itself need not be Galois.

\begin{introtheorem}[Uniform loss in division fields]\label{tf}
Fix a number field \(K\), a non-CM elliptic curve \(E/K\) and an integer \(d\ge1\). There are nonnegative integers \(a_p,b_p\), bounded in terms of \(K,E,d\) alone, with \(b_p=0\) for every sufficiently large prime. For every finite admissible \(F/K\), every integer \(N\ge1\), and every \(p^j\Vert N\) with \(1\le n\le j\), put
\[
 h=\operatorname{corank}_{\Z_p}H(E/F,p), \qquad
 c_p(j,n)=(a_p-j+n)_++2b_p.
\]
If \(n>c_p(j,n)\), there is a surjection of abelian groups
\[
 \operatorname{Cl}_{\Sigma_p}(F(E[N]))
 \twoheadrightarrow (\Z/p^{\,n-c_p(j,n)}\Z)^{2h}.
\]
In fact for each elementary divisor \(p^u\) of \(D=H/H_{\rm div}\) one may append, simultaneously, two cyclic factors of order
\[
 p^{(\min\{u,n,j-a_p\}-2b_p)_+}.
\]
This convention permits trivial factors. One may thus take \(c_p=a_p+2b_p\) independently of both levels. When \(K=\Q\) and \(d=2\), one can take \(a_p\le1\) for every sufficiently large prime. For any \(K,d\), at sufficiently large primes the full exponent \(n\) occurs whenever \(j\ge n+a_p\). The bounds for distinct primes dividing the same \(N\) give simultaneous quotients of the ordinary class group by taking their product.
\abcproof{uniform}
\end{introtheorem}
\subsection{Explicit constants for a fixed curve}
\begin{introtheorem}[No loss at odd levels and a dyadic bound]\label{tg}
Let \(E:y^2=x^3+x+2\), let \(F/\Q\) be finite multiquadratic and put \(h_p=\operatorname{corank}_{\Z_p}H(E/F,p)\). For every \(N\ge1\) there is a quotient
\[
 \operatorname{Cl}(F(E[N]))\twoheadrightarrow
 \prod_{p^j\Vert N}(\Z/p^{(j-c_p)_+}\Z)^{2h_p},
 \quad c_p=0\ (p\ne2),\qquad c_2=8.
\]
One can take \(c_2=3\) if \(F\) is unramified at seven, every dyadic completion embeds into \(\Q_2(\sqrt2)\), and each quadratic subfield ramifies at an odd prime other than seven. Under these additional hypotheses, if \(F\) is totally real and two splits completely, one may take \(c_2=2\). For the fields of degree \(2^m\) in the two families of Corollary~\ref{te} the following estimates hold, with \(c=3\) for the cubic family and \(c=2\) for the sextic family,
\[
 \operatorname{Cl}(F(E[N]))\twoheadrightarrow
 \big(\Z/(N/\gcd(N,2^c))\Z\big)^{2m}.
\]
For both families one has the stronger common order estimate
\[
 (N/\gcd(N,4))^{2m}\mid\#\operatorname{Cl}(F(E[N])) .
\] These bounds require no finiteness assumption on \(\Sha\) or recent rank formula. These losses are sufficient. The improved losses hold for all fine directions in their respective families. Arithmetic minimality remains open.
\abcproof{sec:applications}
\end{introtheorem}
Proposition~\ref{twothresholds} separates the onset of the order formula from that of a section. Proposition~\ref{fullstrict} retains even finite strict factors over solvable bases at supported primes. Theorem~\ref{tf} uses an arbitrary base field. For Theorem~\ref{tg} we exploit the particular rational four-torsion point and the Tate curve at seven. We prove the stronger dyadic estimate by choosing classes modulo a finite restriction kernel before passing to finite coefficients. Further applications concern solvable base change, the count by discriminant in Corollary~\ref{prescribedquotient} and finite tests for integral Tate tensors.

Proposition~\ref{signedtwo} refines the ramified case. It gives the order bound by allowing some pairs of exponents \(j-1,j-3\) in place of \(j-2,j-2\). For totally real bases the invariant directions admit the common exponent \(j-2\) at \(j\ge4\).

Proposition~\ref{oddwitness} gives the exponent \(j-2\) for a ramified character space when a good odd prime with a specified Frobenius detects both coordinates. In the cubic family of Corollary~\ref{te} write
\(t_n=112n+16\) and \(A(n)=(t_n^3+t_n+2)/2\).
In particular the subfamily with a single generator and \(3\mid A(n_1)\) admits \(c=2\) for the two-factor quotient.

\subsection{A simultaneous quotient in two ray directions}
In the ray statements \(A_p(B)\) denotes the \(p\)-primary subgroup of the ordinary class group of a number field \(B\). A subscript on \(K\) denotes a ray level, whereas \(K_v\) for a place \(v\) denotes a completion. The symbols \(B,D,M,S,T,W,\Lambda\) used for fields, group variables and rings in these statements are local to the ray calculation. The preceding Selmer definitions remain in force inside \(H(E/F,p)\).
\begin{introtheorem}[Ray and elliptic quotients]\label{raymain}
Let \(p\ge5\), \(E:y^2=x^3+x+2\), and let \(F/\Q\) be multiquadratic. Take an imaginary quadratic \(K\), a finite extension \(M/K\) of degree \(t\), and a finite solvable Galois extension \(W/F\) containing \(M\) and \(\mu_p\). No condition on the class number of \(K\) or on ramification at \(p\) is imposed. Write \(K_n\) for the maximal \(p\)-extension of \(K\) in its ray class field of modulus \(p^n\mathcal O_K\). Put \(D_n=WK_n(E[p^n])\), \(h_p=\operatorname{corank}_{\Z_p}H(E/F,p)\), and
\[
 \begin{split}
 a&=v_p([W:M]),\quad b=\max_{w\mid v\mid p}v_p([M_w:K_v]),\\
 s_0&=\left(\sum_{w\mid v\mid p}[K_v:\Q_p]-t-1+\delta_M\right)_+ .
 \end{split}
\]
Here \(w,v\) are places of \(M,K\) and \(\delta_M\) is the Leopoldt defect at \(p\). For all \(n\ge1\) there are norm-compatible surjections
\[
 \operatorname{Cl}(D_n)[p^\infty]\twoheadrightarrow
 (\Z/p^{(n-1-a-b)_+}\Z)^{s_0}\oplus E[p^n]^{h_p}.
\]
The inverse limit target is \(\Z_p^{s_0}\oplus(T_pE)^{h_p}\). If all \(v\mid p\) split completely in \(M/K\), then \(s_0=t-1+\delta_M\) and \(b=0\). Section~\ref{raysec} gives a sharper rank, smaller possible losses and a version for any solvable Galois \(K/\Q\).
\abcproof{raysec}
\end{introtheorem}

Propositions~\ref{centralray} and \ref{raystair} determine the exact eventual growth of the coinvariants on the ray side, and Corollary~\ref{vedcentral} identifies them from the first layer in two explicit examples.

In two subfamilies, normalized local units determine the action on the full inverse limit. The choice of the two base discriminants was motivated by joint investigations with V. Men{\dj}u\v{s}i\'c. All arithmetic inputs for the following result are established below or cited from public sources.

Put \(K_\infty=\bigcup_{n\ge1}K_n\) in the ray tower of the specified base.
\begin{introtheorem}[Two complete ray modules at 23]\label{raywhole}
Set \(p=23\), \(K=\Q(\sqrt D)\), and write \(K_n\) as in Theorem~\ref{raymain}. Let \(J_D\) denote the splitting field of the cubic in the following table.
\[
\begin{array}{c|c|c|c}
 D &\text{cubic}&M&s\\ \hline
 -35 & X^3+2X-2 &J_D(\sqrt5)&5\\
 -403 & X^3-X^2-3X-7&J_D&2
\end{array}
\]
For every \(n\ge1\), with transition by norm,
\[
 A_{23}(MK_n)\simeq(\Z/23^{n-1}\Z)^s,\qquad
 \varprojlim_n A_{23}(MK_n)\simeq\Z_{23}^s
\]
with trivial action of \(\Gal(MK_\infty/M)\) and reduction on the displayed finite groups. Here \(K\) and \(M\) vary with the row.
\abcproof{primegen}
\end{introtheorem}

The action changes upon adjoining the second square root at discriminant \(-403\). Write \(\mathfrak a\) for the augmentation ideal of the completed group ring of the ray direction \(\Gamma=\Gal(K_\infty/K)\). Proposition~\ref{secondaug} computes the whole quotient by \(\mathfrak a^2\) using an exterior square. For abelian bases of degree prime to \(p\) satisfying its hypotheses, Corollary~\ref{charcriterion} detects triviality on the entire tower at level two.

\begin{introtheorem}[An extra factor at discriminant \(-403\)]\label{rayextra}
Take \(K=\Q(\sqrt{-403})\), \(p=23\), \(L=K(\sqrt{13})\), \(N=J_{-403}(\sqrt{13})\), and \(q=23^{n-1}\). Then
\[
 A_p(LK_n)/\mathfrak a^2 A_p(LK_n)\simeq(\Z/q\Z)^2
\]
with one generator of \(\Gamma\) acting by \((a,b)\mapsto(a,b+a)\) and the other trivially. This is a quotient of \(A_p(NK_n)\). More generally let \(F/\Q\) be multiquadratic of degree \(2^m\), unramified at \(23\), with \(F\cap N=\Q\). For \(E:y^2=x^3+x+2\) and \(h_p=\operatorname{corank}_{\Z_p}H(E/F,p)\) we have simultaneous norm-compatible quotients
\[
 A_p(FNK_n(E[p^n]))\twoheadrightarrow
 (\Z/q\Z)^{6\cdot2^m}\oplus E[p^n]^{h_p}.
\]
The first factor already occurs over \(FNK_n\).
\abcproof{secondray}
\end{introtheorem}

The first coefficients of two local series can suffice to determine every group in a tower. We give an example at the inert prime three. This result concerns the ray part alone.

\begin{introtheorem}[A full tower and all its cyclic directions]\label{sample8}
Take \(p=3,\ K=\Q(i),\ R=\Q(\sqrt{13}),\ M=KR\). Let \(K_n\) be the maximal \(3\)-subextension over \(K\) of the ray class field modulo \(3^n\), and \(K_\infty=\bigcup_n K_n\). Choose generators \(x,y\) of the plus and minus lines for complex conjugation on \(\Gamma=\Gal(K_\infty/K)\). Put \(q=3^{n-1}\), \(T=y-1\). Then, compatibly under norms,
\[
 A_3(MK_n)\simeq(\Z/q\Z)[T]/(T^2),\qquad
 \varprojlim_n A_3(MK_n)\simeq\Z_3[T]/(T^2)
\]
as modules with \(x\) acting trivially. For a surjection \(\Gamma\to\Z_3\), let \(M'_n\) denote the subfield of \(MK_n/M\) cut out by its reduction modulo \(q\). If \(x\) maps to a generator then \(A_3(M'_n)=0\). Otherwise normalize \(y\mapsto1\) and put \(a\in3\Z_3\) for the image of \(x\). Then \(A_3(M'_n)\simeq\Z_3/(q,a^2)\) with reduction maps. In particular, for \(a\ne0\) the order stabilizes at \(3^{2v_3(a)}\), whereas for \(a=0\) it is \(q\) at every level.
\abcproof{complete8}
\end{introtheorem}

\subsection{Dihedral descent on the anticyclotomic line}
Let \(p\) be an odd prime inert in an imaginary quadratic field \(K\), and split in a real quadratic field \(R\). Put \(M=KR\). Assume \(A_p(M)=0\) and that a unit \(\epsilon\) of \(R\) has \(\epsilon^{p-1}\not\equiv1\bmod p^2\) at one place over \(p\). These conditions imply the ordinary unit rank hypothesis of Proposition~\ref{secondaug}, since \(A_p(K)=0\) by norm and the normalized unit has nonzero reduction. As in Theorem~\ref{sample8}, write \(x,y\) for generators of the plus and minus lines of \(\Gamma=\Gal(K_\infty/K)\), respectively. For \(q=p^{n-1}\) let \(D_n^{\rm ac}\) be the degree \(q\) extension of \(M\) in \(MK_n\) obtained by killing \(x\), and let \(B_n^{\rm ac}\) be its fixed field under complex conjugation. The superscripts distinguish these fields from division fields. At each of the two primes of \(R\) over \(p\) the field \(B_n^{\rm ac}\) is totally ramified over \(R\). Fix one such prime and write \(P_n^*\) for the \(p\)-primary projection of the class of the prime above it in \(B_n^{\rm ac}\).

\begin{introtheorem}[Dihedral class groups and a ramified class]\label{dihedral9}
At every level,
\[
 \# A_p(D_n^{\rm ac})\,\#\langle P_n^*\rangle
   =q\,\# A_p(B_n^{\rm ac})^2 .
\]
All \(A_p(B_n^{\rm ac})\) vanish if and only if \(A_p(B_2^{\rm ac})=0\).
Otherwise the following conditions are equivalent.
\begin{enumerate}
\item \(P_2^*\) generates \(A_p(B_2^{\rm ac})\).
\item \(P_n^*\) generates \(A_p(B_n^{\rm ac})\) for every \(n\).
\item The full modules \(A_p(MK_n)\) are \((\Z/q\Z)[T]/(T^2)\), with \(T=y-1\) and \(x\) acting trivially, compatibly for every \(n\).
\end{enumerate}
In the case of vanishing, a principal generator test for the third condition is given in Corollary~\ref{mirror9}.
\abcproof{desc9}
\end{introtheorem}

The ordinary class group of a degree \(2p\) field thus decides the first test. The second test can require just one principalization. In the case of Theorem~\ref{rayextra}, either of the two base discriminants \(-403,-31\) can be used for these tests, as proved below. Classical dihedral class number formulae, including \cite{cap9}, involve unit cohomology. We use the action on a one-variable module to identify the signs, the class of a ramified prime and a test for a different, two-variable tower. We make no priority claim for class number relations alone.

\subsection{The two full modules at twenty-three}
The first-coefficient tests can be evaluated using a second multiplicative derivative of a unit constructed from CM isogenies. A regulator argument fixes the residual class-number ambiguity. In particular we can remove the augmentation quotient in the first assertion of Theorem~\ref{rayextra}.

\begin{introtheorem}[Both imaginary bases at twenty-three]\label{full10}
Take \(p=23\), \(R=\Q(\sqrt{13})\), and take \(K\) to be either \(\Q(\sqrt{-31})\) or \(\Q(\sqrt{-403})\). Put \(M=KR\), \(q=23^{n-1}\), \(T=y-1\) with \(x,y\) as in Theorem~\ref{dihedral9}. Then for every \(n\ge1\)
\[
 A_{23}(B_n^{\rm ac})=0,\qquad
 A_{23}(MK_n)\simeq(\Z/q\Z)[T]/(T^2),\qquad
 \varprojlim_n A_{23}(MK_n)\simeq\Z_{23}[T]/(T^2),
\]
with \(x\) acting trivially and norm maps given by reduction. For a surjection \(\Gamma\to\Z_{23}\), consider its degree-\(q\) layer over \(M\). If \(x\) maps to a generator the \(23\)-class group vanishes. Otherwise normalize the image of \(y\) to one and denote the image of \(x\) by \(a\). The group is cyclic of order \(23^{\min(n-1,2v_{23}(a))}\), with \(v_{23}(0)=+\infty\).
\abcproof{eval10}
\end{introtheorem}

The initial derivative criterion of Proposition~\ref{deriv10} concerns a real quadratic field of prime discriminant inert in the imaginary base. The calculation for \(23\) uses the smaller imaginary discriminant and the interchange in Corollary~\ref{mirror9}. It determines a principalization slope modulo \(23\) without constructing a generator in a degree-\(46\) field.

\subsection{One class for both coefficients}
Return to all the hypotheses of Theorem~\ref{dihedral9}, with \(p\) odd. Write \(D=D_2^{\rm ac}\), \(B=B_2^{\rm ac}\), \(P=P_2^*\), \(G=\Gal(D/M)=\langle h\rangle\), and let \(\tau\) be the involution acting on \(R\) alone over the anticyclotomic extension of \(K\). Write \(U_F\) for ordinary units of a field \(F\) modulo roots of unity and use additive notation on these lattices. Put
\[
 V=\ker(N_{D/M}:U_D\longrightarrow U_M)^{\tau=-1}.
\]
Use arithmetic reciprocity with \(x\) normalized by \(1+p\) at the first prime over \(p\). Let \(b,d\) be the first coefficients of the two local series of Proposition~\ref{sharp8}, respectively. Let \(\eta^\circ\) be the product of discriminant ratios of degree-\(p^2\) isogenies defined in Section~\ref{reverse11}. For \(p=3\) take its cube root in \(D\), denoted by \(\eta^\flat\), and otherwise put \(\eta^\flat=\eta^\circ\).

\begin{introtheorem}[Projective derivative and the reflection quotient]\label{both11}
The unit \(\eta^\flat\) exists and belongs to \(V\) modulo torsion. Its index satisfies
\[
 p^{v_p([V:\Z[G]\eta^\flat])}
 =p\,\#\big(A_p(B)/\langle P\rangle\big)^2.
\]
The class of \(\prod_{i=0}^{p-1}(h^i\eta^\flat)^{i^2}\) modulo \(p\)-th powers in \(D\) comes from a unique class \(\beta\) of \(p\)-units of \(R\) modulo \(p\)-th powers. Write \(v_1,v_2\) for the valuations at the two ordered primes of \(R\) over \(p\), normalized by \(v_i(p)=1\). For a representative \(u\), let \(u_2\) be its second local image and put
\[
 m=v_1(u)\bmod p,\qquad
 j=\frac{(p^{-v_2(u)}u_2)^{p-1}-1}{2p}\bmod p.
\]
There is a scalar \(\lambda\in\F_p^\times\) such that
\[
 (m,j)=\lambda(\overline b,\overline d).
\]
In particular \(\beta\) is nontrivial exactly when the ramified class generates \(A_p(B)\), including the trivial group. The case \(m=0,\ j\ne0\) detects the full two-variable module of Theorem~\ref{dihedral9} even when the reflection group is nonzero.
\abcproof{reverse11}
\end{introtheorem}

The norm index will be identified with the order of the ramified class. This replaces a possible factor of \(p\) in the determinant comparison by an exact group invariant. The product allows relative conductor one, split conductor primes, dyadic conductors and primes ramified in both quadratic fields. At three the cube extraction is essential to the formula for this product.

\subsection{Reflection groups and universal norms}
Keep the hypotheses immediately preceding Theorem~\ref{dihedral9}, the ordered primes and the reciprocity convention of Theorem~\ref{both11}. For \(n\ge2\) write \(a=n-1,\ q=p^a,\ D(q)=D_n^{\rm ac},\ B(q)=B_n^{\rm ac}\), and \(P(q)=P_n^*\). Put
\[
 \mathcal R=\Z_p[[W]],\quad
 N_q(W)=\sum_{j=0}^{(q-1)/2}\binom q{2j+1}W^j,\quad
 \mathcal S_q=\mathcal R/(N_q).
\]
On \(D(q)\), \(y\) induces a generator \(h_q\) over \(M\). On its abelian ray group and local multiplicative groups use \(t=(h_q-1)/(h_q+1)\) and \(W=t^2\). This last operator preserves the two reflection signs. Let \(Y_E\) denote the maximal abelian pro-\(p\) Galois group over \(E\) unramified outside \(p\). Identify \(Y_{B(q)}\) with the \(c\)-fixed part of \(Y_{D(q)}\) by extension of ideles, where \(c\) denotes complex conjugation. Write \(\tau\) for the involution on the real quadratic factor. For a local element \(z\) at the first prime of \(B(q)\) above \(p\), let \(\Delta_q(z)\) be the class of the pair \((z,(\tau z)^{-1})\) in \(Y_{B(q)}\), with ones elsewhere.

In the negative \(\tau\)-part of the \(p\)-unit lattice of \(R\) tensored with \(\Z_p\), take coordinates
\[
 m=v_1(w),\qquad j=\frac{\log_p(p^{-m}w_1)}{2\log_p(1+p)} .
\]
Here \(w_1\) is the first local image and the \(p\)-adic logarithm kills roots of unity. In this formula the subscripts on local images denote the two embeddings of \(R\), corresponding to the same numbered primes of \(M\). The formulas extend linearly. Since the other local image is its inverse on this sign, its unit part is \((1+p)^{-2j}\) modulo roots of unity. Its \((p-1)\)-st power is \(1+2pj\bmod p^2\), giving exactly the second coordinate of Theorem~\ref{both11} after reduction. Denote by \(\mathcal L_q\) the image in these coordinates of the norms to \(R\) of the negative \(\tau\)-part of the \(p\)-units of \(B(q)\) tensored with \(\Z_p\).

\begin{introtheorem}[Two local classes and the common norm line]\label{refnow12}
The module \(Y_{B(q)}^{\tau=-1}\) is free of rank one over \(\mathcal S_q\). Choose compatible local norm lifts \(u_q,v_q\) of \(1+p,p\), respectively, at the first prime. In a compatible basis specified in Section~\ref{rayproof12}, the coordinates of \(-\Delta_q(u_q),\ \Delta_q(v_q)/2\) are the reductions of two series \(\mathcal F,\mathcal G\in\mathcal R\) with
\[
 \mathcal F(0)=2b,\qquad \mathcal G(0)=2d .
\]
In particular an arbitrary basis gives the two constants modulo \(q\) up to a common unit. Smith reduction over \(\Z_p\) in the following descriptions gives all elementary divisors.
\[
\begin{aligned}
 A_p(B(q))&\simeq\mathcal S_q/(\mathcal F,W\mathcal G),\\
 A_p(D(q))^{c=-1}&\simeq\mathcal S_q/(W\mathcal F,W\mathcal G),\\
 A_p(B(q))/\langle P(q)\rangle &\simeq\mathcal S_q/(\mathcal F,\mathcal G).
\end{aligned}
\]
The class \(P(q)\) corresponds to \(\mathcal G\) in the first line. The norm lattice has index \(q\) in \(\Z_p^2\). With \(H=\gcd(\mathcal F,\mathcal G)\) and \((f,g)=(\mathcal F/H,\mathcal G/H)\), write
\[
 (f(0),g(0))=p^\sigma \mathbf v,\qquad
 \mathbf v\in\Z_p^2\ \text{primitive}.
\]
Put \(I=(f,g)\), \(h(I)=\min\{i\ge0:p^i\in I\}\),
\(r(I)=\dim_{\F_p}\mathcal R/(p,I)\). These numbers are finite.
Define
\[
 a_{\mathrm n}=\max\{1,\ h(I)+\max(\sigma,\max\{i\ge0:p^i\le 2r(I)+1\})\}.
\]
Then for any completion \((\mathbf v,\mathbf w)\) to a basis,
\[
 \bigcap_{a\ge1}\mathcal L_{p^a}=p^\sigma\Z_p\mathbf v,
 \qquad
 \mathcal L_{p^a}=p^\sigma\Z_p\mathbf v\oplus
 p^{a-\sigma}\Z_p\mathbf w\quad(a\ge a_{\mathrm n}).
\]
At any \(a\ge1\) the second equality holds for every completion
exactly when \(I\cap(N_{p^a})\subseteq(p^\sigma,W)I\).
This includes \(b=d=0\) in \(\Z_p\). If \((b,d)\ne(0,0)\), the common line over \(\Q_p\) is spanned by \((b,d)\).
\abcproof{rayproof12}
\end{introtheorem}

When the pair is nonzero the constants recover the slope to arbitrarily high finite precision by going up the tower. A single level can lose all projective information when both coordinates are divisible by \(q\). Corollary~\ref{depth12} distinguishes the further information available at the first level. Proposition~\ref{smith12} gives an explicit threshold for the eventual elementary divisors. Examples~\ref{normsharp12} and~\ref{smithsharp12} show that both bounds are attained for abstract presentations. Compare the reflection ranks of Lemmermeyer \cite{lemm12}, the dihedral class number relations in \cite{cap9} and the computation of abelian \(p\)-ramification in \cite{gras12}. For the intersection of norms of \(p\)-units in cyclotomic towers see Jaulent \cite{jaul12}. Here the reflection fields are generally nonnormal over the real base. The point is to recover both signs, a distinguished class and a norm direction from the same two local images throughout a tower. The argument uses the free group calculation and does not require the CM index formula.

\subsection{A finite test and a tower with two sharp thresholds}
Retain the hypotheses of Theorem~\ref{refnow12}. Write
\(J(q)=A_p(B(q))/\langle P(q)\rangle\),
\(A^+(q)=A_p(B(q))\) and \(A^-(q)=A_p(D(q))^{c=-1}\).
A list of exponents \(e\) denotes an additive direct sum of cyclic
groups of orders \(p^e\), including trivial groups when \(e=0\).

\begin{introtheorem}[Two equal orders and all higher signs]\label{stable13}
Suppose \(\#J(p)=\#J(p^2)=p^k>1\). Put \(s=(p-1)/2\),
\(k=sl+r\), \(0\le r<s\). Then
\[
 (\mathcal F,\mathcal G)=(N_p,W^k),\qquad
 J(p^a)\simeq\mathcal S_p/(W^k)\quad(a\ge1).
\]
In the norm formula of Theorem~\ref{refnow12}, \(\sigma=1\)
and the least level from which the formula holds for every
completion of the primitive direction is \(a=2\).

At every \(a\ge1\) the list for \(A^-(p^a)\) consists of
\(r\) copies of \(l+1\), \(s-r-1\) copies of \(l\), and
\[
 m=\min(l,a-1),\qquad l+a-m .
\]
In particular the first level from which
\(A^-(p^a)\simeq J(p)\oplus\Z/p^a\Z\) is exactly \(l+1\).
Moreover \(A^+(p^a)\) has constant order for \(a\ge1\)
if and only if \(P(p)\ne0\). In that case
\(A^+(p^a)\simeq\mathcal S_p/(W^{k+1})\), and
\(\#\langle P(p^a)\rangle=p\) for every \(a\ge1\).
\abcproof{stableproof13}
\end{introtheorem}

\begin{introtheorem}[A nonzero stationary reflection group]\label{real13}
Let \(p=3,\ K=\Q(\sqrt{-43}),\ R=\Q(\sqrt{13})\).
In this tower \((\mathcal F,\mathcal G)=(3,W)\) and
\((\mathcal F,W\mathcal G)=(9,W+3)\). For all \(a\ge1\),
\[
 \begin{aligned}
 J(3^a)&\simeq\Z/3\Z,\qquad A^+(3^a)\simeq\Z/9\Z,\\
 A^-(3^a)&\simeq
 \begin{cases}
 \Z/9\Z &a=1,\\
 \Z/3^a\Z\oplus\Z/3\Z &a\ge2.
 \end{cases}
 \end{aligned}
\]
Both the adapted norm basis and the eventual negative Smith
decomposition start at \(a=2\). In particular \(\mathcal L_9=3\Z_3^2\).
\abcproof{realproof13}
\end{introtheorem}

For stability in potential cyclic towers see Li
\cite[Theorem 1.1]{li13}, following Fukuda. The hypothesis there
includes total ramification at a prime in the Galois tower.
In our example over \(R\), at three the quadratic step is
unramified and at other places the pro-three step is unramified.
We use the separate presentations, including the quotient by
the ramified class. The arithmetic certificate uses a certified
class group in degree six and ten principal ideal identities in
degree eighteen. No class number conjecture in degree eighteen
is involved.

\subsection{Splitting before stabilization}
Continue with the data of Theorem~\ref{refnow12}. Define
\(I_0=(\mathcal F,\mathcal G)\), \(Q_q=(N_q-q)/W\).
For \(1\le i\le a\) put \(u=p^i,\ q=p^a\), and set
\[
 \mathcal U_{a,i}=A^-(q)/W N_u A^-(q),\qquad
 \delta_i=\min\{j\ge0:\overline Q_u\in uJ(u)+J(u)[p^j]\},
\]
where the bar denotes the image in \(J(u)=\mathcal R/(I_0,N_u)\).
This minimum exists by finiteness. The quotient at \(i=a\) is
the entire negative group.

\begin{introtheorem}[Persistent splitting and tests at earlier layers]\label{split14}
For every such pair \((a,i)\) there is an exact sequence of additive groups
\[
 0\longrightarrow J(u)\xrightarrow{\ W\ }\mathcal U_{a,i}
 \xrightarrow{\ W=0\ }\Z/q\Z\longrightarrow0 .
\]
It splits exactly when \(a\ge i+\delta_i\), equivalently when the
middle group is abstractly isomorphic to the direct sum of the ends.
For the full group, splitting at \(a\) holds exactly when
\[
 Q_q\in I_0+(q).
\]
It then holds at all higher levels. If \(\delta_i>0\), full splitting
is impossible at any \(a<i+\delta_i\). This bound gives the exact
first splitting level when also \(\#J(u)=\#J(pu)\).
\abcproof{proofsplit14}
\end{introtheorem}

\begin{introtheorem}[A quotient first splitting at level four]\label{four14}
Take \(p=3,\ K=\Q(\sqrt{-43}),\ R=\Q(\sqrt{2053})\).
Then \(\#J(3)\ge27\). For all \(a\ge1\), with \(m_a=\min(3,a-1)\),
\[
 \frac{A^-(3^a)}{(W N_3,W^4)A^-(3^a)}
   \simeq\Z/3^{m_a}\Z\oplus\Z/3^{a+3-m_a}\Z.
\]
The induced extension of \(\Z/3^a\Z\) by \(\Z/27\Z\) splits
precisely for \(a\ge4\). The full negative extension is nonsplit
for \(a=1,2,3\).
\abcproof{prooffour14}
\end{introtheorem}

The test retains the position of one element in a finite module.
Class numbers alone generally leave this position undetermined.
Theorem~\ref{four14} uses a lower bound on a single class order
in degree six. Theorem~\ref{exact16} below determines the full group.

\subsection{Integral localization in towers}
In the next result \(p\) is any prime. For an abelian variety \(A\)
over a number field \(F\) write \(C_v\subset H^1(F_v,A[p])\) for the
image of \(A(F_v)/pA(F_v)\) by Kummer theory. Use \(C_w\) over
extensions in the same sense.

\begin{introtheorem}[Propagation of strict vanishing]\label{strict14}
Let \(L/F\) be a finite Galois extension of \(p\)-power degree. Suppose
\(A(F_v)[p]=0\) at every \(v\mid p\), and for every \(v\nmid p\),
including infinity, and \(w\mid v\) assume
\[
 \operatorname{res}_{L_w/F_v}^{-1}C_w=C_v.
\]
If \(R_1(A/F)=0\), then for all intermediate fields \(F'\)
and every \(n\ge1\),
\[
 R_n(A/F')=0.
\]
The local condition away from \(p\) holds if the infinite and bad
places split completely and every ramified good place \(v\nmid p\)
has \(\widetilde A(k_v)[p]=0\), where \(\widetilde A\) is the reduction
and \(k_v\) the residue field.
\abcproof{proofstrict14}
\end{introtheorem}

For related control of usual Selmer conditions see
\cite[Lemma 4.9]{pat14}. Under the hypotheses above for
an elliptic curve over \(\Q\) and a multiquadratic extension at
\(p=2\), Proposition~\ref{locsign17} shows that the Selmer
localization map is onto at every finite coefficient level
exactly when all the corresponding rational twists have negative
root number. In this case the same assertion for points is
equivalent to positivity of every twist rank.
Corollary~\ref{twocurves14} constructs a common tower for two
curves using primes of density \(1/9\) for Selmer localization.
Over a subtower formed from primes of density \(1/36\), the
rank theorem of Kriz and Li \cite{kl13} gives the conclusion
on points as well. Proposition~\ref{imag18} allows imaginary
fields for the curve of conductor \(243\). The Selmer corank
then has only two possible ratios to the field degree in the
specified tower, namely one or one half.

The stronger Proposition~\ref{stablelocal19} identifies the whole
Selmer module at each level. For either curve over a finite field
extension \(K/\Q\) in the first common tower, passing to
\(K(\sqrt2)\) preserves the Selmer groups by restriction and
the quadratic twist by two over \(K\) has trivial two-primary
Selmer group. The same comparison holds in the larger towers
specified there. The proof first uses the norm on dyadic formal
groups and then descends every upper Selmer class at level one
by local duality. It uses neither \textup{(S)} nor \textup{(R)}.
The applications to class numbers in Theorem~\ref{tg} concern
a different curve and do not require this comparison.

Proposition~\ref{broad20} extends the integral calculation to
the two enlarged towers. It uses reciprocity at infinity for
conductor \(37\) and the self-twist up to isogeny for conductor
\(243\). Corollary~\ref{traces20} tests equality of the rank and
Selmer corank by at most two traces and determines the index
of the rational twist lattices in that case.
Corollary~\ref{imagratio20} gives the simultaneous ranks in a
common imaginary subtower and proves finiteness at all primes
there by transfer from the individual twists, without assuming
\textup{(S)} or \textup{(R)}.

\subsection{The first split level of the entire negative group}
We now ask for the first split level even when the sizes of the kernels
\(J(p^a)\) never stabilize. Use the presentation in
Theorem~\ref{refnow12} and set
\[
 Z_\infty=\mathcal R/I_0,\quad
 r_\infty=\dim_{\F_p} Z_\infty/pZ_\infty,\quad
 T_\infty=Z_\infty[p^\infty].
\]
Here \(r_\infty\) can be infinite. In the finite case define
\[
 \kappa=\min\{i\ge1:(p^i-1)/2>r_\infty\},\qquad
 u_0=p^\kappa,\qquad z_0=Q_{u_0}\bmod I_0 .
\]
For an additive group \(Y\), \(Y[p^0]\) denotes its zero subgroup.

\begin{introtheorem}[An exact threshold from one obstruction]\label{sharp15}
If \(r_\infty\) is infinite, the entire negative extension in
Theorem~\ref{split14} never splits. Otherwise a split level exists
if and only if
\[
 z_0\ \in\ u_0 Z_\infty+T_\infty .
\]
When it exists, the first one is
\[
 \kappa+\min\{j\ge0:z_0\in u_0 Z_\infty+T_\infty[p^j]\}.
\]
All later levels split. These assertions also hold for the corresponding
abstract presentations for any ideal \(I_0\) giving finite groups at
each level.
\abcproof{proofsharp15}
\end{introtheorem}

Here and below, a splitting means a section of the indicated
sequence of additive groups at that level. It need not respect
the action of \(W\) or choices of sections at other levels.
This criterion uses the full ideal of two ray coordinates. It replaces
the sequence of membership problems by a single test once that ideal
is known. A finite matrix for the first layer alone need not recover
this ideal. At three an especially short test applies if
\(r_\infty\le2\). In that range a split level exists precisely when
\(Z_\infty\) is finite, and its first value is one plus the least
exponent \(j\) such that \(3^j Z_\infty=0\).

We now sharpen the numerical example of Theorem~\ref{four14}.
Write \(k_q=\ell(J(q))\) and use length \(+\infty\) for an
infinite finitely generated \(\Z_3\)-module.

\begin{introtheorem}[Small growth and a finite decision at three]\label{growth15}
At \(p=3\) suppose \(k=k_3>0\) and \(k_9\le k+1\).
Then \(Y=(W+3)Z_\infty\) is cyclic over \(\Z_3\).
For every \(a\ge1\),
\[
 J(3^a)= Z_\infty/3^{a-1}Y,\qquad
 k_{3^a}=k+\min\{a-1,\ell(Y)\}.
\]
The first level of full splitting, possibly infinite, equals
\[
 1+k+\ell(3^k Z_\infty).
\]
It equals \(1+k\) precisely when \(3^k J(3^{k+1})=0\).
For the two fields in Theorem~\ref{four14}, unconditionally,
\[
 k_3=3,\qquad 3\le k_9\le4 .
\]
Consequently the fourth level splits in full precisely when
\(27J(81)=0\). Equivalently, \(Z_\infty\) must be isomorphic to
one of the rings
\[
 \Z/27\Z,\qquad
 (\Z/27\Z)[X]/(X^2-\lambda X),\quad \lambda\in3\Z/27\Z.
\]
Here \(X\) maps to \(W+3\) in the second case.
\abcproof{rayunit15}
\end{introtheorem}

For the next theorem return to the general hypotheses of Theorem~\ref{dihedral9} and assume in addition that
\(\mathcal O_K^\times=\{\pm1\}\) and \(R=\Q(\sqrt r)\), where
\(r\equiv1\bmod4\) is prime and inert in \(K\). In \(D(q)\)
take the ordinary units modulo torsion, then the kernel of norm
to \(M\) on which \(\tau\) acts by inversion. Denote its
\(p\)-adic completion by \(\mathcal V_q\). An orbit of tests
consists of reduction at a split prime followed by a power
residue character of order \(p\), applied to every conjugate
over \(M\). We use primes split also in the ring class field
of conductor \(rpq\) and the required cyclotomic field, as
specified in Section~\ref{proofexact16}. The tests separate the
lattice if the common kernel on \(\mathcal V_q/p\mathcal V_q\)
is zero. With sufficient precision, separation turns the
residue bound of Lemma~\ref{mat15} into an equality.

\begin{introtheorem}[Two residue orbits and a first splitting level of five]\label{exact16}
At every \(q=p^a>1\), the minimum number of orbits separating
\(\mathcal V_q\) is the minimum number of generators of
\(\mathcal I_q=I_0\mathcal S_q\). It is one or two.
If \(r_\infty=1\), one orbit suffices at \(a=1\). At \(a\ge2\)
one suffices precisely when \(k_q>k_{q/p}\).

For \(K=\Q(\sqrt{-43})\), \(R=\Q(\sqrt{2053})\), \(p=3\), we have
\(Z_\infty\simeq\Z/81\Z\). Put \(l_a=\min(a+2,4)\),
\(m'_a=\min(a-1,4)\). For all \(a\ge1\),
\[
\begin{aligned}
 J(3^a)&\simeq\Z/3^{l_a}\Z,\qquad
 A^+(3^a)\simeq\Z/3^{\min(a+2,5)}\Z,\\
 A^-(3^a)&\simeq\Z/3^{m'_a}\Z\oplus
                    \Z/3^{a+l_a-m'_a}\Z .
\end{aligned}
\]
The ramified class \(P(3^a)\) vanishes for \(a\le2\) and has
order three thereafter. The full negative extension splits
exactly for \(a\ge5\), one level later than the quotient in
Theorem~\ref{four14}.
\abcproof{proofexact16}
\end{introtheorem}

Thus \(27J(81)\) has order three. The proof only requires
arithmetic through \(q=27\). The two primes test independence
on a two-dimensional space over the base field, even though the
unit lattices upstairs have unbounded ranks.

\subsection{Capitulation and the number of residue orbits}
Assume only the hypotheses of Theorem~\ref{dihedral9}. Put
\(B(1)=R\), \(J(1)=0\), \(k_1=0\), and choose the reflection
compatibly in the tower. The two primes above \(p\) have opposite
\(p\)-classes, so \(J(q)\) is the \(p\)-class group of the ring
of \(p\)-integers of \(B(q)\). Write
\[
 j_{i,a}: J(p^i)\longrightarrow J(p^a)\qquad(0\le i<a)
\]
for extension of ideals. For \(J\), capitulation always refers to this quotient by
the ramified class. Define \(\mathcal V_q\) as before, allowing tests
at degree-one primes of any fixed finite abelian extension of
\(M\) containing \(D(q)\) and \(\mu_p\). For \(q=p^a\) set
\[
 H_{q/p}=N_q/N_{q/p},\qquad
 d_a'=\deg H_{q/p}=p^{a-1}(p-1)/2,\qquad N_1=1 .
\]

Here and below \(\mathcal I_q=I_0\mathcal S_q\) and
\(k_q=\ell(J(q))\) for every allowed prime.

\begin{introtheorem}[Capitulation at every step]\label{cap17}
For \(a\ge1\) we have
\[
 \dim_{\F_p}\ker j_{a-1,a}
   =\ell\big(J(q)/H_{q/p}J(q)\big)-(k_q-k_{q/p}).
\]
The following conditions are equivalent.
\begin{enumerate}
\item The map \(j_{a-1,a}\) is injective.
\item The ideal \(\mathcal I_q\) is principal.
\item The lattice \(\mathcal L_q\) contains a primitive vector.
\item One residue orbit suffices to separate \(\mathcal V_q\).
\end{enumerate}
If any condition fails, two orbits are necessary and sufficient
at this and every higher level. If
\(r_q=\dim_{\F_p}J(q)/pJ(q)<d_a'\), the first term on the
right of the formula is \(r_q\). Thus one orbit suffices in
this range exactly when the length increases by \(r_q\).

For \(p=3\) and \(r_\infty\le2\), fix any \(i\ge1\).
The first level of full negative splitting, taken to be
infinite if splitting never occurs, equals
\[
 1+\min\{b\ge0:j_{i,i+b}=0\},
\]
where \(j_{i,i}\) denotes the identity and an empty minimum
is infinite. In the example of Theorem~\ref{exact16}, total
capitulation takes exactly four steps from every such \(i\).
\abcproof{proofcap17}
\end{introtheorem}

The formula tests injectivity in a single step.
Lemma~\ref{transfer17} and Corollary~\ref{bothcap17} give
the kernels between arbitrary layers on the quotient and both
signs. In the same example the full positive group takes five
steps to capitulate. The negative group has a cyclic quotient
on which every extension map is injective. For capitulation of \(S\)-ideals in \(\Z_p\)-extensions
see Sumida \cite{sum17}. For the relation to the maximal finite
Iwasawa submodule compare Bandini and Caldarola
\cite[Proposition~3.3]{bc17}. Here the reflection fields need
not be normal over \(R\). The same local ideal controls their
transfer kernels, norm lattices and residue tests.

\subsection{One tower and infinitely many geometric curves}

For the following result set \(q^*=(-1)^{(q-1)/2}q\)
for odd primes \(q\). Write \(D^+\) for the largest real
subfield of a multiquadratic field \(D\).
The regular group ring for a quotient group is viewed as a
module for the original group by inflation.

\begin{introtheorem}[Two infinite lists in a single tower]\label{tower22}
There are infinitely many primes \(q\) of each odd residue
class modulo four, forming a set \(\mathcal P_0\), and two
infinite families of elliptic curves over \(\Q\), with
positive and negative discriminant respectively, together
pairwise geometrically nonisogenous. The set has density zero but
\[
 \sum_{\substack{q\in\mathcal P_0\\q\equiv i\bmod4}}\frac1q=\infty
             \qquad(i=1,3).
\]
Every prime in
\(\mathcal P_0\) admits a sixth root of two. For every
finite subfield
\[
      D\subseteq\Q(\sqrt{q^*}:q\in\mathcal P_0),
\]
every curve \(A\) from either list and every \(n\ge1\),
setting \(F=D^+\) for positive and \(F=D\) for negative
discriminant, one has
\[
 \Sel_{2^n}(A/D)\simeq(\Z/2^n\Z)[\Gal(F/\Q)],
 \qquad
 \operatorname{corank}_{\Z_2}\Sel_{2^\infty}(A/D)=[F:\Q].
\]
The isomorphisms are compatible over coefficient levels.
The same formulas hold on this tower for \(37{\rm a}1\)
with \(F=D^+\) and for \(43{\rm a}1,243{\rm a}1\)
with \(F=D\).

If the rational two-primary Selmer converse in coranks zero
and one of \cite{converse19} is used, then on both lists
\[
       \rk A(D)=[F:\Q],\qquad
       \#\Sha(A/D)<\infty,\qquad 2\nmid\#\Sha(A/D).
\]
In that case, for any intermediate field \(K\) of \(D/\Q\),
the index modulo torsion in \(A(D)\) of the sum of the
images of the quadratic twists over \(K\) trivialized by \(D\),
including the trivial twist, is
\[
                   [F:F\cap K]^{[F:\Q]/2}.
\]
For the three specified curves these conclusions on points
and finiteness hold without the general converse.
\abcproof{towproof22}
\end{introtheorem}

The construction has two stages. First we twist an arbitrary
curve with good supersingular reduction at two until its
ordinary two-Selmer line is detected at two and, when needed,
at infinity. Then we alternate choosing geometric curves with
prescribed reductions and choosing tower primes. Thus every
new curve must pass all earlier tests, and each new prime
must work for all earlier curves. The positive density of admissible primes at each stage
allows us to retain divergent reciprocal sums in the limit.
For comparison, Costa and Lozano-Robledo \cite[Abstract]{costa22}
give constructions with large lower bounds on rank growth for
an individual curve under parity or other hypotheses. Here
the curve may first be twisted. The simultaneous assertion
concerns exact integral Selmer modules in every subfield.

\subsection{Sharp density and the obstruction to a Heegner input}

Take two elliptic curves \(C_+,C_-\) over \(\Q\) of opposite
discriminant signs, good supersingular at two, with multiplicative
reduction of odd minimal discriminant valuation at every bad prime.
One may take \(37{\rm a}1,43{\rm a}1\). Write \(\mathcal P_*\)
for the good odd primes of both curves with no local two-torsion
on either curve. A prime density below is relative to the primes.

\begin{introtheorem}[Sharp common density]\label{dense23}
There are two infinite lists of elliptic curves \(A/\Q\), together
pairwise geometrically nonisogenous, with \(A[2]\simeq C_\pm[2]\)
as Galois modules on the respective lists. They are good
supersingular at two, with the respective discriminant signs.
The set \(\mathcal P_*\) has density \(1/9\), equally divided
between the two odd classes modulo four. For every finite
subfield
\[
 D\subseteq\Q(\sqrt{-1},\sqrt q:q\in\mathcal P_*),
 \qquad F=\begin{cases}D^+&\text{on the positive list},\\
                         D&\text{on the negative list},\end{cases}
\]
we have, compatibly over levels \(n\ge1\),
\[
 \Sel_{2^n}(A/D)\simeq(\Z/2^n\Z)[\Gal(F/\Q)],
 \qquad \operatorname{corank}_{\Z_2}\Sel_{2^\infty}(A/D)=[F:\Q].
\]
The rank, finiteness and relative index conclusions of
Theorem~\ref{tower22} for varying curves hold with the same
converse input. The bound \(1/9\) on upper density is optimal
even requiring only the mod two formula over \(\Q\) and the real
quadratic subfields of the signed tower generated by the
\(\sqrt{q^*}\). None of the constructed curves admits the
Heegner unit condition \textup{(F)} of \cite{kl13}.
\abcproof{dproof23}
\end{introtheorem}

Proposition~\ref{iff23} gives a criterion for positive density
for arbitrary lists. Proposition~\ref{block23} shows that even
varying the Heegner fields, condition \textup{(F)} can then occur
for only finitely many distinct \(j\)-invariants. This obstruction
concerns a sufficient criterion and leaves the actual ranks of
the varying lists open without a further input.
Proposition~\ref{signed24} computes the optimal density for
the full signed tower. For the three fixed curves there is a
different outcome. Propositions~\ref{move24}, \ref{rankmove24}
and~\ref{fullrank24} remove the fixed splitting requirements
of the initial Heegner argument. The simultaneous three-cubic
prime density for ranks increases from \(1/108\) to \(1/27\),
and the two-cubic optimum \(1/9\) is attained for the ranks
of the fixed pair of conductors \(37,43\) as well as for
their integral Selmer modules. The optimality statement
concerns Selmer regularity.

\section{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}[y=8.3mm]
\node[block] (a) at (-4.7,0) {Ray presentation\\Theorem~\ref{refnow12}};
\node[main] (b) at (0,0) {Splitting test\\Theorem~\ref{split14}};
\node[block] (c) at (4.7,0) {First layer\\Corollary~\ref{first14}};
\node[block] (d) at (0,-1.8) {Ideal and residue\\identities};
\node[main] (e) at (4.7,-1.8) {Threshold four\\Theorem~\ref{four14}};
\node[block] (f) at (-4.7,-3.6) {Sign test\\Proposition~\ref{locsign17}};
\node[main] (g) at (0,-3.6) {Strict vanishing\\Theorem~\ref{strict14}};
\node[block] (h) at (4.7,-3.6) {Integral map\\Corollary~\ref{twocurves14}};
\draw[arr](a)--(b);\draw[arr](b)--(c);\draw[arr](c)--(e);
\draw[arr](d)--(e);\draw[arr](g)--(h);\draw[arr](g)--(f);
\draw[arr](f.south)--++(0,-.5)-|(h.south);
\end{tikzpicture}
\legendtext
\end{center}

Theorem~\ref{both11} supplies the coordinate and index identities for Corollaries~\ref{twores11} and~\ref{rootindex11}. Corollary~\ref{rootorder11} uses the latter identity and the descent in Proposition~\ref{deriv10}.
\begin{center}
\begin{tikzpicture}[y=8.1mm]
\node[hyp] (s) at (-4.5,0) {Finiteness (S)\\\cite{sha}};
\node[block] (k) at (0,0) {Kummer transition\\Lemma~\ref{ob}};
\node[main] (a) at (4.5,0) {Exact order\\Theorem~\ref{ta}};
\node[block] (r) at (-4.5,-1.7) {Localization\\Lemma~\ref{loc}};
\node[main] (b) at (0,-1.7) {Excess rank\\Theorem~\ref{tb}};
\node[main] (c) at (4.5,-1.7) {Class groups\\Corollary~\ref{tc}};
\node[block] (y) at (-4.5,-5.05) {Two transitions\\Lemma~\ref{two}};
\node[main] (z) at (0,-5.05) {General order\\Theorem~\ref{td}};
\node[main] (w) at (4.5,-5.05) {Fine corank\\Corollary~\ref{te}};
\node[block] (a1) at (-4.5,-6.8) {Local torsion\\Lemma~\ref{localcost}};
\node[block] (b1) at (0,-6.8) {Galois image\\Lemma~\ref{imagecost}};
\node[main] (c1) at (4.5,-6.8) {Uniform quotients\\Theorem~\ref{tf}};
\draw[arr](y)--(z);\draw[arr](z)--(w);\draw[arr](w)--(c1);
\draw[arr](b1)--(c1);\draw[arr](a1.south)--++(0,-.4)-|(c1.south);
\node[hyp] (v) at (0,-3.4) {Rank formula (R)\\analytic version};
\node[ext] (x) at (4.5,-3.4) {Comparison \cite{xib}};
\draw[arr](s)--(k);\draw[arr](k)--(a);\draw[arr](s)--(b);\draw[arr](r)--(b);
\draw[arr](v)--(b);\draw[arr](b)--(c);\draw[arr](a)--(c);\draw[arr](x)--(c);
\end{tikzpicture}
\legendtext
\end{center}

\begin{center}
\begin{tikzpicture}
\node[block] (i) at (-4.6,0) {Local presentation\\Theorem~\ref{refnow12}};
\node[block] (n) at (0,0) {Stopping test\\Proposition~\ref{stop13}};
\node[main] (r) at (4.6,0) {Both signs\\Theorem~\ref{stable13}};
\node[ext] (c) at (-4.6,-1.8) {Degree six\\\cite{paricert13}};
\node[block] (m) at (0,-1.8) {Orbit test\\Lemma~\ref{orbit13}};
\node[main] (v) at (4.6,-1.8) {Sharp thresholds\\Theorem~\ref{real13}};
\draw[arr](i)--(n);
\draw[arr](n)--(r);
\draw[arr](i)--(m);
\draw[arr](c.south) -- ++(0,-.55) -| (v.south);
\draw[arr](m)--(v);
\draw[arr](r)--(v);
\end{tikzpicture}
\legendtext
\end{center}

\subsection{The uniformity argument and the explicit curve}
\begin{center}
\begin{tikzpicture}
\node[ext] (s) at (-4.7,0) {Local degrees\\\cite{checcoli}};
\node[ext] (t) at (0,0) {Adelic image\\\cite{serre}};
\node[ext] (m) at (4.7,0) {Tate curve and\\isogenies \cite{advanced,mazurprime}};
\node[block] (a) at (-4.7,-1.8) {Local cost\\Lemma~\ref{localcost}};
\node[block] (b) at (0,-1.8) {Matrix algebra\\Lemma~\ref{imagecost}};
\node[block] (c) at (4.7,-1.8) {Odd and dyadic\\\ref{lem:oddadelic}, \ref{lem:dyadicimage}};
\node[main] (f) at (-2.35,-3.6) {Joint images\\Theorem~\ref{tf}};
\node[block] (d) at (4.7,-3.6) {Local tests\\\ref{dyadicseven}, \ref{oddlocseven}, \ref{lossseven}};
\node[main] (n) at (-4.7,-5.4) {Norm limit\\Corollary~\ref{normlimit}};
\node[block] (k) at (2.35,-5.4) {Kernel correction\\\ref{lem:absorb}, \ref{prop:four}};
\node[ext] (p) at (-4.7,-7.25) {Corollary~\ref{te}\\and parity \cite{dd}};
\node[main] (g) at (0,-7.25) {Explicit loss\\Theorem~\ref{tg}};
\node[main] (v) at (4.7,-7.25) {Solvable extension\\Proposition~\ref{vedplus}};
\foreach \aa/\bb in {s/a,t/b,m/c,a/f,b/f,c/d,d/k,f/n,f/k,k/g,p/g,g/v}
\draw[arr](\aa)--(\bb);
\end{tikzpicture}
\legendtext
\end{center}
In the first diagram the arrows from Theorems~\ref{ta} and \ref{tb} to Corollary~\ref{tc} concern its formulas under (S). Its other formulas follow from the comparison, using Lemma~\ref{two} for the exact identification. Theorem~\ref{tf} also uses the lift of Lemma~\ref{two} and Artin reciprocity. Corollary~\ref{te} supplies \(h_p\) for the two families. The odd part of Theorem~\ref{tg} yields Corollary~\ref{twistex}. Proposition~\ref{tensorprop} uses only the two matrix groups and elementary tensor calculations.

\subsection{Improved losses in the two families}
\begin{center}
\begin{tikzpicture}
\node[block] (a) at (-4.7,0) {Local torsion\\Lemma~\ref{dyadicseven}};
\node[block] (b) at (0,0) {Kernel cocycles\\Lemma~\ref{lem:absorb}};
\node[block] (c) at (4.7,0) {Matrix span\\Lemma~\ref{lem:dyadicimage}};
\node[block] (d) at (-2.35,-1.82) {Kernel at two\\Lemma~\ref{ker2small}};
\node[block] (e) at (2.35,-1.82) {Isogenous kernel\\Lemma~\ref{ksplit}};
\node[block] (f) at (-4.7,-3.64) {Anti-invariants\\Proposition~\ref{ramifiedthree}};
\node[block] (g) at (4.7,-3.64) {Split places\\Proposition~\ref{splittwo}};
\node[ext] (h) at (0,-3.64) {Artin reciprocity\\\cite{neuk}};
\node[main] (i) at (0,-5.46) {Family quotients\\Theorem~\ref{tg}};
\foreach \aa/\bb in {a/d,b/d,b/e,c/e,d/f,e/g,h/f,h/g,f/i,g/i}
\draw[arr](\aa)--(\bb);
\end{tikzpicture}
\legendtext
\end{center}
Proposition~\ref{lossseven} supplies the anti-invariant rank. Proposition~\ref{allthree} follows from Lemma~\ref{ksplit} and the commutator calculation there. The improvements use the annihilator argument of Theorem~\ref{tf}, the odd factors of Lemma~\ref{lem:oddadelic} and the congruence before Lemma~\ref{lem:absorb}.

\subsection{The ray tower and the two signs}
\begin{center}
\begin{tikzpicture}
\node[main] (g) at (-4.65,0) {Odd quotient\\Theorem~\ref{tg}};
\node[ext] (u) at (0,0) {Ray reciprocity\\\cite{neuk}};
\node[ext] (r) at (4.65,0) {Unit ranks\\\cite{sharifiray}};
\node[block] (s) at (-4.65,-1.9) {Sign separation\\Proposition~\ref{vedplus}};
\node[block] (q) at (4.65,-1.9) {Full inertia\\Lemma~\ref{rayquot}};
\node[main] (t) at (0,-3.65) {Ray quotient\\Theorem~\ref{raymain}};
\node[main] (e) at (-4.65,-5.4) {Two discriminants\\Corollary~\ref{rayexamples}};
\draw[arr](g)--(s);\draw[arr](u)--(s);\draw[arr](u)--(q);\draw[arr](r)--(q);
\draw[arr](q)--(t);\draw[arr](s)--(t);\draw[arr](t)--(e);
\end{tikzpicture}
\legendtext
\end{center}
The sign argument uses the compatible lifts of Corollary~\ref{normlimit}. Theorems~\ref{raywhole} and \ref{rayextra} use the module and ray calculations proved in this paper.

\begin{center}
\begin{tikzpicture}
\node[block] (a) at (-4.6,0) {Sign analysis\\Proposition~\ref{signedtwo}};
\node[block] (b) at (0,0) {Central quotients\\Proposition~\ref{centralray}};
\node[ext] (c) at (4.6,0) {Reciprocity\\\cite{neuk}};
\node[hyp] (d) at (-4.6,-1.75) {Odd inertia and\\residue degree one};
\node[block] (e) at (0,-1.75) {Prime generation\\Proposition~\ref{localtest}};
\node[block] (f) at (4.6,-1.75) {Local determinants\\Section~\ref{primegen}};
\node[main] (g) at (-4.6,-3.5) {Character bound\\Proposition~\ref{oddwitness}};
\node[main] (h) at (2.3,-3.5) {Full modules\\Theorem~\ref{raywhole}};
\draw[arr](a.west)--++(-.45,0)|-(g.west);
\draw[arr](d)--(g);\draw[arr](b)--(e);\draw[arr](c)--(e);
\draw[arr](e)--(h);\draw[arr](f)--(h);
\end{tikzpicture}
\legendtext
\end{center}
The additional branch for Theorem~\ref{rayextra} uses local units, the freeness criterion of \cite{barbray} and the exterior square in Proposition~\ref{secondaug}. Its elliptic factors use Proposition~\ref{vedplus}. Theorem~\ref{sample8} uses the quadratic presentation, the descent formula in Proposition~\ref{sharp8} and two local reciprocity tests in Lemma~\ref{jet8}.
Theorem~\ref{dihedral9} follows from the quadratic series presentation, its cyclic specialization, and the two sign presentations of Proposition~\ref{signs9}. Its proof is independent of the numerical example at three and of the further computations at 23.
Theorem~\ref{full10} uses the norm and index of the CM unit in Lemmas~\ref{unit10} and~\ref{index10}, the derivative criterion in Proposition~\ref{deriv10}, and the finite calculation in Lemma~\ref{res10}. The index uses complex multiplication, the Kronecker limit formula and the analytic class number formula. The input from the ray calculation is Theorem~\ref{dihedral9}. Neither the strict Selmer comparison nor any finiteness assertion on a Tate--Shafarevich group enters this argument.

\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (-4.65,0) {CM reciprocity\\and limit formula};
\node[main] (b) at (0,0) {Dihedral orders\\Theorem~\ref{dihedral9}};
\node[ext] (c) at (4.65,0) {Hilbert 90 and\\principal divisors};
\node[block] (d) at (-4.65,-1.8) {Relative conductor\\Lemma~\ref{discr11}};
\node[block] (e) at (0,-1.8) {Principalization\\Corollary~\ref{mirror9}};
\node[block] (f) at (4.65,-1.8) {Norm index\\Lemma~\ref{ambig11}};
\node[main] (g) at (0,-3.6) {Both coefficients\\Theorem~\ref{both11}};
\foreach \aa/\bb in {a/d,b/e,b/d,c/f,d/g,e/g,f/g}
\draw[arr](\aa)--(\bb);
\end{tikzpicture}
\legendtext
\end{center}
Theorem~\ref{both11} uses the two Hilbert 90 steps in the proof of Proposition~\ref{deriv10}. Lemma~\ref{kernel11} gives a separate check of Lemma~\ref{res10} by a cycle of degree-five isogenies. The general theorem does not use the residue calculation.

\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (-4.65,0) {Freeness and local\\reciprocity \cite{barbray,neuk}};
\node[block] (b) at (0,0) {Two-step quotient\\Proposition~\ref{sharp8}};
\node[ext] (c) at (4.65,0) {Power series\\\cite{sharpmod12}};
\node[block] (d) at (-4.65,-1.7) {Two ray images\\Lemma~\ref{reg12}};
\node[block] (e) at (0,-1.7) {Norm lattice\\Lemma~\ref{link12}};
\node[block] (f) at (4.65,-1.7) {Eventual divisors\\Proposition~\ref{smith12}};
\node[main] (g) at (0,-3.4) {All reflections\\Theorem~\ref{refnow12}};
\node[main] (h) at (-4.65,-3.4) {First layer\\Corollary~\ref{depth12}};
\foreach \aa/\bb in {a/d,b/d,d/e,c/f,d/g,e/g,g/h}
\draw[arr](\aa)--(\bb);
\draw[arr](c.east)--++(.42,0)|-(g.east);
\end{tikzpicture}
\legendtext
\end{center}
The elementary divisor calculation of Proposition~\ref{smith12} applies to the three presentations in Theorem~\ref{refnow12}. Only the final identification by a derivative in Corollary~\ref{depth12} additionally uses Corollary~\ref{rootorder11}.
For Theorem~\ref{cap17}, the norm-compatible presentation of
Lemma~\ref{link12} gives the extension map of
Lemma~\ref{transfer17}. The orbit criterion uses only the
separation and principality arguments in
Lemma~\ref{sep16} and Proposition~\ref{orbit16}. The equality
between the splitting level and the capitulation delay uses
Corollary~\ref{small15}. The numerical value four for this
delay also uses Theorem~\ref{exact16}.

\section{The finite obstruction and its transition}\label{level}
Keep the notation of Theorem~\ref{ta}. We assume
\textup{(S)} for the assertions involving \(e\) and \(\omega\).
The global Kummer sequence and local Kummer injections give maps
\[
 0\longrightarrow M/p^nM\longrightarrow\Sel_{p^n}(A/F)
 \longrightarrow S[p^n]\longrightarrow0,\qquad
 \Sel_{p^n}(A/F)\longrightarrow U/p^nU .
\]
The identification of local point quotients with those of their completions follows from an open subgroup isomorphic to a finite free \(\Z_p\)-module, with finite quotient. Localizing a lift of \(x\in S[p^n]\) gives a well-defined class
\(\delta_n(x)\in C/p^nC\), since changing the lift adds an element of the image of \(M\).
\begin{lemma}[The lifting obstruction]\label{ob}
There is an exact sequence
\[
 0\to\ker(f\bmod p^n)\to R_n(A/F)\to\ker\delta_n\to0 .
\]
Under \textup{(S)}, for \(n\ge e\) the map on \(S\) is
\[
 \delta_n(x)=p^{n-e}\widetilde{\delta_e(x)}\pmod{p^n C}
\]
for any lift to \(C\). Thus \(\ker\delta_n=\ker\omega\) for \(n\ge e+e(C_t)\).
\end{lemma}
\begin{proof}
A lift can be made locally zero precisely when its localization comes from global points modulo \(p^n\), proving exactness. The inclusion of coefficient modules \(A[p^e]\to A[p^n]\) induces the identity on the underlying \(H^1(F,A)\)-class. It sends a local Kummer class of \(P\) to that of \(p^{n-e}P\), since a \(p^e\)-division of \(P\) is a \(p^n\)-division of this multiple. This proves the formula and also its independence of the chosen representative. A splitting of \(C\) into torsion and a free summand shows that the torsion contribution dies for \(n-e\ge e(C_t)\), while multiplication by \(p^{n-e}\) embeds \(\overline C/p^e\overline C\) into \(\overline C/p^n\overline C\). The kernel is independent of the splitting.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{ta}]
Right exactness modulo \(p^n\) gives
\[
 \ell\ker(f\bmod p^n)=\ell(M/p^n M)-\ell(U/p^nU)+\ell(C/p^n C).
\]
For \(B=M,U,C\) each term is \(n\rk_{\Z_p}B+\ell(B_t)\) once \(n\ge e(B_t)\). The rank of \(C\) is \(\rk U-\rho\). Add the kernel length of Lemma~\ref{ob} to prove Theorem~\ref{ta}.
\end{proof}
The finite obstruction cannot in general be discarded on the basis of the transition law when \(\overline C\ne0\). For a module model \(C=\Z_p\), \(S=\Z/p\) and \(\delta_1(1)=1\bmod p\), every \(\delta_n\) is injective. This illustrates the role of the free quotient without asserting arithmetic realization.

\section{Characters and the local rank}\label{char}
\begin{lemma}[Localization over multiquadratic fields]\label{loc}
For an elliptic curve over \(\Q\) base changed to a finite multiquadratic field the localized point map satisfies
\[
 \rk_{\Z_p} M=\sum_{d\in D_F}r_d,\qquad
 \rho=\sum_{d\in D_F}\mathbf1_{r_d>0}.
\]
\end{lemma}
\begin{proof}
Work after tensoring with \(\Q_p\). The projector indexed by \(d\) is the average of the elements of \(\Gal(F/\Q)\) weighted by its character. On global points it picks out \(E^d(\Q)\otimes\Q_p\), by twisting the action and descending invariants. To justify passage through completion, use that global points are finitely generated and that taking invariants is a kernel of finitely many differences, preserved by flat extension to \(\Q_p\).

On the product over \(v\mid p\) the same operation picks out the rational local space for \(E^d\). Indeed twisting replaces the character subspace by invariants. Choose one place over \(p\). The invariant tuple is determined there by the decomposition-group invariants. On a sufficiently small open subgroup the formal logarithm identifies this representation after inverting \(p\) with \(F_v\) in a rational differential coordinate for the twist. Its invariant space is \(\Q_p\). A rational nontorsion point cannot vanish in this space, since a fixed nonzero multiple lies in the logarithm subgroup and has nonzero logarithm. Hence the local image on this character has rank one if \(r_d>0\) and zero otherwise. This part of the argument works at \(p=2\) because only rational projectors are used.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{tb}]
Subtract the two identities of Lemma~\ref{loc}. To identify the fine Selmer corank, pass to the full Kummer sequence. At a finite place away from \(p\), local points tensored with \(\Q_p/\Z_p\) vanish by the open pro-residue-characteristic subgroup and finite quotient. The same tensor vanishes at infinite places, by divisibility on the identity component and finiteness of the component group. The everywhere locally trivial subgroup of \(H^1(F,E[p^\infty])\) lies in the usual full Selmer group. Its intersection with global point classes is exactly the kernel of
\[
 M\otimes_{\Z_p}\Q_p/\Z_p\longrightarrow U\otimes_{\Z_p}\Q_p/\Z_p.
\]
In Smith normal form every nonzero diagonal entry has finite kernel on \(\Q_p/\Z_p\), so this kernel has corank \(r-\rho\). The remaining quotient embeds in \(S\), finite by hypothesis. Finally the \(L\)-function factors over the rational twists by Artin formalism. Under (R) the order of each factor is \(r_d\), so subtracting the number of vanishing factors gives the stated expression and proves Theorem~\ref{tb}.
\end{proof}

\section{Two transitions without a finiteness assumption}\label{uncond}
For a finite place away from \(p\) the local Kummer group at infinite level is zero, as in Section~\ref{char}. This also holds at infinity. Thus \(H\) is the everywhere locally trivial subgroup in Theorem~\ref{tb}. At the places above \(p\) we keep the torsion in the finite-level Kummer groups.

\begin{lemma}[Compatibility of connecting maps]\label{two}
There is a natural exact sequence, with no surjectivity assertion on the right,
\[
 0\to\ker(M_t/p^nM_t\to U_t/p^n U_t)\to R_n(A/F)
 \to H[p^n]\xrightarrow{\partial_n} B/p^nB.
\]
For \(x\in H[p^{n+1}]\) and \(y\in H[p^n]\) one has
\[
 \partial_n(px)=\partial_{n+1}(x)\bmod p^nB,\qquad
 \partial_{n+1}(y)=p\,\partial_n(y)\bmod p^{n+1}B .
\]
The last multiplication takes any representative of the class.
\end{lemma}
\begin{proof}
The map \(\Sel_{p^n}\to\mathcal S[p^n]\) is onto with kernel \(M_t/p^n M_t\). Indeed, in the Kummer sequences the right map on the group \(\Sha(A/F)[p^n]\) is the identity. On the left, \(M/p^nM\to(M\otimes_{\Z_p}\Q_p/\Z_p)[p^n]\) is onto with exactly that kernel by the structure theorem. The bottom sequence on \(p^n\)-torsion is right exact since the point term in the direct limit is divisible. Locally the corresponding surjection from \(U/p^nU\) has kernel \(U_t/p^nU_t\). Apply the snake lemma to these two horizontal surjections with the vertical localization maps. The cokernel on torsion is \(B/p^nB\). In particular \(\partial_n\) takes a finite-level lift, localizes it and records its torsion class modulo global torsion. Multiplication by \(p\) from coefficient level \(n+1\) to \(n\) reduces local point classes and multiplies infinite classes by \(p\). Inclusion in the other direction multiplies local point classes by \(p\) while preserving infinite classes. These are the two compatibilities.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{td}]
The finite \(p\)-Selmer group surjects onto \(\mathcal S[p]\), so \(H[p]\) is finite. By the structure theorem for discrete \(p\)-primary groups of finite corank, \(H\) splits noncanonically as \((\Q_p/\Z_p)^h\oplus D\) with \(D\) finite. Equivalently the dual is finitely generated over \(\Z_p\) by compact Nakayama. Global torsion injects into the product of local torsion groups, since completion at a place above \(p\) retains all local \(p\)-primary torsion. Thus \(e(M_t)\le e(U_t)\) and the first kernel in Lemma~\ref{two} vanishes for \(n\ge e(U_t)\).

The downward compatibility defines
\[
 \lambda((x_n)_n)=(\partial_n(x_n))_n\in\varprojlim B/p^nB=B .
\]
No simultaneous choice of lifts is needed. The projection of \(T_pH\) to \(H[p^n]\) has image \(H_{\rm div}[p^n]\), since finite summands have zero Tate module and division is possible in the divisible summand. Thus for \(n\ge e(B)\) the image of this summand under \(\partial_n\) equals \(\im\lambda\). If \(D\ne0\), start at \(e(D)\) on a chosen finite complement. The upward compatibility kills its image after \(e(B)\) further steps. This conclusion is automatic for \(D=0\). Taking lengths in the lemma now gives the claim. When \(B=0\), both outside terms already vanish at the indicated earlier level.

For the structural assertion use the canonical identification \(T_pH/p^nT_pH\simeq H_{\rm div}[p^n]\). When \(n\ge n_*\), one has \(p^nT_pH\subseteq\Lambda\), and the kernel of \(\partial_n\) on this summand corresponds to \(\Lambda/p^nT_pH\). The image of \(R_n(A/F)\) in \(H\) is exactly \(\ker\partial_n\), with zero kernel. A fixed splitting of \(H\to D\) has image killed by \(\partial_n\) at every such level, so it gives a splitting of the asserted sequence. In a Smith basis of \(T_pH\), the sublattice \(\Lambda\) has diagonal entries \(p^{s_i}\), proving the formula. With these simultaneous choices the downward maps reduce the lattice coordinate and multiply the \(D\)-coordinate by \(p\). The upward maps multiply the lattice coordinate by \(p\) and preserve the \(D\)-coordinate, by the coefficient transitions of Lemma~\ref{two}.
\end{proof}

For splittings of Kummer sequences in general see
\cite[Theorem~1.1 and Sections~1.3--1.4]{gg17}. For the strict
condition one must keep the localization of the chosen lifts.
The next statement does this simultaneously for both coefficient
maps. All choices are over the fixed field \(F\).

\begin{proposition}[A presentation at every coefficient level]\label{allstrict17}
Put \(T=T_pH\). Choose a splitting of \(H\to D\) and generators
\(y_i\) of the cyclic factors of the resulting complement, of
orders \(p^{d_i}\). There exist a lift \(\nu:T\to U_t\) of
\(\lambda:T\to B\) and elements \(z_i\in U_t\) mapping to
\(\partial_{d_i}(y_i)\) in \(B/p^{d_i}B\) with the following
property. For every \(n\ge1\), write \(c_i=\min(d_i,n)\).
Then \(R_n(A/F)\) is isomorphic to the kernel of
\[
\begin{aligned}
 \Phi_n:\quad M_t/p^n M_t\oplus T/p^n T\oplus
    \bigoplus_i\Z/p^{c_i}\Z &\longrightarrow U_t/p^n U_t,\\
 (m,x,(a_i)_i)&\longmapsto
 f(m)+\nu(x)+\sum_i p^{n-c_i}a_i z_i .
\end{aligned}
\]
On the first two coordinates the downward map is reduction
and the upward map is multiplication by \(p\). Identify the last
coordinates with \(D[p^n]\) by sending the \(i\)-th generator to
\(p^{d_i-c_i}y_i\). There the downward map is multiplication by
\(p\) and the upward map is inclusion. In particular
\[
 \ell(R_n)= hn+\ell(M_t/p^n M_t)+\sum_i c_i-\ell(\im\Phi_n).
\]
\end{proposition}
\begin{proof}
Let \(L_n\) be the preimage of \(H[p^n]\) in \(\Sel_{p^n}(A/F)\).
By the proof of Lemma~\ref{two} its kernel over \(H[p^n]\) is
\(M_t/p^n M_t\), and its localization takes values in
\(U_t/p^n U_t\). We construct simultaneous sections for this
surjection before imposing zero localization.

For each member of a basis of \(T\), choose lifts in \(L_n\)
of its components, compatible downwards. Such lifts exist by
compactness. At each level the set of lifts is nonempty and finite,
and lifting at the largest level of a finite string and mapping
down gives a compatible string. Linear extension gives a section
on \(T/p^nT\) because \(p^n L_n=0\). It is compatible upwards too,
since going down and then up on \(L_{n+1}\) acts as multiplication
by \(p\). The localizations therefore define \(\nu\) by inverse
limit, and its projection to \(B\) is \(\lambda\).

For each \(i\) choose one lift of \(y_i\) in \(L_{d_i}\) and
represent its localization by \(z_i\). Below that level use
successive downward maps and above it use successive upward maps.
The resulting element at level \(n\) projects to
\(p^{d_i-c_i}y_i\) and is killed by \(p^{c_i}\), so it defines a
section on that cyclic factor. The two composites of consecutive
coefficient maps are multiplication by \(p\), which gives both
compatibilities. Localization reduces downwards and multiplies
by \(p\) upwards, giving the factor \(p^{n-c_i}\).
Together the sections identify \(L_n\) with the displayed source
and its localization with \(\Phi_n\). Taking the kernel proves
the assertions, including the length formula by counting the source.
\end{proof}

\begin{proposition}[Two exact thresholds in the stable range]\label{twothresholds}
Fix a splitting of \(H\to D\) and cyclic generators \(y_i\) of the resulting finite summand, of orders \(p^{d_i}\). Write \(I=\im\lambda\), choose representatives \(\eta_i\in B\) of \(\partial_{d_i}(y_i)\), and set
\[
 m_0=\max\{1,e(U_t),e(D)\},\quad
 l_i=e(\langle\eta_i+I\rangle),\quad
 t_i=\min_{u\in I}e(\langle\eta_i-u\rangle).
\]
The cyclic group defining \(l_i\) lies in \(B/I\). For \(n\ge m_0\), the order formula in Theorem~\ref{td} holds if and only if \(n\ge\max_i(d_i+l_i)\). The projection onto \(D\) is surjective and admits a section if and only if \(n\ge\max_i(d_i+t_i)\). Empty maxima are zero. These criteria are independent of the choices after taking the maximum with \(m_0\).
\end{proposition}
\begin{proof}
In this range the first kernel of Lemma~\ref{two} vanishes and \(p^nB=0\). With the chosen splitting the group is exactly the kernel of
\[
 T_pH/p^nT_pH\oplus D\longrightarrow B,\qquad
 (x,\textstyle\sum a_i y_i)\longmapsto\lambda(x)+\sum_i a_i p^{n-d_i}\eta_i .
\]
The formula follows from the two transitions. In particular, the difference between the predicted and actual lengths is
\[
 \ell\!\left(\left(I+\sum_i\Z_p\,p^{n-d_i}\eta_i\right)/I\right).
\]
It vanishes precisely at the first threshold. For a section, each \(y_i\) must lift to the kernel with order dividing \(p^{d_i}\). Its first coordinate must therefore be a multiple of \(p^{n-d_i}\), since the first summand is free over \(\Z/p^n\Z\). This is possible exactly when \(p^{n-d_i}(\eta_i-u)=0\) for some \(u\in I\), giving the second threshold. The lifts then define a homomorphism on the direct sum. Both tests characterize intrinsic properties in the stated range. The two thresholds are at most \(n_*\).
\end{proof}
For example, in the abstract kernel model let \(T_pH=\Z_p\), \(B=\Z/p^2\Z\), \(\lambda(x)=px\), \(D=\Z/p^2\Z\) and \(\eta_1=1\). At \(n=3\) the predicted length is correct, but the equation \(px+py=0\bmod p^2\) forces the first coordinate of any lift of the generator to be a unit. A section appears at \(n=4\). This distinguishes the tests at the module level, without asserting arithmetic realization.

\begin{proof}[Proof of Corollary~\ref{te}, character formula and cubic degree]
The rational character projectors can be applied on the duals after tensoring with \(\Q_p\). On the full Selmer groups restriction and corestriction preserve the local Kummer conditions. Their composites are multiplication by the extension degree and the sum over the Galois group. They have these same properties on the product of the local Kummer groups, taking the sum of local transfers when several places lie over one place. These identities identify the invariant components with the rational spaces after inverting \(p\). Twisting the actions over \(F\) by each sign character gives the corresponding identifications on every component, compatibly with localization. Duality is exact, and each sign character is its own inverse. Hence the corank of the kernel is the sum of the coranks of the rational kernels. Each rational local target has corank one, so \(0\le u_d\le\min(1,s_d)\). In particular a nontorsion rational point gives \(u_d=1\) by Lemma~\ref{loc}. We do not infer \(u_d=0\) merely from \(r_d=0\).

For the family assertions we first record local data. In the cubic case
\(A(n)\equiv1\bmod8\), \(A(n)\equiv6\bmod7\) by substitution.
Every weight exceeds one and supplies an odd prime away from seven
which occurs for no other generator. This proves independence of the
square classes and the degree assertion.
\end{proof}

In the next two lemmas \(s_{2,\infty}(B')\) denotes the full
\(2^\infty\)-Selmer corank of \(B'/\Q\). We use
\(w(B')=(-1)^{s_{2,\infty}(B')}\) by \cite[Theorem 1.4]{dd}.
\begin{lemma}[The two initial twists]\label{small}
Here \(E^2\) means the quadratic twist by \(2\). We have
\[
 (\rk E(\Q),s_{2,\infty}(E),w(E))=(0,0,+1),\qquad
 (\rk E^2(\Q),s_{2,\infty}(E^2),w(E^2))=(1,1,-1).
\]
\end{lemma}
\begin{proof}
After translating the root to zero the two equations have the form \(y^2=x^3+ax^2+bx\), with \((a,b)=(-3,4),(-6,16)\). Their 2-isogenous curves have coefficients \((-2a,a^2-4b)\), respectively \((6,-7),(12,-28)\). We recall the 2-isogeny descent \cite[Ch.~X, Section 4]{silver}. On either member the quotient map to square classes sends the origin to 1, \((0,0)\) to \(b\), and other points to \(x\), using that member's coefficients. Its locally soluble classes have squarefree representatives \(d\mid b\) with either sign and obey
\[
 W^2=dU^4+aU^2V^2+(b/d)V^4 .
\]
Indeed negative valuations of \(x\) are even by the equation and positive ones away from \(b\) are even. Substitution \(x=dU^2/V^2\) gives the displayed condition. At 2 scale \(U,V\) to integral elements with at least one unit.

On the original members the quadratic factors are positive everywhere, so the possibilities are \(1,2\), both attained using \((2,2)\) and \((2,4)\) on the respective translated models. On the first partner the classes contain \(1,-7\). The class \(-1\) requires
\[
 W^2=-U^4+6U^2V^2+7V^4.
\]
Opposite parities give 7 modulo 8 and two units give 12 modulo 16. Thus precisely \(1,-7\) survive. On the second partner the points with abscissae \(2,-14\) give a subgroup of order four in \(\langle-1,2,7\rangle\). The other coset contains \(-1\), which would require \(W^2=-U^4+12U^2V^2+28V^4\). For odd \(U\) this is 7 modulo 8, and for even \(U\) and odd \(V\) it is 12 modulo 16.

Both isogeny Selmer groups in each pair are therefore exhausted by points. By the isogeny Kummer sequence both corresponding isogeny kernels on the Tate--Shafarevich groups vanish. Their composition is multiplication by two, so \(\Sha[2]=0\) on the original member, hence its full 2-primary part vanishes. For clarity, the product of the two point-quotient orders equals \(4\cdot2^r\). Indeed the original member has exactly two rational 2-torsion points including the origin. Mapping the partner quotient by the dual isogeny to the original group modulo doubles gives kernel of order two, and the remaining quotient is the original isogeny quotient. Thus \(2^{r+1}\) equals half the product. The products \(4,8\) give the ranks and the claimed signs follow by parity.
\end{proof}

\begin{lemma}[Cubic family]\label{signs}
All twists indexed by \(D_F\) have sign \(+1\). Each generating twist has a rational point of infinite order.
\end{lemma}
\begin{proof}
The discriminant of \(E\) is \(-2^8\cdot7\) and that of its twist by 2 is multiplied by \(2^6\). Both have multiplicative reduction at 7 since the discriminant has valuation one and \(c_4\) is a unit there. Thus both conductors have support in \(\{2,7\}\) with exponent one at 7. Write \(a_i=A(n_i)\), and let \(N_B\) denote the conductor of \(B\). For a subset \(J\) put \(a=\prod_{i\in J} a_i\). It is a positive fundamental discriminant if \(J\ne\varnothing\), equal to 1 modulo 8 and prime to 7. Twisting \(B=E\) for even \(|J|\), or \(B=E^2\) for odd \(|J|\), gives by \cite[p.~2]{rad}
\[
 w(B^a)=w(B)\chi_a(-N_B)=w(B)(a/7)=w(B)(-1)^{|J|}=1 ,
\]
using \((6/7)=-1\) and Lemma~\ref{small}. The empty subset is covered directly by that lemma.

For \(t=t_{n_i}\) and \(d=f_E(t)=2a_i\), \(P=(dt,d^2)\) lies on \(E^d\). The tangent slope is \((3t^2+1)/2\), so \(X(2P)=(3t^2+1)^2/4-2dt\) is nonintegral. By the Nagell--Lutz theorem on the integral short equation, \(2P\), and hence \(P\), has infinite order.
\end{proof}
\begin{proof}[Completion of the proof of Corollary~\ref{te}]
The cubic generating twists have \(s_d\ge2\) by the point just
constructed and \(p\)-parity \cite[Theorem 1.4]{dd}. Each contributes
at least one to \(h\). For the sextic family we use the two sections
of Rubin and Silverberg \cite[Corollary 3.3]{rs} and check their
independence for every specialization under consideration.

Here \(B\) is odd, \(v_2(C_+)=1\) and \(v_2(C_-)=3\), by reduction at \((15,1)\). At the seed \(B=229,\ C_+=274,\ C_-=184\). The modulus gives \(3G/16\equiv1\bmod8\) and \(3G/16\equiv1\bmod7\). At 3 all three factors are units. Consequently \(A_*\) is prime to \(42\), and \(B,C/16\) are coprime squarefree integers greater than one. The last size assertion follows from \(u>4v>0\). For example \((15,1)\) gives \(d=3\cdot229\cdot137\cdot23\).

Translate \(E^d\) by putting \(x=X+d\), \(y=Y\). The equation is \(y^2=x(x^2-3dx+4d^2)\). More generally let \(d=3G/L^2\) with \(L\) a positive integer. Direct substitution gives the points
\[
 P=\left(\frac{dB}{3v^2},\frac{Ld^2}{9v^3}\right),\qquad
 Q=\left(\frac{4dB}{3u^2},\frac{8Ld^2}{9u^3}\right).
\]
We use \(L=4\) here. For any such \(L\) the following test suffices. One prime outside \(42L\) divides \(B\) exactly once and misses \(C\), and another divides \(C\) exactly once and misses \(B\). These conditions hold in our family.

Write \(\alpha,\beta=(3\pm\sqrt{-7})/2\), so \(\alpha\beta=4\), and set \(T=(0,0)\). Over \(J=\Q(\sqrt{-7})\), the Kummer maps \(\delta_r\) for roots \(r=0,\alpha d,\beta d\) send a point to the square class of \(x-r\), with value 1 at the origin and \(\prod_{r'\ne r}(r-r')\) at \((r,0)\). They are homomorphisms killing doubles by the standard full two-descent \cite[Ch.~X]{silver}. In \(J^\times/J^{\times2}\) one has
\[
 \delta_0(P)=\delta_0(Q)=C,\quad \delta_0(T)=1,\qquad
 \delta_{\alpha d}(P+Q)=-C,\quad \delta_{\alpha d}(T)=-\alpha d .
\]
Indeed \(4-3\alpha=-\alpha^2\) and
\((u^2-\alpha^2v^2)(u^2-\beta^2v^2)=C\). The selected primes are unramified in \(J\), and \(\alpha\) is a unit there. At the prime of \(C\) the first character excludes a relation modulo doubles using exactly one of \(P,Q\). At the prime of \(B\) the second excludes both \(T\) and \(P+Q+T\) as doubles. The prime of \(C\) also excludes \(P+Q\) as a double. Thus \(P,Q,T\) are independent modulo doubles over \(\Q\). The rational two-torsion has order two, so the finite torsion contributes exactly one dimension modulo doubles, already accounted for by \(T\). Hence \(P,Q\) are independent modulo torsion.

Each generator has a private prime, is positive and is a local square
at two and seven. Thus the degree is \(2^m\), and the root number
formula of Lemma~\ref{signs} gives all signs positive.
Kummer applied to the two independent points on each generating
twist gives \(s_d\ge2\) for every \(p\), proving the bound.
\end{proof}

When (S) holds, Theorems~\ref{ta} and \ref{td} in particular imply
\[
 \ell(D)-\ell(\im\lambda)
 =\ell(M_t)-\ell(U_t)+\ell(C_t)+\ell(\ker\omega).
\]
The two descriptions give potentially different sufficient starting levels. The first can be applied with finite data on points and the Tate--Shafarevich group. The second isolates the obstruction from compatible locally trivial classes even when that group is unknown.

\section{Uniformity in the base field, division conductor and prime}\label{uniform}
Fix \(K,E,d\) as in Theorem~\ref{tf}. Put \(L_N=F(E[N])\), and write \(G_{F,p}\) for the image on \(T_pE\) in a fixed basis. Our argument uses restriction and the simultaneous image of several classes as in \cite[Sections 5 and 10]{xib}. Uniformity requires separate control of the local torsion, the kernel of restriction, and the algebra generated by the Galois image.

\begin{lemma}[Local loss]\label{localcost}
There are \(a_p\) as in Theorem~\ref{tf} with the following property. If \(z\in\Sel_{p^n}(E/F)\) maps to \(H[p^n]\), and \(j=v_p(N)\ge n\), then the restriction of \(p^{(a_p-j+n)_+}z\) to \(L_N\) vanishes at all archimedean places and all places above \(\Sigma_p\). It is unramified at every other finite place.
\end{lemma}
\begin{proof}
The compositum of all finite Galois extensions of \(K\) of exponent dividing \(d\) is Galois, of exponent dividing \(d\), by restriction to the respective factors. It contains all our \(F\). By \cite[Theorem 1.2]{checcoli} its local degrees are bounded uniformly, the finite case being automatic. Consequently at any one finite place \(v\) of \(K\) all completions of admissible fields embed into a single finite extension \(M_v/K_v\). Indeed we may take the completion of the compositum at a chosen prolongation, and Galois conjugacy handles all other prolongations.

The torsion of \(E(M_v)\) is finite, by the existence of a torsion-free open subgroup. Take \(a_p\) to be the maximum of \(e(E(M_v)[p^\infty])\) for \(v\in\Sigma_p\), enlarged to at least one when \(p=2\). We can use the completions of the compositum itself. Outside finitely many \(p\), the fixed bad places contribute nothing. For large \(p\), every \(v\mid p\) has \(K_v/\Q_p\) unramified and \(E\) has good reduction. The extension \(M_v/K_v\) has Galois exponent dividing \(d\). For \(p\nmid d\) it is tame, and its cyclic inertia and residue groups each have order dividing \(d\). Thus the absolute ramification index is at most \(d\) and the residue degree \(f\) is at most \(d[K:\Q]\). For \(p>d+1\) the formal kernel is torsion-free by the injectivity of the formal logarithm for valuations \(>1/(p-1)\) normalized by \(v(p)=1\) \cite[Ch.~IV]{silver}. The \(p\)-primary torsion injects into \(E(\F_{p^f})\), whose order is at most \((p^{f/2}+1)^2<p^{f+1}\) for \(p\ge5\). This proves uniform boundedness. If \(K=\Q,d=2\), the group embeds into \(E(\F_{p^2})\). With \(a=p+1-\#E(\F_p)\),
\[
 \#E(\F_{p^2})=(p+1-a)(p+1+a).
\]
The factors are positive and less than \(p^2\) for \(p\ge5\) and cannot both be divisible by \(p\) since their sum is \(2p+2\). This gives the asserted \(a_p\le1\).

At places above \(\Sigma_p\) the local class of \(z\) is a point class which becomes zero at infinite level. It is represented by a \(p\)-primary torsion point, by Lemma~\ref{two}'s local calculation at \(p\) and the open pro-residue-characteristic subgroup away from \(p\). After multiplication by \(p^{(a_p-j+n)_+}\) the representative is killed by \(p^{j-n}\). Every \(p^n\)-division point of it then belongs to \(E[p^j]\). This proves local vanishing over \(L_N\). At good places away from \(p\) multiplication by \(p^n\) on the good model is finite \'etale, so the point class is unramified, a property preserved upon restriction. At real places the cohomology is killed by two. For \(p=2,j=1\) our multiplier includes two, and for \(p=2,j\ge2\) the Weil pairing places \(\mu_4\) in \(L_N\), which then has no real place.
\end{proof}

\begin{lemma}[The supported adelic factor]\label{imagecost}
There are \(b_p\) as in Theorem~\ref{tf} for which the \(\Z_p\)-span of \(G_{F,p}\) contains \(p^{b_p}M_2(\Z_p)\), and the kernel of
\[
 H^1(F,E[p^n])\longrightarrow H^1(L_N,E[p^n])
\]
is killed by \(p^{b_p}\) whenever \(p^n\mid N\).
\end{lemma}
\begin{proof}
Every \(d\)-th power of an element of the adelic image over \(K\) belongs to the image over \(F\). Indeed the \(d\)-th power of a lift fixes the normal closure of \(F/K\). By Serre's adelic open image theorem \cite{serre}, the image over \(K\) contains a principal congruence subgroup in \(\mathrm{GL}_2(\widehat{\Z})\). In particular it contains a copy of \(1+p^tM_2(\Z_p)\), supported at \(p\) and equal to the identity at every other prime, for some \(t\ge2\) depending on \(E,K,p\). For almost all primes it contains the entire supported factor \(\mathrm{GL}_2(\Z_p)\).

First take \(b_p=t+v_p(d)\). For a matrix unit \(e_{ik}\) with \(i\ne k\), raising \(I+p^te_{ik}\) to the power \(d\) gives \(I+dp^te_{ik}\). For a diagonal unit the new coefficient after subtracting \(I\) is \((1+p^t)^d-1\), of valuation \(b_p\). This follows by binomial expansion, since raising to a power prime to \(p\) preserves the valuation of the difference from one and each \(p\)-th power increases it by one for \(t\ge2\). This proves the span claim. The image also contains the supported scalar \((1+p^t)^d\).

At an odd prime \(p\nmid d\) with full supported factor, elementary upper and lower unipotents are \(d\)-th powers, by dividing the off-diagonal entry by \(d\). Subtracting \(I\) gives the off-diagonal matrix units, whose products give the diagonal units since the span of a group is an algebra. The supported element \(-I\) belongs to the group, as the square of the product of upper, lower and upper unipotents with entries \(1,-1,1\). Take \(b_p=0\) here.

These supported scalars descend to central elements in \(\Gal(L_N/F)\) even at a composite conductor. Inflation--restriction identifies the kernel with cohomology of that finite group since \(E[p^n]\) is rational over \(L_N\). For a central element \(s\) and cocycle \(\xi\), evaluating \(\xi(sg)=\xi(gs)\) gives
\[
 (s-1)\xi(g)=(g-1)\xi(s).
\]
Thus the scalar difference \(s-1\) kills cohomology. Apply this to the two choices of supported scalar, including \(-I\) at the good odd primes. If the first scalar acts trivially at level \(n\), then \(b_p\ge n\) already.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{tf}]
Take cyclic generators \(x_i\) of a direct sum decomposition of \(H[p^n]\), of orders \(p^{d_i}\), \(1\le i\le l\). There are \(h\) generators with \(d_i=n\) from the divisible part and the others have \(d_i=\min(u,n)\) for the elementary divisors \(p^u\) of \(D\). Put
\[
 R=\Z/p^n\Z,\quad b=b_p,\quad a_i=(a_p-j+d_i)_+,\quad
 k_i=(d_i-a_i-2b)_+=(\min\{d_i,j-a_p\}-2b)_+ .
\]
Lift \(x_i\) at its own level to \(z_i\in\Sel_{p^{d_i}}(E/F)\) by the surjection in the proof of Lemma~\ref{two}. Restrict \(p^{a_i}z_i\) to \(L_N\) and include the coefficients in \(E[p^n]\). The coefficients there are trivial, so the restrictions are homomorphisms. Lemma~\ref{localcost} and global class field theory \cite{neuk} yield maps
\[
 \psi_i:\operatorname{Cl}_{\Sigma_p}(L_N)\longrightarrow E[p^n]\simeq R^2 .
\]
Triviality at real places permits the ordinary class group. Primes over \(\Sigma_p\) are killed since their decomposition groups act trivially on the corresponding extensions. The maps are equivariant by invariance of restricted global classes and naturality of reciprocity. If \(\sum r_i\psi_i=0\) with \(r_i\in R\), Lemma~\ref{imagecost} kills the relation among the scaled lifts at level \(n\) after multiplication by \(p^b\). On passing to the infinite Selmer group the coefficient inclusions preserve the classes. Thus \(\sum_i p^{a_i+b}r_i x_i=0\), which implies \(p^{d_i}\mid p^{a_i+b}r_i\) for each \(i\).

Group all first coordinates together and let \(W\subset R^l\oplus R^l\) be the joint image. It is stable under the four matrix units multiplied by \(p^b\), by Lemma~\ref{imagecost}. If \((u,v)\) annihilates \(W\) under the dot product, apply it to the four images of each vector in \(W\). Thus \(p^b u\) and \(p^b v\) are each relations among the \(\psi_i\). Consequently
\[
 W^\perp\subseteq\big(\textstyle\bigoplus_i p^{k_i}R\big)^2,\qquad
 W\supseteq\big(\textstyle\bigoplus_i p^{n-k_i}R\big)^2
\]
by perfect finite duality. A finite abelian group containing a subgroup of the displayed type also has a quotient of that type. Indeed dualize the inclusion and identify both finite groups noncanonically with their duals. On the divisible directions alone one can alternatively use Smith form. Writing \(c=(a_p-j+n)_++2b\), the projected image \(W_0\subset R^{2h}\) contains \(p^cR^{2h}\), so \(W_0/p^{n-c}W_0\simeq(\Z/p^{n-c}\Z)^{2h}\) for \(n>c\). No equivariant splitting is asserted. The loss \(c\) is uniform per exponent. For several primes the maps from \(\operatorname{Cl}(L_N)\) are simultaneously surjective since the respective target orders are relatively prime.
\end{proof}

\begin{corollary}[A quotient in the norm limit]\label{normlimit}
Fix \(F,p\) as above and let \(D\) be any fixed positive integer prime to \(p\). Set \(L(j)=F(E[Dp^j])\) and
\[
 X=\varprojlim_j\operatorname{Cl}_{\Sigma_p}(L(j))[p^\infty]
\]
with norm transition maps. There is a continuous \(\Gal(\bigcup_jL(j)/F)\)-equivariant quotient \(X\twoheadrightarrow W_\infty\) satisfying
\[
 p^{2b_p}(T_pE)^h\ \subseteq\ W_\infty\ \subseteq\ (T_pE)^h .
\]
In particular \(X\) surjects onto \(\Z_p^{2h}\) as a \(\Z_p\)-module. For sufficiently large \(p\) the equivariant target is all of \((T_pE)^h\).
\end{corollary}
\begin{proof}
Choose a \(\Z_p\)-basis of \(T_pH\). Its projections are bases of \(H_{\rm div}[p^n]\). There are compatible lifts \(z_{i,n}\in\Sel_{p^n}(E/F)\) under the downward transition, since for every finite chain one can lift at its highest level and descend, and the finite sets of lifts are compact. Restrict these classes at level \(n\) to \(L(n+a_p)\) without scaling. Lemma~\ref{localcost} applies with zero loss. The resulting class group maps on the \(p\)-primary parts are compatible with the norms on the source and multiplication by \(p\) on the target. This follows from restriction of the classes, the coefficient transition, and functoriality of Artin reciprocity. Hence they give a continuous equivariant map \(X\to(T_pE)^h\) with compact image \(W_\infty\).

For any prescribed vector in \(p^{2b_p}(T_pE)^h\), its projection at each level \(n>2b_p\) lies in the joint image by the proof of Theorem~\ref{tf}. A preimage can be taken in the \(p\)-primary part, since every prime-to-\(p\) element maps to zero. Each finite system of lifting conditions is therefore solved by a preimage at a sufficiently high level and norms down the chain. Compactness gives a simultaneous preimage without any hypothesis of surjectivity on individual norms. The last assertions follow from the structure of sublattices of a free \(\Z_p\)-module.
\end{proof}

\section{The explicit adelic and local estimates}\label{explicit}
\subsection{Independent odd components for the curve of the family}
\begin{lemma}[Odd adelic components]\label{lem:oddadelic}
Let \(E:y^2=x^3+x+2\) and let \(F/\Q\) be finite multiquadratic. In any product of Tate-module bases, the image of
\(\Gal(\overline{\Q}/F)\) on \(\prod_\ell T_\ell E\) contains
\[
 \{I_2\}\times\prod_{p\ {\rm odd}}\mathrm{SL}_2(\Z_p),
\]
where the first factor denotes the identity at two. Consequently at every odd prime there is a central element supported there acting by \(-I\), and the projected integral span is \(M_2(\Z_p)\).
\end{lemma}
\begin{proof}
Write \(G\) for the rational adelic image. We first verify that \(E[p]\) is irreducible over \(\Q\) for every odd prime \(p\). Otherwise a stable line gives a rational isogeny of degree \(p\). The prime-degree theorem of Mazur \cite[Theorem~1]{mazurprime} leaves only the primes in the table. In each row, \(q\) is a good prime outside the indicated set. Counting the points modulo \(q\) gives \(a_q=q+1-\#E(\F_q)\), and \(a_q^2-4q\) is a quadratic nonresidue at each listed \(p\).
\[
\begin{array}{c|r|r|l}
 q&a_q&a_q^2-4q&p\\ \hline
 3&0&-12&5,11,17\\
 5&2&-16&3,7,19,43,67,163\\
 11&-4&-28&13\\
 17&-6&-32&37
\end{array}
\]
Thus some Frobenius has no eigenline over \(\F_p\) in each case.

At \(7\) the discriminant \(-2^8\cdot7\) has valuation one and \(c_4=-48\) is a unit. The reduction is multiplicative, split over an unramified extension, and the Tate parameter \(q_E\) has valuation one. On inertia the unramified twist is trivial. In Tate bases the matrices have diagonal entries \(\chi_\ell,1\), with \(\chi_\ell\) the cyclotomic character, and upper entry given by the Kummer cocycle of \(q_E\) \cite[Ch.~V]{advanced}.

For \(p\ne7\), prime-to-seven roots of unity are unramified and the \(p\)-adic upper entry maps inertia onto \(\Z_p\). Indeed \(q_E^{1/p^k}\) has ramification degree \(p^k\) over the maximal unramified extension by its valuation. A pro-\(p\) Sylow subgroup of inertia still surjects onto this group, by the Sylow theorem in finite quotients and compactness. Its images at all \(\ell\ne7,p\) are trivial, being simultaneously pro-\(p\) and pro-\(\ell\). At seven the upper triangular inertia image has pro-seven kernel under reduction of its diagonal character modulo seven, and the residual diagonal image has order dividing six. Thus for odd \(p\ne3,7\) we have a primitive transvection supported at \(p\) alone. For \(p=3\) we have one supported in \(\{3,7\}\).

For \(p=7\) put \(K=\Q_7^{\rm nr}\), the maximal unramified extension inside an algebraic closure. The extension \(K(q_E^{1/7})/K\) has degree seven by valuation. It is not Galois, since normality would force it to contain \(K(\mu_7)\) of degree six. In particular it is not contained in the abelian extension \(K(\mu_{7^\infty})/K\). On the subgroup of inertia fixing all these roots of unity the upper entry is an additive homomorphism nonzero modulo seven. Its image is all of \(\Z_7\). The subgroup of this kernel lying in wild inertia still has the full image, since its quotient is pro-prime-to-seven. Wild inertia acts trivially at every other Tate prime by the preceding unipotent description. This gives a primitive transvection supported at seven alone.

For any of these odd primes, a conjugate by \(G\) has a fixed line distinct modulo \(p\) from the original one, by irreducibility. Generators of the two integral fixed lines form a basis. In it the two projected transvections are upper and lower elementary matrices with unit entries off the diagonal. Their powers and limits give both elementary subgroups, which generate \(\mathrm{SL}_2(\Z_p)\) by elimination over the local ring. For \(p\ge5\) these groups are already supported at the single prime.

At three the projection of \(G\) therefore contains \(\mathrm{SL}_2(\Z_3)\). Its determinant is the full cyclotomic character by the Weil pairing, so the projection is \(\mathrm{GL}_2(\Z_3)\). Take the above transvection \(T\) supported in \(\{3,7\}\), with projection \(U(t)\) upper elementary for \(t\in\Z_3^\times\). Choose \(g\in G\) projecting at three to \(\operatorname{diag}(-1,1)\). The commutator \(gTg^{-1}T^{-1}\) projects to \(U(-2t)\), is trivial outside \(\{3,7\}\), and has determinant one at seven. Cancel its component at seven by the isolated group just constructed. Conjugation and elementary generation now give the isolated \(\mathrm{SL}_2(\Z_3)\).

For any odd \(p\) each isolated elementary matrix is the square of one with half its off-diagonal entry. All squares in \(G\) lie in the image over \(F\), since \(\Gal(F/\Q)\) has exponent dividing two. Closedness supplies the full product from the finite products. Finally the span of a group is an algebra. Subtracting the identity from the two elementary matrices with unit entry gives the off-diagonal matrix units, and multiplication gives the diagonal ones.
\end{proof}
\subsection{An explicit scalar and integral matrix algebra at two}\label{sec:dyadicimage}
Here and below write \(E:y^2=x^3+x+2\). For a number field \(F\) let \(G_F^{(2)}\) be the image of its absolute Galois group on \(T_2E\), and let \(\mathcal B_F\) be its \(\Z_2\)-linear span. This span is an algebra because the image is a group. Write \(G=G_\Q^{(2)}\), and use the matrix notation
\[
 U(t)=I+t e_{12},\qquad L(t)=I+t e_{21},\qquad
 D(v)=\operatorname{diag}(v,v^{-1}).
\]
The following calculation uses the Tate curve and one good Frobenius. It avoids a classification of subgroups of \(\mathrm{GL}_2(\Z_2)\).

\begin{lemma}[The dyadic image after base change]\label{lem:dyadicimage}
For every finite multiquadratic \(F/\Q\) we have
\[
 5I\in G_F^{(2)},\qquad 8M_2(\Z_2)\subseteq\mathcal B_F.
\]
Suppose in addition that every quadratic subfield of \(F\) ramifies at an odd prime different from \(7\). Then
\[
 G_F^{(2)}=G,\qquad 4M_2(\Z_2)\subseteq\mathcal B_F.
\]
In this second case the exponent two in the matrix-algebra inclusion is minimal. In both cases, for \(j\ge n\ge1\), the kernel of restriction from \(H^1(F,E[2^n])\) to \(H^1(F(E[2^j]),E[2^n])\) is killed by \(4\).
\end{lemma}
\begin{proof}
The discriminant \(-2^8\cdot7\) has valuation one at \(7\), and \(c_4=-48\) is a unit there. The multiplicative reduction becomes split over an unramified extension. By Tate uniformization \cite[Ch.~V]{advanced}, in a suitable basis the inertia image at \(7\) contains \(U(t)\) for all \(t\in\Z_2\). Indeed the Tate parameter has valuation \(-v_7(j(E))=1\). Over the maximal unramified extension the \(2\)-power roots of unity are present, and adjoining a \(2^k\)-th root of that parameter has degree \(2^k\) by its valuation. The inertia action on the corresponding torsion basis therefore gives every upper unipotent modulo \(2^k\), and the image is closed.

The point \(P=(1,2)\) has \(2P=(-1,0)\). The fixed points of \(U(1)\) on \(E[4]\) form the first coordinate line. Since \(P\) has order four it generates this line. Thus every matrix
\(g_0=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\in G\)
has \(a\equiv1\) and \(c\equiv0\pmod4\).
Take for \(g_0\) an arithmetic Frobenius at \(5\). The reduction has the three affine points \((1,\pm2),(4,0)\), so
\[
 \det g_0=5,\qquad
 4=\det(I-g_0)=(a-1)(d-1)-bc.
\]
The first term is divisible by \(8\), whence \(v_2(c)=2\). Right multiplication by \(U(-b/a)\) gives a lower triangular element
\[
 g=\begin{pmatrix}a&0\\c&d_0\end{pmatrix},
 \qquad d_0=5/a,\qquad d_0/a\equiv1\pmod4.
\]
Apply the same triangularization to complex conjugation, of determinant \(-1\), obtaining \(g'\) with entries \(a',0,c',d'_0\), where \(4\mid c'\) and \(d'_0/a'\equiv-1\pmod4\).

Let \(N\) be the closed subgroup generated by squares and commutators in \(G\). It is contained in \(G_F^{(2)}\) since \(\Gal(F/\Q)\) is abelian of exponent dividing two. In particular \(U(2\Z_2)\subset N\). On the slope of a vector \(g\) acts as \(x\mapsto c/a+(d_0/a)x\). With \([g,g']=gg'g^{-1}(g')^{-1}\) this gives
\[
 [g,g']=L(t),\qquad
 t=\frac ca\left(1-\frac{d'_0}{a'}\right)
   +\frac{c'}{a'}\left(\frac{d_0}a-1\right).
\]
The first summand has valuation three and the second is divisible by \(16\), so powers and closure give \(L(8\Z_2)\subset N\). Now \([g,U(1)]\) has determinant one, upper left entry \(u=1-c/d_0\equiv5\pmod8\), lower left entry \(-c^2/(ad_0)\in16\Z_2\), and even upper right entry. Left multiplication by a suitable \(L(8z)\) clears the lower left entry and right multiplication by a suitable \(U(2w)\) clears the upper right entry. Thus \(D(u)\in N\). Since \(v_2(u^{2^k}-1)=k+2\) for all \(k\ge0\), the powers of \(u\) generate \(1+4\Z_2\) topologically. This proves \(D(1+4\Z_2)\subset N\).

Finally \(g^2\in N\) has lower left entry \(c(a+d_0)\in8\Z_2\), upper left entry \(a^2\), and determinant \(25\). Clear its lower left entry and multiply the resulting diagonal matrix by \(D(5/a^2)\). This gives \(5I\in N\). The central scalar calculation in Lemma~\ref{imagecost} now gives the restriction assertion.

The algebra \(\mathcal B_F\) contains \(2e_{12}\) and \(8e_{21}\). To obtain the diagonal units with the same cost, observe that
\[
 D(5)-5^{-1}I=(5-5^{-1})e_{11},\qquad
 v_2(5-5^{-1})=3 .
\]
Together with \(I\) this proves the first inclusion. For the stronger assertion, the \(2\)-power division tower is unramified outside \(2,7\) at finite places by good reduction. Any nontrivial intersection with \(F\) would contain a quadratic subfield. The ramification hypothesis excludes this, proving \(G_F^{(2)}=G\). Now \(e_{12}\in\mathcal B_F\), and
\[
 e_{12}g-d_0 e_{12}=c e_{11},\qquad
 g e_{12}-a e_{12}=c e_{22}.
\]
Subtracting \(aI+(d_0-a)e_{22}\) from \(g\) produces \(c e_{21}\), since \(4\mid d_0-a\). As \(v_2(c)=2\), we obtain \(4M_2(\Z_2)\). Every lower left entry in \(\mathcal B_\Q\) is divisible by four, proving the stated minimality for the algebra. This does not assert optimality of a class-group bound.
\end{proof}

For the multiquadratic fields in the cubic family of Corollary~\ref{te}, each nontrivial quadratic subfield is generated by the square root of a nonempty product of the generating square classes. Each individual parameter \(A(n_i)>1\) has an odd prime divisor different from \(7\) absent from every other parameter. Thus the stronger assertion applies.
\subsection{Local calculations for the curve of seven-full sums}\label{locseven}
Fix \(E:y^2=x^3+x+2\) and any finite multiquadratic \(F/\Q\). Put \(L_j=F(E[p^j])\), \(j\ge n\ge1\). We examine the restriction of
\[
 z\in\Sel_{p^n}(E/F),\qquad z\longmapsto x_n\in H[p^n].
\]
At a finite place above \(p\) the point representing the local Kummer class of \(z\) may be chosen in the local \(p\)-primary torsion, by the local Kummer transition. The discriminant is \(-2^8\cdot7\), \(c_4=-48\) and \(j(E)=432/7\). Thus only \(2,7,p\) and the infinite places require attention. At real places the cubic has just one real root, so the point group is connected and divisible. The usual class group suffices.

\begin{lemma}[Dyadic torsion]\label{dyadicseven}
Let \(M_2^{\rm el}=\Q_2(i,\sqrt2,\sqrt5)\), the compositum of the quadratic extensions of \(\Q_2\). Then \(E(M_2^{\rm el})[2^\infty]\) has exponent eight, and
\[
 E(\Q_2(\sqrt2))[2^\infty]=E(\Q_2)[2^\infty]
 \simeq \Z/4\Z\oplus\Z/2\Z .
\]
\end{lemma}
\begin{proof}
Write \(X=x+1\), so \(y^2=X(X-\alpha)(X-\beta)\) with
\[
 \alpha+\beta=3,\qquad \alpha\beta=4,\qquad
 \alpha\equiv7,\quad \beta\equiv4\pmod8 .
\]
Indeed \(-7\) is a dyadic square, the odd root is \(\alpha\), and the even root \(4/\alpha\) is \(4\bmod8\). Denote the point \((0,0)\) in these coordinates by \(T_0\).

We recall the halving criterion over any characteristic-zero field containing the roots \(e_1,e_2,e_3\) of the cubic. A finite point \((X,y)\) has a rational half exactly when every \(X-e_i\) is a square, allowing zero. For necessity evaluate the tangent line \(l\) at a half \(Q\) at each root. The identity
\[
 l(e_i)^2=(X(Q)-e_i)^2(X-e_i)
\]
follows by factoring the difference of the cubic and the squared tangent. For sufficiency take \(r_i^2=X-e_i\) with \(r_1r_2r_3=-y\), and put \(u=\sum r_i\), \(v=\sum_{i<k}r_ir_k\). The point \((X+v,-y-uv)\) has tangent of slope \(-u\) passing through \((X,-y)\). Indeed \(X+v-e_i=(r_i+r_k)(r_i+r_l)\) for \(\{i,k,l\}=\{1,2,3\}\), and the product of the three pairwise sums is \(uv+y\ne0\). Substitution in the curve and the derivative gives the assertion.

Both \(-\alpha,-\beta\) are squares in \(\Q_2\). The four halves of \(T_0\) are \((2,\pm2)\) and \((-2,\pm2\sqrt{-7})\). The other nonzero points of order two have no half over \(\Q_2(\sqrt2)\), since each of \(\alpha,\beta\) has square class \(-1\). None of the four displayed halves has a further half there. For \(X=-2\) the first square test fails, and for \(X=2\) the number \(2-\alpha\equiv3\bmod8\) fails. Here the kernel on rational square classes for \(\Q_2(\sqrt2)\) is generated by \(2\). This proves the second assertion.

The same criterion gives \(\Q_2(E[4])=\Q_2(i,\sqrt5)\). In fact the necessary differences include \(\alpha\) and \(\alpha-\beta\), of classes \(-1\) and \(3\), and over the indicated biquadratic field all root differences are squares. The classes of \(-1,3\) span those of \(-1,5\). Let \(\sigma\) fix \(i\) and negate \(\sqrt5\). Its action on \(T_2E\) is \(I+2A\) since all points of order two are rational over \(\Q_2\). Modulo two, \(A\ne0\), \(AT_0=0\) by the rational half of \(T_0\), and \(\operatorname{tr}A=0\) since the Weil pairing gives determinant one modulo four. Thus \(\ker\overline A=\langle T_0\rangle\) and \(\overline A^2=0\). The square \(\sigma^2\) acts as \(I+4A\bmod8\). It fixes every point over \(M_2^{\rm el}\), so every \(Q\) of order eight there has \(4Q=T_0\).

If \(Q=2R\) with \(R\in E(M_2^{\rm el})\), choose \(\tau\) negating \(\sqrt2\) and fixing the four-division field. Since \(4R=2Q\) is one of the four rational halves of \(T_0\), the point \(\tau R-R\) belongs to \(E[4]\). It is fixed by \(\tau\) and negated by \(\tau\), hence is killed by two. Thus \(Q\) is defined over \(\Q_2(i,\sqrt5)\), where neither \(2\) nor \(-2\) is a square. This contradicts the first halving test for \(2Q\). Finally \((2,2)\) has a half over \(M_2^{\rm el}\) since every element of \(\Q_2^\times\) is a square there. This proves the exact exponent.
\end{proof}

\begin{lemma}[Odd primes]\label{oddlocseven}
For every odd \(p\) and every \(v\mid p\), \(E(F_v)[p]=0\). For every odd \(p\) the restriction of \(z\) to \(L_j\) is unramified everywhere at finite places and zero at infinite places.
\end{lemma}
\begin{proof}
The local ramification index \(e\) and residue degree \(f\) above an odd rational prime are at most two. For \(p\ge5\), the formal group kernel is torsion-free because \(1/e>1/(p-1)\). At good \(p\ge5\), rational order four of \((X,y)=(2,2)\) gives \(4\mid p+1-a_p\) by reduction, with \(a_p=p+1-\#E(\F_p)\). If \(p\mid\#E(\F_{p^2})=(p+1-a_p)(p+1+a_p)\), then \(a_p\equiv\pm1\bmod p\). For \(p\ge7\) the Hasse bound forces \(a_p=\pm1\), impossible since \(a_p\) is even. At five the candidates \(\pm1,\pm4\) all violate \(4\mid6-a_5\). This excludes local \(p\)-torsion at those good primes. At three the division polynomial in the original coordinate is
\[
 \psi_3(x)=3x^4+6x^2+24x-1.
\]
A root has negative valuation, and among the three nonconstant terms the quartic term then has strictly least valuation. Cancellation against the constant requires \(v_3(x)=-1/4\), impossible for \(e\le2\). At seven the reduction is multiplicative of type \(I_e\), since \(c_4\) remains a unit and the minimal discriminant valuation is \(e\). The geometric component group has order \(e\), and the nonsingular residue group has order \(7^f\pm1\). These orders are prime to seven, and the formal group has no seven-torsion. This proves local vanishing above \(p\).

If \(p\ne7\) is odd, the geometric component group at seven has order prime to \(p\). Over the maximal unramified extension the smooth identity subgroup is \(p\)-divisible, by the multiplicative group over the algebraic closure of the residue field and unique \(p\)-divisibility of the formal kernel. Hence the whole point group there is \(p\)-divisible and every local Kummer class is unramified. At two the invariant \(j(E)\) is integral, so \(E\) has potentially good reduction and inertia has finite image on \(T_pE\). Over \(L_j\) this image lies in the torsion-free group \(1+pM_2(\Z_p)\) for \(p\) odd, by the convergent matrix logarithm and exponential. Thus \(E\) has good reduction there by the N\'eron--Ogg--Shafarevich criterion \cite[Ch.~VII]{silver}. The restricted local Kummer class is then unramified by the finite \'etale multiplication map. This proves the assertion.
\end{proof}

\begin{proposition}[Dyadic loss after restriction]\label{lossseven}
For \(p=2\), the restriction of \(2^a z\) to \(L_j\) is unramified at all finite places and zero at infinity with
\[
 a=\max\{0,A-(j-n)\},\qquad
 A=\begin{cases}
 2 &\text{if each dyadic completion embeds into }\Q_2(\sqrt2),\\
 3 &\text{in general}.
 \end{cases}
\]
For the first case assume in addition that every dyadic completion equals \(\Q_2(\sqrt2)\). Let \(\sigma\) generate the common dyadic decomposition subgroup of \(\Gal(F/\Q)\). If \(x_n\) is the level-\(n\) component of an element of
\[
 X^-=\ker(1+\sigma:T_2H\longrightarrow T_2H),
\]
one may take \(A=1\) after changing the lift by a global torsion Kummer class.
\end{proposition}
\begin{proof}
At places above two, the local Kummer representative belongs to \(E[2^A]\) by Lemma~\ref{dyadicseven}. Its \(2^a\)-multiple has a \(2^n\)-division point in \(E[2^j]\) since \(a+j-n\ge A\).

At seven the type \(I_e\) argument gives unramifiedness already over \(F_v\) after multiplication by two, and without multiplication if \(e=1\). If \(j\ge n+1\), use a completion \(L_{j,w}\) and its maximal unramified extension. By Tate uniformization \cite[Ch.~V]{advanced}, over this extension the group of points is the multiplicative group modulo powers of a period of rational valuation one, with \(v_7(7)=1\). The period has a \(2^j\)-th root there, since its root represents a \(2^j\)-torsion point, and any Galois conjugate representing the same point can differ only by a period power of valuation zero. Thus \(2^j\mid e(L_{j,w}/\Q_7)\). Representatives of \(F_v\)-points over the maximal unramified extension of \(F_v\) have rational valuation in \(\frac1e\Z\) with \(e\le2\). Their normalized valuations over \(L_{j,w}\) are multiples of \(2^n\). Units admit \(2^n\)-th roots over its maximal unramified extension by Hensel's lemma, so these points are \(2^n\)-divisible there.

For the last assertion \(\sigma\) fixes every dyadic place since the global group is abelian. It acts trivially on every local torsion group by Lemma~\ref{dyadicseven}, hence also on \(B=U_t/f(M_t)\). The map \(\lambda:T_2H\to B\) is equivariant by construction. For \(x\in X^-\), \(2\lambda(x)=0\). Choose \(u\in U_t\) representing \(\lambda(x)\), so \(2u=f(t)\) for a global torsion point \(t\). We correct the lift itself at every level, including \(j=n\). Here every dyadic torsion group is generated by the rational order-four point \(P=(2,2)\) in the translated coordinates and an additional point of order two. Consequently \(2u\) is a diagonal tuple of \(0\) or of \(2P\). Choose \(Q\in\{O,P\}\) with \(2u=2f(Q)\). If \(b\in U_t\) represents the dyadic localization of \(z\), then \(\partial_n(x_n)=\lambda(x)\bmod 2^nB\) gives
\[
 b-u=f(t')+2^n v,\qquad t'\in M_t,\quad v\in U_t.
\]
Writing \(\kappa_n\) for the global Kummer map, take
\[
 z'=z-\kappa_n(t'+Q),\qquad
 b-f(t'+Q)\equiv u-f(Q)\pmod{2^nU_t}.
\]
This is still a lift of \(x_n\) since global torsion dies at infinite level. The representative on the right is killed by two. The first argument now applies with \(A=1\). All such corrections are themselves point classes and satisfy the preceding unramifiedness arguments away from two.
\end{proof}

The integral kernel \(X^-\) is saturated since \(T_2H\) is free over \(\Z_2\). Hence its basis extends to a basis of \(T_2H\), and reductions of that basis give independent generators in \(H_{\rm div}[2^n]\). In a field \(F=\Q(\sqrt{2a_1},\ldots,\sqrt{2a_m})\) with \(a_i\equiv1\bmod8\) as in the original progression of Corollary~\ref{te}, the involution \(\sigma\) negates each displayed square root. The \(m\) generating twists each contribute at least one dimension by Corollary~\ref{te}. Thus \(\rk_{\Z_2}X^-\ge m\). If two splits completely, the case \(A=2\) applies to the full module, without this involution argument.
\subsection{Absorbing the restriction kernel at two}\label{sec:absorb}
Assume that \(F/\Q\) is finite multiquadratic and unramified at seven, that all dyadic completions embed in \(\Q_2(\sqrt2)\), and that \(G_F^{(2)}=G\) as in Lemma~\ref{lem:dyadicimage}. Both families of Corollary~\ref{te} meet these assumptions. Every nontrivial product of generators ramifies at a private odd prime outside \(7\). The completions at two are respectively \(\Q_2(\sqrt2)\) and \(\Q_2\). Write \(A=E[2^\infty]\), \(H=H(E/F,2)\) and \(h=h_2\). Fix an odd integer \(M\ge1\) and set
\[
 L_\infty=F(E[2^\infty],E[M]),\qquad \mathcal G=\Gal(L_\infty/F).
\]
In the following calculation a matrix is called isolated if its components at the odd primes of \(M\) are the identity.

We first check a congruence. If \(\sigma\) fixes \(\sqrt2\), its lower left matrix entry in the basis at seven is divisible by eight. Indeed for \(2Q=P=(1,2)\), the translated abscissa \(X=x(Q)+1\) satisfies by duplication
\[
 2=\frac{(X^2-4)^2}{4(X^3-3X^2+4X)},\qquad
 (X+4/X)^2-8(X+4/X)+8=0.
\]
Hence \(X+4/X=4\pm2\sqrt2\) is fixed. The two possible abscissae are \(X\) and \(4/X\), the latter belonging to \(Q+T\) with \(T=2P\), by the addition law. Each abscissa determines its point among the halves of \(P\), since \(P\ne-P\). Thus \(\sigma Q-Q\in\{O,T\}\). The column of \(Q\) in \(E[8]\) has odd first entry and second entry divisible by four. The lower right entry of \(\sigma\) is odd. Reading the second entry of \((\sigma-I)Q\) proves the congruence. In particular complex conjugation has lower left entry divisible by eight. Triangularize on the right by an upper unipotent and clear the lower left entry by \(L(8\Z_2)\). The resulting diagonal is \(\operatorname{diag}(a,-1/a)\) with \(a\in1+4\Z_2\). Thus \(J=\operatorname{diag}(1,-1)\in G\) by Lemma~\ref{lem:dyadicimage} and its proof.

\begin{lemma}[Local representatives of the kernel]\label{lem:absorb}
Every class in \(H\) that vanishes in \(H^1(L_\infty,A)\) admits an inflated representative \(f\) on \(\mathcal G\) with values in \(E[4]\). At every dyadic place \(f\) is the coboundary of a point of \(E[4]\).
\end{lemma}
\begin{proof}
By inflation--restriction start with a cocycle on \(\mathcal G\). Its restriction to the kernel of the projection to the two-adic factor is a homomorphism to \(A\). It vanishes on the isolated odd special linear factors of Lemma~\ref{lem:oddadelic}, since each is generated by unipotents of odd order at finite level. Thus the cocycle descends to the image \(\mathcal B\) of \(\mathcal G\) under the two-adic representation together with the odd determinant modulo \(M\). Indeed Lemma~\ref{lem:oddadelic} realizes the whole kernel of this latter map. Write members of \(\mathcal B\) as pairs. The second coordinate is central in the ambient product, so commutators have second coordinate one. In the rest of this proof we call such pairs isolated. We do not assume independence of the two-adic image and the odd determinant.

Lift the lower triangular \(g,g'\) of Lemma~\ref{lem:dyadicimage} and \(J\) arbitrarily to \(\mathcal B\). Lift \(U(1)\) by inertia at seven, possible since \(F\) is unramified there, and call this lift \(u\). The commutator of the lower triangular lifts generates isolated \(L(8\Z_2)\) by closure, and the commutator of the lift of \(J\) with \(u\) gives isolated \(U(-2)\). The commutator of the lift of \(g\) with \(u\) therefore gives isolated \(D(1+4\Z_2)\) by the same elimination as in Lemma~\ref{lem:dyadicimage}. In particular, clearing the lower left entry of the square of the lift of \(g\), then multiplying by the isolated \(D(5/a^2)\), yields a central pair \(z\) with first component \(5I\). Here \(a\) is the top left entry of \(g\).

Subtract a coboundary to make \(f(z)=0\), possible by divisibility of \(A\). Centrality gives \(4f=0\). Local triviality at seven gives \(f(u)\in(U(1)-I)A\), the first coordinate line. Subtracting the coboundary of a vertical point in \(E[4]\) makes \(f(u)=0\) and preserves \(f(z)=0\).

Write \(b=2f\), an \(E[2]\)-valued cocycle. We claim that its values lie on the first coordinate line. On the subgroup with lower triangular first component, \(b\) is a homomorphism, since those matrices reduce to the identity modulo two. Hence \(b\) kills the isolated \(L(8\Z_2)\) by the first commutator above. It also kills isolated \(U(2\Z_2)\). Indeed \(u^2\) has zero \(f\)-value, and its quotient by isolated \(U(2)\) acts trivially on \(A\) and has odd order. Its odd determinant is supported at seven by unramifiedness of the other cyclotomic characters there, and the squares in \((\Z/7^l\Z)^\times\) have odd order. This also covers \(7\nmid M\), when the quotient is trivial. The square of the lift of \(g\) also has zero \(b\)-value. Comparing with the construction of \(z\) shows that \(b\) kills isolated \(D(5/a^2)\), hence all isolated \(D(1+4\Z_2)\) because \(5/a^2\equiv5\bmod8\).

For any lift \(k\) with lower triangular first component
\(\left(\begin{smallmatrix}a_1&0\\ c_1&d_1\end{smallmatrix}\right)\),
the isolated commutator \([k,u]\) has top left \(1-c_1/d_1\in1+4\Z_2\), lower left in \(16\Z_2\), and even upper right. Eliminating the lower left and upper right entries by the isolated lower and upper subgroups just treated leaves an isolated diagonal \(D(v)\) for \(v\in1+4\Z_2\). Hence \(b([k,u])=0\). On the other hand the cocycle identity gives
\[
 b([k,u])=(I-\overline{U(1)})b(k),
\]
where the bar denotes reduction modulo two. Thus \(b(k)\) is horizontal. Triangularization by right multiplication by powers and limits of \(u\) gives the assertion on all of \(\mathcal B\), since \(b(u)=0\).

Fix a dyadic place and write \(f(\tau)=(\tau-I)w\) on its decomposition image, with \(w\in A\) by local triviality. Then \(4w\in E(F_v)[2^\infty]\), so \(16w=0\) by Lemma~\ref{dyadicseven}. Choose a local element with dyadic determinant \(-1\bmod8\). It exists because the automorphism of \(\Q_2(\mu_8)\) sending roots to inverses fixes \(\sqrt2\), and \(F_v\subseteq\Q_2(\sqrt2)\). Its lower left entry is divisible by eight by the congruence above, and its lower right entry is \(-1\bmod4\) since its top left is \(1\bmod4\). In coordinates in \((\Q_2/\Z_2)^2\), the second entry of \((\tau-I)2w=b(\tau)\) is zero. The lower left term vanishes since \(16w=0\), so \(4w\) is horizontal. It therefore belongs to the globally fixed group \(\langle P\rangle\).

All the dyadic images in \(\mathcal B\) are conjugate there. Indeed \(F/\Q\) is Galois, so they are conjugate by the rational absolute group. The two-adic component of any such conjugator lifts to \(\mathcal B\) by \(G_F^{(2)}=G\), and the second component does not affect conjugation. At a conjugate place the local representative may thus be taken as \(\sigma w-f(\sigma)\). Subtracting the global coboundary of \(w\) preserves \(4f=0\) and changes each representative to \(\sigma w-f(\sigma)-w\in E[4]\). This proves the lemma.
\end{proof}
\begin{proposition}[A quotient with a loss of four levels]\label{prop:four}
Under the assumptions of this subsection, for \(j\ge n>4\) there is a surjection
\[
 \operatorname{Cl}(F(E[M2^j]))\twoheadrightarrow
     (\Z/2^{n-4}\Z)^{2h}.
\]
Thus \(c_2=4\) is admissible for the indicated family.
\end{proposition}
\begin{proof}
Put \(L=F(E[M2^j])\), \(M'=H_{\rm div}\) and
\(K=\ker(M'\to H^1(L,A))\). Since \(L\subset L_\infty\), every member of \(K\) is killed on restriction to \(L_\infty\). By Lemma~\ref{lem:absorb} it is represented by a cocycle with values in \(E[4]\). Hence \(K\subset M'[4]\) and in particular \(K\) is finite. This uses centrality only in the quotient retaining the odd determinant. The quotient \(M'/K\) is divisible of corank \(h\), hence its \(2^n\)-torsion is free of rank \(h\) over \(R=\Z/2^n\Z\). Lift a basis of the latter to \(x_i\in M'\). The lifts need not have order \(2^n\).

For each \(i\), the class \(2^nx_i\in K\) vanishes on restriction to \(L_\infty\). Apply Lemma~\ref{lem:absorb} to choose a representative \(f_i\) on \(\mathcal G\) and inflate it to the absolute Galois group of \(F\). Choose an \(A\)-valued cocycle \(z_i\) for \(x_i\) with \(2^nz_i=f_i\) as cocycles. This is possible since a difference of representatives is a coboundary and its defining point is divisible by \(2^n\) in \(A\). Then \(4z_i\) takes values in \(E[2^n]\). Its class at finite level satisfies the ordinary Selmer conditions because its image in \(H^1(F,A)\) is everywhere locally trivial, and hence so is its image in \(H^1(F,E)\).

At any dyadic place \(v\), local triviality of \(x_i\) gives \(z_i|_v=\delta t\) for some \(t\in A\). The lemma gives \(f_i|_v=\delta w_v\) with \(w_v\in E[4]\). Thus \(2^nt-w_v\in E(F_v)[2^\infty]\), so \(2^{n+2}t=0\). Consequently \(4z_i|_v=\delta(4t)\) is already trivial at finite level. At good places away from two, finite Kummer classes are unramified. At places above \(7\), the reduction remains multiplicative of type \(I_1\) because the extension is unramified. Over the maximal unramified extension the component group is trivial, the torus over the algebraic closure of the residue field is divisible by \(2\), and multiplication by \(2\) on the formal group is invertible. Hence every local point is divisible by \(2^n\) there, giving unramifiedness. Finally \(L\) contains \(i=\sqrt{-1}\) by the Weil pairing.

Restriction of \(4z_i\) therefore yields equivariant homomorphisms
\(\psi_i:\operatorname{Cl}(L)\to E[2^n]\). If \(\sum r_i\psi_i=0\), then \(4\sum r_i x_i\) restricts to zero in \(H^1(L,A)\), hence belongs to \(K\). Since the chosen basis was taken modulo \(K\), each \(r_i\) belongs to \(2^{n-2}R\). For the joint image \(W\subset R^h\oplus R^h\) and a functional \((u,v)\in W^\perp\), apply it to the four images obtained with \(4e_{kl}\in\mathcal B_F\) from Lemma~\ref{lem:dyadicimage}. The vectors \(4u,4v\) are relations, so \(W^\perp\subseteq 2^{n-4}R^{2h}\). By duality \(W\supseteq 16R^{2h}\), and the Smith argument in Theorem~\ref{tf} finishes the proof.
\end{proof}

\subsection{Sharper bounds from the dyadic decomposition group}\label{sec:smallerloss}
We retain the hypotheses of Section~\ref{sec:absorb}. Write
\[
 L=F(E[M2^j]),\qquad \Gamma=\Gal(\overline{\Q}/F),
 \qquad M\text{ odd}.
\]
Use \(\mathcal B\) as in Lemma~\ref{lem:absorb}, retaining only the two-adic matrix and the odd determinant. We may choose prolongations of all dyadic places so that their decomposition subgroups have \emph{identical} images in \(\mathcal B\). Indeed any element of \(\Gal(F/\Q)\) lifts to an absolute automorphism acting trivially on \(T_2E\), since \(G_F^{(2)}=G\). Use such lifts to transport one fixed prolongation. The odd determinant is unaffected by conjugation. This observation will also apply to coefficient modules obtained by isogeny. Use the coboundary convention \(\delta t(\gamma)=(\gamma-I)t\).

\begin{lemma}[Restriction on the two-torsion kernel]\label{ker2small}
An element of order dividing two in the kernel of
\(H\to H^1(L_\infty,A)\) has a representative on \(\mathcal B\) with values in \(E[2]\) vanishing on all the chosen dyadic decomposition groups. Moreover the whole kernel is fixed pointwise under \(\Gal(F/\Q)\).
\end{lemma}
\begin{proof}
The last assertion follows by using the same lifts as above on inflated cocycles. For the first assertion take a representative \(f\) on \(\mathcal B\) by Lemma~\ref{lem:absorb}. Since \(2f\) is a coboundary, subtracting the coboundary of a half of its defining point yields an \(E[2]\)-valued cocycle. At seven its value on the lift \(u\) of \(U(1)\) from inertia is horizontal by local triviality. Subtract a coboundary from \(E[2]\) to arrange \(f(u)=0\).

On the lower triangular subgroup \(f\) is a homomorphism, because the action on \(E[2]\) is trivial. It kills the isolated \(L(8\Z_2)\) by the lower triangular commutator in Lemma~\ref{lem:absorb}. It kills the isolated \(D(1+8\Z_2)\), since these are squares in the isolated \(D(1+4\Z_2)\). It also kills the isolated \(U(2\Z_2)\) by comparison with \(u^2\), whose odd determinant has odd order, as in that lemma. For lower triangular \(k\) with lower left entry divisible by eight, \([k,u]\) has upper left entry in \(1+8\Z_2\), lower left in \(64\Z_2\) and even upper right entry. The three isolated groups just treated give a triangular decomposition of this commutator. Thus
\[
 0=f([k,u])=(I-\overline{U(1)}) f(k).
\]
It follows by triangularization on the right by powers and limits of \(u\) that \(f(\tau)\) is horizontal whenever the lower left entry of \(\tau\) is divisible by eight.

At the chosen dyadic place write \(f=\delta w\) locally. Then \(2w\) belongs to the local torsion of Lemma~\ref{dyadicseven}, so \(8w=0\). Choose \(\tau\) of determinant \(-1\bmod 8\) as in Lemma~\ref{lem:absorb}. Its lower left entry is divisible by eight and its lower right entry is \(-1\bmod4\). The vanishing second coordinate of \((\tau-I)w\) implies that \(2w\) is horizontal, hence globally fixed since it has order dividing four. Subtracting \(\delta w\) globally preserves the coefficient group \(E[2]\). The identical decomposition images give the claimed simultaneous vanishing.
\end{proof}

\begin{proposition}[A ramified quadratic completion]\label{ramifiedthree}
Suppose each dyadic completion is \(\Q_2(\sqrt2)\), with common decomposition involution \(\sigma\). Write \(h^-=\rk_{\Z_2} X^-\) as in Proposition~\ref{lossseven}. For \(j>3\),
\[
 \operatorname{Cl}(L)\twoheadrightarrow
 (\Z/2^{j-3}\Z)^{2h^-}.
\]
In particular \(h^-\ge m\) in the cubic family of Corollary~\ref{te}.
\end{proposition}
\begin{proof}
Write \(D^-\) for the image of \(X^-\otimes_{\Z_2}\Q_2/\Z_2\) in \(H_{\rm div}\). This is a divisible group of corank \(h^-\) by saturation. Its restriction kernel \(K\) over \(L\) is killed by two, because \(\sigma\) acts by negation on \(D^-\) and fixes \(K\) by Lemma~\ref{ker2small}. Lift a basis of \((D^-/K)[2^j]\) to classes \(x_i\in D^-\). For one lift \(x\) at a time take a cocycle \(z\) with \(2^j z=f\), where \(f\) represents \(2^jx\) as in Lemma~\ref{ker2small}. Such an adjustment is possible by divisibility of \(A\). At each dyadic place \(v\) write \(z=\delta t_v\) locally. Then
\[
 u_v=2^jt_v\in E(F_v)[2^\infty]=E(\Q_2)[2^\infty].
\]

We claim that \(2u_v\) is independent of \(v\). Lift \(\sigma\) to an absolute automorphism \(\eta\) acting trivially on \(T_2E\). With the cochain action \((\eta z)(\gamma)=\eta z(\eta^{-1}\gamma\eta)\), anti-invariance gives \(\eta z=-z+\delta s\) for some \(s\in A\). Choose a local lift \(\eta_v\) of \(\sigma\) for the first prolongation and transport it by the rational automorphisms fixed at the start of this subsection. Thus \(\tau_v=\eta_v\eta^{-1}\in\Gamma\) has the same image in \(\mathcal B\) at every \(v\). The cocycle identity gives \(\tau_v z=z+\delta z(\tau_v)\), so on the local group
\[
 (1+\eta_v)t_v-\tau_vs+z(\tau_v)\in E(F_v)[2^\infty].
\]
Indeed \(\eta_v\) normalizes that group and \(\eta_v z=\tau_v(\eta z)\). Multiplying by \(2^j\) kills the local torsion and \(\eta_v\) fixes \(u_v\). Consequently
\[
 2u_v=\tau_v(2^js)-f(\tau_v),
\]
which is independent of \(v\). Each \(2u_v\) is either zero or \(2P\) by Lemma~\ref{dyadicseven}, hence globally fixed. Subtract \(\delta w\) from \(2z\), where \(2^jw=2u_v\). The resulting cocycle takes values in \(E[2^j]\) and is locally a coboundary of \(2t_v-w\in E[2^j]\) at every dyadic place. The good primes, seven and infinity are treated exactly as in Proposition~\ref{prop:four}, since its infinite-level class is \(2x\).

Restriction now gives maps to \(E[2^j]\) whose relations have coefficients divisible by \(2^{j-1}\), using the chosen basis modulo \(K\). Applying the four matrix units multiplied by four bounds the annihilator by \(2^{j-3}\) as in Proposition~\ref{prop:four}. This proves the assertion.
\end{proof}

\subsubsection{The lattice of the two-isogenous curve}
Return to the full hypotheses of Section~\ref{sec:absorb}. Let \(E'=E/\langle 2P\rangle\), \(A'=E'[2^\infty]\) and \(H'=H(E'/F,2)\). The isogeny and its dual give maps both ways on the everywhere locally trivial groups with composites multiplication by two, so their coranks coincide. In the rational Tate space the lattice of \(E'\) is generated by \(e_1/2,e_2\) in the basis at seven. Indeed its quotient by \(T_2E\) is the kernel of the isogeny on the torsion module, which is generated by \(e_1/2\) modulo \(T_2E\). Thus the change of matrices is
\[
 g=\begin{pmatrix}a&b\\ c&d\end{pmatrix}
 \longmapsto
 g'=\begin{pmatrix}a&2b\\ c/2&d\end{pmatrix}.
\]
In particular \(E'[2]\) is rational. The integral span in this basis contains \(2M_2(\Z_2)\). Indeed \(U(1)\) gives \(2e_{12}\), the element \(J\) preceding Lemma~\ref{lem:absorb} gives \(2e_{22}\), and the lower triangular element at five in Lemma~\ref{lem:dyadicimage} has lower left entry twice a unit after the change of lattice. Its diagonal can be subtracted using \(I,2e_{22}\). This proves the inclusion.

For clarity, the character \(c/4\bmod2\) on \(G\) is exactly the character of \(\sqrt2\). It is additive by matrix multiplication, is nonzero by Frobenius at five, and vanishes on the subgroup fixing \(\sqrt2\) by the calculation before Lemma~\ref{lem:absorb}. On the rational dyadic decomposition subgroup \(b\) is even since \(E[2]\) is rational over \(\Q_2\). As \(a\equiv1\bmod4\), local elements of determinants \(5,-1\bmod8\), respectively, have
\[
 g'_5\equiv I+2e_{21},\qquad
 g'_{-1}\equiv I+2e_{22}\pmod4 .
\]
These determinants occur by the cyclotomic character over \(\Q_2\). No point of exact order four is fixed by both matrices. Thus \(E'(F_v)[2^\infty]=E'[2]\) if two splits completely. For the other allowed completion we next use a commutator of the same rational matrices.

\begin{lemma}[Kernel on the isogenous lattice]\label{ksplit}
Under the hypotheses of Section~\ref{sec:absorb}, every class of \(H'\) trivial over \(L_\infty\) has an \(E'[2]\)-valued representative \(f\) on \(\mathcal B\), zero on the chosen dyadic decomposition groups. It vanishes on the absolute group of \(L\) whenever \(j\ge3\). This holds for either dyadic completion and for either signature.
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:absorb}, inflation and the vanishing of homomorphisms from the isolated odd special linear factors to a two-group allow us to work on \(\mathcal B\). The central pair with two-adic component \(5I\) still acts as \(5I\). Subtracting a coboundary to make its value zero gives \(4f=0\). At the first dyadic place write \(f=\delta w\). Then \(4w\in E'(F_v)[2^\infty]\). The dual isogeny in these coordinates is \((x,y)\mapsto(x,2y)\). By Lemma~\ref{dyadicseven} the original local torsion is generated by the horizontal point of order four and \(E[2]\). Thus \(E'(F_v)[2^\infty]\subset E'[4]\). The element \(g'_{-1}\) above occurs even over \(\Q_2(\sqrt2)\), so the double of every local torsion point is horizontal.

Write \(b_0=2f\), a homomorphism to the trivial module \(E'[2]\). Take \(g_5,g_{-1}\) at the first rational dyadic place as above, choosing both in inertia. In the new basis the commutator satisfies
\[
 [g'_5,g'_{-1}]\equiv I+4e_{21}\pmod8,
\]
by expanding the product and computing \(4(e_{21}e_{22}-e_{22}e_{21})\) modulo eight. The corresponding pair belongs to the chosen dyadic image over \(F\) since the local extension is abelian. It is also a commutator in \(\mathcal B\), since both matrices lift globally and the odd determinant is central. Thus the commutator fixes \(2w\). Since \(16w=0\), this forces the first coordinate of \(8w\) to vanish. The second already vanishes by the preceding paragraph. Hence \(4w\in E'[2]\) is fixed globally. Subtracting \(\delta w\) preserves \(4f=0\) and gives zero at every chosen dyadic place. Recompute \(b_0=2f\) after this change.

The kernel of \(\mathcal B\to G\) is central and acts trivially, so its \(f\)-values are globally fixed. The global fixed subgroup is \(E'[2]\), by the two matrices modulo four and the full projection. Thus \(b_0\) factors through \(G\). Its coordinates are rational quadratic characters unramified outside \(2,7\) at finite places. They are trivial over \(F_v\) at two. Among the classes generated by \(-1,2,7\), the kernel over \(\Q_2(\sqrt2)\) is generated by \(-7,2\), since \(-7\) is a dyadic square and \(-1\) remains nonsquare. Consequently
\[
 b_0=\chi_{-7}v_7+\chi_2v_2,\qquad v_7,v_2\in E'[2],
\]
where \(\chi_d\) is the additive quadratic character for \(\sqrt d\).

We check that \(f(1,\beta^2)=0\) for every odd determinant \(\beta\) modulo \(M\), including those for which \((1,\beta)\) need not occur. At a prime \(l\mid M\), \(l\ne7\), rational inertia acts trivially on the two-adic module and realizes the full \(l\)-component of the odd determinant, with other components trivial. Its squares fix \(F\), so the corresponding pairs occur in local inertia over \(F\), where local triviality forces zero \(f\)-value. At seven, if present, take rational inertia mapping to the desired determinant component. Its two-adic projection is upper unipotent, so by taking powers tending to zero in \(\Z_2\) and to one modulo the odd order of the squared determinant, its square yields the required isolated odd component over \(F\). Every such pair has odd order and acts trivially on the module, so its value is zero. Products prove the assertion.

For a global lift \((g_5,\beta)\), its square differs from the local pair \((g_5^2,1)\) by \((1,\beta^2)\), since the chosen rational dyadic inertia element squares into the local group over \(F\). Hence
\[
 0=(1+g'_5)f(g_5,\beta)=(I+e_{21})b_0(g_5).
\]
The last equality uses \(4f=0\). The matrix on the right is invertible modulo two and \(g_5\) negates \(\sqrt2\) while fixing \(\sqrt{-7}\). Thus \(v_2=0\). At seven inertia acts by \(U(2t)\) in the new basis, forcing \(v_7\) to be horizontal by local triviality. For rational complex conjugation \(C\) the original upper right entry is odd by the action on the roots of the cubic, the lower left is divisible by eight and the lower right is \(-1\bmod4\). For a global lift \((C,\beta)\) the same square calculation gives
\[
 0=(1+C')f(C,\beta)=(I+e_{12}+e_{22})v_7 .
\]
The kernel modulo two is the diagonal line, so \(v_7=0\). We have proved \(2f=0\) without assuming a real place.

The resulting \(f\) is a homomorphism on \(\mathcal B\). To prove the last assertion, consider a pair \((g,1)\) with \(g\equiv I\bmod8\). Dyadic inertia over \(F_v\) supplies a pair \((g_0,1)\) with \(\det g_0=\det g\), because the two-power cyclotomic extensions of \(\Q_2\) are totally ramified, the determinant fixes \(\sqrt2\), and the odd roots of unity are unramified. Its \(f\)-value is zero. Its upper right entry is even and the lower left is a multiple of eight by the character formula above. Thus \(gg_0^{-1}\) has determinant one, upper left entry in \(1+4\Z_2\), upper right entry even and lower left divisible by eight. It factors, by triangular elimination, into the isolated \(L(8\Z_2),D(1+4\Z_2),U(2\Z_2)\) in the original coordinates. All three lie in the closed commutator subgroup by the constructions in Lemma~\ref{lem:absorb}. They are killed by \(f\), as required.
\end{proof}

\begin{proposition}[All fine directions]\label{allthree}
Under the hypotheses of Section~\ref{sec:absorb}, for every odd positive integer \(M\) and every \(j\ge4\) there is a quotient
\[
 \operatorname{Cl}(F(E[M2^j]))\twoheadrightarrow
 (\Z/2^{j-3}\Z)^{2h}.
\]
\end{proposition}
\begin{proof}
Set \(n=j-2\), \(R=\Z/2^n\Z\) and \(K=\ker(H'_{\rm div}\to H^1(L_\infty,A'))\). By Lemma~\ref{ksplit}, \(K\) is finite and killed by two. Lift a basis of \((H'_{\rm div}/K)[2^n]\) to classes \(x_i\), and choose cocycles \(z_i\) representing them with \(2^n z_i=f_i\) as in that lemma. As before one divides the point defining a coboundary. Write \(\Gamma_L=\Gal(\overline{\Q}/L)\). The \(z_i\) take values in \(E'[2^{n+1}]\), trivial as a module over \(L\) by the change of lattice, and their restrictions to \(\Gamma_L\) take values in \(E'[2^n]\). At each chosen dyadic place put \(z_i=\delta t_{iv}\) locally. Then \(u_{iv}=2^nt_{iv}\in E'(F_v)[2^\infty]\subset E'[4]\). Fix a first place \(v_0\) and subtract \(\delta t_{iv_0}\) globally, replacing \(t_{iv}\) by \(t_{iv}-t_{iv_0}\) everywhere. The new \(u_{iv}\) remain local since the decomposition images coincide. This adjustment may change the representative \(2^n z_i\) by a coboundary. It preserves the stated coefficient bounds since \(2u_{iv_0}\) is rational, and \(\Gamma_L\) fixes \(u_{iv_0}\). We now have \(z_i|_{v_0}=0\).

Write \(W\subset R^{2h}\) for the joint restriction image over \(L\), with horizontal coordinates first. Conjugation is exact since \(\Gamma_L\) fixes \(E'[2^{n+1}]\). On the subgroup over \(L_\infty\) no nonzero linear combination over \(R\) of the vector-valued restrictions vanishes, by our basis modulo \(K\). The integral span contains \(2M_2(\Z_2)\) in the new basis. The annihilator argument of Theorem~\ref{tf} gives \(2R^{2h}\subset W\).

Write \(2u_{iv}=(a_{iv},0)\in E'[2]\), \(a_v=(a_{iv})_i\), and let \(\overline W\) denote reduction in the ambient space modulo two. We show \((0,a_v)\in\overline W\). For a linear functional vanishing on \(\overline W\), let \(D\subset E'[2]^h\) be its kernel, stable since \(E'[2]\) is rational. Project \(2^{n-1}(z_i)_i\) to \(E'[4]^h/D\). This cocycle vanishes on \(\Gamma_L\), and descends to \(\mathcal B\) since the omitted odd special linear groups act trivially and are generated by odd order elements at finite level. It vanishes on the chosen dyadic images by normalization at \(v_0\). On the dyadic commutator used in Lemma~\ref{ksplit}, its value before projection is
\[
 \big(([g'_5,g'_{-1}]-I)2^{n-1}t_{iv}\big)_i=(0,a_v),
\]
since \(2^{n-1}t_{iv}\in E'[8]\). Testing every functional proves the claim.

Over \(L\) the original matrix is \(I+2^j B\). On \(E'[2^j]\) only \(2^{j-1} B_{21}e_{21}\) survives after subtracting the identity. Thus each local value at a chosen dyadic place is zero or the order-two vector attached to \((0,a_v)\), which belongs to \(2^{n-1}W\). Exact conjugation gives the same containment at all prolongations. At good places away from two, local coboundaries in \(A'\) vanish on inertia. At seven take a transported Tate basis. Local triviality gives \(z_i=\delta t\) on the decomposition group. Inertia with matrix \(U(2)\) shows that the second coordinate of \(t\) is killed by \(2^{n+2}\). Inertia over \(L\) has upper entry divisible by \(2^{j+1}\), hence vanishing value. Finally \(L\) has no real places. Reciprocity gives a surjection onto \(W/2^{n-1}W\), which is free of rank \(2h\) over \(\Z/2^{n-1}\Z\) by \(2R^{2h}\subset W\). This proves the assertion.
\end{proof}

\begin{proposition}[Split dyadic places]\label{splittwo}
Suppose in addition that \(F\) is totally real and two splits completely. Then for all \(j\ge3\),
\[
 \operatorname{Cl}(F(E[M2^j]))\twoheadrightarrow
 (\Z/2^{j-2}\Z)^{2h}.
\]
\end{proposition}
\begin{proof}
Put \(n=j-1\), \(R=\Z/2^n\Z\) and let \(K\) be the kernel on \(H'_{\rm div}\) of restriction to \(L_\infty\). By Lemma~\ref{ksplit}, \(2K=0\). Lift a basis of \((H'_{\rm div}/K)[2^n]\) to \(x_i\). Choose cocycles \(z_i\) for these classes with \(2^nz_i=f_i\), where \(f_i\) is as in Lemma~\ref{ksplit}. Then \(z_i\) takes values in \(E'[2^j]\) and restricts to \(E'[2^n]\) on \(\Gamma_L=\Gal(\overline{\Q}/L)\). The action on this last group of coefficients is trivial over \(L\) by the displayed matrix change or by the isogeny. At the chosen dyadic places write
\[
 z_i|_v=\delta t_{iv},\qquad u_{iv}=2^nt_{iv}\in E'[2].
\]
The second inclusion follows from the local vanishing of \(f_i\). Thus \(t_{iv}\in E'[2^j]\). Subtract the coboundary of \(t_{iv_0}\) globally at one chosen dyadic place \(v_0\) for every \(i\). This preserves \(2^nz_i=f_i\) because \(u_{iv_0}\) is rational. We may therefore assume \(z_i|_{v_0}=0\). We also replace \(t_{iv}\) by \(t_{iv}-t_{iv_0}\) and \(u_{iv}\) by \(u_{iv}-u_{iv_0}\), retaining the same letters for the normalized representatives.

There is a minor equivariance issue in restricting a cocycle with these coefficients. For \(s\in\Gamma\) and \(\gamma\in\Gamma_L\), the term \((1-s\gamma s^{-1})z_i(s)\) in the conjugation formula has order at most two, since \(\Gamma_L\) acts trivially on \(E'[2^n]\). In the new basis its value is vertical. We remove this issue by first passing to the smaller group \(\Gamma_*=\Gal(\overline{\Q}/L_\infty)\), where conjugation is exact. 

Let \(W_*\subseteq W\subseteq R^{2h}\) be the joint images of the restrictions of \((z_i)_i\) to \(\Gamma_*\) and \(\Gamma_L\), respectively, using first coordinates followed by second coordinates. These restrictions are homomorphisms. On \(\Gamma_*\) any scalar relation among the \(h\) vector-valued homomorphisms implies a relation among the \(x_i\) modulo \(K\), hence all its coefficients vanish in \(R\). As \(W_*\) is stable under the four matrix units multiplied by two, the annihilator argument of Theorem~\ref{tf} gives
\[
 W\supseteq W_*\supseteq 2R^{2h}.
\]
In particular \(W\) is stable under the action on the coefficients, since the correction above belongs to \(2^{n-1}R^{2h}\subset W\).

At a good place for \(E'\) away from two the finite Kummer class is unramified and the inertia action is trivial. Here \(E'\) has good reduction outside two and seven by the isogeny and the good reduction criterion. Use a transported Tate basis at each place over seven. There \(z_i\) is locally \(\delta t\) for \(t\in A'\). Applying inertia with matrix \(U(2)\) in the new basis shows that the second coordinate of \(t\) is killed by \(2^{j+1}\), since the values of \(z_i\) are killed by \(2^j\). On inertia over \(L\) the upper entry is divisible by \(2^{j+1}\) in this basis. The restriction therefore vanishes there. The field \(L\) is totally imaginary.

It remains to control dyadic inertia without multiplying every homomorphism by two. Denote reduction of \(W\) modulo two in the ambient lattice by \(\overline W\). For a chosen dyadic place \(v\), write \(u_{iv}=(a_{iv},b_{iv})\) in the basis of \(E'[2]\), and set \(a_v=(a_{iv})_{i=1}^h\). We claim
\[
 (0,a_v)\in\overline W .
\]
Take a linear functional \(\ell\) on \(E'[2]^h\) vanishing on \(\overline W\). Its kernel \(D\subset E'[2]^h\) is a Galois submodule since the two-torsion is rational. Project the cocycle \(2^{n-1}(z_i)_i\) to
\[
 E'[4]^h/D .
\]
It vanishes on \(\Gamma_L\) by the definition of \(D\). This module is trivial over \(L\) since \(j\ge3\), so the projected cocycle descends to \(\Gal(L/F)\) and hence inflates from \(\mathcal B\). For this last step, the omitted isolated odd special linear groups act trivially on the coefficients and admit no nonzero homomorphism to a finite abelian two-group, as in Lemma~\ref{lem:absorb}. The projected cocycle vanishes on the first dyadic decomposition group, so it also vanishes on every chosen dyadic decomposition group by identical images. On an element at \(v\) with matrix \(g'_5\equiv I+2e_{21}\bmod4\) its value before projection is
\[
 \left((g'_5-I)2^{n-1}t_{iv}\right)_i=(0,a_v)
 \quad\text{in } E'[2]^h .
\]
Thus \(\ell(0,a_v)=0\) for every such functional, proving the claim.

For \(\gamma\) in the dyadic decomposition group over \(L\), its matrix on \(T_2E\) has the form \(I+2^j B\). On \(T_2E'\), modulo \(2^j\), its matrix is \(I+2^{j-1} B_{21}e_{21}\). Applied to \((t_{iv})_i\) this shows that the joint cocycle value is either zero or the order-two vector corresponding to \((0,a_v)\). The claim places this vector in \(2^{n-1}W\).

For other prolongations over the same \(v\), conjugating in \(\Gamma\) can introduce the correction described above. We must show that the correction too lies in \(2^{n-1}W\). 
Write \(\ell=(r,s)\) in horizontal and vertical coordinates, with \(r,s\in\F_2^h\), and write \((f_i)_i=(f_{\rm hor},f_{\rm ver})\) for the rows of the joint cocycle. If \(k\) is in the central kernel of \(\mathcal B\to G\), the projected cocycle evaluated on \(k\) is fixed by \(G\), since \(k\) acts trivially and commutes with every element of \(\mathcal B\). Twice any lift of this value to \(E'[4]^h\) is \((f_i(k))_i\). The congruences
\[
 (g'-I)/2\equiv
 \begin{pmatrix}0&\chi_{-7}(g)\\
 \chi_2(g)&\chi_{-1}(g)\end{pmatrix}\pmod2
\]
use additive quadratic characters. The upper entry comes from the roots of the cubic, the lower left from the character calculation above, and the lower right from the determinant. The three rational square classes are independent and the projection to \(G\) is full. Applying \(\ell\) to the difference of the lift under \(g'\) gives
\[
 r\cdot f_{\rm ver}(k)=s\cdot f_{\rm hor}(k)=s\cdot f_{\rm ver}(k)=0 .
\]
In particular \(s\cdot f_{\rm hor},s\cdot f_{\rm ver}\) descend to characters of \(G\), each zero or \(\chi_{-7}\) by the square-class test of Lemma~\ref{ksplit}, since the dyadic completion here is \(\Q_2\). The second vanishes on inertia at seven by local triviality, so it is zero. At complex conjugation \(C\) the two agree. Indeed the rational line of the image of \(C'-I\) has primitive generator with both coordinates odd, by the second column divided by two and the two eigenvalues of conjugation. The image on \(A'\) thus meets \(E'[2]\) in the diagonal line. Here we use local triviality at a real place. Thus the first is zero as well.

Consequently \((0,f_{\rm hor}(\gamma))\in\overline W\) for every \(\gamma\in\Gamma\), by testing all \(\ell\). The conjugation correction on the joint image is zero or the order-two vector attached to such a pair, by the same matrix calculation as at the dyadic places. It belongs to \(2^{n-1}W\). Since the action is trivial on order-two vectors, the asserted dyadic vanishing modulo \(2^{n-1}W\) holds at every prolongation. Artin reciprocity now gives
\[
 \operatorname{Cl}(L)\twoheadrightarrow W/2^{n-1}W
 \simeq(\Z/2^{n-1}\Z)^{2h}.
\]
The isomorphism uses \(2R^{2h}\subseteq W\) and the elementary divisor theorem. This proves the result.
\end{proof}

\subsubsection{Elementary divisors in the ramified case}
Retain Section~\ref{sec:absorb} and assume \(F_v=\Q_2(\sqrt 2)\) at two. Let \(\sigma\) be the common decomposition involution. For \(\epsilon=\pm1\) put
\[
 h^\epsilon=\rk_{\Z_2}\ker(\sigma-\epsilon:T_2H\to T_2H).
\]
We obtain bounds separately on each eigenspace. We do not take their direct sum integrally at two.

\begin{proposition}[Dyadic elementary divisors by sign]\label{signedtwo}
Let \(j\ge4\) and \(0\le d\le h^\epsilon\). For some \(0\le q\le d\) the class group of \(L=F(E[M2^j])\), with arbitrary odd \(M\), surjects onto
\[
 (\Z/2^{j-1}\Z)^q\oplus
 (\Z/2^{j-2}\Z)^{2d-2q}\oplus
 (\Z/2^{j-3}\Z)^q .
\]
The quotient also holds for \(j=3\) if \(F\) is totally real. For the plus sign at \(j\ge4\) one can take \(q\le1\), and \(q=0\) if \(F\) is totally real. In particular the cubic family of Corollary~\ref{te} satisfies
\[
 v_2(\#\operatorname{Cl}(L))\ge 2m(j-2).
\]
\end{proposition}
\begin{proof}
First suppose \(j\ge4\). The isogeny identifies the rational Tate spaces of \(H\) and \(H'\) equivariantly. In the saturated \(\epsilon\)-kernel on \(T_2H'\) choose a direct summand of rank \(d\), giving a divisible subgroup \(D\subset H'\) of corank \(d\) on which \(\sigma\) acts as \(\epsilon\). Let \(K\) denote its restriction kernel over \(L_\infty\). Put \(n=j-1\) and \(R=\Z/2^n\Z\). As in Proposition~\ref{splittwo}, lift a basis of \((D/K)[2^n]\) to classes in \(D\) with cocycles \(z_i\) satisfying \(2^nz_i=f_i\) as in Lemma~\ref{ksplit}. Use column notation \(z=(z_i)_i\), with horizontal and vertical rows \(f=(f_x,f_y)\) for \(2^nz\).

At the chosen places write \(z=\delta t_v\) locally. Subtract \(\delta t_{v_0}\) globally and replace all \(t_v\) by their differences from \(t_{v_0}\), so \(z|_{v_0}=0\). The normalized \(u_v=2^nt_v\) are in \(E'(F_v)[2^\infty]^d\), killed by four with horizontal doubles. As in Proposition~\ref{allthree}, the adjusted \(f\) still has values in \(E'[2]^d\), factors through \(\mathcal B\), and vanishes on the chosen dyadic groups and on \(\Gamma_L\). In particular \(z\) has coefficients in \(E'[2^{n+1}]^d\). Its image \(W\) on \(\Gamma_L\) lies in \(R^{2d}\), contains \(2R^{2d}\) by the argument on \(\Gamma_*\) in Proposition~\ref{splittwo}, and is a homomorphic image of \(\Gamma_L\), since the values on this subgroup belong to its fixed module \(E'[2^n]^d\). Write \(B\) for its reduction in \(\F_2^{2d}\). On the kernel of \(\Gamma\to\mathcal B\) the values of \(z\) already lie in the image on \(\Gamma_*\), since the intervening odd special linear groups have no abelian two-group quotient and act trivially on the coefficients.

Choose lifts \(s_v\) of \(\sigma\) at the chosen places, obtained by transporting one rational dyadic inertia element with matrix \(g_5\) as above. They have identical two-adic matrix and odd determinant one. Put \(s=s_{v_0}\) and \(k_v=s_vs^{-1}\), so \(k_v\in\ker(\Gamma\to\mathcal B)\). With the cochain action used in Proposition~\ref{ramifiedthree},
\[
 sz=\epsilon z+\delta b,\qquad
 s_vz=\epsilon z+\delta(b+\epsilon z(k_v)).
\]
Indeed \(k_v\) acts trivially on points and its cochain action adds \(\delta z(k_v)\). At \(v_0\) the first identity shows \(4b=0\). At \(v\) the second gives
\[
 (g'_5-\epsilon I)t_v=b+\epsilon z(k_v)+\tau_v,
 \qquad 4\tau_v=0,
\]
since the error is local torsion. Multiplication by \(2^n\) yields \((g'_5-\epsilon I)u_v=0\). For the minus sign \((g'_5+I)/2\) is invertible. For the plus sign \((g'_5-I)/2\equiv e_{21}\bmod 2\) is injective on the horizontal line containing \(2u_v\). In both cases \(2u_v=0\). Multiplication instead by \(2^{n-1}\) now gives, identifying order-two vectors with binary vectors,
\[
 A_\epsilon u_v\in B,\qquad
 A_+=e_{21},\qquad A_-=I+e_{21}.
 \tag{*}
\]
Here \(n\ge3\) is used to kill both torsion errors.

Take \(\gamma_5\in\Gamma\) with matrix \(g_5\) by the full projection, allowing arbitrary odd determinant. The elements \(s^{-1}\gamma_5s\) and \(\gamma_5\) agree in \(\mathcal B\), so their \(z\)-values differ by a vector in \(W\), using the kernel on the left. Evaluating \(sz=\epsilon z+\delta b\) at \(\gamma_5\) and multiplying by \(2^{n-1}\) gives
\[
 A_\epsilon f(\gamma_5)\in B .
 \tag{**}
\]
Indeed \(g'_5\) acts trivially on the order-two error after multiplication.

Let \(T=\{x\in\F_2^d:(0,x)\in B\}\), \(P_x=\operatorname{pr}_x B\). A space of vertical vectors sufficient to remove is \(0\oplus U\), where \(U\) is spanned by the first rows of the \(u_v\) and the \(f(\gamma)\) for \(\gamma\in\Gamma\). To see this, \(t_v\) is killed by \(2^{n+1}\), and the change of lattice on \(\Gamma_L\) leaves only the term \(2^n B_{21}e_{21}\) modulo \(2^{n+1}\) for a matrix \(I+2^j B_0\) with \(B_{21}=(B_0)_{21}\). The conjugation correction at other prolongations uses precisely the same term on \(z(\gamma)\). Outside two the argument at good places, seven and infinity in Proposition~\ref{splittwo} applies unchanged. Thus reciprocity gives the quotient of \(W\) by the order-two vectors attached to \(0\oplus U\).

We claim that \(U\subset P_x+T\). By (*) and (**) this holds for the local rows and for \(f_x(\gamma_5)\), which even lie in \(T\) for the plus sign. As in Proposition~\ref{splittwo}, for every \(\ell=(r,s')\in B^\perp\) project \(2^{n-1}z\) modulo \(\ker\ell\subset E'[2]^d\). It descends to \(\mathcal B\). The central-kernel calculation there shows that \(s'\cdot f_x,s'\cdot f_y\) descend to \(G\), hence belong to the span of \(\chi_{-7},\chi_2\) by the ramified square-class test. The possible \(s'\) are exactly \(T^\perp\), by extending a functional from the vertical space modulo \(B\). Thus modulo \(T\) the only further generator needed is \(f_x(c)\), for a lift \(c=(C,\beta)\in\mathcal B\) of rational complex conjugation. Here \(f_y(c)\in T\), since \(s'\cdot f_y\) vanishes on inertia at seven, where \(\chi_{-7}\) is nontrivial and \(\chi_2\) is trivial. For totally real \(F\) one may take actual complex conjugation and local triviality gives \(f_x(c)=f_y(c)\) by the diagonal-line calculation in Proposition~\ref{splittwo}.

For arbitrary signature the projected cocycle vanishes at \(c^2=(1,\beta^2)\). Indeed the inertia argument for isolated squares in Lemma~\ref{ksplit} applies to this projection, as \(z\) is locally a coboundary in \((A')^d\), and inertia away from two and seven acts trivially on \(A'\). At seven the isolated squared determinant has odd order. Expanding the square before projection gives
\[
 (I+e_{12}+e_{22}) f(c)=(f_x(c)+f_y(c),0)\in B
\]
by testing every \(\ell\). This proves the claim.

For the boundary case \(j=3\) with \(F\) totally real we give a modified dimension argument. Everything up to \(2u_v=0\) still holds. In (*) the two errors after doubling are horizontal, so the vertical row of \(A_\epsilon u_v\) lies in \(P_y=\operatorname{pr}_y B\). In (**) the error \(2\delta b\) vanishes because \(2b\) is rational, so (**) remains valid. We show \(U\subset P_y\). For the plus sign the vertical rows just obtained are the desired horizontal inputs. For the minus sign we must remove the second rows of \(u_v\) and \(f(\gamma_5)\). Both lie in \(T\). Indeed, for every \(\ell\) use the projection of \(2^{n-1}z\) as above. Its value at the chosen local \(g_{-1}\) is zero by identical decomposition images. Before projection this value at \(v\) is \(e_{22}u_v\). Now take the commutator of \(\gamma_5\) with the chosen local lift of \(g_{-1}\) at \(v_0\). In \(\mathcal B\) this agrees with the commutator of the two rational local inertia elements because the odd determinant is central. That commutator belongs to the local group over \(F\), so the projected value is zero. Before projection its value is \(e_{22}f(\gamma_5)\), by the cocycle identity since the two matrices commute modulo four and \(z\) vanishes at the second element. Testing all \(\ell\) gives both assertions. The central-kernel and real-place arguments are unchanged and \(T\subset P_y\), proving the inclusion.

Finally set \(b_0=\dim B\), \(r_0=\dim(U\cap T)\) and \(q=\dim U-r_0\). Then
\[
 q\le\dim P_x=b_0-\dim T\le b_0-r_0 ,
\]
with \(q\le1\) in the plus case and \(q=0\) for the totally real plus case when \(j\ge4\). For \(j=3\) replace this inequality by \(q+r_0=\dim U\le\dim P_y\le b_0\), which also gives \(q\le b_0-r_0\). The elementary divisors of \(W\) have exponents \(n\) repeated \(b_0\) times and \(n-1\) repeated \(2d-b_0\) times. The removed subgroup meets \(2^{n-1}W\) in dimension \(r_0\). Consequently \(r_0\) long factors and \(q\) short factors lose one step each. Explicitly, choose bases first on the intersection and then on the projection to the short factors. The long components of those projected generators can be cleared by adding twice long generators to short generators. At least \(q\) long factors survive, so truncating the excess long factors gives the asserted quotient. Its length is \(2d(j-2)\). For the cubic family take \(d=m\) in the minus space by Proposition~\ref{ramifiedthree}.
\end{proof}

The distinction between length and the smallest exponent is essential. For instance, one diagonal line \(B\subset\F_2^2\) and the full vertical correction give exponents \(n,n-2\) in this lattice calculation. The resulting group has no quotient with two exponents \(n-1\). This is a model of the limitation of this argument. No arithmetic minimality of the loss follows.

Proposition~\ref{allthree} uses an extra dyadic commutator to treat all directions, while Proposition~\ref{ramifiedthree} uses only the anti-invariant lattice on the original curve. The precision of the matrix-span step alone does not determine the least possible class-group loss. These arguments give sufficient constants on the indicated bases.

\subsubsection{A good odd prime removing the short factors}
A further local condition suffices to remove the loss for a whole character space. The prime used in this condition can divide the odd level.

\begin{proposition}[A ramified odd prime of residue degree one]\label{oddwitness}
Assume the hypotheses of Proposition~\ref{signedtwo}, with \(F\) totally real. Let \(\chi\) be a quadratic character of \(\Gal(F/\Q)\) with \(\chi(\sigma)=-1\). Suppose the inertia groups at odd primes on which \(\chi\) is trivial generate \(\ker\chi\). Suppose also that there is an odd prime \(q\ne7\) with
\[
 q\equiv3\bmod8,\qquad
 \left(\frac{-7}{q}\right)=-1,\qquad
 f(F/\Q,q)=1,\qquad \chi|_{I_q}\ne1 ,
\]
where \(f(F/\Q,q)\) is the residue degree. Write \(d\) for the dimension of the \(\chi\)-space of \(T_2H\otimes\Q_2\). Then for every \(j\ge3\) and odd \(M\)
\[
 \operatorname{Cl}(F(E[M2^j]))\twoheadrightarrow
 (\Z/2^{j-2}\Z)^{2d}.
\]
\end{proposition}
\begin{proof}
Use the saturated \(\chi\)-lattice on \(T_2H'\) to define \(D\) as in Proposition~\ref{signedtwo}. Retain its \(n=j-1\), \(z,f,W,B,T\), with \(z\) zero at the first dyadic place. For any absolute lift \(a\) of an element of \(\Gal(F/\Q)\) there exists \(b_a\in (A')^d\) with
\[
 az=\chi(a)z+\delta b_a .
\]
This follows because each lifted class belongs to \(D\). The ambiguity in \(b_a\) is killed by two since \((A')^\Gamma=E'[2]\). For products one has
\[
 b_{ab}\equiv\chi(b)b_a+a b_b\pmod{E'[2]^d}.
\]

Let \(a\) belong to inertia at a good odd prime, so its action on \(A'\) is trivial. Write \(z=\delta t\) at the place of \(F\) determined by this inertia group. The lift normalizes the local absolute group of \(F\) there. Restricting the preceding identity gives
\(b_a-(1-\chi(a))t\in E'(F_w)[2^\infty]^d\).
If \(\chi(a)=1\), this only gives local torsion. To obtain a uniform bound, note that \(a^2\in\Gamma\) lies in local inertia and \(z(a^2)=0\), so \(2b_a\in E'[2]^d\). Thus the bound needed here is \(4b_a=0\). Every element of \(\ker\chi\) has a lift by products of such inertias, acting trivially on \(A'\) and with \(4b_a=0\) by the product formula. These lifts move the first dyadic place to all dyadic places since \(\sigma\notin\ker\chi\). At the transported prolongation one may therefore take a local primitive killed by four, and \(u_v=2^nt_v=0\). The lifts have identical conjugation on \(\mathcal B\), as their two-adic matrices are the identity.

Choose a rational inertia lift \(a\) at \(q\) with \(\chi(a)=-1\), and write \(z=\delta t\) locally there. A local arithmetic Frobenius \(g\) over \(F\) has on \(E'\)
\[
 g'\equiv I+2J_0\pmod4,\qquad
 J_0=\begin{pmatrix}0&1\\1&1\end{pmatrix}
\]
by residue degree one and the three characters in Proposition~\ref{splittwo}. In particular \(E'(F_w)[2^\infty]=E'[2]\), since \(J_0\) is invertible. Thus \(b_a-2t\in E'[2]^d\), and \(2^nt\) is killed by four, since \((g'-I)2^nt=f(g)\) has order dividing two.

Multiply \(a\) by a product of the positive inertia lifts to obtain a lift \(a_0\) of \(\sigma\) trivial on \(A'\). Then \(2^nb_{a_0}=2^{n+1}t\). Let \(s\) be the dyadic lift of \(\sigma\) used in Proposition~\ref{signedtwo}, with \(4b_s=0\). Set \(\gamma_5=sa_0^{-1}\in\Gamma\). Its matrix is \(g_5\), with no restriction needed on its odd determinant. Apply the product formula to \(s=\gamma_5 a_0\), using \(b_{\gamma_5}=z(\gamma_5)\), to get
\[
 f(\gamma_5)=2^{n+1}t,\qquad f(g)=J_0 f(\gamma_5).
\]

By the central-kernel calculation and the real-place argument of Proposition~\ref{signedtwo}, both rows of \(f\) modulo \(T\) factor through \(G\) and are multiples of \(\chi_2\). Indeed the potential \(\chi_{-7}\) coefficient vanishes in the vertical row by inertia at seven and then in the horizontal row by complex conjugation. This argument uses only \(n\ge2\). The two elements \(g,\gamma_5\) have the same nonzero \(\chi_2\)-value. Thus after reduction modulo \(T\) the displayed identities identify \(f(\gamma_5)\) with its image by \(J_0\). As \(I-J_0\) is invertible over \(\F_2\), both rows vanish modulo \(T\). Hence \(U\subseteq T\), including the conjugation corrections, and the elementary divisor calculation of Proposition~\ref{signedtwo} gives the claimed quotient.
\end{proof}

For example, in Corollary~\ref{te} with one generator, \(n_1=1\) gives \(A(1)=1048641=3\cdot11\cdot43\cdot739\). Take \(q=3\). More generally every retained one-generator parameter with \(3\mid A(n_1)\) meets the criterion. This gives relative density \(1/4\) in the one-generator family ordered by discriminant. Indeed \(t_n^2-t_n+2\) has no root modulo three, while \(t_n+1\) has a single simple root. Of the eight allowed classes modulo nine exactly two have valuation one. Imposing those two classes changes only this local factor in the sieve for the weights \(A(n)\). To justify the sieve, outside \(2,7\)
the two factors \(t_n+1,t_n^2-t_n+2\) have disjoint simple roots
when they have roots at all, since their resultant is \(4\) and
the quadratic discriminant is \(-7\). Each prime has at most three
roots modulo its square. For \(n\le X\), a prime square dividing
either factor has prime at most \(cX\) for an absolute constant \(c\).
Primes above \(P\) therefore remove \(O(X/P+\pi(cX))\) parameters,
with \(\pi\) the prime counting function. Let \(X\) and then \(P\)
tend to infinity, applying the Chinese remainder theorem at bounded
primes. The unrestricted product density is positive. The
discriminant \(8A(n)\) increases strictly with \(n\). In several generators one may use a private prime of a chosen generator having the two displayed residue properties at which all other quadratic generators split. Their private odd inertia groups generate the required kernel. The conclusion then concerns that character space. Adding these bounds over characters would require simultaneous integral control at two, which rational character decomposition alone does not provide.

\subsubsection{Sharpness of the final matrix steps}
There are exact limitations on deductions from stability and scalar relations alone. In the ramified argument let \(R=\Z/2^j\Z\) and take one vector-valued map with image
\[
 W_0=2R e_1\oplus 8R e_2\subset R^2.
\]
This is stable since every original lower left entry is a multiple of four. Its scalar relations are exactly \(2^{j-1}R\), yet its shorter factor has order \(2^{j-3}\). In the split argument put \(R=\Z/2^{j-1}\Z\) and use the isogenous basis. The stable module \(R e_1\oplus 2R e_2\) has zero scalar annihilator and shorter factor of order \(2^{j-2}\), even before killing any inertia. In either example there is no quotient consisting of two cyclic groups each of twice the shorter order. Multiplication by the shorter order leaves a cyclic group on the source but would leave two independent involutions on such a target. These examples establish sharpness only for the indicated module implications. Realization as class group images is a separate arithmetic problem.

It also matters that the annihilator in Proposition~\ref{splittwo} uses mixed functionals. For the diagonal line in \(\F_2^2\) no nonzero purely vertical functional vanishes on it, yet the vertical unit vector is outside the line. The functional \((1,1)\) detects this obstruction. The finite checks in \texttt{dyadic\_relations.py} test all subspaces of \(\F_2^{2h}\) for \(h=1,2,3\) and the change of lattice for \(16{,}384\) matrices modulo \(32\) satisfying the specified congruences. They are independent of the global arithmetic proof.

\section{Twists and an independent class group contribution}\label{sec:applications}
\begin{proof}[Proof of Theorem~\ref{tg}]
Apply Lemma~\ref{lem:oddadelic} and Lemma~\ref{oddlocseven} to the proof of Theorem~\ref{tf}. The full local vanishing needed there for an \(S\)-class group is replaced by unramifiedness for the ordinary group. For an odd \(p^j\Vert N\), take \(n=j\). There is no local multiplier, the central scalar \(-I\) gives zero kernel, and the integral matrix span is full. Thus the joint map is onto \(E[p^j]^{h_p}\). At two under the additional hypotheses use Proposition~\ref{allthree} with the odd part of \(N\) for \(j>3\). More generally, over any finite multiquadratic field the central scalar \(5I\) in the two-adic projection can be realized as a central element at composite level. In fact the construction in Lemma~\ref{lem:dyadicimage} uses products and limits of squares and commutators of rational elements. Lift these to the rational adelic group before taking products. Compactness gives a lift in the image over \(F\) with odd determinants squares. Multiplication by the odd special linear groups of Lemma~\ref{lem:oddadelic} adjusts each odd component to a scalar with its prescribed determinant. The restriction loss is then two. With matrix loss three and local loss three by Proposition~\ref{lossseven}, the same argument gives loss eight over arbitrary multiquadratic fields.

If \(F\) is totally real with two split under the stronger hypotheses, apply Proposition~\ref{splittwo} instead. In the cubic family all generating twists have nontrivial local class at two. The anti-invariant rank is at least \(m\) by the character calculation following Proposition~\ref{lossseven}, so Proposition~\ref{ramifiedthree} gives a second proof for the stated \(2m\) factors. When \(j\) is no larger than the claimed loss the corresponding uniform dyadic target is trivial. For the common order estimate use Proposition~\ref{signedtwo} in the cubic family when \(j\ge3\), including its boundary case because these fields are totally real. Combine this with the odd-primary divisibilities. The paired exponents established there need not give a common exponent \(j-2\).

For both families Corollary~\ref{te} gives \(h_p\ge m\). In the sextic case this uses just the two points in each generating twist and Kummer. For the first family the input is \(p\)-parity for the twists. Combining the prime parts by the Chinese remainder theorem proves Theorem~\ref{tg}.
\end{proof}

\begin{proposition}[The full strict group over solvable bases]\label{fullstrict}
Suppose \(E/K\) is non-CM and the adelic image over \(K\) contains the supported \(\mathrm{SL}_2(\Z_p)\) at \(p\ge5\). This holds at all sufficiently large primes for each such curve. Allow \emph{any} finite \(F/K\) with solvable normal closure. Put \(L=F(E[N])\), \(j=v_p(N)\ge n\ge1\). Let \(C\subset\Sel_{p^n}(E/F)\) be a subgroup whose classes become unramified at all finite places upon restriction to \(L\). Then evaluation gives an equivariant quotient
\[
 \operatorname{Cl}(L)\twoheadrightarrow
 \operatorname{Hom}_{\Z/p^n\Z}(C,E[p^n]).
\]
It has two copies of every elementary divisor of \(C\). For \(E:y^2=x^3+x+2\) over \(\Q\), one may take \(C=R_n(E/F)\) provided \(p=7\) or
\[
 j-n\ge\max_{v\mid7}v_p(e(F_v/\Q_7)).
\]
In this case the quotient includes two copies of \(D\) as well as the growing cyclic factors from Theorem~\ref{td} once \(n\ge n_*\).
\end{proposition}
\begin{proof}
The supported group exists for large \(p\) by \cite{serre}. It survives passage to \(F\). Indeed the image over the normal closure has solvable quotient, whereas the supported group is perfect. Conjugation by \(\operatorname{diag}(2,1/2)\) scales the two elementary parameters by \(4,1/4\), and their differences from one are units. Thus each elementary matrix is a commutator, and these generate by elimination. The supported \(-I\) kills the restriction kernel by the central scalar calculation. By reciprocity we therefore have an injection
\[
 C\hookrightarrow\operatorname{Hom}_{\Gal(L/F)}(\operatorname{Cl}(L),E[p^n]),
\]
since real decomposition groups have order at most two. With \(R=\Z/p^n\Z\), \(C^*=\operatorname{Hom}_R(C,R)\), the evaluation image in \((C^*)^2\) is stable under the full matrix algebra by the elementary matrices. Hence it is \(U\oplus U\) for one submodule \(U\subset C^*\), by applying matrix units. Its common annihilator in \(C\) vanishes by injectivity. Finite duality gives \(U=C^*\) without a freeness assumption on \(C\).

For the given curve Lemma~\ref{lem:oddadelic} supplies the supported group over \(\Q\). Strict classes vanish locally above \(p\), and the good places away from \(p\) cause no ramification. At two the potentially good reduction becomes good over \(L\) by the torsion-free congruence argument of Lemma~\ref{oddlocseven}, which is independent of the local degree. At seven when \(p\ne7\), work over the maximal unramified local extension to split the Tate curve. Since the rational valuation of its period is one, adjoining \(E[p^j]\) forces \(p^j\) to divide the absolute ramification index there. If the absolute ramification indices of the two completions are \(e_L,e_v\), the normalized valuation over \(L\) of each such representative from \(F_v^{\rm nr}\) lies in \((e_L/e_v)\Z\subset p^n\Z\) under the displayed bound. Units are \(p^n\)-divisible over the maximal unramified extension by Hensel's lemma. This proves the required vanishing on inertia. The case \(p=7\) was already covered by strictness.
\end{proof}
For a multiquadratic \(F/\Q\), the same conclusion for this curve holds also at \(p=3\) by the supported group in Lemma~\ref{lem:oddadelic} and Lemma~\ref{oddlocseven}. In all odd cases over these fields, \(U_t=0\) by that local calculation, so \(R_n\simeq H[p^n]\) at \emph{every} level by Lemma~\ref{two}. This retains the finite summand even before its exponent has stabilized.

\begin{corollary}[Twists over the rationals]\label{twistex}
If \(B=E^a\) has sign \(+1\) and a rational point of infinite order, then for every odd \(N\) there is an equivariant quotient
\[
 \operatorname{Cl}(\Q(B[N]))\twoheadrightarrow B[N].
\]
\end{corollary}
\begin{proof}
For every \(p^j\Vert N\), Kummer and \(p\)-parity \cite[Theorem 1.4]{dd} give Selmer corank at least two, hence fine corank at least one by the one-dimensional local target. Lift a class of order \(p^j\) in the divisible fine group to finite Selmer. Over \(F=\Q(\sqrt a)\) restriction preserves its order because corestriction gives multiplication by \([F:\Q]\), a unit. Identify \(B\) with \(E\) there. Restriction to \(F(E[N])=F\Q(B[N])\) gives an unramified surjective homomorphism by the odd-prime argument of Theorem~\ref{tg} with one generator. Already over \(\Q(B[N])\) the coefficients are trivial and the restricted class is surjective. It kills inertia since the further local extension has degree at most two and its image has odd order. It kills real decomposition groups for the same reason. Class field theory and the product over \(p\) give the result. Equivariance follows from the rational origin of the classes.
\end{proof}

\subsection{The two signs over solvable auxiliary fields}
Write \(A_p(B)=\operatorname{Cl}(B)[p^\infty]\). We retain \(E,F\) from Theorem~\ref{tg}. Fix \(p\ge5\), set \(C_n=F(\mu_{p^n})\), \(J_n=F(E[p^n])\), and take a nested sequence of finite solvable Galois extensions \(P_n/F\) containing \(C_n\). Set \(D_n=P_nJ_n\). The degrees \([P_n:C_n]\) can have arbitrarily large \(p\)-parts. We compare the full auxiliary class group and the elliptic quotient obtained from the fixed base. Hiranouchi and Ohshita \cite[Theorem 1.1]{hiranooh} study a different comparison with fine Selmer groups over varying cyclotomic layers, under conditions including good reduction at \(p\).

\begin{proposition}[Separation at finite and infinite levels]\label{vedplus}
There are equivariant simultaneous surjections
\[
 A_p(D_n)\twoheadrightarrow A_p(P_n)\oplus E[p^n]^{h_p}.
\]
They commute with norms on class groups and multiplication by \(p\) on the elliptic terms. In particular, writing \(X(B_\bullet)=\varprojlim_n A_p(B_n)\) for norm limits,
\[
 X(D_\bullet)\twoheadrightarrow X(P_\bullet)\oplus (T_pE)^{h_p}.
\]
A compatible central involution acts by \(+1\) on the first factor and by \(-1\) on the second. The action is over \(F\). No splitting of the quotient map is asserted.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:oddadelic} and the determinant give
\(\Gal(J_n/C_n)=\mathrm{SL}_2(\Z/p^n\Z)\). This group is perfect. Conjugation by \(\operatorname{diag}(2,1/2)\) scales the upper and lower elementary parameters by \(4\) and \(1/4\), respectively. Subtracting one gives units for \(p\ge5\), so each elementary matrix is a commutator, and elimination gives generation. As \(P_n/C_n\) is solvable Galois, \(P_n\cap J_n=C_n\). The same proof works with \(P_n/C_n\) Galois disjoint from \(J_n/C_n\) in place of solvability, retaining \(P_n/F\) Galois for equivariance. Over \(C_n\) the group of \(D_n\) is a direct product. The pair \(\epsilon_n=(1,-I)\) is central even over \(F\), by embedding the latter group in the product of the two groups over \(F\).

The norm to \(P_n\) is onto by reciprocity \cite{neuk}. Indeed \(D_n/P_n\) is perfect and its intersection with the Hilbert class field of \(P_n\) is trivial over \(P_n\). For the other factor, choose global Selmer lifts of a basis of \(T_pH\) compatibly, using the finite-chain argument of Corollary~\ref{normlimit}. The proof of Theorem~\ref{tg} at the odd prime \(p\) provides equivariant surjections
\(\psi_n:A_p(J_n)\to E[p^n]^{h_p}\) from these lifts. Their compatibility follows from the coefficient transition and reciprocity.

It would be insufficient here to multiply by \([D_n:J_n]\). Instead let \(U_n/J_n\) be the unramified abelian extension cut out by \(\psi_n\). Equivariance makes \(U_n/F\) Galois. Conjugation by \(-I\in\Gal(J_n/C_n)\) acts by negation on \(\Gal(U_n/J_n)\), hence also on its quotient for \(U_n\cap D_n\). On \(\Gal(D_n/J_n)\) the same action is trivial, by the direct product over \(C_n\). These actions agree on the intersection since lifts of the same automorphism of \(J_n\) induce the same action on an abelian extension group. An odd order group on which negation is the identity vanishes. Thus \(U_n\cap D_n=J_n\), so \(\psi_n\circ N_{D_n/J_n}\) is onto by reciprocity. This argument does not require surjectivity of the entire norm to \(J_n\).

The projectors \((1\pm\epsilon_n)/2\) separate the two maps. Norm transitivity and the compatibility of the \(\psi_n\) give the asserted transitions. For any target sequence, every finite set of equations for a lift can be solved at the highest index and projected down. Compactness of the product of the finite class groups proves surjectivity in the limit.
\end{proof}

In particular take \(P_n=FB_0(\mu_{p^n})\) for a finite solvable Galois extension \(B_0/\Q\). Norm to \(B_0(\mu_{p^n})\) is surjective on \(p\)-parts since its degree is a power of two. This recovers the cyclotomic auxiliary quotient even when \(p\mid[B_0:\Q]\).

\subsection{Counting fields with prescribed class group quotients}
Here the division level is chosen for the desired quotient. We count the resulting division fields themselves, since counting the bases alone would leave open a possible multiplicity in the compositum.
We derive both base counts here. The form variables and constants in
the next two lemmas are local to their proofs and statements.

Let \(E_0:y^2=x(x^2+ax+b)\) with \(a,b\in\Z\), \(ab(a^2-4b)\ne0\). The construction below includes split two-torsion. We separate a local seed from the count. Define
\[
 B_0=u^2+b^2v^2,\qquad C_0=B_0^2-a^2b u^2v^2,\qquad
 G_0=B_0 C_0,\qquad g=-abG_0 .
\]
Select a primitive integral vector \(P_0\) with \(g(P_0)\ne0\) and let \(d_0\) be the signed squarefree part of \(g(P_0)\). Write \(D_0\) for its fundamental discriminant, with \(D_0=1\) if \(d_0=1\).

\begin{lemma}[A prescribed local seed]\label{seedcountV}
For any fixed \(m\ge1\), there is a family of degree \(2^m\) multiquadratic fields \(F\) with generators \(d_i=d_0 A_i\), \(A_i>1\) pairwise coprime and squarefree. At any prescribed finite set of places, including all bad places and those above \(2\), all \(d_i\) can be required to have the local square class of \(d_0\). At infinity their signs are those of \(d_0\). One has
\[
 \rk E_0(F)\ge \rk E_0(\Q)+2m,\qquad
 |\operatorname{disc} F|=(|D_0|\textstyle\prod_i A_i)^{2^{m-1}} .
\]
A product of an even number of generating classes gives root number \(w(E_0)\), and an odd product gives \(w(E_0^{d_0})\). The everywhere locally trivial corank is at least \(m\) for every \(p\). There is a positive \(\kappa\) for this family such that its count by absolute discriminant at most \(X\) is asymptotic to
\[
 \kappa X^{1/(3\cdot2^{m-1})}(\log X)^{m-1}.
\]
The family may be required to be disjoint from any given finite extension.
\end{lemma}
\begin{proof}
First we verify the two-section argument over a general specialization. Write the twist in the model \(y^2=x(x^2+ad x+bd^2)\) with \(l\ge1\) integral, \(d=g(u,v)/l^2\) and \(uvg(u,v)\ne0\). Substitution gives the two points of \cite[Corollary 3.3]{rs}, in these coordinates,
\[
 \left(-\frac{dB_0}{abv^2},\frac{ld^2}{a^2b^2v^3}\right),\qquad
 \left(-\frac{bdB_0}{au^2},\frac{bld^2}{a^2u^3}\right).
\]
Call them \(P,Q\). Let \(\alpha,\beta\) be the roots of \(z^2+az+b\). Assume that there are primes of valuation one in \(B_0,C_0\), respectively, outside the primes of \(2ab(a^2-4b)l\), each missing the other factor. Put \(T=(0,0)\). With the same square-class maps as in the proof of Corollary~\ref{te}, the Kummer computation over \(\Q(\alpha)\) gives
\[
 \delta_0(P)=\delta_0(Q)=C_0,\quad
 \delta_{\alpha d}(P+Q)=-bC_0,\quad
 \delta_0(T)=b,\quad\delta_{\alpha d}(T)=-\alpha d.
\]
The product identity is
\((u^2-b\alpha^2v^2)(u^2-b\beta^2v^2)=C_0\).
At the prime of \(C_0\) the first component forces equal coefficients for \(P,Q\). At the prime of \(B_0\) the second component forces the coefficient of \(T\) to vanish. At the prime of \(C_0\) that same component then excludes \(P+Q\). This gives independence modulo doubles of \(P,Q,T\). In the split case also include \(T'=(\alpha d,0)\). The value \(\delta_0(T')=\alpha d\) has odd valuation at the selected prime of \(B_0\), while the other three values there have even valuation. Thus the independent torsion images account for the entire rational torsion modulo doubles in both cases. Independence modulo torsion follows.

We specify a lattice and a real region on which to count. Let \(\Sigma\) include the given finite primes, the primes of \(2ab(a^2-4b)g(P_0)\), those dividing the discriminant of \(G_0\), and those ramified in the fixed extension. The form \(G_0\) is separable, since \(B_0\) and \(C_0\) have no common root and the quadratic in \(u^2/v^2\) giving \(C_0\) has discriminant \(a^2b^2(a^2-4b)\) and nonzero constant. Choose a vector \(Q_0\) completing \(P_0\) to a unimodular basis. Take \(M_0\) supported on \(\Sigma\), divisible by \(8\) and by \(|G_0(P_0)|\prod_{p\in\Sigma}p\). The binary form
\[
   J(w,z)=G_0(wP_0+M_0 z Q_0)/G_0(P_0)
\]
is integral, has \(J(1,0)=1\), is separable and has irreducible factors of degree at most four. Require \((w,z)\equiv(1,0)\bmod M_0\). Put \((u,v)=wP_0+M_0zQ_0\), \(A=J(w,z)\), and \(l^2=g(P_0)/d_0\). Then \(g(u,v)=l^2 d_0 A\), and \(A\) is a unit and local square throughout \(\Sigma\).

Choose a small open cone \(\mathcal C\) on which \(J>0\), with its closed angular interval avoiding the zeros of \(J,uv\), and disjoint from its images under all nonidentity rational automorphisms of \(J\). To do this choose a direction sufficiently near \((1,0)\) avoiding the finitely many fixed projective directions of nonscalar automorphisms, then shrink the cone and exclude its negative. The only nonidentity scalar is \(-I\). On this cone \(J\) is comparable to the sixth power of the norm. Both \(|B_0|\) and \(|C_0|\) grow uniformly with the norm. Their valuations at primes in \(\Sigma\) are bounded since \(G_0=G_0(P_0)A\). Therefore once \(\prod A_i\) is squarefree and all pairs are large enough, the two required primes exist, and no prime used by one pair occurs in another outside \(\Sigma\).

By the conductor--discriminant formula the field discriminant is the product of the individual quadratic discriminants. The discriminant for a subset \(I\) is \(D_0^{|I|\bmod2}\prod_{i\in I} A_i\), as the \(A_i\) are \(1\bmod8\) and prime to \(D_0\). Twisting \(E_0\) or \(E_0^{d_0}\) by this positive product of the \(A_i\) contributes sign \(+1\) because it is a local square at all primes of the respective conductors. Every nonempty product ramifies at a prime outside the fixed set.
A nontrivial intersection with the fixed field would contain such a quadratic
extension, which is impossible. The two points for each generator
contribute in distinct character spaces as the generator varies.
Their ranks give the rank bound, and Kummer together with
Corollary~\ref{te} gives the asserted local-kernel bound.

In this cone the number of pairs before sieving with weight \(A\le T\)
is \(\lambda T^{1/3}+O(T^{1/6}+1)\), where \(\lambda>0\) is the
area cut out by \(J\le1\) divided by \(M_0^2\). Indeed boundary
squares in the dilation by \(T^{1/6}\) contribute only the stated
error. Further fixed compatible congruences divide the area term by
their additional index. The same argument works for a separable
quartic in a cone avoiding all its zeros with exponent \(1/2\).
We give the product count explicitly. If \(m\) lists of positive integer weights have one-variable counts \(\lambda_i T^\gamma+O(T^{\gamma/2}+1)\), \(\gamma=1/3\) or \(\gamma=1/2\), then the number with product at most \(Z\), for \(m\ge2\), equals
\[
 \frac{\gamma^{m-1}\prod_i\lambda_i}{(m-1)!}
 Z^\gamma(\log Z)^{m-1}
 +O\bigl(Z^\gamma(1+\log Z)^{m-2}\bigr).
\]
Indeed partial summation of the count on list \(i\) gives
\[
 \sum_{a\le Z}a^{-\gamma}(\log(Z/a))^j
 =\frac{\gamma\lambda_i}{j+1}(\log Z)^{j+1}
  +O((1+\log Z)^j)
\]
with each weight taken with multiplicity. Sum over the last coordinate and induct. At \(m=2\) the error from the first list is bounded by \(\sum_{a\le Z}O((Z/a)^{\gamma/2}+1)=O(Z^\gamma)\), again by partial summation. This proves the displayed count. Imposing prime-square exclusions through any fixed cutoff multiplies the main term by the corresponding product of local densities, by summing over the allowed tuples of residue classes.

For clarity we justify the one sieve change needed for an irreducible quartic factor. For nonzero values of \(J\) up to absolute value \(T\), the number of all integer pairs is \(A_JT^{1/3}+o(T^{1/3})\), where \(A_J\) is the full real area, by \cite[Lemma 2.1]{sxk}. For any fixed prime cutoff \(P\), imposing \(p^2\nmid J\) for \(p\le P\) multiplies this main term by the finite product of local densities. Indeed first bound the coordinates by \(BT^{1/6}\) and count residue classes in this bounded dilation. The omitted tail is bounded by the unrestricted count minus the count in the bounded region, so its relative size tends to zero as \(B\to\infty\). By \cite[Theorem 1.2]{sxk}, the count of squarefree values with their representing pairs has the main term with the full Euler product, since \(2>7\cdot4/18\) and there is no fixed square divisor. Subtracting these counts shows that among pairs passing the finite sieve the loss to larger prime squares is \(o_{P\to\infty}(1)T^{1/3}\) in the limit superior as \(T\to\infty\). This upper bound applies in our cone and congruence class too, since the small-prime conditions at \(\Sigma\) hold automatically.

At \(p\notin\Sigma\) the at most six simple projective roots give
loss \(O(1/p)\) for one divisibility test and \(O(1/p^2)\) for
divisibility by \(p^2\), by lifting each projective root and
including the case of two coordinates divisible by \(p\).
A shared prime between two coordinates of the tuple therefore
also costs \(O(1/p^2)\). Each local factor is positive by
\(J(1,0)=1\).
To control the tails use dyadic shells \(W\le A<2W\), \(H=W^{1/6}\), with \(|w|,|z|\ll H\). Count errors relative to \(H^2\). For shared primes in two shells of scales \(H\le H'\), a single divisibility test costs \(O(1/p+1/H)\) on the first shell, with the analogous bound on the second. For \(P<p\le H\) multiply these bounds and sum. Above \(H\) fix the first pair. Its value is \(O(H^6)\), so only a bounded number of primes above \(H\) can divide it, and for each the second shell loses \(O(1/H)\).

Here a single divisibility test counts points on at most six lines
modulo the prime, plus pairs with both entries zero modulo that prime.
Fixing one coordinate on each affine chart gives the stated bound.
The product of the shell volumes summed over \(\prod W_i\le Z\) is \(O_m(Z^\gamma(1+\log Z)^{m-1})\), by grouping powers of two with fixed sum of exponents. Shells where any \(W_i\) stays bounded lose a logarithm for \(m\ge2\) and contribute a bounded count for \(m=1\). We may therefore let \(Z\), the minimum retained shell scale and then \(P\) tend to infinity. The single-coordinate
square tail bound above applies on each large shell by comparison
with the count up to twice its lower endpoint, after imposing the
fixed small-prime sieve.

By \cite[Lemma 2.4]{sx}, for degree \(d=6\) or \(4\), the representing
pairs with \(0<|J|\le T\) whose value has more than one rational
automorphism orbit number \(O(T^{2/d-\eta})\) for some \(\eta>0\).
The same shell sum with a saving \(W_i^{-\eta}\) on the affected
coordinate gives negligible contribution. There are only finitely
many rational automorphisms, since projectively they permute at
least three distinct roots faithfully and the scalar kernel has
order at most two. Thus our choice of cone ensures a unique
representative of every nonexceptional value. In the quadratic
discriminants remove the primes of \(\Sigma\). The minimal nonunit
remaining products under divisibility are exactly the \(A_i\).
They recover \(F\), so divide by \(m!\) to pass from ordered tuples
to fields. Taking \(Z=X^{1/2^{m-1}}/|D_0|\) in the product count
gives the stated asymptotic and a strictly positive coefficient.
\end{proof}

\begin{lemma}[A quartic family]\label{quarticV}
Let \(A/\Q\) be elliptic and \(B/\Q\) a fixed finite extension.
For any fixed \(m\ge1\) and finite set \(S_0\) of primes containing
two and the bad primes there exist degree \(2^m\) multiquadratic
fields \(F=\Q(\sqrt{d_1},\ldots,\sqrt{d_m})\) disjoint from \(B\),
with discriminant coprime to that of \(B\). The \(d_i\) are pairwise
coprime odd fundamental discriminants of absolute value greater than
one, local squares on \(S_0\) and of real sign \(w(A)\).
Each generating twist has sign \(+1\) and a rational point of infinite
order, so \(h_p(A/F)\ge m\) at every prime, where \(h_p(A/F)\)
denotes the corank of \(H(A/F,p)\). The constructed family has count
asymptotic to \(\kappa X^{1/2^m}(\log X)^{m-1}\) by absolute
discriminant at most \(X\), for some \(\kappa>0\).
\end{lemma}
\begin{proof}
Choose an integral short equation \(A:y^2=f(x)=x^3+a x+b\). We first make a finite enlargement of the field to avoid. The torsion of \(A\) in the compositum of all quadratic fields is finite. Indeed at two distinct odd good primes \(\ell_1,\ell_2\) the residue degrees in every finite multiquadratic field divide two. Reduction injects prime-to-\(\ell_i\) torsion into \(A(\F_{\ell_i^2})\), by the formal group. Thus every torsion order divides the product of these two group orders. Adjoin to \(B\) the coordinates of all such torsion and take a normal closure \(B'\). Disjointness from this field also preserves the rational torsion.

Enlarge \(S_0\) to a finite set \(\Sigma\) containing three, all primes ramified in \(B'\) and those dividing \(4a^3+27b^2\). Put \(M=8\prod_{\ell\in\Sigma,\ \ell>2}\ell\), \(L=M^2\), and
\[
 J(u,v)=v(u^3+aL^2uv^2+bL^3v^3).
\]
This is separable of degree four, and \(J(u,v)=L^3v^4f(u/(Lv))\) when \(v\ne0\). Require \(u\equiv v\equiv1\bmod M\).
Then \(J\equiv1\bmod M\), so every value has the required
local square classes.

For each real sign take an open angular sector with \(v>0\) in which \(J\) has that sign. Both exist by taking \(u/v\) large positive or large negative. As in the proof of Lemma~\ref{seedcountV}, shrink each sector so its closed angular interval misses the zeros of \(uvJ\), and the sector is disjoint from its images under all nonidentity rational automorphisms of \(J\). Fix one such sector per sign. Throughout the sectors require \(|J|>1\). For \(d=J(u,v)\), the twist \(d y^2=f(x)\) has the rational point
\[
 \left(\frac{u}{Lv},\frac{1}{M^3 v^2}\right).
\]
On \(A\) this gives a point over a quadratic field. The finite torsion set above excludes only finitely many abscissae. A squarefree nonzero value forces \(\gcd(u,v)=1\) by homogeneity, so deleting the corresponding pairs costs finitely many choices.

Require the product of all values to be squarefree. Each nonempty product \(d_I\) is an odd fundamental discriminant with a prime outside \(\Sigma\) occurring to order one. This proves independence of the square classes and disjointness from \(B'\), since a nontrivial intersection would contain a quadratic field. The conductor--discriminant formula gives
\[
 |\operatorname{disc}F|=\left(\prod_i |d_i|\right)^{2^{m-1}} .
\]
Write \(N_A\) for the conductor of \(A\). For each generating discriminant the twist formula of \cite[p.~2]{rad}
gives \(w(A^{d_i})=w(A)\chi_{d_i}(-N_A)=1\), since the character is trivial at its prime
divisors and \(\chi_{d_i}(-1)=w(A)\).
Kummer and \(p\)-parity \cite[Theorem 1.4]{dd} give full Selmer
corank at least two for each generating twist. Apply
Corollary~\ref{te} to obtain the stated bound.

Use the product count in Lemma~\ref{seedcountV} with
\(\gamma=1/2\), \(Z=X^{1/2^{m-1}}\) and a single sector of
the prescribed sign. At primes outside \(\Sigma\), at most four
simple projective roots occur, possibly including infinity.
They leave a unit direction since the prime is at least five.
Both affine charts in the line count give the same tail bound.
The largest irreducible degree is at most three, so the same
squarefree sieve \cite[Theorem 1.2]{sxk} applies. The orbit
bound already given applies to this quartic as well. The
minimal nontrivial absolute quadratic discriminants under
divisibility recover the \(|d_i|\), and their signs were fixed.
Division by \(m!\) therefore gives the count.
\end{proof}

\begin{corollary}[A prescribed quotient]\label{prescribedquotient}
Let \(E_0/\Q\) be any non-CM elliptic curve with a rational point of order two. There is a positive integer \(C_{E_0}\) such that for every \(q\ge2\) one may choose a level \(L\) with
\[
 q\mid L,\qquad L\mid C_{E_0}q\operatorname{rad}(q).
\]
Put \(B=\Q(E_0[L])\), \(b=[B:\Q]\). For each \(m\ge1\) there is a family of distinct Galois fields \(J=BF\) of degree \(b2^m\) with
\[
 \rk E_0(F)\ge\rk E_0(\Q)+2m,\qquad
 \operatorname{Cl}(J)\twoheadrightarrow(\Z/q\Z)^{2m}.
\]
For fixed \(E_0,q,m\) the number in this constructed family with \(|\operatorname{disc}J|\le X\) is asymptotic to
\[
 \kappa' X^{1/(3b2^{m-1})}(\log X)^{m-1},\qquad \kappa'>0 .
\]
For \(E_0:y^2=x^3+x+2\) one may take \(L=q\) for odd \(q\) and \(L=4q\) for even \(q\), with \(F\) totally real and all its twist signs positive.
\end{corollary}
\begin{proof}
Translate the two-torsion point and clear denominators to use \(y^2=x(x^2+ax+b_0)\) with integral coefficients. The coefficient \(a\) cannot vanish since that would give \(j=1728\). Take the constants of Theorem~\ref{tf} with \(K=\Q,d=2\). Set
\[
 c_p=a_p+2b_p,\qquad C_{E_0}=\prod_p p^{(c_p-1)_+},
 \qquad L=q\prod_{p\mid q}p^{c_p}.
\]
The first product is finite by that theorem. Apply Lemma~\ref{seedcountV} with the prescribed local set enlarged to include every ramified prime of \(B\). Thus the multiquadratic \(F\) has generators \(d_0 A_i\), the \(A_i>1\) are squarefree, pairwise coprime and supported outside this set and the primes of \(2d_0\). They are local squares throughout the chosen set, including the primes of \(2d_0\). Every quadratic subfield of \(F\) ramifies at a prime outside the set, so \(B\cap F=\Q\). We have \(h_p\ge m\) for all \(p\). At \(p\mid q\) use Theorem~\ref{tf} with \(N=L\), \(n=j=v_p(L)\). The retained exponent is \(v_p(q)\). Combine the targets and project to \(2m\) factors.

For the specified curve use the seed \((30,1)\) after translation, so \(a=-3,b_0=4\) and \(d_0=2164737=3\cdot23\cdot137\cdot229\). Indeed \(g(30,1)=64^2d_0\) in the notation of Lemma~\ref{seedcountV}. This positive seed is a square at two and seven. The sign computation of Lemma~\ref{signs} applies. Each quadratic subfield has a private odd ramified prime away from seven, and the field splits at two and seven. Use Theorem~\ref{tg} with the indicated smaller levels. Here one may take \(C_{E_0}=2\) in the divisibility assertion.

To see that \(J\) determines \(F\), consider all quadratic characters of \(J/\Q\). Each is a product of a character from \(B\) and one from \(F\), by linear disjointness. Outside the fixed set their ramification supports are precisely the unions of the sets of primes dividing the \(A_i\). The minimal nonempty supports recover the unordered \(A_i\), hence the field since \(d_0\) is fixed. Distinct fields here are also nonisomorphic over \(\Q\) since they are normal.

Put \(D=|\operatorname{disc}\Q(\sqrt{d_0})|\), taking \(D=1\) for a trivial square class, and let \(\mathfrak f_0\) be the relative discriminant of \(B(\sqrt{d_0})/B\), with the unit ideal in the trivial case. For any nonempty subset \(I\), the corresponding relative quadratic character has conductor at the fixed primes equal to the fixed part of \(\mathfrak f_0\) for odd \(|I|\), and trivial there for even \(|I|\). This follows from the local square conditions. Away from that set its conductor is \(\prod_{i\in I} A_i\mathcal O_B\), since \(B\) is unramified there and the ramification at the indicated primes is tame quadratic. The conductor--discriminant formula \cite{neuk} and the discriminant in Lemma~\ref{seedcountV} give
\[
 |\operatorname{disc}J|=K_0|\operatorname{disc}F|^b,\qquad
 K_0=|\operatorname{disc}B|^{2^m}
 \left(\frac{N_{B/\Q}\mathfrak f_0}{D^b}\right)^{2^{m-1}} .
\]
Indeed every index occurs in \(2^{m-1}\) subsets and exactly as many subsets have odd size. If the base count has coefficient \(\kappa\) and power \(\alpha=1/(3\cdot2^{m-1})\), substitution gives \(\kappa'=\kappa K_0^{-\alpha/b}b^{1-m}\).
\end{proof}
\begin{corollary}[A larger family without the torsion restriction]\label{allquot}
For any non-CM \(E_0/\Q\) the level choice, degree, and quotient of Corollary~\ref{prescribedquotient} hold for another family with
\[
 \rk E_0(F)\ge \rk E_0(\Q)+m,\qquad
 \#\{J:|\operatorname{disc}J|\le X\}\sim
   c X^{1/(b2^m)}(\log X)^{m-1},\qquad c>0 .
\]
For the specified curve one may again take \(L=q\) for odd \(q\) and \(L=4q\) for even \(q\).
\end{corollary}
\begin{proof}
Use the same general level \(L\) of the preceding proof and \(B=\Q(E_0[L])\). Choose the quartic family of Lemma~\ref{quarticV} with every generating sign positive, all local symbols at the bad primes and two positive, and generator signs at infinity equal to \(w(E_0)\). This gives \(h_p\ge m\) at every prime. For the particular curve the signs at infinity are positive, two splits completely, seven is unramified and every quadratic subfield has a private odd ramified prime outside seven. Hence the smaller levels work there by Theorem~\ref{tg}. The same projection as before gives the quotient. Since \(B,F\) have coprime discriminants, the product basis is integral locally everywhere and
\[
 |\operatorname{disc}J|=|\operatorname{disc}B|^{2^m}
                          |\operatorname{disc}F|^b.
\]
Indeed at each prime one factor is an unramified algebra, so its base change is finite \'etale over the integral algebra of the other factor. This proves the product basis assertion and the discriminant follows from the trace pairing. The minimal nonempty ramification supports of quadratic characters outside the primes of \(B\) recover the absolute values of the generators. Their signs are prescribed. Thus the compositum again determines \(F\). Substitution into that quartic count proves the formula with coefficient \(\kappa |\operatorname{disc}B|^{-1/b} b^{1-m}\), where \(\kappa\) is the coefficient for \(F\).
\end{proof}

For instance, for the specified curve and \(q=3\), Lemma~\ref{lem:oddadelic} and the cyclotomic determinant give \(b=48\). Taking \(m=1\) yields a family of degree \(96\) with a quotient \((\Z/3\Z)^2\) and counting power \(1/144\) in Corollary~\ref{prescribedquotient}. Corollary~\ref{allquot} gives power \(1/96\) at the same degree, with a smaller guaranteed rank. The asymptotic concerns fixed \(q,m\) and makes no assertion of uniform error as the requested group grows.

\subsection{Unramified quotients over ray towers}\label{raysec}
We prove Theorem~\ref{raymain} by a construction for arbitrary number fields \(K\subset M\subset W\) and odd \(p\). The fields need not be normal in the relative construction. Put \(P_n=WK_n\), \(K_\infty=\bigcup_n K_n\), \(P_\infty=\bigcup_n P_n\). Write \(Y_B\) for the Galois group of the maximal abelian pro-\(p\) extension of a number field \(B\) unramified away from \(p\), and \(U_{B,v}=(\mathcal O_{B_v}^{\times})^{\wedge p}\). By ray class reciprocity \cite{neuk} and the unit rank calculation \cite[Theorem 1.5.7]{sharifiray},
\[
 \mathcal O_B^\times\otimes\Z_p\longrightarrow
 \prod_{v\mid p} U_{B,v}
 \longrightarrow Y_B\longrightarrow A_p(B)\longrightarrow0 .
\]
Indeed the finite ray sequences give this after taking \(p\)-parts and inverse limits, which are exact here by compactness. The kernel of the first map has rank \(\delta_B\), the Leopoldt defect. Hence \(\rk Y_B=r_2(B)+1+\delta_B\), with \(r_2\) the number of pairs of complex embeddings.

Use additive notation. Put \(\Gamma=Y_K=\Gal(K_\infty/K)\). Let \(\mathcal L\subset\Gamma\) be the image of \(\prod_{v\mid p}(1+p\mathcal O_{K_v})\). Then
\[
 \Gamma_n=\Gal(K_\infty/K_n)=p^{n-1}\mathcal L .
\]
Indeed the ray kernel is precisely the indicated image at modulus \(p^n\), and logarithm and exponential identify these deep units with \(p^n\mathcal O_{K_v}\) even at ramified primes, since \(1>1/(p-1)\).

For each \(w\mid v\mid p\) let \(I_w\subset\Gamma\) be the image of \(U_{M,w}\) by local norm and reciprocity. Form the quotient \(Y\) of \(Y_M\) by the sum of the images of the kernels \(U_{M,w}\to I_w\). By norm functoriality the restriction \(\rho:Y\to\Gamma\) is defined and has finite-index image. In fact its image is \(\Gal(K_\infty/(K_\infty\cap M))\). The image of each local unit group in \(Y\) identifies with \(I_w\), giving a section \(i_w:I_w\to Y\) of \(\rho\) over that subgroup. Different places can have different sections. Set
\[
 Z=\ker\rho,\quad s=\rk_{\Z_p} Z,\quad
 B=\im\big(\Gal(\overline{\Q}/W)\to Y\big).
\]
The index \([Y:B]\) divides \([W:M]\) by restriction to the finite intersection. Write \(V\) for the image of the completed global units of \(M\) in \(\bigoplus_w I_w\). The ray sequence gives the exact rank
\[
 s=\sum_w\rk I_w-\rk V-\rk\Gamma .
\]
Here \(\rk V\le r_1(M)+r_2(M)-1-\delta_M\), where \(r_1\) counts real embeddings.

Put \(c=e(\mathcal L_t)\), \(J=p^c\mathcal L\), which is free, and choose nonnegative \(a,b\) satisfying
\[
 p^aY\subset B,\qquad p^bJ\subset\rho(Y),\qquad
 p^b(J/(J\cap I_w))_t=0\quad\text{for all }w.
\]
These are indices or elementary divisor conditions in finitely generated modules. In particular \(a=v_p([W:M])\) suffices.

\begin{lemma}[Relative ray quotient]\label{rayquot}
There are norm-compatible surjections
\[
 A_p(P_n)\twoheadrightarrow
 (\Z/p^{(n-1-c-a-b)_+}\Z)^s
\]
with reduction as transition. The action of \(\operatorname{Aut}(P_n/M)\) on this quotient is trivial.
\end{lemma}
\begin{proof}
Lift a basis of \(p^bJ\) to \(Y\), giving a single section \(j:p^bJ\to Y\). Let \(k=n-1-c-a-b>0\), so \(\Gamma_n=p^{k+a+b}J\). The image of the absolute group of \(P_n\) in \(Y\) is precisely \(B\cap\rho^{-1}(\Gamma_n)\), since the condition of fixing \(K_n\) is read off in \(\Gamma\). This image has a direct decomposition
\[
 B\cap\rho^{-1}(\Gamma_n)=(B\cap Z)\oplus j(\Gamma_n)
\]
because \(j(\Gamma_n)\subset p^aY\subset B\). Project to \(B\cap Z\), remove its torsion, and reduce modulo \(p^k\). This gives the required rank since \(B\) has finite index.

Away from \(p\) the resulting homomorphism is unramified. For a place above \(w\mid p\), inertia maps into \(i_w(I_w\cap\Gamma_n)\). If \(h=p^{k+a+b}u\in I_w\cap\Gamma_n\), \(u\in J\), then the class of \(u\) modulo \(J\cap I_w\) is torsion. Hence \(t'=p^bu\in J\cap I_w\) by the chosen bound, and
\[
 i_w(h)-j(h)=p^{k+a}(i_w(t')-j(t'))\in p^k(B\cap Z).
\]
This proves vanishing on inertia. Real decomposition groups have order dividing two. Reciprocity now gives the ordinary class group quotient. For \(k\le0\) use the trivial target. All projections are restrictions of the same difference \(y\mapsto y-j(\rho y)\) wherever \(k>0\), proving norm compatibility. Conjugation over \(M\) acts trivially because the construction factors through the abelian group \(Y\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{raymain}]
For imaginary quadratic \(K\) and \(p\ge5\), global units have order prime to \(p\). Thus the full product of completed local units injects into \(\Gamma\), even if \(A_p(K)\ne0\). Consequently \(c=0\), \(\rk\Gamma=2\) and \(J\) is the direct sum of the groups \(J_v=1+p\mathcal O_{K_v}\) in additive notation. Each \(I_w\) is supported at \(v\) and contains \([M_w:K_v]J_v\) by applying the norm to base units. In particular it has rank \([K_v:\Q_p]\). The \(b\) in the theorem satisfies both conditions of the lemma, since the other summands \(J_{v'}\) are free. This proves \(s\ge s_0\), with equality under complete splitting because the local maps then have zero kernel. In fact even \(b=\max_w e(J_v/(J_v\cap I_w))\) suffices. It vanishes for unramified local extensions, by surjectivity of the local norm on units.

For any solvable Galois \(K/\Q\) and \(p\ge5\), the modulus is stable and the maximal \(p\)-quotient characteristic, so \(K_n/\Q\) and \(P_n/F\) are solvable Galois under the assumptions on \(W\). For totally imaginary \(K\) the full ray class field contains \(K(\mu_{p^n})\), since a principal generator congruent to one modulo the modulus has norm congruent to one modulo \(p^n\). For general \(K\) one uses just the cyclotomic \(p\)-part, where a change of sign in the norm is immaterial. Thus the cyclotomic \(p\)-part lies in \(K_n\), and \(W\) supplies \(\mu_p\). Hence \(P_n\) contains \(C_n=F(\mu_{p^n})\). Proposition~\ref{vedplus} and Lemma~\ref{rayquot} prove the theorem, including the inverse limit by compactness. The same proof for general solvable Galois \(K\) uses \(s\) and \(n-1-c-a-b\) from that lemma.
\end{proof}

For imaginary quadratic \(K\), the group \(\Gal(P_\infty/W)\) is an open subgroup of \(\Gamma\), possibly with torsion. Choose a free open subgroup \(\Gamma^\circ\simeq\Z_p^2\) therein. Let \(\chi_p\) denote its cyclotomic character on roots of unity in \(P_\infty\). Lift \(\gamma\in\Gamma^\circ\) to the pair
\[
 \left(\gamma,\operatorname{diag}(\chi_p(\gamma),1)\right)
 \in\Gal\big(\textstyle\bigcup_n D_n/F\big).
\]
Indeed the elliptic image over \(F\) contains the full special linear group by Lemma~\ref{lem:oddadelic}, and at each level the two automorphisms agree on \(C_n=P_n\cap J_n\). These pairs give a continuous section over \(\Gamma^\circ\). The quotient in the limit, with the full rank \(s\), as a module over \(\Lambda=\Z_p[[\Gamma^\circ]]\) is
\[
 \Z_p^{s+h_p}\oplus\Z_p(\chi_p)^{h_p}.
\]
Each character line is annihilated by \(\gamma_i-\chi(\gamma_i)\) for a basis \(\gamma_1,\gamma_2\) and the corresponding character \(\chi\). The two elements generate a height-two ideal by translation in the power series ring. Hence this target is pseudo-null over \(\Lambda\), and its rank over \(\Z_p\) supplies no height-one characteristic factor.

\subsection{Coinvariants at finite levels and in the limit}\label{raycontrol}
For this subsection take \(P_n=MK_n\), so there is no additional field \(W\). One can equally apply the calculation with \(W\) in place of \(M\), recomputing the local indices, unit image and rank. Write
\[
 \Theta=\rho(Y)=\Gal(P_\infty/M),\quad
 \Theta_n=\Theta\cap\Gamma_n,\quad
 Q_n=A_p(P_n)_{\Theta/\Theta_n},\quad
 X=\varprojlim A_p(P_n).
\]
Subscripts denote coinvariants, with the closed subgroup of differences understood. Let \(D_w\subset\Theta\) be the decomposition group at \(w\mid p\), with inertia \(I_w\) as above. Use the modules
\[
 \mathcal E=\frac{\bigwedge^2_{\Z_p}\Theta}
 {\sum_{w\mid p}\im(\bigwedge^2 D_w)},\qquad
 S_n=\sum_{w\mid p}i_w(I_w\cap\Theta_n),\qquad
 R_n^*=\rho^{-1}(\Theta_n)/S_n .
\]
This is the classical distinction between central and genus class fields. Compare Razar \cite[Proposition 1 and Theorem 3]{razar} for the central quotient and the exterior-square description of the Hasse norm obstruction. We only use an upper bound by that exterior quotient. The point here is to control the transition maps and all growing elementary divisors in these particular ray towers.

\begin{proposition}[Central and abelian quotients]\label{centralray}
For odd \(p\) there are compatible exact sequences
\[
 \mathcal E\longrightarrow Q_n\longrightarrow R_n^*\longrightarrow0,
 \qquad
 \mathcal E\longrightarrow X_{\Theta}\longrightarrow Z\longrightarrow0 .
\]
The left-hand map need not be assumed injective. The first arrows use the identity as transition on \(\mathcal E\). The same assertions hold for any abelian pro-\(p\) tower of a number field \(M\) unramified away from \(p\), with \(\Theta\) its Galois group, \(\Theta_n\) a decreasing open filtration with trivial intersection, and \(Y\) formed from \(Y_M\) using the local images in \(\Theta\).
\end{proposition}
\begin{proof}
In the Hilbert \(p\)-class field of \(P_n\) take the subfield corresponding to \(Q_n\). Its Galois group over \(M\) is a central extension of \(\Theta/\Theta_n\) by \(Q_n\), by equivariance of reciprocity. The commutator of any two lifts is independent of the lifts and defines an alternating bilinear pairing onto a generating set of the derived group. Lifts of elements of a decomposition group may be chosen in a common decomposition group upstairs. Their commutator lies in inertia since the residue extension is cyclic. It also fixes \(P_n\) and thus is trivial by unramifiedness over \(P_n\). This gives the first arrow. Norm compatibility follows by restriction, since the earlier Hilbert class field becomes unramified after base change and the central quotient remains central after that base change.

After killing the derived group we obtain the largest extension abelian of \(p\)-power degree over \(M\) containing \(P_n\) and unramified over it. Its Galois group over \(M\) is \(Y/S_n\). Indeed it is unramified away from \(p\), and the required local kernel in \(U_{M,w}\) is the preimage of \(I_w\cap\Theta_n\). Killing first the kernel to \(I_w\), then its indicated subgroup, imposes exactly this condition. The quotient is finite because \(S_n\) has finite index in the sum of the local images, itself of finite index by the ray sequence. Restricting over \(P_n\) gives \(R_n^*\). Its transition is induced by inclusion of the preimages.

All groups here are compact. Passing to inverse limits is exact by the finite-chain and compactness argument. In particular \(\varprojlim R_n^*=Z\), since the preimages intersect in \(Z\) and \(S_n\) tends to zero by continuity of the finitely many \(i_w\). The finitely generated \(\Z_p\)-module \(\Theta\) has a finite list of topological generators \(\theta_i\). Coinvariants are cokernels of the map \((x_i)\mapsto\sum_i(\theta_i-1)x_i\), whose image is compact, so they commute with this inverse limit. This proves the second sequence.
\end{proof}

\begin{proposition}[Exact eventual elementary divisors]\label{raystair}
Suppose \(\mathcal E\) is finite and, from some index on,
\[
 S_{n+1}=pS_n,\qquad \rho(S_n)=\Theta_n .
\]
Put \(A=X_\Theta\) and \(s=\rk Z\). There are an index \(n_0\), a free finite-index submodule \(H_0\subset A\) and nonnegative integers \(a_1,\ldots,a_s\) such that, for every \(k\ge0\),
\[
 Q_{n_0+k}\simeq A/p^k H_0
 \simeq A_t\oplus\bigoplus_{i=1}^s\Z/p^{k+a_i}\Z ,
\]
compatibly with reduction. In particular \(\rk A=s\) and \(\ell(Q_n)=sn+O(1)\). The hypotheses hold for \(P_n=MK_n\) for \emph{every} imaginary quadratic \(K\), every finite \(M/K\), and every \(p\ge5\).
\end{proposition}
\begin{proof}
Enlarge the starting index so \(S_n\) is torsion-free and \(\Theta_n\) is torsion-free. The latter follows since the filtration has trivial intersection and \(\Theta_t\) is finite. Set \(H_n'=S_n\cap Z\). Surjectivity onto \(\Theta_n\) gives \(R_n^*=Z/H_n'\), and torsion-freeness of \(\Theta_n\) gives \(H_{n+1}'=pH_n'\). Each \(H_n'\) has finite index in \(Z\). The kernels of \(\mathcal E\to Q_n\) decrease and therefore stabilize by finiteness. Thus for all sufficiently large \(n\), the left images in Proposition~\ref{centralray} are the same finite group, mapped isomorphically by the transitions and from the limit. It follows that \(A\to Q_n\) is onto and that its kernel maps isomorphically to \(H_n'\) under \(A\to Z\). These kernels are nested. Since the first such kernel maps injectively, each subsequent one is exactly \(p\) times its predecessor. This proves the first description with \(H_0=\ker(A\to Q_{n_0})\). Choose \(n_0\) further along so that \(H_0\) lies in a fixed free complement to \(A_t\), possible by the multiplication formula. Smith reduction in that complement gives the second description.

For the imaginary quadratic case recall that \(\Gamma_n=p^{n-1}\bigoplus_{v\mid p}J_v\) and \(I_w\supseteq p^bJ_v\) is supported at \(v\). Thus for \(n\ge b+1\), \(\Theta_n=\Gamma_n\) and \(I_w\cap\Theta_n=p^{n-1}J_v\). This proves both assertions about \(S_n\).

It remains to establish finiteness of \(\mathcal E\). A decomposition group in \(K_\infty/K\) at \(v\mid p\) is open if there is just one such prime, by the rank of inertia. If \(p\) splits, write \(v'\) for the other prime. Choose \(h>0\) with \(v^h=(\alpha)\), where \(v\) denotes also the prime ideal. Reciprocity applied to \(\alpha\) shows that the decomposition image at \(v\) contains the inverse of the image of the unit \(\alpha\) at \(v'\). This has infinite order in the completed units at \(v'\), since a unit of \(\Q_p\) with finite image in its pro-\(p\) completion is a root of unity, incompatible with the ideal of \(\alpha\). By injectivity of the product of completed units this gives a second independent direction. The decomposition group at \(w\) after base change has finite index in this open group by the finite local degree. Hence its exterior square spans rationally, as required.
\end{proof}

In particular the rank computed from the local norm images and the actual unit image is exact for the largest quotient with trivial \(\Theta\)-action. The statement is about coinvariants over \(M\). It neither bounds all nontrivial characters by this rank nor computes the characteristic ideal of \(X\). With \(M\) replaced by \(W\) as above, Proposition~\ref{vedplus} also gives compatible surjections from \(A_p(D_n)\) onto these coinvariants together with the elliptic factors, under its hypotheses.

\subsection{Ramification, class divisibility and partial splitting at five}
The following two specializations illustrate the scope of Theorem~\ref{raymain}. In both take \(p=5\) and the fields \(F\) of degree \(2^m\) from Lemma~\ref{quarticV} for \(E\), with five in the prescribed set and disjoint from the compositum of the two normal closures used below. Thus five splits completely in \(F\), and the positive generating signs and points give \(h_5\ge m\) by parity and Corollary~\ref{te}.

First let \(K=\Q(\sqrt{-415})\), \(M=FK\), \(W=M(\mu_5)\). The fundamental discriminant \(-415=-5\cdot83\) is divisible by five. The reduced positive primitive forms have pairs of first two coefficients
\[
 (1,1),\ (2,\pm1),\ (4,\pm1),\ (5,5),\ (8,\pm1),\ (10,\pm5).
\]
Indeed \(1\le a\le\sqrt{415/3}\), \(|b|\le a\le c\), \(4ac=b^2+415\) with \(b\ge0\) at equality give exactly these pairs. Thus the class number is ten. Despite both ramification and class divisibility, \(a=b=0\) in the notation of the theorem, and we obtain
\[
 A_5(D_n)\twoheadrightarrow(\Z/5^{n-1}\Z)^{2^m-1}\oplus E[5^n]^m .
\]
The reason is that only the deep unit lattice, which injects in \(\Gamma\), has to be split.

Next take \(K=\Q(i)\) and \(M_0/K\) generated by a root of \(X^3+(6-6i)X+15\). The polynomial is Eisenstein at the prime \((3)\), inert in \(K/\Q\). At the two primes over five it reduces to \(X^3-X\) and \(X^3-2X\), by putting \(i=2,-2\) respectively. Both reductions are separable, of respective splitting types \(1+1+1\) and \(1+2\). Let \(W_0\) be the normal closure over \(\Q\) of \(M_0\). Over \(K\) it is contained in the compositum of two cubic splitting fields and has Galois group embedded in \(S_3\times S_3\). Hence \(W_0/\Q\) is solvable of degree prime to five. Set \(M=FM_0\), \(W=FW_0(\mu_5)\). The local types above five are each repeated \(2^m\) times because of the splitting in \(F\) and the degree equality from disjointness. Thus \(t=3\cdot 2^m\), the sum of base local degrees in Theorem~\ref{raymain} is \(5\cdot 2^m\), and again \(a=b=0\). Even with nonsplit places we get
\[
 A_5(D_n)\twoheadrightarrow(\Z/5^{n-1}\Z)^{2^{m+1}-1}\oplus E[5^n]^m .
\]
Both examples give compatible quotient maps. No nonzero Leopoldt defect is needed.

\subsection{Two discriminants at 23}
The examples use two quadratic base fields and their explicit sextic extensions. For \(D=-35,-403\) put \(K=\Q(\sqrt D)\) and take \(N\) to be the splitting field of the indicated cubic together with the indicated square root.
\[
\begin{array}{c|c|c|c}
 D& f & \text{extra root} & f\bmod23\\\hline
 -35& X^3+2X-2 &\sqrt5 &(X+6)(X^2-6X-8)\\
 -403& X^3-X^2-3X-7 &\sqrt{13} &(X+11)(X^2+11X-9)
\end{array}
\]
\begin{corollary}[The example at twenty-three]\label{rayexamples}
Take \(p=23\) and a multiquadratic \(F/\Q\) of degree \(2^m\) unramified at \(p\) with \(F\cap N=\Q\). Put \(D_n=FNK_n(E[p^n])\). For every \(n\ge1\),
\[
 A_p(D_n)\twoheadrightarrow
 (\Z/p^{n-1}\Z)^{6\cdot 2^m-1}\oplus E[p^n]^{h_p}.
\]
The choices may be made compatibly under norms. For the subfamilies of Lemma~\ref{quarticV} avoiding ramification at \(23\) and disjoint from \(N\) one can retain \(m\) copies of \(E[p^n]\).
\end{corollary}
\begin{proof}
The cubics are irreducible by the rational root test, with discriminants \(4D\). Each splitting field has group \(S_3\) and unique quadratic subfield \(K\). The extra square root thus doubles the degree to twelve. For both \(D\), the residue \(D\bmod23=11\) is nonsquare, and both displayed quadratics are irreducible modulo \(23\). Thus the local splitting field is unramified quadratic, already the completion of \(K\), and it contains the extra square root because every nonzero residue from \(\F_{23}\) becomes a square in \(\F_{23^2}\). The reduced positive primitive forms for the two discriminants are, respectively, \([1,1,9],[3,1,3]\) and \([1,1,101],[11,9,11]\). These lists follow by \(1\le a\le\sqrt{|D|/3}\), \(|b|\le a\le c\), \(4ac=b^2-D\), with \(b\ge0\) at equality. Hence both class numbers are two. The unramified completions of \(F\) at \(23\) have degree at most two, so \(M=FN\) has complete splitting over \(K\) there and \(t=6\cdot 2^m\). Apply Theorem~\ref{raymain} with \(W=M(\mu_p)\). The roots of unity are already present in the final division field. The last assertion uses Corollary~\ref{te} via positive signs, points and \(p\)-parity on the generating twists.
\end{proof}

\begin{corollary}[Coinvariants in the two examples]\label{vedcentral}
Under the hypotheses of Corollary~\ref{rayexamples} put \(M=FN\), \(P_n=MK_n\) and use the notation of Section~\ref{raycontrol}. Let \(S\subset Y\) be generated by the local images above \(p\), and put \(H_*=S\cap Z\). Then
\[
 X_{\Theta}\simeq Z,\qquad Q_n\simeq Z/p^{n-1}H_*,
 \qquad Z/H_*\simeq A_p(M),\qquad
 \rk Z=6\cdot2^m-1 .
\]
In particular the full coinvariants have this exact linear slope in length. The same finite groups are obtained as coinvariants over \(M\) on the \(p\)-class groups of \(FB_n\), where \(B_n=K((2p^n))\) is the full ray field.
\end{corollary}
\begin{proof}
The class number of \(K\) is two, \(p\) is inert and \(M/K\) has complete splitting at \(p\). Thus every \(I_w=\Gamma=\Theta\) and \(\Gamma_n=p^{n-1}\Gamma\), so \(\mathcal E=0\) and \(S_n=p^{n-1}S\). The group \(\Gamma\) is free because its local units after pro-\(p\) completion are free. Consequently \(S_n\cap Z=p^{n-1}H_*\). Proposition~\ref{centralray} and the ray sequence give the identifications, since there is no local kernel and \(S\to\Theta\) is onto. Complete splitting gives \(\rk Z=6\cdot 2^m-1+\delta_M\).

Here \(\delta_M=0\). We include the elementary multiplicity-one argument for these fields, without any claim of novelty for Leopoldt's conjecture in this case. The Galois group over \(\Q\) is \(G_0=S_3\times(C_2)^{m+1}\). Complex conjugation \(c_0\) has transposition component since the cubics have negative discriminant. By the archimedean logarithmic embedding and Dirichlet's unit theorem the rational unit representation has character
\[
 \operatorname{Ind}_{\langle c_0\rangle}^{G_0}\mathbf 1-\mathbf 1.
\]
All irreducibles are absolutely irreducible over \(\Q\). Each occurs at most once, since a transposition has one eigenvalue of each sign on the standard representation and the remaining representations of \(S_3\) have dimension one. Hence any nonzero \(G_0\)-stable kernel after extending scalars to \(\Q_p\) would contain an entire rational constituent and thus a nonzero rational vector. After clearing denominators this gives a nontorsion global unit whose local images in the completed units are torsion. This is impossible even at one place, since the completion of the local unit group only discards finite prime-to-\(p\) torsion. Thus the rank is as asserted.

For the final assertion use the ray-field identification below, valid for both discriminants. The extension \(FB_n/P_n\) is Galois of order prime to \(p\), by the ray sequence since \([B_n:K_n]\) is prime to \(p\). For such an extension the norm identifies coinvariants with the base \(p\)-group by extension of ideals and the two norm identities. Taking coinvariants in stages proves the assertion.
\end{proof}

\subsection{When the ramified primes generate the whole module}\label{primegen}
A description of coinvariants usually leaves the action on the inverse limit undetermined. A useful test is to generate the coinvariants by classes which are visibly fixed at every level. We give a local calculation for this test. Throughout the next result \(A_p\) denotes the full \(p\)-primary class group.

\begin{proposition}[A test by normalized local units]\label{localtest}
Let \(K\) be imaginary quadratic and \(p\ge5\) inert in \(K\), with \(A_p(K)=0\). Take a finite extension \(M/K\) of degree \(t\) in which the prime of \(K\) above \(p\) splits completely. Assume \(A_p(M)=0\). Put \(P_n=MK_n\) and let \(S_p\) be the primes of \(M\) over \(p\). For \(a\in\mathcal O_M[1/p]^\times\) define the vector
\[
 \mathcal D(a)_w=
 \frac{(a p^{-v_w(a)})^{p^2-1}-1}{p}\bmod p
 \quad(w\in S_p),
\]
using \(M_w=K_p\) to identify the residue fields. Include ordinary units among the inputs. If these vectors have rank \(2t-2\) over \(\F_p\), then
\[
 A_p(P_n)\simeq (\Z/p^{n-1}\Z)^{t-1}\quad(n\ge1),\qquad
 X\simeq\Z_p^{\,t-1}
\]
with reduction as transition and trivial \(\Theta\)-action. The classes of primes over \(p\), projected to the \(p\)-part, generate every group. Conversely, under the stated arithmetic hypotheses generation by these classes at all levels implies the rank condition.
\end{proposition}
\begin{proof}
The primes in \(S_p\) are totally ramified in \(P_n/M\), as the local units already map onto \(\Gamma\) and \(M_w=K_p\). In particular \(\Theta=\Gamma\simeq\Z_p^2\). Let
\[
 U=\bigoplus_{w\in S_p}U_{M,w},\qquad
 U^0=\ker\left(U\xrightarrow{\ \sum\ } U_{K,p}\right).
\]
The map is split surjective, so \(U^0\) is free of rank \(2t-2\) and its reduction injects into \(U/pU\). The completed ordinary units have image \(V\subset U^0\). The normalized local units of any \(a\) as in the statement also belong to \(U^0\), since \(N_{M/K}a\) is a power of \(p\) times a global unit of \(K\). The displayed map \(\mathcal D\) gives the reduction in \(U/pU\) up to an invertible scalar. Indeed, raising to \(p^2-1\) kills the prime-to-\(p\) roots of unity, and on \(1+p\mathcal O_{K_p}\) the quotient by \(p\)-th powers is computed by subtracting one and dividing by \(p\) modulo \(p\).

At each place above \(p\) the local units map isomorphically onto the ray group, so \(Y=Y_M\). Reciprocity and the two class number assumptions give \(Y=U/V\), \(Z=U^0/V\). With \(\mathcal E=0\) and \(S_n=p^{n-1}Y\) in Proposition~\ref{centralray}, we have
\[
 Q_n=Z/p^{n-1}Z,\qquad X_\Theta=Z.
\]
The equalities use the torsion-free quotient \(Y/Z=\Gamma\). Let \(z_w\in Y\) be the image of the idele equal to \(p\) at \(w\) and one elsewhere. It lies in \(Z\), since its norm to \(K\) is principal modulo local units away from \(p\). At level \(n\) its class in \(Q_n\) is the image of the unique prime of \(P_n\) above \(w\), up to reciprocity convention. To check this, a local uniformizer of \(P_n\) has norm of valuation one by total ramification. Its norm differs from \(p\) by a unit with trivial image in \(\Gamma/\Gamma_n\), hence with image in \(S_n\). The norm rule of reciprocity gives the assertion.

For a principal \(S_p\)-divisor the vector of normalized units maps in \(Z\) to \(-\sum_w v_w(a)z_w\). Conversely, for each \(w\) a power \(w^b\) prime to \(p\) in its exponent is principal because \(A_p(M)=0\). Thus the normalized units span \(U^0\) exactly when the \(z_w\) generate \(Z\), by including \(V\) and taking closed spans. This proves the equivalence with the rank test by reduction modulo \(p\).

The prime classes at each level are fixed by the finite \(p\)-group \(\Theta/\Theta_n\). If their images generate the coinvariants, the quotient by their span has zero coinvariants and is zero. Indeed any nonzero finite abelian \(p\)-group with this action has a nonzero invariant linear form modulo \(p\), by the orbit count on the dual. Thus \(A_p(P_n)=Q_n\) with trivial action. Conversely generation at all levels already gives generation of \(Z/pZ\) at level two.

Finally, the \(t\) valuations of an \(S_p\)-unit have only \(t-1\) degrees of freedom modulo the vector for \(p\), whose normalized units are all one. If a valuation vector is constant modulo \(p\), divide out that power of \(p\). The remaining divisor is a \(p\)-th power of an ideal supported at \(S_p\), necessarily principal before raising to \(p\), since \(A_p(M)=0\). Thus the rank test forces the ordinary units alone to have rank at least \(t-1\) modulo \(p\). Their absolute rank is \(t-1\) and there is no local \(p\)-torsion. Consequently \(V\) is primitive of rank \(t-1\) and \(Z\) is free of rank \(t-1\). This proves both formulas and the compatibility.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{raywhole}]
Write \(x\) for a root of the corresponding cubic, \(J=\Q(x)\) and \(M\) for the field in the theorem. As shown in Corollary~\ref{rayexamples}, the splitting fields have quadratic resolvent \(K\), and \(23\) is inert in \(K\) and splits completely above it. We verify the class number and linear algebra inputs of Proposition~\ref{localtest}.

\smallskip\noindent\emph{The class number input for \(-35\).}
Here \(M=N\), with group \(S_3\times C_2\). Put \(B=J(\sqrt5)\), and \(t_5=(1+\sqrt5)/2\). In \(J\), the index of \(\Z[x]\) is prime to five by the polynomial discriminant \(-140\). The factorization modulo five is \((X-2)(X+1)^2\). Thus \((x-2)(x+1)/\sqrt5\) is integral in \(B\), since its numerator has valuation at least one at each prime over five in \(J\) and the ramification indices there are at most two. This element does not lie in the product order \(\Z[x,t_5]\), as its \(x^2\) coefficient is \((2t_5-1)/5\). Its quintuple does lie there. Hence
\[
 |\operatorname{disc}B|\le140^2\,5^3/25=98000.
\]
The Minkowski bound \((4/\pi)^2(6!/6^6)\sqrt{98000}<8\) leaves only primes over \(2,3,5,7\). At two the cubic is Eisenstein and five gives the unramified quadratic extension through \(\sqrt5\), so there is one prime with cube \((2)\). The cubic is irreducible modulo three. At seven the quadratic field is inert, so no prime there has norm below eight. At five the doubly ramified factor of the cubic gives the quadratic completion \(\Q_5(\sqrt{-35})\), by the discriminant of the linear times quadratic algebra. The square classes \(5,-35\) differ by the nonsquare unit \(-7\) at five. Thus that factor has residue degree two after adjoining \(\sqrt5\). There is only one prime of norm five, coming from the simple factor. Its square divides the principal ideal of \(x-2\), whose absolute norm in \(B\) is \(100\). The factor above two accounts for the remaining norm four. Thus the small prime classes have trivial 23-part.

For the passage to \(M\), invariants in \(\mathrm{Cl}(M)[23]\) under any subgroup identify with the corresponding subfield classes killed by \(23\), by norm and extension of ideals since the group order is prime to \(23\). The transposition fixing \(B\) has no invariants, so every transposition in the \(S_3\) factor acts by negation. The entire space therefore comes from \(K(\sqrt5)\). Its three quadratic subfields of discriminants \(-35,5,-7\) have class numbers \(2,1,1\) by reduction or Minkowski. Every character of the Klein four group is trivial on a subgroup of order two. The simultaneous sign decomposition thus gives zero, as required.

\smallskip\noindent\emph{The class number input for \(-403\).}
Here \(M\) is just the cubic splitting field. In \(J\) the Minkowski bound \((4/\pi)(3!/3^3)\sqrt{1612}<12\) suffices. The cubic becomes Eisenstein after translation at two and the index is prime to every odd prime by the polynomial discriminant. At \(3,5,7\) there is one linear and one irreducible quadratic factor modulo each prime, and at \(11\) the cubic is irreducible. The respective elements
\[
 x-3,\quad -5-4x-2x^2,\quad -2-2x-x^2,\quad -x
\]
have absolute norms \(2,3,5,7\). The degree-two prime at three is principal by dividing \((3)\) by the degree-one prime. These exhaust the possible generators, proving \(A_{23}(J)=0\). The transposition argument reduces \(A_{23}(M)\) to \(A_{23}(K)=0\).

\smallskip\noindent\emph{Two local rank certificates.}
Here are small determinants which avoid computing class groups upstairs. Work in \((\Z/23^3\Z)[z]/(z^2-5)\). The extra digit permits one division by the uniformizer before computing \(\mathcal D\). In each case take a cyclic ordering \(x_0,x_1,x_2\) of the three roots, with the following local images, recorded as pairs of coefficients of \(1,z\).
\[
\begin{array}{c|ccc}
 -35 &(1006,0)&(11664,5993)&(11664,6174)\\
 -403&(2887,0)&(10724,10422)&(10724,1745)
\end{array}
\]
These are distinct modulo 23 and substitution gives zero modulo \(23^3\), so Hensel lifting identifies the roots. The places are indexed by cyclic shifts \(i=0,1,2\), sending \(x_k\) to the entry \(i+k\bmod3\). In the first case take these three shifts first with \(\sqrt5=z\), then with \(\sqrt5=-z\). The image of \(\sqrt{-7}\) can be chosen to be \(594\) in the first block and \(-594\) in the second, since \(\sqrt{-35}\) is fixed by the shifts. These are exactly the embeddings over \(K\) for the chosen embedding of \(K\) into its completion.

For \(-35\) use \(t_5,4+\sqrt{-7}\), then each expression below in the displayed order with \(x=x_0,x_1\) in that order.
\[
 x-1,\qquad x^2+2x-1,\qquad t_5x^2-1,\qquad
 x^2-x-1+t_5(1-x).
\]
The first two inputs have absolute norms \(1,23\) in their quadratic subfields. The four expressions have absolute norms \(1,23^2,1,23^2\) in \(B\). All have local valuations at most one over \(23\), since each prime there in \(B\) has residue degree at least two. For \(-403\) use the two expressions
\[
 -10+15x-4x^2,\qquad -11-2x+2x^2
\]
again with \(x=x_0,x_1\) for each. Their absolute norms in \(J\) are \(1,23\). The norm computations are determinants of multiplication in the indicated power bases, or polynomial resultants with the displayed cubic after taking the quadratic norm.

Use these inputs as rows, writing the two residues in the order \(1,z\) at each place. To check the arithmetic directly, for a nonunit first divide both coefficients by \(23\), then raise the resulting pair to \(528\) modulo \(529\) with
\[
 (a,b)(c,d)=(ac+5bd,ad+bc).
\]
Subtract \((1,0)\), divide by \(23\) and reduce modulo \(23\). In the two cases the determinants on the first \(10\) and first \(4\) columns respectively are
\[
 4,\qquad 21\qquad\text{in }\F_{23}.
\]
These calculations are reproduced by \texttt{class6.py}. They give the required ranks \(2t-2\) for \(t=6,3\), proving the theorem by Proposition~\ref{localtest}.
\end{proof}

For the larger fields of Corollary~\ref{vedcentral}, extension of ideals identifies the groups in Theorem~\ref{raywhole} with the invariants relative to \(MK_n\), both for \(FNK_n\) and for \(FB_n\), since the remaining degrees are prime to \(23\). The complementary character components require separate arguments. In particular for \(-403\) the theorem leaves out the part on which the extra quadratic involution acts by negation.

\subsection{Detecting nontrivial action at the second layer}\label{secondray}

Retain the arithmetic hypotheses and notation of Proposition~\ref{localtest}, but impose the rank condition only on the ordinary units, with required rank \(t-1\). Thus \(Y=U/V\) is free of rank \(t+1\) and \(Z\) is free of rank \(t-1\). Put
\[
 A_n=A_p(P_n),\quad q=p^{n-1},\quad
 \Lambda=\Z_p[[\Gamma]],\qquad \mathfrak a=\ker(\Lambda\longrightarrow\Z_p).
\]
The notation \(A_n\) is local to this subsection. For each \(w\mid p\), the local units give a section \(s_w:\Gamma\to Y\). Define a finite type \(\Z_p\)-module by
\[
 C=\bigwedge\nolimits^2 Y \bigg/
 \left(\bigwedge\nolimits^2 Z+
 \sum_{w\mid p}\bigwedge\nolimits^2(s_w\Gamma+\Z_p z_w)\right).
\]
The summands here mean images in the exterior square. In particular the definition uses the uniformizers as well as inertia.

\begin{proposition}[Second augmentation quotient]\label{secondaug}
With compatible choices there are isomorphisms
\[
 A_n/\mathfrak a^2 A_n\simeq (Z/qZ)\oplus(C/qC),
 \qquad X/\mathfrak a^2 X\simeq Z\oplus C,
\]
with reduction maps. The action of \(\gamma\in\Gamma\) sends
\((z,c)\) to \((z,c+s_w(\gamma)\wedge z)\), independently of \(w\).
In particular the last summand is the first augmentation submodule of each displayed quotient.
\end{proposition}
\begin{proof}
Let \(G\) denote the Galois group of the maximal pro-\(p\) extension of \(M\) unramified outside \(p\). We use the classical characterization of \(p\)-rationality in \cite[p.~161]{barbray}. The abelianization \(Y\) is free over \(\Z_p\) of rank \(1+r_2(M)=1+t\), so \(G\) is a free pro-\(p\) group. For the upper bound we do not need freeness.

Let \(E_n\) be the group over \(M\) corresponding by class field theory over \(P_n\) to \(B=A_n/\mathfrak a^2 A_n\). The extension is Galois over \(M\) by stability. Its group is an extension of \(\Gamma/q\Gamma\) by \(B\), split by inertia at any \(w\), since inertia maps isomorphically to \(\Gamma/q\Gamma\). In each decomposition group the commutators lie in inertia by cyclicity of the residue group and map trivially to \(\Gamma/q\Gamma\). Hence all decomposition groups at \(p\) are abelian. The splitting gives
\(
 [E_n,E_n]=\mathfrak a B
\)
central. Inertia groups and their conjugates generate \(E_n\), since a nontrivial everywhere unramified \(p\)-group quotient would have a quotient of order \(p\), contradicting \(A_p(M)=0\). All generating elements have order dividing \(q\). By centrality, their pairwise commutators have order dividing \(q\), and \(q\mid\binom q2\) for odd \(q\). The class two power formula now gives exponent dividing \(q\).

Consequently \(E_n^{\mathrm{ab}}\) is a quotient of \(Y/qY\). Its commutator pairing factors through \(C/qC\), as lifts of \(Z\) lie in the abelian kernel \(B\) and local decomposition groups are abelian. This bounds \(\# E_n\) by \(\#(Y/qY)\#(C/qC)\).

For equality use the pro-\(p\) group on \(Y\oplus C\) with product
\[
 (a,c)(b,d)=(a+b,c+d+\tfrac12 a\wedge b).
\]
Bilinearity gives associativity, commutators are exterior products and reduction modulo \(q\) has exponent dividing \(q\). Lift the abelianization of \(G\) to this group by choosing images of free generators. The lift is onto since the commutators generate \(C\). In its reduction modulo \(q\) every decomposition group above \(p\) is abelian by the defining relations of \(C\). Inertia is therefore a quotient of the local pro-\(p\) units modulo \(q\) by local reciprocity. Its order is at most \(q^2\), and it already surjects onto \(\Gamma/q\Gamma\), of order \(q^2\). This proves unramifiedness over \(P_n\). The kernel over \(P_n\) is the additive group displayed in the assertion, with conjugation as stated. Here \(Z\cap qY=qZ\). It is killed by \(\mathfrak a^2\), so the upper bound is attained and the resulting group equals \(E_n\).

Restriction coincides with norm on classes. The common lift makes all maps reductions. Quotient by \(\mathfrak a^2\) commutes with this inverse limit. Indeed the ideal has three generators, and the simultaneous equations expressing membership in their image have compatible solutions by compactness, solving any finite set at its highest level. The same compactness argument lifts compatible cosets. Finally wedges \(s_w(\gamma)\wedge z\) span \(C\) by the splitting \(Y=s_w\Gamma\oplus Z\).
\end{proof}

\begin{corollary}[Character criterion]\label{charcriterion}
Suppose \(H=\Gal(M/K)\) is abelian of order \(t\) prime to \(p\). Over the integers \(\mathcal O\) of an unramified splitting field write subscripts \(\lambda\) for character components after scalar extension. For any one \(w\mid p\),
\[
 C_{\mathbf1}=0,\qquad
 C_\lambda\simeq Z_\lambda/\mathcal O e_\lambda z_w
 \quad(\lambda\ne\mathbf1),\qquad
 \operatorname{rank}_{\mathcal O}Z_\lambda=1\quad(\lambda\ne\mathbf1).
\]
Here \(e_\lambda\) denotes the character idempotent. The following conditions are equivalent.
\begin{enumerate}
\item The action on \(A_2\) is trivial.
\item The action on \(X\) and on every \(A_n\) is trivial.
\item The vectors \(\mathcal D\) of all \(S_p\)-units have rank \(2t-2\).
\end{enumerate}
\end{corollary}
\begin{proof}
The \(H\)-module \(U\) is two regular representations, and the ordinary units over characteristic zero afford the regular representation minus one trivial constituent by the archimedean logarithm, since the complex places form an \(H\)-torsor. Our rank hypothesis preserves this representation in \(V\). The split free character lattices of \(Z\) thus have the asserted ranks and \(Z_{\mathbf1}=0\). Use the average of the sections to write \(Y=\Gamma\oplus Z\). Modulo \(\bigwedge^2 Z\) we have \(\bigwedge^2\Gamma\oplus(\Gamma\otimes Z)\). The trivial component is killed by averaging the local exterior squares. In a nontrivial component let \(b_1,b_2\) be a basis of \(\Gamma\). The first local relation is
\[
 b_1\otimes e_\lambda s_w(b_2)-b_2\otimes e_\lambda s_w(b_1).
\]
It is primitive, because all translates of \(s_w(\Gamma)\) generate \(Y\) and the projected translates differ only by unit scalars. Modulo this relation the rank two component is free of rank one. The remaining relations come from \(\Gamma\otimes\mathcal O e_\lambda z_w\), giving the formula. The commutator identification of \(C/qC\) in Proposition~\ref{secondaug} respects \(H\) by functoriality, regardless of the choice of lift. Triviality on \(A_2\) forces \(C/pC=0\), hence \(C=0\), equivalently the \(z_w\) generate \(Z\). Apply the proof of Proposition~\ref{localtest} to conclude.
\end{proof}

\begin{proposition}[A quadratic component as a one-variable module]\label{quadraticseries}
Suppose in Proposition~\ref{secondaug} that \(M=KR\) with \(R\) real quadratic and \(p\) split in \(R\). Choose generators \(x,y\) of the plus and minus lines of \(\Gamma\) for complex conjugation. Write
\(S=x-1,\ T=y-1\) and \(\nu_q(W)=\sum_{i=0}^{q-1}(1+W)^i\).
Then \(C\simeq\Z_p\), the action of \(x\) on \(A_n/\mathfrak a^2 A_n\) is trivial and that of \(y\) is a single shear as in Theorem~\ref{rayextra}. There are series \(f_0,g_0\in T\Z_p[[T]]\), defined by local words below, such that
\[
 \begin{aligned}
 X&\simeq\Z_p[[T]]/(Tg_0),\qquad S=T f_0,\\
 A_n&\simeq X/(\nu_q(T), f_0\nu_q(T f_0))X .
 \end{aligned}
\]
The transitions in this description are quotient maps.
\end{proposition}
\begin{proof}
Complex conjugation fixes both primes \(w_1,w_2\) over \(p\) and fixes the image of the ordinary units. Indeed a real quadratic unit already generates a finite index subgroup up to torsion. On \(U^0\) there is one line of each sign, so \(Z\) is entirely negative. Thus both \(z_{w_i}=0\) as the ideles are fixed. Moreover \(s_{w_2}(x)=s_{w_1}(x)\) and \(s_{w_2}(y)-s_{w_1}(y)\) generates \(Z\), since the two sections generate \(Y\). In the exterior formula the second local wedge kills precisely \(x\otimes Z\) after killing the first local wedge. This gives the claimed actions.

For the presentation, lift the involution of \(M/K\) to an involution \(\tau\) over \(K\) on the maximal pro-\(p\) extension under consideration. Such a lift exists by profinite Schur--Zassenhaus, since the kernel is pro-\(p\). It acts trivially on \(\Gamma\) since \(MK_\infty/K\) is abelian. At \(w_1\) choose local inertia elements mapping to \(x,y\) under local abelianization on units and choose a local element mapping to the uniformizer \(p\). Denote their global images by \(x_1,y_1,u_1\) and use their \(\tau\)-translates \(x_2,y_2,u_2\) at \(w_2\). These triples generate the respective decomposition groups, by local reciprocity and generation modulo the Frattini subgroup. The elements \(x_1,y_1,v=y_2 y_1^{-1}\) are a free basis of \(G\), since their images form a basis of \(Y\) and \(G\) is free of rank three.

First impose only the relations that the kernel over \(\Gamma\) be abelian and \(x_1,y_1\) commute, taking closed normal closures throughout. The resulting group is
\(\Lambda\rtimes\Gamma\), with \(v=(1,1_\Gamma)\), \(x_1=(0,x)\), \(y_1=(0,y)\), in additive module notation. Indeed the commuting lifts give a section and the kernel is topologically generated as module by \(v\). Conversely the indicated images define a map onto the semidirect product by freeness, inverse on generators. Write \(x_2=(f,x)\), \(y_2=(1,y)\), \(u_i=(g_i,1_\Gamma)\). The constant terms of \(f,g_i\) vanish by the identities in \(Y\).

Commutation of \(x_2,y_2\) imposes \(S-Tf=0\) on the module. At this stage the defining relations are stable under \(\tau\). Indeed the kernel over \(\Gamma\) is stable since \(\tau\) fixes \(\Gamma\), and the two local pair commutators are exchanged. The involution acts on the module by negation since \(\tau(v)=v^{-1}\) and \(\Gamma\) is fixed. Thus \(g_2=-g_1\) modulo \(S-Tf\). The remaining local commutators give \(Sg_1=Tg_1=0\). The quotient by \(S-Tf\) is \(\Z_p[[T]]\) by the unique solution \(S=\sigma(T)\) of \(S=T f(S,T)\), obtained by iteration in the \(T\)-adic topology. Equivalently \(S-Tf(S,T)\) is a unit times \(S-\sigma(T)\) by subtraction. Set \(f_0=f(\sigma(T),T)\), \(g_0=g_1(\sigma(T),T)\). The resulting module is \(B=\Z_p[[T]]/(Tg_0)\).

To see the finite relations, impose \(x_i^q=y_i^q=1\) for both pairs. The first pair reduces the section to \(\Gamma/q\Gamma\), imposing \((1+S)^q-1=(1+T)^q-1=0\) on the module. The other pair imposes \(f_0\nu_q(T f_0)=\nu_q(T)=0\), which already implies those two module relations. The resulting module quotient of \(B\) is precisely \(A_n\). In one direction the full Hilbert \(p\)-class field over \(P_n\) gives a quotient by these relations, since inertia splits the group over \(\Gamma/q\Gamma\) and the local groups are abelian as above. Conversely the imposed local commutativity and powers force the inertia orders to be at most \(q^2\) by local reciprocity. They must map isomorphically to \(\Gamma/q\Gamma\). Thus the module kernel is everywhere unramified and abelian over \(P_n\), hence finite and a quotient of \(A_n\). These identifications come from the same map out of \(G\). Finally the two extra relations tend to zero in the maximal ideal topology, by the binomial coefficients for \(q=p^{n-1}\). The ideals decrease by divisibility of the geometric sums, so compactness identifies their inverse limit of quotients with \(B\).
\end{proof}

Complex conjugation imposes a further check on the series. Put \(\iota(T)=(1+T)^{-1}-1\). Then
\[
 (g_0(\iota(T)))=(g_0(T)),\qquad
 \sigma(\iota(T))\equiv\sigma(T)\pmod{Tg_0}.
\]
Indeed the annihilator of \(X\) in \(\Lambda\) is stable under the involution fixing \(S\) and sending \(T\) to \(\iota(T)\). Its intersection with \(\Z_p[[T]]\) is \((Tg_0)\), giving the first identity since \(\iota(T)/T\) is a unit. Apply the involution to \(S-\sigma(T)\) for the second.

The presentation does not evaluate the Frobenius word \(g_0\). In particular the rank two quotient need not exhaust the module by this argument. It does certify a nonzero action on the inverse limit and at every level \(n\ge2\).

\begin{corollary}[Every line in the quadratic case]\label{quadraticlines}
Under Proposition~\ref{quadraticseries} let \(M_n'\) be the subfield of \(P_n\) cut out by any surjection of \(\Gamma\) onto \(\Z_p\), reduced modulo \(q\). If \(x\) maps to a generator then \(A_p(M_n')=0\) for every \(n\). Otherwise normalize the image of \(y\) to be \(1\) and write \(a\in p\Z_p\) for the image of \(x\). Set
\[
 \eta_a(T)=\frac{(1+T)^a-1}{T}.
\]
There are norm-compatible identifications
\[
 \begin{aligned}
 A_p(M_n')&\simeq\Z_p[[T]]/(Tg_0,f_0-\eta_a,\nu_q(T)),\\
 \varprojlim_n A_p(M_n')&\simeq\Z_p[[T]]/(Tg_0,f_0-\eta_a).
 \end{aligned}
\]
In the second case \(A_p(M_n')/T A_p(M_n')\simeq\Z_p/(q,a)\). In particular already at \(n=2\) the class group detects whether \(x\) maps to a generator.
\end{corollary}
\begin{proof}
An unramified abelian \(p\)-extension of \(M_n'\) remains so after base change to \(P_n\). Hence the full Hilbert \(p\)-class field of \(M_n'\) lies inside that of \(P_n\). In the semidirect description above one must now kill in both inertia groups the kernel of projection onto the selected cyclic quotient. These relations suffice, since after killing the first inertia kernel the group over \(M_n'\) is a quotient of the abelian module, and killing both inertia kernels makes the extension unramified.

If \(y\) maps to the \(b\)-th power of the image of \(x\), impose \(y_i=x_i^b\) for both \(i\). The second relation, after the first, kills \(1-\eta_b(S)f_0\) in the module, a unit. Otherwise impose \(x_i=y_i^a\). The first relation forces \(S=T\eta_a(T)\), and the second imposes \(f_0=\eta_a(T)\), implying the first module relation. Now \(f_0\nu_q(T f_0)=\eta_a(T)\nu_q(T\eta_a(T))=\nu_q(T)\eta_a((1+T)^q-1)\), so this extra relation is redundant. These identities hold by the binomial expansion for \(p\)-adic exponents. Passage to the limit is as before, and evaluation at \(T=0\) proves the last assertion.
\end{proof}

The order of the coinvariants along a line and the vanishing test also follow from Chevalley's ambiguous class number formula \cite{yuray}. Indeed both primes are totally ramified and the local norm obstruction on units has order equal to the order of the image of \(x\) modulo \(q\), since the ordinary units generate the primitive plus line in \(U^0\). Local norms on units are automatic elsewhere. By the Hasse norm theorem this gives the global index. The ambiguous order on the \(p\)-part is \(q\) divided by that index. For a cyclic action on a finite group of classes the invariants and coinvariants have equal order by the kernel and cokernel formula. The presentation above retains the module relations beyond this order.

Yanagisawa \cite[Theorem~1.3]{yanagray} determines Iwasawa invariants along a family of lines over a quartic CM field under complete splitting of \(p\) and a cyclotomic module hypothesis. In Corollary~\ref{quadraticlines} there are two places of degree two and the lines lie in the two-variable extension from \(K\). The vanishing criterion here is unconditional under the stated base tests. The other lines retain the two local series.

\begin{proof}[Proof of Theorem~\ref{rayextra}]
In \(L\) the three quadratic subfields have discriminants \(-403,13,-31\). Their class numbers are \(2,1,3\) by the computation above, the real Minkowski bound \(\sqrt{13}/2<2\), and the forms \([1,1,8],[2,\pm1,4]\), respectively. Hence \(A_{23}(L)=0\) by the three quadratic characters, using extension and norm of ideals. The square roots of \(13\) modulo \(529\) are \(40,489\). For the real unit \((3+\sqrt{13})/2\) of norm \(-1\) the two entries of \(\mathcal D\) are \(16,7\) modulo \(23\). Proposition~\ref{quadraticseries} applies with \(M=L\). In particular the ordinary unit rank test holds but the full normalized rank is one, since both \(z_w\) vanish.

Put \(M'=FN\) and \(H=\Gal(M'/K)\). Let \(\lambda\) be the quadratic character cutting out \(L\). The \(H\)-action at ray levels uses the extension fixing \(K_n\), possible because \(p\nmid\# H\). Norm identifies the \(\lambda\)-component of \(A_p(M'K_n)\) with \(A_p(LK_n)\). Indeed transfer identifies the invariants of \(\ker\lambda\) and the trivial component is zero by Proposition~\ref{localtest} with base \(K\) itself. The same identification holds for coinvariants under \(\Gamma\). The \(\lambda\)-part has coinvariant limit of rank one by Proposition~\ref{secondaug}. Thus on the complementary projector \(1-e_\lambda\), Corollary~\ref{vedcentral} gives rank \(6\cdot2^m-2\) for the coinvariant limit. Project the complementary lattice modulo torsion and then reduce modulo \(q\). This factors through the finite coinvariants by their formula \(Z/qH_*\), with compatible reductions. Combining with the two factors on \(\lambda\) proves the ray bound. Finally adjoin \(\mu_{p^n}\) to \(M'K_n\), a step of degree prime to \(p\) by the ray construction. Apply Proposition~\ref{vedplus} and take norms down this step on the ray factor. This preserves the simultaneous surjections and compatibility.
\end{proof}

The same proof counts several characters at once. For either discriminant in Corollary~\ref{rayexamples}, let \(b\) count the distinct quadratic extensions \(KR/K\) in \(FN\) with \(R\) real quadratic split at \(23\), \(A_{23}(KR)=0\), and an ordinary unit with nonzero \(\mathcal D\). The exponent counting cyclic factors in that corollary can be replaced by \(6\cdot2^m-1+b\). Indeed the corresponding idempotents are orthogonal, and for each of them the two factors replace one coinvariant factor. No class number hypothesis on \(FN\) is needed.

For example \(F=\Q(\sqrt2,\sqrt3)\) gives \(b=7\) at \(D=-403\), hence \(30\) cyclic factors in place of \(23\). It is disjoint from \(N\), whose only real quadratic subfield is \(\Q(\sqrt{13})\). The following table gives the class number of the imaginary quadratic field of square class \(-403d\), together with a unit \(a+b'\sqrt d\) and its two normalized residues, for \(R=\Q(\sqrt d)\).
\[
\begin{array}{c|rrrrrrr}
 d&2&3&6&13&26&39&78\\\hline
 h&28&40&24&3&8&4&12\\
 a&1&2&5&18&5&25&53\\
 b'&1&1&2&5&1&4&6\\
 \mathcal D_1&7&16&14&2&8&3&9\\
 \mathcal D_2&16&7&9&21&15&20&14
\end{array}
\]
Here \(2,3,13\) are all squares modulo \(23\), and the residues use the two roots modulo \(529\) in increasing order. The imaginary class numbers follow by reduced forms with the same inequalities as in Corollary~\ref{rayexamples}. The real Minkowski bounds are less than nine and there are at most \(\sum_{i=1}^8\lfloor 8/i\rfloor=20\) integral ideals of norm at most eight, by the divisor bound on quadratic ideal counts. The proof for \(L\) therefore applies to all seven fields. These are all possible quadratic characters since \(H\simeq C_6\times C_2^2\).

\begin{proposition}[Sixty-three quadratic characters]\label{sixtythree7}
Keep \(K,N,p\) of Theorem~\ref{rayextra}. Put
\[
 F_0=\Q(\sqrt2,\sqrt3,\sqrt{31},\sqrt{55},\sqrt{47}).
\]
For \(F=F_0\) one may replace \(6\cdot2^5\) in that theorem by \(254\). More generally for any \(F\supset F_0\) satisfying the same hypotheses, one may replace \(6\cdot2^m\) by \(6\cdot2^m+62\).
For fixed \(t\ge1,\ m=5+t\), there are
\[
 \gg_t X^{1/2^m}(\log X)^{t-1}
\]
such \(F\) of absolute discriminant at most \(X\) with \(h_{23}\ge t\) and \(\rk E(F)\ge\rk E(F_0)+t\). Thus the extra cyclic factors coexist with a growing supply of elliptic factors.
\end{proposition}
\begin{proof}
The five classes and \(13\) are independent by valuations. The only real quadratic subfield of \(N\) is \(\Q(\sqrt{13})\), so \(F_0\cap N=\Q\). All six classes are squares at \(23\). The nonempty products give 63 distinct squarefree parts \(d\). For each take
\[
 e=-403d/\gcd(403,d)^2,\qquad R=\Q(\sqrt d).
\]
We verify that the ordinary class numbers of \(\Q(\sqrt d)\) and \(\Q(\sqrt e)\) are prime to 23 and that \(R\) has an ordinary unit with nonzero normalized residues. Together with \(h(K)=2\) this proves \(A_{23}(KR)=0\), by decomposing into characters of the biquadratic group and using the norm and transfer. The argument following Theorem~\ref{rayextra} now gives \(6\cdot 2^m-1+63\) cyclic factors. For the base \(F_0\) this uses every nontrivial quadratic character over \(K\) of \(F_0N\).

Here are reproducible details of the finite proof. The file \texttt{ray63.txt} gives all 63 rows produced by \texttt{ray63.py}. In increasing order of \(d\) the columns are \(d,h(d),e,h(e)\), the two coefficients modulo 529 of an ordinary unit \(a+b\sqrt d\), and its two residues \(\mathcal D\). The sums of the two class number columns are \(483,7959\), and those of the residues are \(760,689\). The tests are made separately in each row. Every product of the two class numbers and the two residues is nonzero modulo 23.

For negative discriminant use the reduced forms above, enumerating divisors of \((b^2-D)/4\) for each \(0\le b\le\sqrt{|D|/3}\) of the correct parity, with the boundary sign convention already given. For positive fundamental discriminant \(D\) form the finite list
\[
 0<b<\sqrt D,\qquad a\mid(D-b^2)/4,\quad
 \sqrt D-b<2a<\sqrt D+b,\qquad a>0,\quad b\equiv D\bmod2.
\]
Count cycles of the permutation
\[
 b'=2a\left\lfloor\frac{\sqrt D+b}{2a}\right\rfloor-b,\qquad
 (a,b)\longmapsto ((D-b'^2)/(4a),b').
\]
Indeed these are precisely the reduced complete quotients \(\alpha=(\sqrt D+b)/(2a)>1\) with conjugate in \((-1,0)\). A fractional ideal up to homothety is given by the ratio of a basis modulo \(\mathrm{GL}_2(\Z)\). The primitive quadratic equation of that ratio has discriminant \(D\), since for \(a\alpha^2-b\alpha+c=0\) primitive its multiplier ring is \(\Z+\Z a\alpha\), by testing multiplication on \(1,\alpha\). Conversely that ring is maximal at fundamental discriminant, giving an invertible ideal. Continued fractions reach the reduced list, and Serret's equivalence of tails and the pure periodicity criterion \cite{cass7} identify ordinary classes with cycles. No orientation is imposed. The script checks the cycles by deleting the states once each. For the unit use the first ordinary continued fraction convergent \(a/b\) to \(\sqrt d\) with \(a^2-db^2=\pm1\), checking the identity exactly. For each of the two roots \(r\) of \(d\) modulo \(529\) use \(((a+br)^{528}-1)/23\bmod23\), reducing the power modulo \(529\) before division.

Finally take a field \(L\) from Lemma~\ref{quarticV} for \(E\) with \(t\) generators, positive real signs and trivial local square classes at the conductor, at two, at \(23\), and at the primes ramifying in \(F_0N\). Use the avoidance field \(F_0N\). The sign of \(E\) is positive, so the \(t\) characters contribute at least \(t\) strict directions and \(t\) independent points. Restriction on rationalized cohomology is injective by corestriction and preserves zero localization. The rank contributions in \(F=F_0 L\) are independent of \(E(F_0)\) by their distinct nontrivial characters over \(F_0\). Disjointness gives \(F\cap N=\Q\), and the coprime discriminants give
\[
 |\operatorname{disc}F|=|\operatorname{disc}F_0|^{2^t}|\operatorname{disc}L|^{32}.
\]
The stated count follows since \(F\) has boundedly many subfields for fixed \(t\).
\end{proof}

\subsection{A finite test for a full module and every line}\label{complete8}
Use \(A_n=A_p(MK_n)\) as in Section~\ref{secondray}. In this subsection the ray calculations of Propositions~\ref{secondaug} and~\ref{quadraticseries} and Corollary~\ref{quadraticlines} include \(p=3\) when it is inert in \(K\). Indeed the completion is unramified quadratic, with no \(p\)-power roots of unity, and the global units of \(K\) have order prime to \(p\). The local logarithm on principal units and the class two power formula hold for odd \(p\). The proof uses the odd-prime freeness criterion and ordinary class field theory. This extension of the range does not apply to the elliptic separation argument of Proposition~\ref{vedplus}.

\begin{proposition}[First coefficients and exact descent]\label{sharp8}
In the setting of Proposition~\ref{quadraticseries}, put
\(b=f_0'(0)\), \(d=g_0'(0)\) and
\(\rho=\ord_T(\overline{Tg_0})\), with \(\ord_T(0)=\infty\). For \(q=p^{n-1}\),
\[
 \dim_{\F_p} A_n/pA_n=\min(\rho,q-1).
\]
For \(\ell<p\), \(\ell\ge1\), one has
\[
 A_n/\mathfrak a^\ell A_n
 \simeq (\Z/q\Z)[T]/(T^\ell,Tg_0),
 \qquad S=T f_0 .
\]
For \(p\ge5\) the third quotient as an abelian group is
\((\Z/q\Z)^2\oplus\Z_p/(q,d)\).
If \(d\) is a unit, then \(X=\Z_p[T]/T^2\), \(S=0\), and \(A_n=(\Z/q\Z)[T]/T^2\) compatibly under reduction. This condition is necessary too and can be checked by \(p\)-rank two at any one level with \(q>3\).

If in addition \(b\) is a unit, then on the lines of Corollary~\ref{quadraticlines} normalized by \(y\mapsto1,\ x\mapsto a\in p\Z_p\),
\[
 A_p(M_n')\simeq\Z_p/(q,a^2),\qquad
 T\ \text{acts by}\ \frac{a}{b-\binom a2}.
\]
The transition maps are reductions. On the other lines all groups vanish.
\end{proposition}
\begin{proof}
Modulo \(p\), \(\nu_q(W)=W^{q-1}\), so the relation involving \(f_0\) is redundant after \(T^{q-1}=0\). The augmentation ideal acts as \((T)\). Modulo \(T^\ell\), \(\nu_q(T)\) is \(q\) times a unit, because \(\binom qj/q=\binom{q-1}{j-1}/j\) is integral for \(1\le j\le\ell<p\). The same holds at \(Tf_0\). This proves the quotients. If \(d\) is a unit, \(Tg_0\) is associated to \(T^2\), and if it is not a unit the rank formula distinguishes the cases for \(q>3\). Finally the line relation is \((b-\binom a2)T=a\) modulo \(T^2\), with unit coefficient, giving the asserted formula.
\end{proof}

Here is a test that also works at \(p=3,\ q=3\), when the rank alone cannot distinguish the third coefficient relation. It only needs a field of degree \(2p\) over \(\Q\). Let \(D/M\) be the degree \(p\) extension cut out by \(y\) modulo \(p\) with \(x\) killed. It is obtained from the first anticyclotomic layer over \(K\). Write \(D_0=D^{\langle c\rangle}\) for a choice of complex conjugation \(c\), and let \(\tau\) act on \(D\) through \(R\) alone, fixing the anticyclotomic field over \(K\). Then \(D_0=Rk\) with \(k\) the degree \(p\) subfield fixed by \(c\) in that anticyclotomic field. At \(p\), \(k\) has a single totally ramified completion \(L\), and \(D_0\) has two copies of \(L\), exchanged by \(\tau\). Use the identification by \(\tau\). Write \(B_0\) for the maximal abelian exponent \(p\) quotient unramified outside \(p\) of the absolute Galois group of \(D_0\). Superscript minus refers to \(\tau\). Let \(\delta(u)\) be the image in \(B_0^-\) of the pair \((u,u^{-1})\) of local ideles.

\begin{lemma}[Two reciprocity tests]\label{jet8}
Let \(h\) generate \(\Gal(D/M)\). Identify \(B_0\) by extension of ideles with the \(c\)-invariants of the corresponding exponent \(p\) group \(B_D\) over \(D\). The operator \(J=h+h^{-1}-2\) preserves \(B_0^-\). Then
\[
 \dim_{\F_p} B_0^- /J B_0^-=1.
\]
In this quotient the images of
\(\delta(u),\delta(v)\) are respectively nonzero exactly when \(d,b\) are units, provided
\[
 N_{L/\Q_p} u=p,\qquad
 N_{L/\Q_p}v\in\Z_p^\times\setminus\Z_p^{\times p}.
\]
In particular if \(\dim B_0^-=1\), testing for nonzero classes suffices.
\end{lemma}
\begin{proof}
Use the semidirect quotient over \(M\) at level two with kernel \(A_2/\mathfrak a^2 A_2\), written multiplicatively. It is generated by \(x_1,y_1,v_0=y_2y_1^{-1},z=[y_1,v_0]\), with \(x_1,z\) central of order \(p\). The kernel over \(D\) is the elementary abelian group generated by \(x_1,v_0,z\), of rank three. By the presentation in Proposition~\ref{quadraticseries},
\[
 x_2=x_1 z^b,\qquad u_1=z^d,\qquad u_2=z^{-d}.
\]
The quotient is intrinsic, since the augmentation ideal is preserved by conjugation. The involutions \(c,\tau\) of \(D\) act on its abelian kernel independent of lifts. On \(z\), \(c\) acts trivially and \(\tau\) acts by negation. Indeed \(z\) comes from the wedge of the two negative lines for \(c\), and only the second line changes sign under \(\tau\). The commuting actions split since \(p\) is odd.

Class field theory over \(D\) maps \(B_D\) onto this kernel. Extension of ideles from \(D_0\) identifies \(B_0\) with \(B_D^{c=1}\), since the two composites with norm act by \(2\) and \(1+c\), respectively. Both maps descend to the groups unramified outside \(p\) since local norms and extension preserve units. Taking the \(\tau\)-negative, \(c\)-positive part gives a surjection onto the line spanned by \(z\). The operator \(J\) commutes with both involutions since \(chc^{-1}=h^{-1}\), and kills the target.

To check the dimension, write \(H=h-1\). The group \(B_D\) is the elementary abelian quotient of the index \(p\) subgroup of \(G\) over \(D\). Indeed the Galois closure over \(M\) of a finite Galois \(p\)-extension of \(D\) unramified outside \(p\) again has \(p\)-power degree and the same ramification restriction. The coinvariants \(B_D/HB_D\) are generated by the classes of \(x_1,v_0,y_1^p\), by collecting powers of \(y_1\) in words in the three generators. Modulo \(H\) the action of \(\tau\) fixes \(x_1,y_1^p\) and negates \(v_0\). Indeed the quotient over \(M\) with this central kernel and cyclic cokernel is abelian, \(x_2=x_1\) in the abelianization of \(G\), and \(y_2^p=v_0^p y_1^p=y_1^p\) there modulo the kernel powers. Thus the negative part is generated by \(v_0\), on which \(c\) acts by negation since its class in the abelianization comes from \(Z\). The next graded piece on this negative part is generated by \(Hv_0\), of positive sign for \(c\). Now \(J=h^{-1}H^2\). Exactness of taking signs shows that \(B_0^-/JB_0^-\) has dimension at most one, proving equality and identifying this quotient with the indicated line.

Locally each decomposition group over \(M\) is abelian by the proof of Proposition~\ref{secondaug}. Extension of local ideles to \(D\) followed by norm to \(M\) takes values \(N_{L/\Q_p}u\) and its inverse at the two primes, since \(L/\Q_p\) is totally ramified and \(M_w/\Q_p\) unramified quadratic. By compatibility of local Artin maps the first pair thus gives \(u_1u_2^{-1}=z^{2d}\), up to convention. The norm of the second unit is a generator of the plus direction modulo \(p\)-th powers, so the second pair gives a nonzero power modulo \(p\) of \(x_1x_2^{-1}=z^{-b}\). These elements already lie in the projected line.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sample8}]
The three quadratic subfields of \(M\) have discriminants \(-4,13,-52\) and class numbers \(1,1,2\), by Minkowski for the first two and the forms \([1,0,13],[2,2,7]\) for the third. Thus \(A_3(M)=0\) by character decomposition. The unit \((3+\sqrt{13})/2\) has eighth powers \(4,7\) modulo nine at the two places, so the ordinary unit test holds. The prime three is inert in \(K\) and split in \(R\).

Let \(k=\Q(\theta)\) with \(\theta^3-3\theta^2+6=0\). The polynomial is Eisenstein at three with discriminant \(-324\). The index is prime to three by local monogenicity at the uniformizer, and even index would give discriminant \(-81\), impossible modulo four. Thus \(\Z[\theta]\) is maximal. The splitting field has group \(S_3\) and quadratic field \(K\). At two the reduction has a simple root, so the splitting field locally has degree at most two. Over \(K\) its cyclic cubic extension is therefore unramified off three. Local cubes contain the units congruent to one modulo nine, so it is contained in \(K_2\). Complex conjugation acts by inversion, identifying precisely the minus line. Take the real root of the cubic. This identifies \(D_0=kR\) in Lemma~\ref{jet8}.

We give details of a finite certificate for \(B_0^-\). The code \texttt{ray3full.py} uses integer arithmetic and prints the elements giving the principal relations used here in \texttt{ray3full.txt}. Put \(\beta=(1+\sqrt{13})/2\). By coprime discriminants \(D_0\) has integer ring \(\Z[\theta,\beta]\) and discriminant \(324^2\cdot13^3\). It has two real embeddings and two complex pairs, so the Minkowski bound is less than \(381\).

First the \(\tau\)-negative 3-class group is zero. Consider prime ideals of norm at most \(380\). Those fixed by \(\tau\) disappear under projection. This includes the primes over 13 by ramification over \(k\), and those over two because the residue degrees in \(k\) are one and two is inert in \(R\). For each other rational prime \(\ell\) use the distinct irreducible factors of the cubic modulo \(\ell\) of degree \(j\) with \(\ell^j\le380\). For each such factor giving two roots of \(B^2-B-3\) over the residue field retain a single oriented pair of primes, using the first root in lexicographic coefficient order as positive. This gives 40 pairs. At three only the linear factor is used, once. For \(a,b'\in\Z[\theta]\) with all six coefficients between \(-3\) and \(3\), take
\[
 N=|N_{k/\Q}(a^2+ab'-3b'^2)|.
\]
Omit zero. For each retained pair enter \(+1\) or \(-1\) if \(a+b'\beta\) vanishes at precisely that member, and zero otherwise. Keep a row only when at every \(\ell\ne2,13\) the sum of the residue degrees of its nonzero entries over \(\ell\) equals \(v_\ell(N)\). This ensures that every counted valuation is one and no other prime away from 2 and 13 occurs. Hence each row gives a principal relation after projection. The listed 40 rows have rank 40 modulo three. Minkowski and reduction modulo three prove the claim.

The anti-invariant local space at three is \(L^\times/L^{\times3}\), under the ratio of components. By the preceding class group calculation and the idelic sequence, \(B_0^-\) is its quotient by ratios of global 3-units, meaning units outside three. Indeed quotienting the ideles by the two full local groups leaves a quotient of the class group. Its negative 3-part vanishes, and the kernel in the local groups is the closure of the global 3-units. Their negative rank is \(5-2=3\) by the unit theorem for \(D_0\) and \(k\). There are no cube roots of unity of order three. Thus at most three independent local classes are removed.

Take \(u=3+\theta-\theta^2,\ v=1+\theta\), with norms \(3,-2\), respectively. The latter is not a cube modulo nine. Three global 3-units are
\[
 -2-\theta-(1+\theta)\beta,\qquad -2-\beta,\qquad -2+\beta,
\]
of absolute norms \(3,27,1\). Divide any local element by the power of \(u\) prescribed by its valuation. Record that valuation modulo three and its remaining unit modulo nine in the basis \(1,\theta,\theta^2\). These data suffice modulo cubes since \(1+9\mathcal O_L\subset L^{\times3}\) by the local logarithm. There are 486 units modulo nine and 18 distinct cubes of units. For the root of \(\beta\) congruent to \(5233\) modulo \(3^9\), the three ratios, using the inverse modulo cubes by squaring, are represented by
\[
 (1,(1,2,0)),\quad(0,(7,6,5)),\quad(0,(5,0,0)).
\]
The subgroup generated starting with the 18 cubes grows successively to sizes \(54,162,486\). Adjoining either \((1,(1,0,0))\) or \((0,(1,1,0))\) separately increases the size to \(1458\). Thus \(B_0^-\) has dimension one, and both \(\delta(u),\delta(v)\) are nonzero, since taking a pair and its inverse squares the local class in the ratio convention. Lemma~\ref{jet8} and Proposition~\ref{sharp8} finish the proof.
\end{proof}

\subsection{Signs, ramified classes and a second choice of base}\label{desc9}
Use the hypotheses immediately preceding Theorem~\ref{dihedral9}. The letter \(c\) denotes complex conjugation, and \(\tau\) acts through \(R\) alone. The ray calculation is valid also for \(p=3\) by Section~\ref{complete8}. We change variables in Proposition~\ref{quadraticseries}, writing
\[
 t=\frac{y-1}{y+1},\qquad W=t^2,\qquad
 \mathcal R=\Z_p[[W]],\qquad
 N_q(W)=\sum_{j=0}^{(q-1)/2}\binom q{2j+1}W^j .
\]
Thus \(\Z_p[[T]]=\Z_p[[t]]\) with \(T=2t/(1-t)\), and \(c(t)=-t\). The letters \(t,W\) here denote variables only. Put \(b=f_0'(0)\), \(d=g_0'(0)\) as in Proposition~\ref{sharp8}.

\begin{proposition}[Separate presentations of the two signs]\label{signs9}
There are \(F_*,G_*\in\mathcal R\) with \(F_*(0)=2b,\ G_*(0)=2d\) and compatible identifications
\[
 \begin{aligned}
 A_p(D_n^{\rm ac})^{c=-1}&\simeq
    \mathcal R/(N_q,WF_*,WG_*),\\
 A_p(B_n^{\rm ac})\simeq A_p(D_n^{\rm ac})^{c=1}&\simeq
    \mathcal R/(N_q,F_*,WG_*).
 \end{aligned}
\]
In the second line \(P_n^*\) corresponds up to sign to \(G_*\) for the prime indexed by \(w_1\). On the opposite prime its sign reverses.
\end{proposition}
\begin{proof}
Use the Galois group \(G\) and lifts in Proposition~\ref{quadraticseries}. We spell out a choice of lifts to avoid an ambiguity in the action of \(c\). The maximal pro-\(p\) extension of \(M\) unramified outside \(p\) is stable over \(\Q\). Choose commuting lifts of \(c,\tau\) of order two by profinite Schur--Zassenhaus. The decomposition group at a chosen prolongation of \(w_1\) has an involution over \(c\), since \(c\) fixes \(w_1\) and the kernel over \(M\) there is pro-\(p\). Over \(\langle c\rangle\) the two complements are conjugate by \(G\). Conjugating the prolongation, we may take it fixed by the chosen \(c\). Its \(\tau\)-translate is then also fixed. Changing the reflection at a finite level by conjugation gives isomorphic fixed fields with the indicated primes carried along.

In the quotient used to define \(X\) the local images are abelian. Local reciprocity gives
\(c(x_i)=x_i,\ c(y_i)=y_i^{-1},\ c(u_i)=u_i\)
for the two inertia generators and the image of the local uniformizer \(p\), respectively. This also follows level by level in the Hilbert class fields. With \(v=y_2y_1^{-1}\) as in the presentation, the identity
\(c(v)=y_1^{-1}v^{-1}y_1\)
gives \(c(v)=-y^{-1}v\) in additive notation. A cyclic generator of negative sign is therefore
\[
 e_-=\frac{v-c(v)}2=\frac{1+y^{-1}}2\,v .
\]
The scalar is a unit with constant term one. In the \(e_-\) coordinate, \(x_2x_1^{-1}\) and \(u_1\) have representatives \(2f_0/(1+y^{-1})\) and \(2g_0/(1+y^{-1})\) in \(\Z_p[[t]]\). They are fixed by \(c\), so each representative agrees with its odd part modulo the annihilator \((Tg_0)\). Write these odd parts as \(tF_*(W)\) and \(tG_*(W)\). The indicated constant terms follow by differentiation. In particular \(tG_*\) is \(g_0\) times a unit, since the change from the original representative is divisible by \(Tg_0\). If \(g_0=0\) both are zero. Consequently the annihilator is \((WG_*)\). This argument does not discard any even term which could change the quotient by \(f_0\).

Passing to the anticyclotomic line imposes \(f_0=0\) and \(\nu_q(T)=0\) by Corollary~\ref{quadraticlines}. These relations are equivalent modulo the annihilator to \(tF_*=0\) and \(N_q=0\), since \(\nu_q(T)=(1-t)^{1-q}N_q(W)\). The even coefficients of \(e_-\) give the negative part, and \(t e_-\) times even coefficients gives the positive part. Separating these two terms in the ideal \((N_q,tF_*,WG_*)\) gives the two displayed presentations. Extension of ideals identifies the positive part with the \(p\)-class group of the fixed field by the norm identities \(2\) and \(1+c\).

Over \(M\) the two local extensions in the line are totally ramified of degree \(q\). Their residue fields over \(\Q_p\) have degree two and \(c\) acts as the nontrivial residue involution. Thus the two primes of \(R\) are totally ramified in \(B_n^{\rm ac}\), and each remains inert in the quadratic step. Extension of its prime ideal gives the prime upstairs to exponent one. Local reciprocity over \(M\) sends \(p\) to \(u_1\), which lies over the identity on \(D_n^{\rm ac}\) and induces one residue Frobenius in its unramified class extension. It represents the prime class up to the reciprocity convention. Its coefficient in \(t e_-\) is \(G_*\). The equality \(g_2=-g_1\) gives the other sign. All projections used above commute with the transition maps.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{dihedral9}]
Write \(J_q=\mathcal R/(N_q,F_*,G_*)\). Multiplication by \(W\) embeds \(J_q\) into the negative part with cokernel \(\Z_p/q\Z_p\). Indeed \(W\) is regular modulo \(N_q\) because \(N_q(0)=q\ne0\), as is seen by evaluating \(Wu=N_qv\) at zero and cancelling \(W\). The positive part maps onto \(J_q\) with kernel the ideal generated by \(G_*\). Since \(WG_*=0\) there, this kernel is exactly the cyclic subgroup generated by \(P_n^*\). Multiplication of the two orders proves the formula.

For \(n\ge2\), \(N_q(0)\) is divisible by \(p\). The positive part vanishes precisely when \(F_*\) is a unit, equivalently \(b\in\Z_p^\times\), by reduction modulo \((p,W)\). Otherwise it is a nonzero local ring as an additive module, and the indicated class generates it exactly when \(G_*\) is a unit. In detail, a nonunit maps to zero in the residue field, whereas a unit forces \(W=0\) and generates the resulting cyclic group \(\Z_p/(q,2b)\). By Proposition~\ref{sharp8} the latter unit condition is equivalent to the full module assertion, using any level with \(q>3\) for necessity. At \(n=1\) both groups are trivial.
\end{proof}

\begin{corollary}[Principalization test and interchange of imaginary bases]\label{mirror9}
In the notation of Theorem~\ref{dihedral9}, use arithmetic reciprocity and normalize \(x\) by the local unit \(1+p\) at \(w_1\). Suppose \(A_p(B_2^{\rm ac})=0\). Choose \(l>0\) prime to \(p\) such that the \(l\)-th power of the prime of \(B_2^{\rm ac}\) above the first prime of \(R\) is generated by \(\alpha\). Set \(\beta=N_{B_2^{\rm ac}/R}\alpha\) and let \(\beta_2\) be its value in the completion at the other prime of \(R\). Then
\[
 \frac{d}{b}\equiv\frac{1}{l}\,\frac{\beta_2^{p-1}-1}{p}\pmod p .
\]
In particular, the full module assertion of Theorem~\ref{dihedral9} is equivalent to \(\beta_2^{p-1}\not\equiv1\bmod p^2\). This test is independent of the generator and exponent used. For the other imaginary quadratic subfield \(K'\) of \(M\), the two corresponding first coefficients are simultaneously negated modulo \(p\) when the local generators are matched at \(w_1\). In particular both unit tests are unchanged, including when \(A_p(B_2^{\rm ac})\ne0\).
\end{corollary}
\begin{proof}
In the quotient at level two by the second augmentation power, put \(z=[y_1,y_2]\), of order \(p\), with commutators taken as \(aba^{-1}b^{-1}\). By the presentation in Lemma~\ref{jet8},
\(x_2=x_1z^b,\ u_1=z^d\).
The extension over \(D_2^{\rm ac}\) in that quotient is abelian. Apply global reciprocity to the principal idele of \(\alpha\) over \(D_2^{\rm ac}\). All places away from \(p\) contribute trivially. At either of the two places the decomposition group over \(M\) is abelian, so one can take local norm to \(M\) before applying reciprocity. This norm of \(\alpha\) is the corresponding value of \(\beta\), by disjointness of the unramified quadratic step and the totally ramified extension locally. Write \(\beta_1=p^l u\). Since the absolute norm of \(\alpha\) is \(\pm p^l\), we have \(\beta_2=\pm u^{-1}\). Modulo \(p\)-th powers the class of \(u\) is that of \((1+p)^j\), where \(j=(\beta_2^{p-1}-1)/p\bmod p\), by the binomial theorem. The two local factors thus have product
\[
 u_1^l x_1^j x_2^{-j}=z^{ld-bj}=1 .
\]
Here \(b\) is a unit by the preceding proof. This proves the formula and the independence assertions.

The prime \(p\) is inert also in \(K'\), and \(A_p(K')=0\) by extension and norm to and from \(M\). To compare the quotients used for the coefficients, take the maximal class-at-most-two, exponent-\(p\) quotient of \(G\) with abelian decomposition groups at \(p\). This quotient is intrinsic to \(M\). Its abelianization is \(Y/pY\) and its commutator group has dimension at most one by the exterior-square proof of Proposition~\ref{secondaug}, since \(\bigwedge^2 Z=0\). The level-two quotient just used attains this bound, so it is the same group for both bases. Match the local units defining \(x,y\) at \(w_1\) under \(K_p=M_{w_1}=K'_p\). The involution carrying \(w_1\) to \(w_2\) changes from \(\tau\) to \(c\tau\). Thus \(x_1,x_2,u_1,y_1\) are unchanged, while \(y_2\) becomes \(y_2^{-1}\). The new commutator is \(z^{-1}\), proving simultaneous negation.
\end{proof}

As a check at three, use \(\theta,\beta\) from the proof of Theorem~\ref{sample8}, and take \(w_1\) above \(\beta\equiv4\bmod9\). The element \(\alpha=-2-\theta-(1+\theta)\beta\) has relative norm \(-17-13\beta\), since \(N(A+B\theta)=A^3+3A^2B-6B^3\) down to \(R\). This norm has absolute norm of magnitude three. At the other root \(\beta\equiv6\bmod9\) it is \(4\bmod9\). Hence \(l=1\) and \(d/b\equiv2\bmod3\) with the indicated normalization, consistent with both unit tests in the earlier proof.

\begin{example}[The two degree-forty-six tests]\label{small9}
Take the field \(M=\Q(\sqrt{-403},\sqrt{13})\) and \(p=23\) of Theorem~\ref{rayextra}. The other imaginary base is \(\Q(\sqrt{-31})\). Both satisfy the hypotheses by the proof of that theorem. Choose the prime of \(R=\Q(\sqrt{13})\) where \(\sqrt{13}\equiv40\bmod529\) first. The element \(\pi=6+\sqrt{13}\) generates this prime, since its norm is 23. Put \(\epsilon=(3+\sqrt{13})/2\). It is a fundamental unit. Indeed a positive unit \(1<u<\epsilon\) in this real embedding would satisfy \(|u-u'|\le u+1/u<\sqrt{13}\) for its conjugate \(u'\), impossible for a nonrational algebraic integer of \(R\).

If the \(23\)-part of the class group of either degree-forty-six fixed field is zero, the other one vanishes as well. Write the norm of the principal generator in Corollary~\ref{mirror9} as \(\pm\pi^l\epsilon^j\). At the second place \(\sqrt{13}\equiv489\bmod529\). The two Fermat quotients of \(\pi,\epsilon\) there are \(9,7\), respectively, giving
\[
 d/b\equiv9+7j/l\pmod{23}.
\]
Thus the sole exceptional residue for the full module test is \(j\equiv2l\bmod23\). If the \(23\)-part is nonzero, the test instead asks whether the class over \(23\) generates it. These are alternative tests using just one of the two imaginary bases. The principalization test uses the ordinary class group before removing any prime classes over \(p\). Theorem~\ref{full10} resolves these tests by a derivative calculation in Sections~\ref{cmproof10} and~\ref{eval10}.
\end{example}

\begin{proposition}[Ranks and orders along the remaining lines]\label{lines9}
Use Corollary~\ref{quadraticlines}, with \(y\mapsto1,\ x\mapsto a\in p\Z_p\). Put
\[
 r_f=\ord_T(\overline{f_0}),\qquad r_g=\ord_T(\overline{Tg_0}),\qquad
 r_a=p^{v_p(a)}-1\ (a\ne0),\qquad r_0=\infty
\]
with bars denoting reduction modulo \(p\) and the zero series of order infinity. The \(p\)-rank at level \(n\) is exactly
\[
 \min(q-1,r_f,r_g,r_a).
\]
Equivalently this rank equals that of \(A_p(D_{m}^{\rm ac})\) for \(m=\min(n,1+v_p(a))\), with \(v_p(0)=\infty\). In particular set
\[
 L_2=\ell(A_p(B_2^{\rm ac})),\qquad
 j_2=\ell(\langle P_2^*\rangle)\in\{0,1\}.
\]
If \(2L_2+1-j_2<p-1\), then \emph{every} such line at \emph{every} \(n\ge2\) has rank \(2L_2+1-j_2\).
If \(b\) is a unit there is a unique \(r(a)\in p\Z_p\) satisfying \(f_0(r(a))=\eta_a(r(a))\). The group at this level is cyclic of order
\[
 p^{\,\min(n-1,\,v_p(r(a)g_0(r(a))))}
\]
with \(v_p(0)=\infty\) and compatible reduction maps. For \(a\ne0,\ d\ne0\) and \(v_p(a)>v_p(d)\), the second entry of the minimum is \(2v_p(a)+v_p(d)\).
\end{proposition}
\begin{proof}
Modulo \(p\) the order of \(\nu_q(T)\) is \(q-1\). That of \(\eta_a(T)\) is \(r_a\), by taking the \(p^{v_p(a)}\)-th power of the binomial series for the unit part of \(a\), or the zero series when \(a=0\). There is no cancellation relevant to the minimum. Indeed if \(r_f<r_g\), the odd representative \(tF_*\) in Proposition~\ref{signs9} forces \(r_f\) odd, since the coordinate change is invertible and the correction lies in \((Tg_0)\). Finite \(r_a\) is even. Otherwise the relation \(Tg_0=0\) already bounds the order. Corollary~\ref{quadraticlines} now gives the formula.

The equivalence follows by inserting \(a=0\) at level \(m\), since \(p^{m-1}-1=\min(q-1,r_a)\). At \(n=2\) the class of the ramified prime is killed by \(p\) because its \(p\)-th power extends an ideal of \(R\) and \(A_p(R)=0\). The anticyclotomic group is a cyclic module over \(\Z_p[[T]]/(\nu_p(T))\) by Corollary~\ref{quadraticlines}. This ring is a discrete valuation ring with uniformizer \(T\), residue field \(\F_p\) and ramification index \(p-1\), by Eisenstein. Hence its finite cyclic module of length \(2L_2+1-j_2\) from Theorem~\ref{dihedral9} has \(p\)-rank \(\min(p-1,2L_2+1-j_2)\). A value below \(p-1\) forces \(\min(r_f,r_g)\) equal to that value, which proves the uniform assertion.

For unit \(b\) the difference \(f_0-\eta_a\) has constant term \(-a\) and linear coefficient \(b-\binom a2\) a unit. Hensel lifting gives the unique root in \(p\Z_p\), with \(v_p(r(a))=v_p(a)\) by factoring out the linear factor times a unit. The power series quotient is evaluation at that root. Since \(p\) is odd, \(v_p(\nu_q(r(a)))=n-1\) by lifting the exponent, also at zero by direct evaluation. Applying the other relation gives the cyclic order. If \(v_p(a)>v_p(d)\) the linear term of \(g_0\) strictly dominates all later terms at that root, giving the last assertion.
\end{proof}

\subsection{A second derivative of a CM unit}\label{cmproof10}

We prove a criterion for deciding the two first coefficients without a class-group computation in degree \(2p\). Retain the notation and hypotheses of Theorem~\ref{dihedral9}. Suppose in addition that \(p\ge5\), the units of the imaginary quadratic field \(K\) are \(\{\pm1\}\), and \(R=\Q(\sqrt r)\) for a prime \(r\equiv1\bmod4\) inert in \(K\). Write \(A/K\) for the first anticyclotomic layer of degree \(p\), \(D=AR=D_2^{\rm ac}\), \(G=\Gal(D/M)=\langle h\rangle\), and \(\tau\) for the involution over \(A\). We choose \(h\) to be any generator. Write \(c\) for complex conjugation, which inverts \(h\) and commutes with \(\tau\). In this subsection unit groups modulo roots of unity are denoted by \(U_F\) for fields \(F\). Tensoring such groups with \(\Z_p\) is indicated by a subscript \(p\) after parentheses. Let
\[
 V=\{v\in U_D:\tau v=-v,\ N_{D/M}v=0\},
 \qquad
 I=[N_{D/M}((U_D)_p^{\tau=-1}):p(U_M)_p].
\]
We use additive notation in unit lattices. The units of \(M\) modulo torsion have rank one and negative \(\tau\)-sign, whence \(I=1\) or \(p\). None of \(K,M,A,D\) contains \(\mu_p\). Indeed \(M\) is unramified at \(p\) and \(D/M\) has degree \(p\).

Calculations of class numbers by indices of elliptic units have a long history. See, for example, Nakamula \cite{nak10}. Bley and Hofer \cite[Theorem~2.7]{bh10} construct elliptic \(p\)-units for a nonsplit prime and relate their valuations to the logarithm of an elliptic unit using two Iwasawa directions. Here we work in one finite layer, keeping the norm index in a single relative lattice. A second derivative of a specific discriminant unit will give a test by reduction at auxiliary primes.

We describe the element of \(V\) to be used. Put \(\mathcal O=\mathcal O_K,\ f=rp^2,\ \mathcal O_f=\Z+f\mathcal O\). Consider triples \((E,C,H)\), with \(E\) a complex elliptic curve of endomorphism ring \(\mathcal O\), \(C\) cyclic of order \(p^2\) and \(H\) cyclic of order \(r\). Isomorphisms preserve both subgroups. Take the origin triple on \(\mathbb C/\mathcal O\) with subgroups generated by \(1/p^2,1/r\). It is fixed by conjugation. For any nonzero invariant differential \(\omega\), use on every quotient the differential pulling back to \(\omega\). Write \(\Delta\) for the Weierstrass discriminant with this differential. Define
\[
 L(E,C,H)=\frac{\Delta(E/(C+H))}{\Delta(E/C)},\qquad
 L_{\rm base}(E,H)=\frac{\Delta(E/H)}{\Delta(E)}.
\]
These ratios are independent of the common scaling.

The triples form a torsor for \(\mathcal P=\operatorname{Pic}(\mathcal O_f)\), acting by ideal isogenies prime to \(f\). Indeed the full lattice classes are a torsor for \(\operatorname{Cl}(K)\). Over each class the two sets of lines are torsors for the two local factors in
\[
 \ker(\mathcal P\longrightarrow \operatorname{Cl}(K))
  \simeq\prod_{a=r,p^2}(\mathcal O/a\mathcal O)^\times/(\Z/a\Z)^\times .
\]
This follows by contraction of ideals prime to the conductor, since the global units are scalars. Inertness makes every primitive element a generator over the corresponding quadratic ring. An ideal \((z)\) acts on the lines by \(z\) after identifying the quotient with the original curve by multiplication by \(z\). The final quotient lattice at the origin is \(f^{-1}\mathcal O_f\), and for a prime-to-\(f\) ideal the final lattice is the product of this lattice by the inverse contracted ideal. This can also be checked locally at the conductor, where the ideal is the full ring, and away from it, where adjoining the two subgroups leaves the lattice unchanged.

By the main theorem of complex multiplication \cite[Theorem~3.2]{cm10} the ratios are in the ring class field, and the Galois action over \(K\) is this action by ideals, choosing the Artin convention accordingly. In detail, the CM theorem transports the lattice by the inverse ideal and the prime-to-ideal torsion by the corresponding isogeny. The ratios are algebraic functions of the marked curves by formation of the quotients with their differentials. The ambiguity in the isomorphism of the CM curve has no effect on either ratio.

Let \(\psi\) be the sign on \(\mathcal P\) obtained by taking the quadratic residue symbol modulo \(r\) of the absolute ideal norm. It cuts out \(M/K\) by quadratic reciprocity. On the \(r\)-lines it is the nontrivial quadratic character of the nonsplit torus modulo scalars. Let \(i:\mathcal P\to\F_p\) give the action on \(A\), with generator chosen so that adding one acts by \(h\). We use the quotient obtained by forgetting \(H\). Since \(p\nmid h_K\), the \(p\)-part for the order of conductor \(p^2\) has order \(p\), and conjugation inverts it, giving \(A\). We do not need \(p\nmid r+1\). Here \(h_K\) is the ordinary class number. The sign \(\psi\) is also defined after forgetting \(C\).

For each residue \(j\bmod p\), write
\[
 L_j=\prod_{i(E,C,H)=j} L(E,C,H)^{\psi(E,C,H)},\qquad
 L_*=\prod_{(E,H)} L_{\rm base}(E,H)^{\psi(E,H)},\qquad
 \eta=L_0/L_*^{p+1}.
\]
Products run over isomorphism classes. Thus \(h^j\eta=L_j/L_*^{p+1}\).

\begin{lemma}[Norm and sign of the discriminant unit]\label{unit10}
The element \(\eta\) is an ordinary unit in \(D\), inverted by \(\tau\), fixed by \(c\), and of norm one to \(M\).
\end{lemma}
\begin{proof}
The kernel of \((i,\psi)\) fixes the products, and the two signs follow by the permutation action, since conjugation fixes the origin and inverts ideal classes. Each individual ratio is a unit outside \(r\). In fact the source of the degree-\(r\) isogeny has potentially good reduction by integrality of the CM invariant. After passing to good reduction away from \(r\), the isogeny has invertible differential and the two minimal discriminants are units. At \(r\) the involution \(\tau\) belongs to inertia in \(D/K\), because \(A/K\) is unramified there and \(M/K\) is ramified. Thus inversion forces zero valuation there too.

For a fixed \(E\) the product over cyclic \(C\) of \(\Delta(E/C)/\Delta(E)\) is independent of \(E\). It is an everywhere nonvanishing regular function on the affine \(j\)-line, by descent of the product over the finite level cover and invariance under rescaling. The only units of the affine line are constants. Apply this identity on \(E/H\) and \(E\), matching \(C\) under the \(r\)-isogeny. There are \(p(p+1)\) choices of \(C\), giving
\(\prod_C L(E,C,H)=L_{\rm base}(E,H)^{p(p+1)}\).
The sign is independent of \(C\), proving the norm formula.
\end{proof}

\begin{lemma}[The integral index]\label{index10}
Writing \(h_D\) for the ordinary class number, one has
\[
 v_p([V:\Z[G]\eta])=v_p(h_D)-v_p(I).
\]
\end{lemma}
\begin{proof}
Write \(R_F\) for the ordinary regulator of a field \(F\), using \(2\log|\cdot|\) at each complex place. All four fields are totally imaginary. For every nontrivial complex character \(\theta\) of \(G\) use on \(\mathcal P\) the character \(\chi=\psi\,\theta(h)^{i}\). Its conductor over \(K\) is exactly \(f\mathcal O\), since it is nontrivial on the \(r\)-factor and on the kernel of reduction from \(p^2\) to \(p\). We first check the Fourier component
\[
 \left|\sum_{j=0}^{p-1}\theta(h)^j\,2\log|h^j\eta|\right|
 =24\,|L'(0,\chi)|.
\]
Inverting \(\chi\) in this identity has no effect on the absolute value. The constant correction by \(L_*\) disappears, and summation over the \(r\)-lines kills the denominator \(\Delta(E/C)\). The final lattice \(\mathfrak b\) has covolume equal to that of the original lattice divided by \(f\). Hence in the numerator one can replace \(\log|\Delta(\mathfrak b)|\) by
\(\log(|\Delta(\mathfrak b)|\,\operatorname{area}(\mathfrak b)^6)\), since for each initial lattice the difference is constant in the \(r\)-line.

Here are the details of the limit formula with this conductor. For a proper invertible ideal lattice \(\mathfrak b\) of \(\mathcal O_f\) put
\[
 Z_{\mathfrak b}(s)=\sum_{0\ne z\in\mathfrak b}
   \left(\frac{\operatorname{area}(\mathfrak b)}{|z|^2}\right)^s.
\]
The first Kronecker limit formula \cite{kr10}, transferred to zero by the functional equation, gives
\(Z'_{\mathfrak b}(0)=-\frac16\log(|\Delta(\mathfrak b)|\,\operatorname{area}(\mathfrak b)^6)\)
up to an absolute additive constant. In the basis \(1,z_0\) its lattice-dependent part is
\(-\log(\Im z_0)-4\log|\eta_{\rm Ded}(z_0)|\), with \(\eta_{\rm Ded}\) the Dedekind eta function. For \(\Re s>1\) the sum of \(\chi([\mathfrak b]^{-1})Z_{\mathfrak b}(s)\) over all classes equals
\(2\,\operatorname{area}(\mathcal O_f)^s L(s,\chi)\).
Indeed \(z\mathfrak b^{-1}\) runs twice over the integral invertible ideals in the inverse class, by the two units. The norm index here is \(|z|^2\operatorname{area}(\mathcal O_f)/\operatorname{area}(\mathfrak b)\). The ideals prime to \(f\) give the indicated Hecke series. At a conductor prime \(v\) over \(a=r\) or \(p\), the local order is \(\Z_a+a^e\mathcal O_v\) with \(e=1\) or \(2\). A nonunit local generator of an integral invertible ideal belongs to \(a\mathcal O_v\). Multiplying it by any unit of the larger order \(\Z_a+a^{e-1}\mathcal O_v\) preserves membership in the original order, its norm index, and nonunit status. This action on the local component of ideals therefore permutes the terms with that bad prime, leaving all other components fixed. Some such unit acts through a nontrivial value of \(\chi\) by primitivity at \(v\), so these terms sum to zero. This argument may be made separately for each exact set of bad primes. Finally \(Z_{\mathfrak b}(0)=-1\) for every lattice, so \(L(0,\chi)=0\). Differentiating proves the Fourier formula, including the factor \(2\) for the complex logarithm.

Factorization into Hecke functions gives
\[
 \prod_{\theta\ne1}L(s,\psi\theta)
   =\frac{\zeta_D(s)\zeta_K(s)}{\zeta_A(s)\zeta_M(s)}.
\]
The order on the right at zero is \(p-1\) by the unit ranks. Hence all the \(p-1\) zeros just obtained are simple. By the analytic class number formula the product of the absolute derivatives is
\[
 \frac{h_D h_K}{h_A h_M}\,
 \frac{R_D}{R_A R_M}\,\frac{w_Aw_M}{w_Dw_K},
\]
where \(w_F\) counts the roots of unity and \(R_K=1\). The root-of-unity factor is prime to \(p\). Also \(p\nmid h_A\). Indeed a nonzero elementary \(p\)-class quotient of \(A\) would admit a nonzero \(G\)-trivial quotient of dimension one, since \(G\) is cyclic of order \(p\). The corresponding degree-\(p^2\) extension over \(K\) would be abelian and unramified over \(A\). Its single possible ramified prime has inertia of order at most \(p\). Factoring out inertia would contradict \(p\nmid h_K\).

For the last determinant comparison use the \(2p\) complex places represented by \(h^j,\tau h^j\) over a fixed embedding of \(K\). The lattice \(V\) has rank \(p-1\) by the unit theorem and the norm map. Its log vectors are pairs \((v,-v)\) with the first \(p\) entries summing to zero. Let \(R_V\) be the absolute determinant of a basis on the first \(p-1\) entries. The determinant of \(\eta,h\eta,\ldots,h^{p-2}\eta\) on these coordinates is
\[
 [V:\Z[G]\eta]R_V
   =\frac{24^{p-1}}{p}\prod_{\theta\ne1}|L'(0,\psi\theta)|.
\]
Indeed the full matrix is circulant up to a permutation, and a cofactor is the product of its nonzero eigenvalues divided by \(p\) in absolute value, by projection to the constants. The last column is redundant by norm one.

Let \(J=[U_D:U_A+U_M+V]\). Its \(p\)-part is \(I\), since the positive \(\tau\)-part is exactly \((U_A)_p\) by extension and norm, and the negative part modulo \(V\) maps by norm onto \(N_{D/M}((U_D)_p^{\tau=-1})\), with \((U_M)_p\) mapping to \(p(U_M)_p\). The regulator of this sublattice satisfies
\[
 J R_D=2^{p-1}p R_A R_M R_V .
\]
For clarity, omit the final row in the second set of \(p\) embeddings. Subtract each of the first \(p-1\) rows from its partner. Summing the first \(p\) rows now isolates the column of \(U_M\) with absolute entry \(p R_M\). The other two blocks give \(R_A\) and \(2^{p-1}R_V\). Inserting this identity in the cofactor formula cancels the factor \(p\). Since \(p\nmid 24h_Kh_M\), taking valuations gives the result.
\end{proof}

Define the multiplicative second derivative
\[
 \mathcal D_2(\eta)=\prod_{j=0}^{p-1}(h^j\eta)^{j^2},
 \qquad \delta=h-1,\qquad \mathcal N=\sum_{j=0}^{p-1}h^j .
\]
Its class in \(D^\times/D^{\times p}\) is the object to be evaluated.

\begin{proposition}[A derivative criterion for the first coefficient]\label{deriv10}
There exists a unique \(\beta\in(\mathcal O_M[1/p]^\times)_p/p\) projecting to \([\mathcal D_2(\eta)]\) in \(D^\times/D^{\times p}\). It is \(\tau\)-negative. Write \(m\) for its valuation modulo \(p\) at one prime of \(M\) over \(p\). Then
\[
 m\ne0\quad\Longleftrightarrow\quad A_p(B_2^{\rm ac})=0
 \quad\Longleftrightarrow\quad b\in\Z_p^\times .
\]
In that case \(I=1\). If \(\alpha\) is the generator with exponent \(l\) in Corollary~\ref{mirror9}, using that same prime, the ratio
\[
 N_{B_2^{\rm ac}/R}(\alpha/\tau\alpha)
\]
represents \((l/m)\beta\) modulo \(p\)-th powers in additive notation.
\end{proposition}
\begin{proof}
Use additive notation in multiplicative groups tensored with \(\Z_p\). Hilbert 90 gives \(\eta=\delta\gamma\) for \(\gamma\in(D^\times)_p\) of negative \(\tau\)-sign. Tensoring here preserves exactness by flatness, and projection to the sign commutes with \(h\). We may replace \(\gamma\) by \((\gamma-h^{-1}c\gamma)/2\), since \(c\eta=\eta\) and \(c\delta=-\delta h^{-1}c\). This makes \(c\gamma=-h\gamma\). Its divisor is \(G\)-invariant because \(\eta\) is a unit. At the ramified primes it has zero valuation since \(c\) fixes them. At every other prime its divisor descends from \(M\) by absence of ramification. This descended divisor is principal after tensoring since \(p\nmid h_M\). Subtract a generator projected to the same signs (\(\tau\)-negative and \(c\)-negative on \(M\)); the equation and signs are preserved. Thus \(\gamma\) is a unit. Its norm has negative \(c\)-sign in \((U_M)_p\), hence vanishes since \(M\) is CM and all its nontorsion unit directions are real. This proves \(\gamma\in(V)_p\).

Apply Hilbert 90 once more to write \(\gamma=\delta\xi\) with \(\xi\) of negative \(\tau\)-sign. Its divisor again descends away from \(p\) and can be removed there by the same class number argument. Thus \(\xi\) is a \(p\)-unit, now with possibly nonzero valuations at the two primes. The identity
\[
 \left(\sum_{j=0}^{p-1}j^2h^j\right)\delta^2=2\mathcal N
      \qquad\text{in }\F_p[G]
\]
follows by taking second differences cyclically. Hence \(\beta=2N_{D/M}\xi\bmod p\) is the desired class. Restriction from \(M^\times/M^{\times p}\) is injective: a \(p\)-th root in \(D\) of an element of \(M\) is fixed by \(G\), since its conjugate quotients are \(p\)-th roots of unity in \(D\). A \(p\)-th root in \(M\) of a \(p\)-unit is a \(p\)-unit. The derivative class is unchanged by replacing \(\eta\) by \(h^j\eta\), inverted upon inverting \(\eta\) and raised to a nonzero square modulo \(p\) upon replacing the generator, by the same difference formula.

The module \((V)_p\) is free of rank one over \(\Z_p[G]/(\mathcal N)\simeq\Z_p[\zeta_p]\). Indeed it has rank \(p-1\) over \(\Z_p\) and is torsion-free over this discrete valuation ring by extension of scalars to \(\Q_p\). Its uniformizer is \(\delta\). Thus \(t=v_p([V:\Z[G]\eta])\ge1\), with equality exactly when \(\gamma\notin\delta(V)_p\). If \(\gamma\in\delta(V)_p\), then \(\xi\) differs from an ordinary unit by an element of \((M^\times)_p\), whose valuations upstairs are divisible by \(p\) by total ramification. As the residue degrees are one, this forces \(m=0\).

If \(m\ne0\), therefore, \(t=1\). Also the class of the first ramified prime in \(A_p(D)\) vanishes. Indeed the two prime classes are opposite since the single prime over \(p\) in \(A\) extends to their product and \(p\nmid h_A\). The divisor of \(\xi\) is a multiple of their difference with coefficient a \(p\)-adic unit. This kills each class because \(2\) is invertible. The corresponding class in \(B_2^{\rm ac}\) vanishes by extension and norm. Lemma~\ref{index10} gives \(v_p(h_D)=1+v_p(I)\le2\). Theorem~\ref{dihedral9} now gives \(v_p(h_D)=1+2v_p(h_{B_2^{\rm ac}})\), forcing \(A_p(B_2^{\rm ac})=0\) and \(I=1\).

Conversely if this last class group vanishes on its \(p\)-part then \(v_p(h_D)=1\) by the same formula. Thus \(t=1\) and \(I=1\). If \(m=0\), subtract from \(\xi\) a \(p\)-unit from \(M\) to make both valuations zero. This is possible since the two valuations are opposite multiples of \(p\) and \(p\nmid h_M\). The resulting negative-sign ordinary unit has norm in \(p(U_M)_p\) since \(I=1\); subtracting an ordinary unit of \(M\) makes its norm zero. This puts \(\gamma\) in \(\delta(V)_p\), contradicting \(t=1\).

Finally the valuations in \(D\) of \(\alpha/\tau\alpha\) are \(l,-l\). Subtract a multiple of \(2\xi\) with coefficient in \(\Z_p^\times\) reducing to \(l/m\) to cancel them exactly. The remaining ordinary unit has norm divisible by \(p\), again by \(I=1\). The norm on \(\alpha/\tau\alpha\) is the indicated norm by base change, proving the formula. The equivalence with the coefficient \(b\) follows from Proposition~\ref{signs9}.
\end{proof}

\subsection{Exact evaluation at twenty-three}\label{eval10}
We now use the smaller imaginary discriminant \(K=\Q(\sqrt{-31})\), \(r=13\), \(p=23\). The prime \(13\) is inert since \(-31\equiv8\bmod13\) is a nonsquare. All the other base tests were checked in Example~\ref{small9} and the proof of Theorem~\ref{rayextra}. In the notation of that example let \(\pi'=6-\sqrt{13}\) and \(z=\pi/\pi'\). A negative-sign \(p\)-unit class of \(M\) modulo \(p\)-th powers can be written uniquely as \(z^m\epsilon^{j_\epsilon}\), \(m,j_\epsilon\in\F_p\). Indeed \(z\) has valuations \(1,-1\) and the ordinary unit lattice modulo \(p\) is generated by \(\epsilon\), by norm to the real quadratic field and the complex conjugation signs. We will determine the slope \(j_\epsilon/m\) for the class of Proposition~\ref{deriv10}.

\begin{lemma}[Residue certificate]\label{res10}
In this example the derivative class has \(m\ne0\) and \(j_\epsilon/m=17\bmod23\).
\end{lemma}
\begin{proof}
Use the three rational primes in the table, with \(N=13\cdot23^2\). Each is of the form
\(\ell=(1+Na)^2+31(Nb')^2\), with the displayed integers \(a,b'\), and therefore splits completely in the ring class field of conductor \(N\). In the table \([u]_\ell\) means \(u^{(\ell-1)/23}\bmod\ell\), using the smaller positive square root of \(13\) for the two real quadratic entries. The last column is the ordinary representative from the algorithm below followed by this exponentiation.
\[
\begin{array}{r|rr|rr|r}
 \ell&a&b'&[z]_\ell&[\epsilon]_\ell&[\mathcal D_2]_\ell\\ \hline
 50319655439&-17&5&3952373482&1&21214078557\\
 1891766423&3&1&1226280449&1345969660&1\\
 287542196813&-2&14&154403369275&153002539911&281417290625
\end{array}
\]
Only triviality in the last column matters. The first row forces \(m\ne0\), since every power of \(\epsilon\) has trivial residue there. In the second row the unique \(i\) modulo \(23\) with \([z\epsilon^i]_\ell=1\) is \(17\). The alternative square root inverts both residues since \(\epsilon\) has norm \(-1\) and \(-1\) is a \(23\)-rd power. The third row independently excludes \(i=4\).

To compare with Theorem~\ref{both11}, note that the second local unit part of \(z\) is \(\pi_{(2)}^2\), since \(\pi\pi'=23\) and \(\pi\) is a unit at the second place. The two Fermat quotients in Example~\ref{small9} are \(9\) and \(7\). Thus the half-quotient coordinate \(j\) there and the exponent \(j_\epsilon\) here satisfy
\[
 j=9m+(7/2)j_\epsilon,\qquad j/m=9+(7/2)\cdot17=11\quad\text{in }\F_{23}.
\]
Here are full instructions for reproducing the last column. They use finite-field arithmetic in \texttt{v10.py}. The three CM invariants are the roots of
\[
 X^3+39491307X^2-58682638134X+1566028350940383.
\]
For a short independent check of this polynomial, the reduced forms are \([1,1,8],[2,\pm1,4]\). Write \(x=\exp(-\pi_{\R}\sqrt{31}/2)\), where \(\pi_{\R}\) is the circular constant. The three Fourier arguments are \(-x^2,ix,-ix\) with \(i^2=-1\). Use the coefficients through degree 20 of
\[
 qj(q)=\left(1+240\sum_{k\ge1}\sigma_3(k)q^k\right)^3
          \prod_{k\ge1}(1-q^k)^{-24}.
\]
Here \(\sigma_3\) is the sum of the cubes of divisors. The script uses Machin's formula with 60 terms in each arctangent, the integer square root scaled by \(10^{80}\), and 140 exponential terms, rounding \(x\) to 60 decimal places. The alternating-series bound and \(9^{140}/140!<10^{-80}\) give error below \(10^{-59}\). On \(|q|=1/20\) the displayed function is bounded by \(10^6\), using \(\sigma_3(k)\le k^4\) and \(-\log(1-u)\le u/(1-u)\) for \(0\le u<1\). As \(1/7000<x<1/5000\), Cauchy's coefficient bound gives tail below \(10^{-30}\) after division by \(q\). The input error contributes less than \(10^{-30}\) too, by the same bound on the differentiated series and \(|q|>10^{-8}\). The absolute values of the three computed roots are below \(5\cdot10^7\), and the three rational approximations to the coefficients are within \(10^{-3}\) of the displayed integers. Integrality of the class polynomial proves the assertion.

For each \(\ell\), take the three distinct roots modulo \(\ell\) in increasing order. Use curves \(Y^2=X^3+a_4X+a_6\), starting with \((a_4,a_6)=(3k,2k)\), \(k=j/(1728-j)\), or its quadratic twist by the least positive nonsquare. Choose a point \(P\) of order \(N\) on the first curve by multiplying the point of successive positive abscissa and smaller ordinate by \(a^2+31(b')^2\) and verifying its order. Use the twist if needed. Transport the points by the cycle of three degree-two isogenies taking the invariants in the indicated order, followed by an isomorphism to the first model. These are the reductions of the horizontal ideal isogenies. Indeed two splits in \(K\), with prime ideals of classes of order three by the listed reduced forms. The two horizontal neighbours have the other two invariants. The reductions are ordinary since \(\ell\) splits in \(K\), and the maximal CM order remains the full geometric endomorphism ring. A degree-two map between these maximal-order curves is horizontal: its dual composed with a horizontal map in the same direction would otherwise give a degree-four endomorphism other than the two scalar possibilities \(\pm2\), impossible by the norm form. Thus the chosen kernels are unambiguous. Reduction of prime-to-\(\ell\) torsion identifies the two line sets with those in characteristic zero.

Write \(\alpha\) for the composite around the cycle, choosing its sign for trace one. It is a generator of the cube of a prime over two, with norm eight and trace one by the norm form. Thus \(\alpha^2-\alpha+8=0\). To make the sign explicit, use normalized isogenies. If the last isomorphism scales coordinates by \(u^2,u^3\), its tangent multiplier is \(1/u\), so choose \(1-u+8u^2=0\). This determines the sign as \(\ell\ne2\). Set \(Q=(2\alpha-1)P\), and identify \(s=2\alpha-1\) with one of the roots of \(s^2=-31\). Since \(13\) and \(23\) are inert, a point of order \(N\) generates the torsion as an \(\mathcal O/N\)-module, so \(P,Q\) form a basis over \(\Z/N\). Transport both by the first \(v\) isogenies for \(v=0,1,2\).

For a coefficient pair \((a_0,b_0)\) primitive modulo the relevant prime define
\[
 \lambda_{13}(a_0,b_0)=\left(\frac{a_0^2+31b_0^2}{13}\right),\qquad
 \omega_{23}(a_0,b_0)=
 \frac{\operatorname{coeff}_{s}((a_0+b_0s)^{23^2-1}\bmod23^2)}{23}
       \bmod23 .
\]
They are homomorphisms on the respective local unit groups, trivial on scalars, by the norm identity and multiplication of units congruent to one modulo \(23\). The second is nonzero on \(1+23s\), so it generates the additive character line. For lines of order \(d^k\) enumerate \(P_d+iQ_d\) for \(0\le i<d^k\) and \(iP_d+Q_d\) for multiples of \(d\) in this range. Here \(P_d,Q_d\) are the transported basis multiplied by \(N/d^k\). Use \((d,k)=(13,1),(23,2)\).

For each \(13\)-line with coefficients \(a_0,b_0\), use sign \((-1)^v\lambda_{13}(a_0,b_0)\). For each \(23^2\)-line with coefficients \(a_1,b_1\), use label
\[
 \omega_{23}(a_1,b_1)+v\,\omega_{23}(1,1)/3\quad\bmod23 .
\]
Indeed the class inducing one step has norm two, a nonsquare modulo \(13\). Its cube acts by \(\alpha=(1+s)/2\), explaining the shift and its sign. These coordinates can differ from the chosen CM origin by translation, inversion of the sign weights and a nonzero scaling of the additive character. Proposition~\ref{deriv10} shows that none affects triviality of the tested residue.

For a kernel \(B\) on a short model, use V\'elu's normalized formula \cite{velu10}. Sum over its nonzero points \((x,y)\); the new coefficients are
\[
 a_4-5\sum(3x^2+a_4),\qquad a_6-7\sum(5x^3+3a_4x+2a_6).
\]
For a point outside the kernel add to its coordinates the sums of the coordinate differences between each translate and the translating point. Factor each cyclic \(23^2\)-quotient as two successive \(23\)-quotients. On this target take the product of the discriminants \(-16(4a_4^3+27a_6^2)\) after each \(13\)-quotient with its sign exponent. The common denominator cancels because the fourteen signs sum to zero. Multiply these values within each label to obtain \(L_j\). Without the two \(23\)-quotients the analogous product over the three curves gives \(L_*\). Divide each \(L_j\) by \(L_*^{24}\) and use exponent \(j^2\). In table order the three products before residue exponentiation are \(29147793971,\ 285007465,\ 222329775838\). This gives the table and proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{full10}]
By Proposition~\ref{deriv10} and Lemma~\ref{res10} the degree-\(46\) field for the smaller discriminant has trivial \(23\)-class group. If the norm of the principal generator of Corollary~\ref{mirror9} is \(\pm\pi^l\epsilon^{j_0}\), its ratio to its conjugate has class \(z^l\epsilon^{2j_0}\), since \(-1\) is a \(23\)-rd power. Thus \(2j_0/l=17\bmod23\), so \(j_0/l=20\bmod23\). Example~\ref{small9} gives
\[
 d/b\equiv9+7\cdot20\equiv11\bmod23 .
\]
Both coefficients are units. Corollary~\ref{mirror9} transfers both tests and the ratio to the other base. Theorem~\ref{dihedral9} gives the assertion about the reflection fields at all levels. Proposition~\ref{sharp8} determines the module and the cyclic specializations, with the vanishing on the other lines from Corollary~\ref{quadraticlines}.
\end{proof}

\subsection{The relative conductor and an exact index}\label{reverse11}

Here we prove Theorem~\ref{both11}. Throughout this subsection assume only the hypotheses preceding Theorem~\ref{dihedral9}. In particular \(p\) may be three. Write \(A\) for the first anticyclotomic extension of \(K\) of degree \(p\), so \(D=AR\). We use the lattice \(V\) in Theorem~\ref{both11}, the norm index \(I\) of Section~\ref{cmproof10} and its convention of a subscript \(p\) for tensor product with \(\Z_p\). As before \(D\) has no \(p\)-th roots of unity other than one, and \(p\nmid h_A\) by the single-prime inertia argument of Lemma~\ref{index10}. We first determine the norm index without any CM calculation.

\begin{lemma}[Norm index from the ramified primes]\label{ambig11}
One has \(I=\#\langle P\rangle\), where \(P\) is the projected prime class of \(B\) in Theorem~\ref{both11}.
\end{lemma}
\begin{proof}
Write \(W_D=(U_D)_p^{\tau=-1}\) and \(\delta=h-1\). Extension identifies \((U_M)_p\) with \(W_D^G\), since tensoring by the flat module \(\Z_p\) preserves kernels, the roots of unity disappear and \(\tau\) has negative sign on \((U_M)_p\). The norm induces
\[
 [\delta W_D:\delta(V)_p]=[W_D:(U_M)_p+(V)_p]=I .
\]
Indeed its kernel on \(W_D\) is \((V)_p\) and its restriction to the fixed lattice is multiplication by \(p\). The norm-zero lattice \((V)_p\) has rank one over \(\Z_p[\zeta_p]\) by the unit ranks and torsion-freeness, with \(\delta\) acting by a uniformizer. Consequently \([(V)_p:\delta W_D]=p/I\).

For a field \(F\) let \(\mathcal J_F\) and \(\mathcal Q_F\) denote its groups of fractional and principal ideals, respectively, tensored with \(\Z_p\). The quotient \(\mathcal J_D^G/\mathcal J_M\) has two summands of order \(p\), one for each totally ramified prime, since the extension of an unramified prime is the orbit sum. Its negative part under \(\tau\) has order \(p\). The kernel of its map to \(A_p(D)\) is \(\mathcal Q_D^G/\mathcal Q_M\) since \(p\nmid h_M\). The latter quotient is \(H^1(G,(U_D)_p)\) by the exact sequence for principal ideals and Hilbert 90. This cohomology identification commutes with tensoring since the cochains for a finite group are finite products in each degree. Its negative part is \((V)_p/\delta W_D\) by the cyclic formula. The image on the negative part therefore has order \(I\). The two prime classes are opposite because their sum is extended from \(A\). Their difference generates the same cyclic group as either one since \(p\) is odd. Finally the prime of \(B\) extends to the corresponding prime of \(D\) with exponent one. Extension is injective on the \(p\)-part by the norm identity for degree two.
\end{proof}

We now change the discriminant ratio so its source already has the relative quadratic conductor. The isogeny used in this ratio has degree \(p^2\) for every \(R\). Let \(\psi\) be the quadratic Hecke character of \(M/K\). It is the pullback of the character of \(R/\Q\) under the norm from \(K\) by compatibility of reciprocity. In particular it is trivial on rational ideles. Its conductor is \(a\mathcal O_K\) for an integer \(a\ge1\) prime to \(p\). To see this, conjugate primes have equal exponents. At a ramified rational prime \(s\) an odd exponent \(2k+1\) is impossible. For \(k=0\) the residue units are rational. For \(k\ge1\) every element of \(1+\mathfrak s^{2k}\) is congruent modulo \(\mathfrak s^{2k+1}\) to \(1+s^k z\) with \(z\in\Z_s\), since \(\mathfrak s^{2k}=s^k\mathcal O_{K,\mathfrak s}\) and the residue degree is one. The local character is trivial on these rational units. Finally \(p\) is split in \(R\).

For \(m\ge1\) put \(\mathcal O_m=\Z+m\mathcal O_K\) and \(\mathcal P_m=\operatorname{Pic}(\mathcal O_m)\). The character \(\psi\) factors through \(\mathcal P_a\) since it kills the units of the local orders, which at \(s^e\Vert a\) are \(\Z_s^\times(1+s^e(\mathcal O_K\otimes\Z_s))\). Here we use the ideal description of \(\mathcal P_a\), obtained by taking locally principal fractional ideals modulo principal ideals, or equivalently finite ideles modulo \(K^\times\) and the local order units. We have \(\mathcal O_a^\times=\{\pm1\}\). This holds for every nonmaximal order in an imaginary quadratic field. If \(a=1\), a nontrivial unramified quadratic character excludes the Gaussian and Eisenstein fields, whose maximal orders are Euclidean.

Put \(f=ap^2\). As in Section~\ref{cmproof10}, let \(i:\mathcal P_f\to\F_p\) be the additive character of \(A/K\) with the chosen generator \(h\). Indeed the kernel of \(\mathcal P_f\to\mathcal P_a\) is
\[
 (\mathcal O_K/p^2\mathcal O_K)^\times/(\Z/p^2\Z)^\times
\]
by taking the quotient of the two local unit groups at \(p\) and using \(\mathcal O_a^\times=\{\pm1\}\). The anticyclotomic character factors already through \(\mathcal P_{p^2}\), since it kills the scalar local units and has conductor \(p^2\mathcal O_K\). The conductor follows from inertness, the exponent-\(p\) quotient of principal units by their \(p\)-th powers and \(p\nmid h_K\). Thus \(i\) takes each value \(p+1\) times over a class of \(\mathcal P_a\).

For \(z\in\mathcal P_f\) take an invertible lattice \(\mathfrak b\) of class \(z^{-1}\) and put \(\mathfrak b_0=\mathfrak b\mathcal O_a\). The quotient \(p^{-2}\mathfrak b/\mathfrak b_0\) is cyclic of order \(p^2\), as follows locally from \(\mathcal O_f\subseteq\mathcal O_a\) at \(p\). Define
\[
 U(z)=\frac{\Delta(p^{-2}\mathfrak b)}{\Delta(\mathfrak b_0)},\qquad
 \eta^\circ=\prod_{i(z)=0} U(z)^{\psi(z)} .
\]
The two lattices scale together, so \(U(z)\) depends only on the class. This construction also covers \(a=1\), when the sign distinguishes ideal classes of the maximal order itself.

\begin{lemma}[Discriminant unit at the relative conductor]\label{discr11}
The element \(\eta^\circ\) is an ordinary unit of \(D\), fixed by \(c\), inverted by \(\tau\), of norm one to \(M\), and
\[
 v_p([V:\Z[G]\eta^\circ])
   =(p-1)v_p(24)+v_p(h_D)-v_p(I).
\]
If \(p=3\) it has a unique cube root in \(D\).
\end{lemma}
\begin{proof}
The pair of lattices is the pair at the origin \((\mathcal O_a,p^{-2}\mathcal O_f)\) transported by an ideal prime to \(f\) in the class \(z\). At a conductor prime the ideal may be taken to be the full local order, and elsewhere both lattices are transported by the same inverse ideal. Equivalently, start on \(\mathbb C/\mathcal O_K\) by adjoining the subgroup generated by \(1/a\), then that generated by \(1/p^2\), and transport both by these prime-to-\(f\) isogenies. Scaling both resulting lattices at the origin by \(a\) gives exactly the displayed pair. Thus the ratios are algebraic functions on marked CM curves. The CM reciprocity argument of Section~\ref{cmproof10}, using \cite[Theorem~3.2]{cm10}, gives the permutation action by multiplication on \(\mathcal P_f\). More precisely, apply that theorem on the maximal-order source with a sufficiently divisible multiple of \(f\), then restrict to its \(f\)-torsion and pass to the marked quotients. The reflex norm is the identity for the chosen embedding of \(K\). Global units acting on the marked curves preserve the ratios under the induced isomorphism. Hence \(\eta^\circ\in D\), with the stated signs by inversion of classes under \(c\) and the character \(\psi\) under \(\tau\).

Over each class of \(\mathcal P_a\) the fiber consists of all cyclic subgroups of order \(p^2\) of the source curve. Locally at \(p\) these are the lines generated by a unit of \(\mathcal O_K/p^2\mathcal O_K\), since \(p\) is inert. The product over this fiber is constant by the discriminant product argument of Lemma~\ref{unit10}. The character \(\psi\) is nontrivial on \(\mathcal P_a\), so its exponents sum to zero and the norm is one. The ratios are units away from \(p\) by potential good reduction and the isogeny degree. Each prime above \(p\) is totally ramified in \(D/M\), so the norm identity forces zero valuation there as well.

For a nontrivial character \(\theta\) of \(G\), use \(\chi(z)=\psi(z)\theta(h)^{i(z)}\). Its conductor is \(f\mathcal O_K\) because the two conductors are coprime. In the Fourier sum the denominator cancels by the sum of \(\theta\) over each fiber, choosing the same source lattice within that fiber. For the numerator use the scale-invariant logarithm of Lemma~\ref{index10}. The area of the final lattice is the area of the source divided by \(p^2\), so the extra term cancels in the same fiber. The local cancellation in the lattice series still applies. For \(s^e\Vert f\) write \(O=\mathcal O_K\otimes\Z_s\). A nonunit generator in \(\Z_s+s^eO\) lies in \(sO\), including when \(O\) is split. Multiplication by a unit of \(\Z_s+s^{e-1}O\) stays in the order, preserves norm index and permutes the contributing invertible ideals. Some such unit has nontrivial \(\chi\), since triviality would give conductor dividing \((f/s)\mathcal O_K\). This proves cancellation also at two and at split or ramified primes. The two global units of \(\mathcal O_f\) give the same factor two. Hence the nonconstant Fourier magnitudes are exactly \(24|L'(0,\chi)|\).

For an independent determinant comparison use Euclidean volumes in the full logarithmic hyperplanes. A unit lattice with \(k\) complex places and no real places has volume \(\sqrt{k}R_F\) by the sum-zero equation. The three mutually orthogonal subspaces for \(U_A,U_M,V\) have respective covolumes
\[
 2^{(p-1)/2}\sqrt p\,R_A,\qquad
 \sqrt{2p}\,R_M,\qquad 2^{(p-1)/2}\sqrt p\,R_V,
\]
where \(R_V\) is defined as in Lemma~\ref{index10}. Indeed the first and third repeat the first \(p\) coordinates with equal and opposite signs, respectively. The second has two constant blocks with opposite signs. Their product divided by \(\sqrt{2p}R_D\) recovers \(2^{p-1}pR_A R_M R_V/R_D\) for the index, of \(p\)-part \(I\). In the hyperplane of dimension \(p-1\), the circulant of logarithms maps the orthogonal projection of \(\Z^p\) to the first-block lattice generated by the translates of \(\eta^\circ\). The projected lattice has covolume \(1/\sqrt p\) by duality with the integral sum-zero lattice of covolume \(\sqrt p\). The nonzero singular values are the Fourier magnitudes by unitary diagonalization up to a column permutation. Dividing the image volume by \(\sqrt p R_V\) gives the factor \(1/p\) again. Substitution of the zeta quotient in Lemma~\ref{index10} now gives the asserted valuation, retaining the factor \(24^{p-1}\).

For \(p=3\), Theorem~\ref{dihedral9} gives \(v_p(h_D)\ge1\) since \(\#\langle P\rangle\le\#A_p(B)\). The valuation just computed is at least two. The uniformizer of \(\Z_3[\zeta_3]\) has square associated to three. Freeness of \((V)_3\) over this ring implies \(\eta^\circ\in3(V)_3\), hence \(\eta^\circ\in3V\) in the integral lattice by reduction modulo three. Cubing is bijective on the roots of unity of \(D\). The cube root therefore exists as an actual unit and is unique. The signs and norm pass to the root by uniqueness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{both11}]
Let \(t=v_p([V:\Z[G]\eta^\flat])\). Extracting the cube root at three reduces the index valuation by \(p-1=2\). For every odd \(p\), Lemmas~\ref{ambig11} and~\ref{discr11} and Theorem~\ref{dihedral9} thus give
\[
 t=v_p(h_D)-v_p(I)
   =1+2\log_p\#\big(A_p(B)/\langle P\rangle\big).
\]

The first two Hilbert 90 steps of Proposition~\ref{deriv10} apply to \(\eta^\flat\). They require only its signs, norm one, \(p\nmid h_M\) and the two totally ramified primes fixed by \(c\). In particular, in additive notation there is a negative \(\tau\)-sign \(p\)-unit \(\xi\) in the tensor product over \(D\) with \(\delta^2\xi=\eta^\flat\) and \(\delta\xi\in(V)_p\), where \(\delta=h-1\). The identity of second differences gives the descended class \(\beta=2N_{D/M}\xi\bmod p\). All \(p\)-units of \(M\) after tensoring have positive \(c\)-sign since \(c\) fixes both primes and the ordinary unit lattice. The norm and extension identities for \(M/R\) therefore identify this lattice with the one over \(R\). Restriction on the classes is injective by degree two and the absence of \(\mu_p\) in \(D\), as in Proposition~\ref{deriv10}.

We check that \(\beta=0\) in additive notation exactly when \(t\ge2\). If \(t\ge2\), write \(\eta^\flat=\delta^2 w\) for \(w\in(V)_p\) by the uniformizer calculation. Then the derivative class is \(2N_{D/M}w=0\). Conversely if \(\beta=0\), both valuations of \(\xi\) are multiples of \(p\) since the residue degrees over \(M\) are one. Subtract a negative-sign \(p\)-unit of \(M\) to cancel them, possible by \(p\nmid h_M\) and total ramification. The new \(\xi\) is an ordinary unit and its norm remains divisible by \(p\) in the \(p\)-unit lattice of \(M\), hence also in the ordinary unit lattice by taking valuations. Subtract the corresponding ordinary unit of \(M\) to make its norm zero. We obtain \(\eta^\flat\in\delta^2(V)_p\), as required.

The coordinate map \(\beta\mapsto(m,j)\) is linear and injective on the negative-sign space. Indeed valuation zero modulo \(p\) at the first prime implies the same at the second by the sign. One can remove both valuations by a \(p\)-th power since \(p\nmid h_R\), which follows from extension to \(M\) and norm. On ordinary units the second coordinate is injective modulo powers by the assumed unit condition and the rank one of \(U_R\). The condition holds at both primes by the rational norm of a unit. Multiplicativity of the unit part and additivity of the Fermat quotient modulo \(p\) prove linearity.

If \(\overline b=0\), then \(A_p(B)\ne0\) by Proposition~\ref{signs9}. A nonzero \(m\) would imply that the divisor of \(\xi\) kills the ramified class as in Proposition~\ref{deriv10} and that \(t=1\), a contradiction. Thus \(m=0\), and \(j\ne0\) exactly when \(P\) generates \(A_p(B)\), equivalently \(\overline d\ne0\) by Proposition~\ref{signs9}.

If \(\overline b\ne0\), the reflection group vanishes, \(t=1\) and \(I=1\). The converse step of Proposition~\ref{deriv10} gives \(m\ne0\). Indeed after removing valuations when \(m=0\), the ordinary norm is divisible by \(p\) since \(I=1\), again forcing \(t\ge2\). Choose \(\alpha,l\) as in Corollary~\ref{mirror9} and put \(w=N_{B/R}\alpha\). Matching valuations of \(\alpha/\tau\alpha\) and \(2\xi\) as in Proposition~\ref{deriv10} shows that \(w/\tau w\) represents \((l/m)\beta\). At the second prime its unit part is \(\pm w_{(2)}^2\), where \(w_{(2)}\) denotes the second local image of \(w\), since \(N_{R/\Q}w=\pm p^l\). Its second coordinate is therefore \((w_{(2)}^{p-1}-1)/p\bmod p\). Corollary~\ref{mirror9} identifies this with \(l\overline d/\overline b\). Hence \(j/m=\overline d/\overline b\), completing the proof of Theorem~\ref{both11}.
\end{proof}

\subsection{A second calculation using degree five}\label{secondcp11}

We check the CM specialization of Theorem~\ref{full10} by changing the ideal used to label the three curves and reversing the order of the two quotients. The calculation uses only abscissas for the large cyclic kernels. We record the discriminant identity to fix the normalization.

\begin{lemma}[Discriminant from the translated kernels]\label{kernel11}
Let \(Y^2=F(X)=X^3+aX+b\) be nonsingular over a field of characteristic different from two and three. Let \(\phi\) be a separable normalized isogeny of odd degree \(n=2k+1\) to a short model. Write \(q_1,\ldots,q_k\) for the abscissas of the nonzero kernel points up to sign. If \(\Delta\) and \(\Delta'\) are the two discriminants, then
\[
 \Delta'=16^{1-n}\Delta^n\prod_{i=1}^k F(q_i)^{-4}.
\]
\end{lemma}
\begin{proof}
Work over an algebraic closure. For a root \(e\) of \(F\), write \(e'\) for the abscissa of \(\phi(e,0)\). Put \(D_0(X)=\prod_i(X-q_i)\) and
\[
 q_i^*=e+\frac{F'(e)}{q_i-e},\qquad
 D_e(X)=\prod_i(X-q_i^*).
\]
The addition law identifies \(q_i^*\) with the abscissa after translation by \((e,0)\). The function \(X'\) on the target pulls back to an even rational function \(g(X)\) of the source abscissa. Its poles are the kernel and the zeros of \(g-e'\) are the translate just described, all of order two on the curve by separability. Normalization fixes the leading term at infinity, giving
\[
 g(X)-e'=(X-e)D_e(X)^2/D_0(X)^2.
\]
The ordinate pulls back to \(Y g'(X)\) by preservation of the invariant differential. Substituting in the target equation and comparing coefficients of \(X^2\) at infinity shows \(g(X)=X+O(1/X)\), so \(e'=e+2\sum_i(q_i^*-q_i)\). For the two other roots \(u,v\), the identity
\[
 u-q_i^*=(u-e)\frac{q_i-v}{q_i-e}
\]
now gives
\[
 u'-e'=(u-e)^n\prod_i\frac{(q_i-v)^2}{(q_i-e)^2(q_i-u)^2}.
\]
Multiplying the three squared differences and using \(\Delta=16\prod_{e<u}(u-e)^2\) for any ordering of the roots proves the formula.
\end{proof}

For comparison with Lemma~\ref{res10}, take \(p=23\), \(a=13\) in Section~\ref{reverse11} and use \(K=\Q(\sqrt{-31})\). In this case \(\eta^\circ=\eta\) at the same origin. Indeed each \((E,H)\) contributes \(p+1\) times in label zero, and for any fixed \(E,C\) the sum of the signs over \(H\) is zero. Expanding the denominator \(L_*^{p+1}\) in \(\eta\) and cancelling the factors independent of \(H\) therefore leaves the product of \(\Delta(E/(C+H))/\Delta(E/H)\). The discriminant of \(E/H\) and all factors independent of the \(23^2\)-line disappear in the derivative modulo powers, because each label occurs \(24\) times and \(\sum_{i=0}^{22}i^2\) is divisible by \(23\).

Here is the independent labeling in \texttt{v11.py}. Order the three invariants by decreasing representatives of the roots of the class polynomial modulo each auxiliary prime. The prime five splits in \(K\), and its primes are nonprincipal by the norm form. Their classes have order three. Each oriented step to the next curve in the chosen cycle is therefore a degree-five horizontal isogeny. There is only one such kernel with that target. Indeed composing with the dual of a known step gives an endomorphism of norm \(25\), and the only solutions of \(u^2+31v^2=100\) are \((\pm10,0)\). This also rules out any additional degree-five maps to the same target after reduction. The kernels are stable over the residue field because Frobenius commutes with the CM order.

More explicitly, write \(F=X^3+aX+b\) for each short model in the computation. Test monic quadratic divisors \(D_0=X^2+sX+t\) of the fifth division polynomial
\[
 \begin{aligned}
 32 F^2 &(X^6+5aX^4+20bX^3-5a^2X^2-4abX-8b^2-a^3)\\
 &\qquad -(3X^4+6aX^2+12bX-a^2)^3 .
 \end{aligned}
\]
The expression is the usual fifth division polynomial from the addition law. Equivalently the kernel test can be checked without this polynomial. Its two distinct roots must be exchanged by doubling, so one checks divisibility of
\(X^4-2aX^2-8bX+a^2+4F(X)(s+X)\) by \(D_0\).
Indeed twice a point then has the other abscissa, and four times the point has the original abscissa. Order dividing three would make the two abscissas equal. This proves order five. For each candidate reconstruct all three images \(e'\) from the preceding proof and select the specified next invariant. The identities
\[
 \sum_i q_i^*=ke-F'(e)D_0'(e)/D_0(e),\qquad
 D_e(X)=\frac{(X-e)^k D_0(e+F'(e)/(X-e))}{D_0(e)}
\]
allow this step even when the individual kernel points are not rational.

The composite around this cycle has norm \(125\). The solutions of \(u^2+31v^2=500\) have \(|u|=2,\ |v|=4\). With a choice of sign it is \(\alpha=1+2s_0\), \(s_0^2=-31\). The final change of coordinates scales by \(w^2,w^3\), so the tangent multiplier \(1/w\) satisfies \(1-2w+125w^2=0\). Start with a point \(P_0\) of exact order \(13\cdot529\), checked by multiplication, and use \(Q_0=(\alpha-1)P_0/2\), dividing in this odd-order group. The calculation checks \(\alpha^2-2\alpha+125=0\) on \(P_0\) and transports the two points around the cycle by \(g(X),Yg'(X)\). For a primitive coefficient pair \((a_0,b_0)\) at \(23\), write
\[
 (a_0+b_0s_0)^{24}=u+23v s_0\bmod529,\qquad
 \omega'(a_0,b_0)=v/u\bmod23 .
\]
The scalar \(u\) is a unit by the norm in the quadratic residue extension. The resulting character is additive under multiplication, trivial on scalars and nonzero on \(1+23s_0\). At step \(k_0=0,1,2\) add \(k_0\omega'(1,2)/3\), since the cube of the ideal acts by \(\alpha\). Multiply the sign of the \(13\)-line by \((-1)^{k_0}\), since five is a nonsquare modulo thirteen. This constructs the labels independently of the degree-two cycle.

After quotienting by each \(13\)-line, apply Lemma~\ref{kernel11} directly with \(n=529\) to the image of each \(529\)-line. Its \(264\) abscissas up to sign are obtained by doubling and then by the addition-law identity
\[
 x_{j+1}+x_{j-1}=
 \frac{2((x_j+x_1)(x_jx_1+a)+2b)}{(x_j-x_1)^2}
\]
on the new short curve, where \(x_j\) denotes the abscissa of the \(j\)-fold multiple. The denominators cannot vanish in the indicated range from \(j=2\) through \(263\). Apply the character signs and the squared labels to the products of \(F(q_i)^{-4}\). In the order of the primes of Lemma~\ref{res10}, raising to \((\ell-1)/23\) gives
\[
 21214078557,\qquad 1,\qquad 281417290625 .
\]
Only the pattern of triviality is invariant under all the choices. The second implementation also uses the other square root of \(13\). Its vanishing tests for \(z\epsilon^i\) yield respectively the empty set, \(\{17\}\) and \(\{4\}\), confirming the slope used in Theorem~\ref{full10}.

\subsection{Residue tests and the order beyond the first derivative}
The following consequences separate the computation of two residues from the determination of class group orders. They require the hypotheses of Theorem~\ref{both11} throughout.
\begin{corollary}[Residue tests without extracting a cube root]\label{twores11}
In Theorem~\ref{both11}, two suitably chosen degree-one prime ideals of a finite auxiliary field determine the two coordinates of \(\beta\) by power residues, using the original unit \(\eta^\circ\) also at three. With only the triviality of each power residue available, \(p+1\) such tests suffice to distinguish zero and all projective directions.
\end{corollary}
\begin{proof}
Write \(H_f\) for the ring class field of conductor \(f\) and take \(L=H_f(\mu_{p^2})\), which contains \(D\) and is abelian over \(M\) since it is abelian over \(K\). The negative-sign space \(E\) of \(p\)-units of \(R\) modulo powers has dimension two. Indeed its valuation image has dimension one by \(p\nmid h_R\), and the negative ordinary units give one further dimension. The ordinary unit has nonzero second coordinate by the Fermat quotient hypothesis, and a class of valuation prime to \(p\) has nonzero first coordinate. The coordinate map of Theorem~\ref{both11} therefore identifies it with \(\F_p^2\).

Restriction embeds \(E\) into \(L^\times/L^{\times p}\). Restriction to \(M\) is injective by the norm and degree two. If a nontrivial class of \(M\) became a power in \(L\), adjoining one root would give a degree-\(p\) extension of \(M\) by irreducibility of a binomial of prime degree. Indeed, for a root \(\alpha\) with \(\alpha^p=a\), the norm identity \(N(\alpha)^p=a^{[M(\alpha):M]}\) forces the degree to be divisible by \(p\). This subextension would be Galois since \(L/M\) is abelian. It would contain \(\mu_p\), impossible since \([M(\mu_p):M]=p-1\) by unramifiedness of \(M\) at \(p\).

By Kummer theory \(\Gal(L(\sqrt[p]{E})/L)=\operatorname{Hom}(E,\mu_p)\). Each character occurs as Frobenius at infinitely many degree-one primes \(\mathfrak l\) of \(L\) by Chebotarev, since prime ideals of higher residue degree have density zero. Outside the bad primes, with \(\ell=N\mathfrak l\), the character on \(\beta\) is its residue raised to \((\ell-1)/p\), using arithmetic Frobenius. For \(p>3\) evaluate this on the derivative of \(\eta^\circ\). For \(p=3\), norm one gives the exact identity
\[
 \mathcal D_2(\eta^\flat)=
 (h\eta^\flat)(h^2\eta^\flat)^4
 =(\eta^\flat)^{-1}(h^2\eta^\flat)^3 .
\]
Consequently the desired character value at three is
\[
 (\eta^\circ)^{-(\ell-1)/9}\pmod{\mathfrak l}
\]
since \(\ell\equiv1\bmod9\). Take the two dual coordinate characters with a fixed primitive root of unity. Alternatively choose one nontrivial character for each kernel line in \(E\). Then zero gives triviality everywhere and a nonzero vector gives triviality exactly on the test whose kernel is its span.
\end{proof}

When both coordinates vanish the projective test alone gives no value at the next precision. One can still recover the order by a finite sequence of exact factorizations in \(D\).
\begin{corollary}[The reflection quotient by successive roots]\label{rootindex11}
Under the hypotheses of Theorem~\ref{both11}, for a nontorsion unit \(z\) of \(D\), write \(e_D(z)=\max\{a\ge0:z\in D^{\times p^a}\}\). Interpret \(\delta=h-1\) multiplicatively, so \(\delta z=(hz)/z\). Then
\[
 \log_p\#(A_p(B)/\langle P\rangle)=
 \sum_{i=0}^{(p-3)/2} e_D(\delta^{2i}\eta^\circ)
 -\mathbf 1_{\{p=3\}}.
\]
In particular at three the order of this quotient is \(3^{e_D(\eta^\circ)-1}\).
\end{corollary}
\begin{proof}
The lattice \(V\) is saturated in \(U_D\) as the simultaneous kernel of the norm and \(1+\tau\) with torsion-free targets. Any root in \(D\) of an ordinary unit is an ordinary unit. Since the roots of unity in \(D\) have order prime to \(p\), taking \(p^a\)-th roots of an element of \(V\) is equivalent to divisibility by \(p^a\) in \((V)_p\). Let \(s=(p-1)/2\), \(k=\log_p\#(A_p(B)/\langle P\rangle)\) and \(e=\mathbf 1_{\{p=3\}}\). The index formula gives uniformizer valuation \(1+2k+2se\) for \(\eta^\circ\) in the rank-one \(\Z_p[\zeta_p]\)-lattice, where \(\delta\) is a uniformizer and \(p\) has valuation \(2s\). Thus every unit used is nontorsion, and
\[
 e_D(\delta^{2i}\eta^\circ)=
 e+\left\lfloor\frac{k+i}{s}\right\rfloor,\qquad 0\le i<s .
\]
The sum of the floors is \(k\), by division with remainder, and \(se=e\).
\end{proof}

\begin{corollary}[One extra valuation for the full order]\label{rootorder11}
Keep \(s,k\) from the preceding proof. Let \(i_*\) be the unique integer in \([0,s-1]\) with \(s\mid k+i_*\). Put \(a_*=e_D(\delta^{2i_*}\eta^\circ)\) and take the unique \(p^{a_*}\)-th root \(z_*\) of \(\delta^{2i_*}\eta^\circ\) in \(D\). Its uniformizer valuation in \((V)_p\) is exactly one. The derivative \(\mathcal D_2(z_*)\) descends to a nonzero class \(\beta_*\) of \(p\)-units of \(R\) modulo powers. If \(m_*=v_1(\beta_*)\bmod p\), then
\[
 \#\langle P\rangle=p^{\mathbf 1_{\{m_*=0\}}},
 \qquad
 \# A_p(B)=p^{k+\mathbf 1_{\{m_*=0\}}}.
\]
In particular \(\# A_p(D)=p\,\# A_p(B)^2/\#\langle P\rangle\).
\end{corollary}
\begin{proof}
The uniformizer valuation is \(1+2k+2se+2i_*-2sa_*=1\) by the proof of Corollary~\ref{rootindex11}. Indeed write  \(z_*=\delta\gamma\) in \((V)_p\), possible by the uniformizer valuation, with \(\gamma\notin\delta(V)_p\). The second Hilbert 90 step of Proposition~\ref{deriv10} gives \(\gamma=\delta\xi\) with \(\xi\) a negative-sign \(p\)-unit after tensoring. This argument needs no assumption on the \(c\)-sign of \(z_*\), since \(\gamma\) already lies in the ordinary norm-zero lattice. Then \(\beta_*=2N_{D/M}\xi\bmod p\) by the second-difference identity, and the argument in Theorem~\ref{both11} shows that this class cannot vanish, since the uniformizer valuation is one. If \(m_*\ne0\) the divisor of \(\xi\) kills the ramified class, forcing \(P=0\). Conversely, if \(P=0\), then \(I=1\) by Lemma~\ref{ambig11}. If also \(m_*=0\), subtract a negative-sign \(p\)-unit of \(M\) from \(\xi\) to clear the valuations. The resulting ordinary unit has norm in \(p(U_M)_p\), so subtracting a further ordinary unit of \(M\) yields \(\gamma\in\delta(V)_p\), a contradiction. Finally \(pP=0\) since the prime of \(R\) extends to the \(p\)-th power of the chosen prime and \(p\nmid h_R\).
The formula for \(D\) is Theorem~\ref{dihedral9} at level two.
\end{proof}
The maxima in Corollary~\ref{rootindex11} can be found by testing for a linear factor of \(X^p-z\) in \(D[X]\) and iterating on its root until no such factor exists. Finiteness follows from the ordinary unit lattice and nontorsion. This order calculation supplies neither a time bound nor a higher projective coefficient, and was not needed for the numerical test at \(23\).

\subsection{Recovering the ray data at arbitrary precision}\label{rayproof12}
We prove Theorem~\ref{refnow12}. For a local multiplicative group we use its pro-\(p\) completion, and we write such groups additively in module arguments. For an involution, taking either sign is exact, as \(2\) is a unit. Put \(C_q=\Gal(D(q)/M)\), generated by \(h_q\), and \(\Lambda_q=\Z_p[C_q]\). Throughout this proof a superscript \(+\) or \(-\) by itself refers to \(c\), not to \(\tau\). Write \(\mathfrak m=(p,W)\) in \(\mathcal R\). The ring \(\Lambda_q\) is local, since it is finite over \(\Z_p\) and reduces modulo \(p\) to \(\F_p[h_q]/(h_q-1)^q\). Thus \(h_q+1\) is invertible. The equation \(h_q^q=1\), after clearing the denominator in \(h_q=(1+t)/(1-t)\), gives
\[
 \Lambda_q=\Z_p[[t]]/(tN_q(t^2))
    =\mathcal R/(WN_q)\ \oplus\ t\mathcal S_q .
\]
Indeed the polynomial \(tN_q(t^2)\) is monic of degree \(q\), reducing to \(t^q\), and either substitution gives the inverse of the other. The two summands have positive and negative sign for inversion of \(h_q\). We use power series division and unique factorization as in \cite[Section~2.2]{sharpmod12}.

\begin{lemma}[A basis and two local coordinates]\label{reg12}
There is a compatible generator \(e_q\) of \(Y_{D(q)}^{\tau=-1}\) over \(\Lambda_q\), freely generating and satisfying \(ce_q=-e_q\). In the basis \(t e_q\) of its \(c\)-fixed part, the classes \(-\Delta_q(u_q)\) and \(\Delta_q(v_q)/2\) give the coordinates and constants of Theorem~\ref{refnow12}.
\end{lemma}
\begin{proof}
In the free pro-\(p\) group on \(x_1,y_1,v=y_2y_1^{-1}\) of Proposition~\ref{quadraticseries}, take the kernel of the map sending \(y_1\) to \(h_q\) and \(x_1,v\) to one. Its abelianization is \(Y_{D(q)}\) by the Galois closure argument in Lemma~\ref{jet8}. It is free over \(\Z_p\) on the \(q\) translates of each of \(x_1,v\) and the single element \(y_1^q\). For generation, move all \(y_1\)-powers to the right in finite words, then use density and closedness of the finitely generated image. For independence map the free group to
\(\Lambda_q^2\rtimes\Z_p\), sending \(x_1,v\) to the two basis vectors and \(y_1\) to \(1\) in the last factor acting by \(h_q\). The kernel under consideration maps into the abelian subgroup \(\Lambda_q^2\times q\Z_p\), where the images are visibly independent.

The actions of \(\tau,c\) on this abelianization commute. They preserve the kernel and act on \(h_q\) by identity and inversion, respectively. The coinvariants by \(h_q\) map isomorphically onto the kernel of \(Y_M\to C_q\), since the three surviving basis elements map to \(x_1,v,qy_1\) in additive notation. On this kernel the negative \(\tau\)-part is generated by \(v\), with \(c\) acting by negation. Indeed \(\tau v=-v\), \(\tau x_1=x_1\) and \(\tau(qy_1)=qy_1+qv\) in the abelianization. Already upstairs \(\tau v=-v\). Nakayama's lemma gives generation of the negative part by \(v\), with freeness by the independence just proved. Consequently \(e_q=(v-cv)/2\) is also a basis, since it agrees with \(v\) on coinvariants. These choices commute with norms, which correspond to the maps induced by subgroup inclusion. Extension of ideles from \(B(q)\) and norm have composites \(2\) and \(1+c\), giving the identification asserted before Theorem~\ref{refnow12}.

Let \(L_q\) be the first completion of \(B(q)\) at \(p\), and \(E_q\) the completion of \(D(q)\) above it. Then \(E_q/M_{w_1}\) is totally ramified of degree \(q\) and \(E_q/L_q\) unramified quadratic, by Proposition~\ref{signs9}. For
\(\mathcal U_q=(E_q^\times)^{\wedge p}\), the local norm identifies
\[
 \mathcal U_q/t\mathcal U_q
 \simeq
 \ker\big((M_{w_1}^\times)^{\wedge p}\longrightarrow C_q\big).
\]
This is local reciprocity and Hilbert 90. To pass to completions, write a local multiplicative group as its units times the discrete valuation group. The unit group modulo its prime-to-\(p\) torsion is already pro-\(p\), and the norm multiplies the valuation by one. A norm-zero element in the completion thus has valuation zero, and its representative can be made norm one by a residue root of unity, since \(q\) is prime to the residue group order. The norm image has the asserted finite index by reciprocity.

Since conjugation inverts \(C_q\), every fixed element downstairs is a norm of a fixed element upstairs by projection. The same argument applies between any two layers. For compatible lifts, first take a fixed norm preimage at
one level and repeat the same argument to lift it to the next.
Thus the two local norm lifts exist compatibly, with \(\mathcal U_q^+=(L_q^\times)^{\wedge p}\) by degree two. Their valuations are zero and one. For actual representatives with the given norms, adjust the residue roots of unity by the inverse of the \(q\)-power map. The negative sign of the local norm image is generated by the \(q\)-fold multiple of the trace-zero unit direction mapping to \(y\), since that direction maps isomorphically to the anticyclotomic \(\Z_p\) by the base assumptions. Let \(\omega_q\) be the extension of that unit from \(M_{w_1}\). It is fixed by \(h_q\). As \(t\) interchanges signs, we obtain
\[
 \mathcal U_q^-=\Z_p\omega_q+t\mathcal U_q^+,\qquad
 \mathcal U_q^+/W\mathcal U_q^+\simeq(\Q_p^\times)^{\wedge p}.
\]
In fact \(t\mathcal U_q^-=W\mathcal U_q^+\). Nakayama and the two norm lifts show that
\(\mathcal U_q^+\) is generated by \(u_q,v_q\) over \(\mathcal R/(WN_q)\). It is free on these generators, since the two sides have equal \(\Z_p\)-rank \(q+1\) and the source is torsion free.

The local classes have compatible coordinates in \(t\mathcal S_q e_q\). To lift them to \(\mathcal R\), note that \(N_q\) divides \(N_{pq}\) by factoring the difference of the \(pq\)-th powers of \(1+t\) and \(1-t\). Also \(N_q\in\mathfrak m^a\) since
\[
 v_p\binom{q}{2j+1}\ge a-v_p(2j+1),\qquad v_p(2j+1)\le j .
\]
The second inequality follows from \(2j+1\le3^j\) for \(j\ge0\). The compatible cosets have a unique common lift by compactness and separation. This defines \(\mathcal F,\mathcal G\).

To calculate their constants use the quotient with kernel \(A_n/\mathfrak a^2 A_n\) over \(MK_n\) from Proposition~\ref{sharp8}. The kernel over \(D(q)\) is abelian, generated by \(x_1,v,z=[y_1,v]\), each of order \(q\), with \(x_1,z\) central. In this quotient \(x_2=x_1 z^b,\ u_1=z^d,\ u_2=z^{-d}\), where \(u_i\) here denotes the uniformizer word from Proposition~\ref{quadraticseries}. These assertions follow from \(S=0,T^2=0\) and the two free coordinates \(1,T\) modulo \(q\). In particular \(t e_q\) maps to \(z/2\) additively, since \(e_q\) agrees with \(v\) modulo \(t\) and \(Tv=z\). The local decomposition groups over \(M\) are abelian, so reciprocity may first take the local norm to \(M\). Consequently \(-\Delta_q(u_q)\) maps to \(bz\), and \(\Delta_q(v_q)/2\) maps to \(dz\). This gives the two constants modulo \(q\), and hence in \(\Z_p\) at all levels. For \(q\ge p\) the symbols \(u_q,v_q\) for the local lifts are distinct from the level-independent words \(u_1,u_2\).
\end{proof}

The preceding computation uses abelian ray data, which can be truncated at a finite modulus for every fixed precision \(p^k\). For example, at each prime of \(B(q)\) above \(p\), the conductor exponent \((k+1)q\) suffices for \(Y_{B(q)}/p^k\). Indeed the logarithm and exponential are inverse on the units of depth \(q\) and the corresponding additive ideal, as \(q>q/(p-1)\). The terms after the first in the two series have strictly higher valuation there by \(v_p(i!),v_p(i)\le(i-1)/(p-1)\). Division by \(p^k\) takes depth \((k+1)q\) into depth \(q\). Thus these deeper units are \(p^k\)-th powers. The action of \(W\) may be computed by extension to \(D(q)\), applying \(t^2\), and returning by half the norm. A basis at finite precision can be chosen by testing the image modulo \((p,W)\). This procedure requires the ray group and the indicated correspondences. It is not a complexity estimate.

\begin{lemma}[The obstruction to a norm]\label{link12}
Write \(J(q)=A_p(B(q))/\langle P(q)\rangle\), and let \(J(q)[W]\) denote the kernel of multiplication by \(W\). Put
\[
 \mathcal K_q=\{(m,j)\in\Z_p^2: dm-bj\in q\Z_p\}.
\]
The three group presentations of Theorem~\ref{refnow12} hold. Moreover
\[
 \mathcal L_q\subseteq\mathcal K_q,\qquad
 \mathcal K_q/\mathcal L_q\simeq J(q)[W],\qquad
 \#J(q)[W]=p^{\min(a,v_p(b),v_p(d))}.
\]
Here \(v_p(0)=+\infty\). In particular \([\Z_p^2:\mathcal L_q]=q\).
\end{lemma}
\begin{proof}
The positive \(\tau\)-sign of \(A_p(D(q))\) vanishes. Indeed the subfield fixed by \(\tau\) is a cyclic \(p\)-extension of \(K\) totally ramified at its single prime above \(p\) and unramified elsewhere. The Galois group of its Hilbert \(p\)-class field over \(K\) is generated by a single inertia group and its conjugates, since \(A_p(K)=0\). That inertia group maps isomorphically to the cyclic quotient. The Frattini quotient thus has at most one generator, so the entire group is cyclic and equals inertia. Extension and norm for the quadratic step prove the claim.

At the two primes of \(D(q)\) use the pair of opposite local classes as in \(\Delta_q\), now on all of \(\mathcal U_q\). This accounts for the full negative \(\tau\)-part since two is invertible. The image of the local units therefore generates all the relations for the ordinary class group in \(\Lambda_q e_q\). We determine the images explicitly. In \(\mathcal U_q^+\) the units are generated over \(\mathcal R\) by \(u_q,Wv_q\), since the valuation of \(r(W)v_q\) is \(r(0)\), as \(W\) kills the valuation quotient. The minus sign consists of units, generated by \(tu_q,tv_q,\omega_q\). The \(\omega_q\)-pair gives a generator of the norm ideal in \(\Lambda_q e_q\). Indeed the extension of a base idele corresponds to transfer, given for the element \(y_i\) generating the cyclic quotient by \(y_i^q\). Their difference in the kernel abelianization is, up to sign,
\[
 y_2^q y_1^{-q}=(1+h_q+\cdots+h_q^{q-1})v
             =(1-t)^{1-q}N_q(W)e_q .
\]
The middle term uses additive module notation. The last identity follows by summing a geometric progression and using that \(e_q-v\) is a multiple of \(t\), killed by the norm. Thus the negative \(c\)-part has relations \(N_q,W\mathcal F,W\mathcal G\) on \(e_q\), and the positive \(c\)-part has relations \(N_q,\mathcal F,W\mathcal G\) on \(t e_q\). The local element \(v_q\) has valuation one. In the ordinary group the opposite prime class is the negative of the first, so half their difference is \(P(q)\) under arithmetic reciprocity. Its coordinate is \(\mathcal G\). This proves all three presentations.

For the lattice statement, the first valuation on the negative \(\tau\)-part of the \(p\)-units of \(R\) is onto \(\Z_p\) because \(p\nmid h_R\), and the logarithm coordinate on the ordinary units is onto by the unit hypothesis. Both ranks are one after taking the respective quotient and kernel. This identifies the full lattice with \(\Z_p^2\). Put
\(\mathcal I_q=(\mathcal F,\mathcal G)\mathcal S_q\).
Ray reciprocity over \(B(q)\) gives the exact sequence
\[
 \big(\mathcal O_{B(q)}[1/p]^\times\otimes\Z_p\big)^{\tau=-1}
 \longrightarrow\mathcal U_q^+\xrightarrow{\ \Delta_q\ }
 \mathcal S_q\longrightarrow J(q)\longrightarrow0 .
\]
Indeed before taking signs, quotienting by local units yields the ordinary class group, and quotienting further by uniformizers kills precisely the prime classes. At the local term the kernel consists of the completed \(p\)-unit images. To see this, first realize the prescribed valuations of a kernel element by a \(p\)-unit after tensoring the divisor sequence with \(\Z_p\), since those valuations map to zero in the ordinary \(p\)-class group. Subtract it and use exactness on local units, where the closure of global units is their \(\Z_p\)-span by finite generation and compactness. Projection to opposite pairs identifies the local term with \(\mathcal U_q^+\).

Now pass to quotients modulo \(W\). By the local norm calculation of Lemma~\ref{reg12}, the map from the \(p\)-unit term becomes exactly the norm in the definition of \(\mathcal L_q\). The reason is that there is just one totally ramified prime above each prime of \(R\), and the norm into \(M_{w_1}\) of an element fixed by \(c\) is its norm into \(\Q_p\). In the coordinates of Theorem~\ref{refnow12}, the first local component of a norm with coordinates \((m,j)\) is \(p^m(1+p)^{2j}\) in the pro-\(p\) completion. The factor two is required by the second-place Fermat quotient in Theorem~\ref{both11}. Right exactness gives
\[
 \Z_p^2/\mathcal L_q\simeq\mathcal I_q/W\mathcal I_q,
 \qquad (m,j)\longmapsto 2(m\mathcal G-j\mathcal F).
\]
Multiplication by \(W\) is injective on \(\mathcal S_q\) since \(N_q(0)=q\ne0\). The exact kernel and cokernel sequence for this multiplication on
\(0\to\mathcal I_q\to\mathcal S_q\to J(q)\to0\) yields
\[
 0\longrightarrow J(q)[W]\longrightarrow
 \mathcal I_q/W\mathcal I_q\longrightarrow \Z_p/q\Z_p
 \longrightarrow J(q)/WJ(q)\longrightarrow0 .
\]
The middle arrow sends the indicated pair to \(4(dm-bj)\bmod q\). The two end groups have equal order by finiteness of \(J(q)\), and the last one is \(\Z_p/(q,b,d)\). This proves the lemma.
\end{proof}

\begin{lemma}[Two coefficient estimates]\label{coef12}
For an integer \(s\ge1\) and \(b'\in\{0,1\}\), let
\[
 \delta_{b'}(s)=\max\{i\in\Z_{\ge0}:p^i\le 2s+2b'-1\}.
\]
Put \(Q_q=(N_q-q)/W\) as a polynomial, with \(q=p^a\).
If \(Z\) is any quotient ring of \(\mathcal R\) in which
\(W^s\in pZ\), then
\[
 N_q\in p^{(a-\delta_0(s))_+}Z,\qquad
 Q_q\in p^{(a-\delta_1(s))_+}Z .
\]
In particular these estimates do not require that \(p\) act injectively.
\end{lemma}
\begin{proof}
For \(1\le i\le p^a\) one has
\[
 v_p\binom{p^a}{i}=a-v_p(i).
\]
Indeed \(\binom{p^a-1}{i-1}\) is a unit by reducing
\((1+X)^{p^a-1}\) to \((1+X^{p^a})/(1+X)\) modulo \(p\).
For \(b'=0,1\) consider the terms
\(\binom q{2j+1}W^{j-b'}\) with \(b'\le j\le(q-1)/2\).
Set \(u=\lfloor(j-b')/s\rfloor\). The power of \(W\) belongs to
\(p^u Z\), and
\[
 2j+1\le 2s(u+1)+2b'-1
 \le (2u+1)(2s+2b'-1)
 \le p^u(2s+2b'-1)
 <p^{u+\delta_{b'}(s)+1}.
\]
Here \(2u+1\le 3^u\) and \(p\) is odd. Thus \(v_p(2j+1)\le
u+\delta_{b'}(s)\), giving the asserted divisibility term by term.
\end{proof}

For every ideal \(I\subseteq\mathcal R\) with finite quotient define
\[
 h(I)=\min\{i\ge0:p^i\in I\},\qquad
 r(I)=\dim_{\F_p}\mathcal R/(p,I).
\]
Both numbers are zero for the unit ideal. Reduction modulo \(p\)
gives the ideal \((W^{r(I)})\) in \(\F_p[[W]]\), by the description
of ideals in a discrete valuation ring. When \(I\ne\mathcal R\),
Lemma~\ref{coef12} therefore applies to \(Z=\mathcal R/I\)
with \(s=r(I)\).

\begin{proof}[Proof of Theorem~\ref{refnow12}]
The pair \(\mathcal F,\mathcal G\) cannot vanish identically since \(J(q)\) is finite and \(\mathcal S_q\) has positive rank. No irreducible factor of \(N_q\) divides their gcd \(H\), since such a factor is distinguished up to a unit and would give \(J(q)\) an infinite quotient. Thus \(H\) is regular in \(\mathcal S_q\) by unique factorization. Cancelling it in the criterion given by Lemma~\ref{link12} shows that \((m,j)\in\mathcal L_q\) precisely when there exist lifts \(M_1,J_1\in\mathcal R\) with constant terms \(m,j\) satisfying
\[
 M_1g-J_1f\in(N_q).
\]
In fact the freedom to change the lifts by multiples of \(W\) gives exactly the correction ideal \(W(f,g)\). Membership for every \(q\) is equivalent to solvability of \(M_1g=J_1f\) in \(\mathcal R\), by nested compactness and \(N_q\in\mathfrak m^a\). The exact solutions are \((M_1,J_1)=u(f,g)\) by coprimality, also if one entry is zero. The two constants cannot both vanish since that would give a common factor \(W\). Taking constant terms proves the intersection formula. If \((b,d)\ne(0,0)\), then \(H(0)\ne0\) and the slope follows from Lemma~\ref{reg12}.

Write \(I=(f,g)\). Its quotient is finite. Indeed \(\mathcal R\)
is a two-dimensional local unique factorization domain, and a proper
nonzero ideal with no common irreducible factor is contained in no
height-one prime. Its radical is therefore \(\mathfrak m\). It contains
powers of both \(p,W\), hence \(\mathfrak m^C\) for some \(C\ge0\).
Evaluation at zero gives \(h(I)\ge\sigma\). When \(\sigma=0\),
\(I\) is the unit ideal. Thus the threshold in the statement is
\[
 a_{\mathrm n}=
 \begin{cases}
 1&\sigma=0,\\
 h(I)+\max\{\sigma,\delta_1(r(I))\}&\sigma>0 .
 \end{cases}
\]
We show that the lattice formula holds for all \(a\ge a_{\mathrm n}\)
and give an exact test also at the smaller levels.

At fixed \(a\ge1\), the formula for every completion of \(\mathbf v\)
is equivalent to \(\mathcal L_q\subseteq p^\sigma\Z_p^2\).
In fact, under this inclusion, subtract the first coordinate along
\(\mathbf v\), using the common line already proved. The remaining
lattice on the second axis has index \(p^{a-\sigma}\) there by
Lemma~\ref{link12}. Conversely, if the formula holds for all
completions, use \(\mathbf w\) and \(\mathbf w+\mathbf v\).
Subtraction gives \(p^{a-\sigma}\mathbf v\in\mathcal L_q\),
forcing \(a-\sigma\ge\sigma\) by the formula in the first basis.
This proves the inclusion and settles \(\sigma=0\).

For every \(a\ge1\) we have the exact criterion
\[
 \mathcal L_q\subseteq p^\sigma\Z_p^2
 \quad\Longleftrightarrow\quad
 I\cap(N_q)\subseteq(p^\sigma,W)I .
\]
Indeed represent an element of the intersection by \(M_1g-J_1f\).
Its constants \((M_1(0),J_1(0))\) belong to \(\mathcal L_q\).
If both constants are divisible by \(p^\sigma\), the element belongs
to the ideal on the right. Conversely membership in that ideal gives
one representation with both constants divisible by \(p^\sigma\).
Any two representations differ by an exact solution, whose constants
are in \(p^\sigma\Z_p\mathbf v\). This proves both implications.
The test can be made in the finite quotient by \((p^\sigma,W)I\)
by intersecting the images of the two ideals there, since
\((p^\sigma,W)I\subseteq I\).

Suppose \(\sigma>0\) and \(a\ge a_{\mathrm n}\). Lemma~\ref{coef12}
gives \(Q_q\in I\), as \(a-\delta_1(r(I))\ge h(I)\).
Also \(q\in p^\sigma I\). Thus \(N_q=q+WQ_q\in(p^\sigma,W)I\).
Alternatively \(a\ge C+\sigma\) suffices by
\(N_q\in\mathfrak m^a\subseteq\mathfrak m^\sigma I\).
This proves Theorem~\ref{refnow12}.
\end{proof}

\begin{example}[A sharp bound for the norm presentation]\label{normsharp12}
The bound \(a_{\mathrm n}\) can be exact for the abstract relation defining
the lattice. For coprime \(f,g\) giving a finite quotient by \(I\),
take all constant pairs of solutions of \(M_1g-J_1f\in(N_q)\).
This lattice still has index \(q\). Indeed its quotient in \(\Z_p^2\)
is the image ideal of \(I\) in \(\mathcal S_q\) modulo its product
by \(W\), and the kernel and cokernel argument of Lemma~\ref{link12}
applies since \(\mathcal R/(N_q,I)\) is finite. The intersection and
the criterion above thus apply to these abstract pairs as well.

Let \(\sigma,d'\ge1\), set \(r'=(p^{d'}-1)/2\) and take
\(f=p^\sigma,\ g=W^{r'}\). Then \(h(I)=\sigma,\ r(I)=r'\) and
\(a_{\mathrm n}=\sigma+\max(\sigma,d')\).
If \(d'\le\sigma\), the index forces \(a\ge2\sigma\) for the inclusion.
If \(d'>\sigma\), take \(a=d'+\sigma-1\).
By the binomial calculation in Lemma~\ref{coef12}, the coefficients of
\(N_q\) below degree \(r'\) are divisible by \(p^\sigma\), whereas
the coefficient at degree \(r'\) has valuation \(\sigma-1\).
Thus \(N_q\in I\) but \(N_q\notin(p^\sigma,W)I\), since every element
of the latter ideal has coefficient at degree \(r'\) divisible by
\(p^\sigma\). In each case the preceding level fails. No arithmetic
realization of these pairs is asserted.
\end{example}

Returning to the arithmetic case, put \(\mathbf v=(v_1',v_2')\), \(\mathbf w=(w_1',w_2')\). The first projection of \(\mathcal L_q\) is \(\#\langle P(q)\rangle\Z_p\). Indeed the divisor of each negative \(p\)-unit at the two primes is a multiple of their difference, whose class is twice \(P(q)\), and any multiple killing this class occurs by the tensored divisor sequence. Thus for \(a\ge a_{\mathrm n}\)
\[
 \ell(\langle P(q)\rangle)=
 \min\{\sigma+v_p(v_1'),\,a-\sigma+v_p(w_1')\}.
\]
It stabilizes if \(v_1'\ne0\), and is \(a-\sigma\) otherwise. If either \(b\) or \(d\) is a unit, Lemma~\ref{link12} already gives \(\mathcal L_q=\mathcal K_q\) for every \(a\), with ramified order \(p^{\min(a,v_p(b))}\).

For example, when \(b\) is a unit choose any principalization \(\alpha\) of the \(l\)-th power of the first prime in \(B(q)\), with \(p\nmid l\), possible by Theorem~\ref{dihedral9} and Proposition~\ref{signs9}. Write \(w=N_{B(q)/R}\alpha\), and \(w_2\) for its second local component. Applying the norm lattice formula to \(\alpha/\tau\alpha\) gives
\[
 \frac{d}{b}\equiv-\frac{\log_p(w_2)}{l\log_p(1+p)}\pmod {q}.
\]
Indeed the valuation is \(l\) and the first local unit part is \(\pm w_2^{-2}\). For arbitrary \(b,d\), if \(r=\min(v_p(b),v_p(d))<a\), division of the two ray constants by \(p^r\) determines the primitive direction modulo \(p^{a-r}\). The coefficients referred to here are \(b,d\) to higher \(p\)-adic precision. No identification of all higher Taylor coefficients of \(f_0,g_0\) with those of \(\mathcal F,\mathcal G\) is asserted.

\subsection{The first layer and eventual Smith exponents}
At the first nontrivial layer the scalar ring is a discrete valuation ring. To specify the additive groups, for integers \(e>0,\ L\ge0\) write \(L=eu+r\), \(0\le r<e\), and define
\[
 \mathcal D(e,L)=(\Z/p^{u+1}\Z)^r\oplus(\Z/p^u\Z)^{e-r}.
\]

\begin{corollary}[First elementary divisors and the divided direction]\label{depth12}
Put \(s=(p-1)/2\), \(k=\ell(J(p))\), and \(\varepsilon=\ell(\langle P(p)\rangle)\in\{0,1\}\). Then
\[
\begin{aligned}
 J(p)&\simeq\mathcal D(s,k),\qquad
 A_p(B(p))\simeq\mathcal D(s,k+\varepsilon),\\
 A_p(D(p))^{c=-1}&\simeq\mathcal D(s,k+1),\\
 A_p(D(p))&\simeq\mathcal D(p-1,2k+1+\varepsilon).
\end{aligned}
\]
If \(\varepsilon=1\), \(P(p)\) spans the last nonzero \(W\)-power of the reflection module. Let \(F_p^\dagger,G_p^\dagger\) be the reductions of the two local coordinates in \(\mathcal S_p\) divided there by \(W^k\). Then \(\mathcal L_p\bmod p\) is the line generated by \((F_p^\dagger,G_p^\dagger)\bmod W\), even when \(b\equiv d\equiv0\bmod p\). This direction is also the pair of coordinates of the nonzero derivative \(\beta_*\) in Corollary~\ref{rootorder11}.
\end{corollary}
\begin{proof}
The polynomial \(N_p\) is Eisenstein of degree \(s\) with uniformizer \(W\) in the quotient. Its nonleading coefficients are divisible by \(p\), and its constant is \(p\). Thus \((\mathcal F,\mathcal G)\mathcal S_p=(W^k)\), and the negative sign has length \(k+1\). The positive sign has length \(k+\varepsilon\) by definition. Its last nonzero power is its full \(W\)-kernel, containing \(P(p)\). On the full group the presentation is cyclic over \(\Z_p[[t]]/(N_p(t^2))\) by the proof of Lemma~\ref{link12}, with Eisenstein degree \(2s\). In a totally ramified discrete valuation ring of degree \(e\) with uniformizer \(\pi\), the quotient modulo \(\pi^L\) has successive \(p\)-power layers of dimensions \(\min(e,\max(0,L-ei))\), \(i\ge0\), because \(p\) has valuation \(e\). This gives exactly the stated additive groups.

The description of \(\mathcal I_p/W\mathcal I_p\) in Lemma~\ref{link12} gives the direction by division in this ring before reducing to the residue field. For the second description, the proof of Corollary~\ref{rootorder11} gives \(\beta_*=2N_{D/M}\xi\bmod p\) for a negative \(\tau\)-sign \(p\)-unit in the tensor product over \(D=D(p)\). The norm down to \(M\) is \(c\)-fixed. Replacing \(\xi\) by its \(c\)-positive projection therefore leaves the norm unchanged. The projection descends by degree two to \(B(p)\), and on that subfield the norm is the one to \(R\). Thus the two coordinates belong to \(\mathcal L_p\bmod p\), and nonvanishing and index \(p\) give equality of lines.
\end{proof}

This use of division is internal to \(\mathcal S_p\). It need not give the direction obtained by dividing \(b,d\) by their common power of \(p\). For instance the abstract pair \(p,W\) at \(p=5\) has constant direction \((1,0)\) after division by \(p\), whereas its direction after division in \(\mathcal S_5\) is \((0,1)\), since \(p\) has \(W\)-valuation two. This is an example about the presentations, without an assertion that the pair occurs for a number field.

At an arbitrary fixed layer use the power basis of \(\mathcal S_q\) and concatenate the matrices of multiplication by the two stated relations. Their cokernel is the required group. One may increase the ray precision until the reduction of this matrix modulo \(p^k\) has no zero Smith entry. This must occur since the group is finite, and the resulting exponents are exact since reduction replaces every exponent \(e\) by \(\min(e,k)\). We next give a formula requiring a single fixed free matrix for the growing exponents, once the full series are given.

\begin{proposition}[Eventual elementary divisors in each sign]\label{smith12}
Let \(\mathfrak b\) be any nonzero ideal of \(\mathcal R\)
with \(\mathcal R/(N_q,\mathfrak b)\) finite for every \(q=p^a\),
\(a\ge1\). This includes each of the three ideals generated by the
pairs in Theorem~\ref{refnow12}. Write
\[
 \mathfrak b=p^\mu D_0\mathfrak b_0,\qquad \lambda=\deg D_0,
\]
where \(p^\mu D_0\) is a gcd up to a unit and \(D_0\) is distinguished,
possibly one. The quotient by \(\mathfrak b_0\) is finite. Put
\[
 \begin{aligned}
 h_0&=h(\mathfrak b_0),\qquad s_0=\lambda+r(\mathfrak b_0),\\
 k_0&=\min\{i\ge1:(p^i-1)/2\ge s_0\},\qquad
 a_* = k_0+\max(1,h_0)-1 .
 \end{aligned}
\]
Let \(E_1,\ldots,E_\lambda\) be the Smith exponents of multiplication
by \(N_{p^{a_*}}\) on \(\mathcal R/(D_0)\).
For every \(a\ge a_*\) form the list
\[
 \{\text{positive elementary divisor exponents of }\mathcal R/\mathfrak b_0\}
 \quad\sqcup\quad \{ E_i+a-a_*:1\le i\le\lambda\}.
\]
Pad with zeros to length \((p^a-1)/2\), then add \(\mu\) to every entry.
These are the elementary divisor exponents of
\(\mathcal R/(N_{p^a},\mathfrak b)\), allowing zeros for trivial factors.
\end{proposition}
\begin{proof}
The factorization exists by power series preparation and unique
factorization. The residual ideal \(\mathfrak b_0\) has finite
quotient by the radical argument in the proof of Theorem~\ref{refnow12}.
Write
\[
 Z_0=\mathcal R/(D_0\mathfrak b_0),\qquad L_0=\mathcal R/(D_0).
\]
Multiplication by \(D_0\) identifies \(\mathcal R/\mathfrak b_0\)
with the kernel \(T_0\) of \(Z_0\to L_0\), which is the entire
additive torsion subgroup since \(L_0\) is free of rank \(\lambda\)
over \(\Z_p\). Modulo \(p\), \(D_0\) becomes \(W^\lambda\), so
\[
 Z_0/pZ_0=\F_p[[W]]/(W^{s_0}).
\]
If \(s_0=0\), \(D_0=1\) and \(\mathfrak b_0=\mathcal R\).
The assertion then just gives the quotient by \(p^\mu\) of the
free module \(\mathcal S_q\).

Suppose \(s_0>0\). Then \(k_0=1+\delta_0(s_0)\), since \(p^i\)
is odd. Lemma~\ref{coef12} with \(Z=Z_0\) gives
\[
 N_q Z_0\subseteq p^{\max(1,h_0)}Z_0 \qquad(a\ge a_*).
\]
Choose a splitting \(Z_0=T_0\oplus L_0\) as \(\Z_p\)-modules.
Since \(p^{h_0}T_0=0\), the displayed inclusion places the
entire image in the chosen free summand. Projection identifies this
image with \(N_qL_0\). Thus, as additive groups,
\[
 Z_0/N_q Z_0\simeq T_0\oplus (L_0/N_qL_0).
\]
This step controls the torsion component of the image even when
multiplication by \(W\) does not preserve the chosen splitting.
Both quotients are finite because the given quotient by
\((N_q,\mathfrak b)\) surjects onto \(Z_0/N_qZ_0\).

For \(\lambda>0\), set
\(A_q=\sum_{j=0}^{(q-1)/2}\binom q{2j}W^j\).
Taking odd terms in \((1+t)^{pq}=(A_q+tN_q)^p\), with \(W=t^2\),
gives
\[
 N_{pq}=N_q\sum_{j=0}^{(p-1)/2}\binom p{2j+1}
 A_q^{p-2j-1}W^j N_q^{2j}.
\]
In the local ring \(L_0\), \(N_q\in pL_0\) in the indicated range.
The first term of the sum is \(p A_q^{p-1}\) with \(A_q\) a unit,
and every later term belongs to \(p^2L_0\). Hence the sum is \(p\)
times a unit. All free exponents are positive at \(a_*\) and
increase by one at each step.

This proves the list when \(\mu=0\), including the padding since
the ambient ring \(\mathcal S_q\) has rank \((q-1)/2\).
Multiplying the full-rank image lattice of \(D_0\mathfrak b_0\)
inside \(\mathcal S_q\) by \(p^\mu\) increases every exponent by \(\mu\).
\end{proof}

If \(\lambda=0\) and \(\mathfrak m^{C_0}\subseteq\mathfrak b_0\),
one may also use \(a\ge\max(1,C_0)\) since \(N_q\in\mathfrak m^a\).
The thresholds depend on the actual ideal of series. A fixed-level
ray test alone does not certify that a common factor persists at
every higher level.

\begin{example}[Sharpness with a finite and a free part]\label{smithsharp12}
For arbitrary integers \(d',h'\ge1\) choose \(\lambda\ge0\) and
\(r'\ge1\) with \(s_0=\lambda+r'=(p^{d'}+1)/2\). Take
\[
 D_0=W^\lambda,\qquad \mathfrak b_0=(p^{h'},W^{r'}),\qquad \mu=0.
\]
All the quotients in Proposition~\ref{smith12} are finite. Indeed
\(W^{s_0}=0\) in \(Z_0\) and \(N_q\) has nonzero constant, so
multiplication by \(N_q\) is invertible after tensoring with \(\Q_p\).
Here \(h_0=h'\), \(k_0=d'+1\), and \(a_*=d'+h'\).
At the preceding level \(a=d'+h'-1\), the coefficient of
\(W^{s_0-1}\) in \(N_q\) has valuation \(h'-1\) and all lower
coefficients have valuation at least \(h'\) by Lemma~\ref{coef12}.
In particular \(N_q\in p^{h'}L_0\), so the same recurrence on \(L_0\)
already gives \(E_i-1\ge h'\) for every free exponent.

Extrapolating the stable list one step back would give \(r'\)
entries \(h'\) and \(\lambda\) entries at least \(h'\).
The resulting group modulo \(p^{h'}\) would have order
\(p^{h's_0}\). In fact
\[
 Z_0/p^{h'} Z_0\simeq(\Z/p^{h'}\Z)[W]/(W^{s_0}),
\]
where \(N_q\) generates the subgroup of order \(p\) spanned by
\(p^{h'-1}W^{s_0-1}\). The true order after both reductions is
\(p^{h's_0-1}\). Hence no smaller starting level works in this family,
including cases with both a nonzero torsion subgroup and positive
free rank. This sharpness is for the algebraic presentations.
It makes no claim of realization by the arithmetic towers.
\end{example}

The torsion component can also be seen in a two-generator presentation
with \(p=3\), \(D_0=W-3\), \(\mathfrak b_0=(W+3,3^{h'})\),
\(h'\ge1\) and \(\mu=0\). Here \(a_*=h'+1\). Put \(u=W-3\).
Division by \((W-3)(W+3)\) and the relation \(3^{h'}u=0\) give
\[
 Z_0=\Z_3\cdot1\oplus(\Z_3/3^{h'}\Z_3)\cdot u,\qquad Wu=-3u .
\]
Indeed \(3^{h'}u\) generates the same submodule over \(\Z_3\)
and over \(\mathcal R\) because \(W\) acts on \(u\) by a scalar.
Write \(c_q=N_q(3)\). Since \(N_3=W+3\) divides \(N_q\),
\(N_q(-3)=0\), and \(v_3(c_q)=a\) follows from \(N_3(3)=6\)
and the recurrence in Proposition~\ref{smith12}. The linear
remainder of \(N_q\) at the two roots gives
\[
 N_q\cdot1=c_q+(c_q/6)u,\qquad N_q u=0 .
\]
The relations have columns \((0,3^{h'})\) and \((c_q,c_q/6)\).
Their determinant and entry valuations give exponents
\((m',h'+a-m')\), where \(m'=\min(h',a-1)\).
At \(a=h'\) they are \(h'-1,h'+1\), whereas from \(h'+1\)
onward they are \(h',a\).

\medskip\noindent\textit{Finite checks of the bounds.}
The accompanying \texttt{norm12.py} checks the binomial test of
Example~\ref{normsharp12} at 108 parameter choices and the index
exclusion at 36 more. For the family
\(D_0=W^\lambda-p,\ \mathfrak b_0=(p^{h'},(W+p)^{r'})\)
the file \texttt{threshold12.py} compares exact integer relation
matrices with Proposition~\ref{smith12}, for \(p=3,5,7\),
\(\lambda=1,2,3,5,8\), and \(1\le h',r'\le3\).
It uses the power basis modulo \(D_0\cdot(W+p)^{r'}\), with relations
given by multiplication by \(p^{h'}D_0\) and \(N_q\).
With \(p^a\le2200\), all 217 comparisons at the bound or the next
level agree, and all 131 available extrapolations to the preceding
level fail. Finally \texttt{stabilize12.py} tests the two sharpness
examples by finite presentations, with 90 norm and 333 Smith
comparisons. These tests are on abstract modules.

\subsection{Detecting the stable ideal at finite level}\label{stableproof13}
We use \(\mathfrak m=(p,W)\) and
\(I_0=(\mathcal F,\mathcal G)\), before dividing by a gcd. For
\(q=p^a\) define \(Q_q=(N_q-q)/W\) in the polynomial ring.

\begin{proposition}[A stopping test for the finite part]\label{stop13}
Let \(\mathfrak b\) be an ideal of \(\mathcal R\), with finite
quotients by \((\mathfrak b,N_q)\). Equality of their orders
at levels \(q\) and \(pq\) holds precisely when \(N_q\in\mathfrak b\).
Then every later quotient equals \(\mathcal R/\mathfrak b\).

In particular suppose \(\#J(q)=\#J(pq)\). Then
\(\mathcal R/I_0=J(q)\) and \(I_0=I\) in Theorem~\ref{refnow12}.
Write \(Z=J(q)\) and let an overline denote reduction modulo \(I_0\).
For \(j\ge0\) one has
\[
 A^-(p^j q)\simeq
 \big(\Z_p\oplus Z\big)/\Z_p\big(p^j q,p^j\overline{Q_q}\big).
\]
To get \(A^+(p^j q)\) impose also the single relation
\[
 \left(\mathcal F(0),
 \overline{(\mathcal F-\mathcal F(0))/W}\right).
\]
Among levels \(p^jq\) with \(j\ge0\), the adapted norm basis of
Theorem~\ref{refnow12} works for all completions exactly when
\(p^j[N_q]=0\) in \(I_0/(p^\sigma,W)I_0\).
\end{proposition}
\begin{proof}
The recurrence in Proposition~\ref{smith12} gives
\(N_{pq}=N_q H_q\) with \(H_q(0)=p\), hence \(H_q\in\mathfrak m\).
In \(\mathcal R/\mathfrak b\) the equality of orders gives equality
of the ideals generated by \(N_q\) and \(N_{pq}\), by the natural
surjection of the quotients. The first ideal therefore equals
its multiple by \(H_q\), so is zero by Nakayama's lemma. The converse
and permanence follow by divisibility. In particular the ideal
\(I_0\) can be recovered as the inverse image of its reduction modulo
\(N_q\) once the test on \(J\) succeeds. Finite colength rules out any
common irreducible divisor, so one can choose \(H=1\) in the
notation of Theorem~\ref{refnow12}.

The additive isomorphism
\[
 \mathcal R/WI_0\longrightarrow \Z_p\oplus Z,\qquad
 U\longmapsto\left(U(0),\overline{(U-U(0))/W}\right)
\]
follows by separating the constant term. The image of any member
of \(I_0\) is killed by \(W\) in the source. Its multiples are
therefore just its scalar multiples over \(\Z_p\), and multiplying
by \(H_q\) acts there by \(p\). This gives the displayed relations
for both signs. Finally \(N_{p^j q}\in I_0\), so the ideal intersection
in Theorem~\ref{refnow12} is simply \((N_{p^j q})\).
Its generator has image \(p^j[N_q]\) in the indicated quotient.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{stable13}]
Apply Proposition~\ref{stop13} at \(q=p\).
The ring \(\mathcal S_p\) is a discrete valuation ring with
uniformizer \(W\) and ramification index \(s\), by Eisenstein.
Its unique ideal of colength \(k\) is \((W^k)\), hence
\(I_0=(N_p,W^k)\). Its constant ideal is \((p)\), so \(\sigma=1\).
The class of \(N_p\) is nonzero in \(I_0/\mathfrak m I_0\)
because its constant term is \(p\). Multiplication by \(p\) kills
this class, which gives the exact norm threshold.

In \(\mathcal S_p\) one has \(W Q_p=-p\), so \(Q_p\) has
uniformizer valuation \(s-1\). A \(\Z_p\)-basis of
\(\mathcal S_p\) is
\[
 1,W,\ldots,W^{s-2},Q_p,
\]
where the initial list is empty if \(s=1\). Indeed \(Q_p\)
is monic of degree \(s-1\). In any linear combination the nonzero
terms have distinct valuations modulo \(s\). Thus membership
in \((W^k)\) is equivalent to membership for each term.
In \(Z=\mathcal S_p/(W^k)\) the first \(r\) basis vectors have
exponent \(l+1\) and the others exponent \(l\).
The last vector has exponent \(l\). In Proposition~\ref{stop13}
only that vector and the free generator occur in the new relation.
Their two relation columns are
\[
 (0,p^l),\qquad(p^a,p^{a-1}).
\]
The minimum entry valuation and determinant valuation give \(m\)
and \(l+a\), respectively. When \(a\le l\) the two exponents
are \(a-1,l+1\), different as a multiset from \(a,l\).
For \(a\ge l+1\) they are \(l,a\).

For completeness, the positive side has a two-relation
description even if it does not stabilize at the first level.
Take \(z=\mathcal F(0)/p\). Writing \(\mathcal F\) in the generators
of \(I_0\) and reducing modulo \(W I_0\) gives
\[
 \mathcal F\equiv zN_p+uW^k\pmod{WI_0},\qquad u\in\Z_p .
\]
The two generators are minimal, since the proper finite-colength
ideal cannot be principal. Thus \(z,u\) are not both divisible
by \(p\), as \(\mathcal F,\mathcal G\) generate it.
Modulo \(N_p\), the first positive quotient has order \(p^{k+1}\)
if \(p\mid u\) and \(p^k\) otherwise. Indeed \(W I_0\)
reduces to \((W^{k+1})\) there. These cases are respectively
\(P(p)\ne0\) and \(P(p)=0\).

In the first case \(z\) is a unit and \(pW^k\in W I_0\).
For the latter inclusion use \(p=N_p-WQ_p\) and \(k\ge1\).
Hence \((\mathcal F,W\mathcal G)=(N_p,W^{k+1})\),
as claimed. In the second case take the pair of relations in
Proposition~\ref{stop13}. In the negative quotient the class
of \(N_p\) has order \(p^{a-1}\) and its span meets \(Z\)
trivially, by projecting to the constant coordinate modulo \(p^a\).
The class of \(W^k\) comes from \(W^{k-1}\in Z\) and has order
\(p\). Thus the class of \(\mathcal F\) has order
\(p^{\max(1,a-1-v_p(z))}\), interpreting \(v_p(0)=+\infty\).
Since the negative group has order \(p^{k+a}\), for every \(a\)
one gets
\[
 \#A^+(p^a)=p^{k+\min(a-1,1+v_p(z))}\qquad(P(p)=0).
\]
In particular its order increases at the second level. This proves
the converse. The full elementary divisors in this case can also
be computed from the negative relations by adjoining the column
\((pz,z\overline{Q_p}+u\overline{W}^{k-1})\), with the convention
\(W^0=1\).
\end{proof}

\subsection{A certificate at discriminant minus forty-three}\label{realproof13}
Here is a way to obtain an upper bound in the nonnormal field
without assuming that a list of small primes generates its class
group. For \(q=p^a\), take the \(p\)-primary projections of the
classes of all primes of \(B(q)\) above a finite set of rational
primes. Let \(C\) be the additive subgroup they generate.

\begin{lemma}[An orbit test using ideals]\label{orbit13}
The subgroup \(C\) is stable under \(\mathcal S_q\).
Suppose \(A^+(p)\ne0\) and some \(x\in C\) has ideal norm
to \(B(p)\) outside \(W A^+(p)\). Then \(C=A^+(q)\).
\end{lemma}
\begin{proof}
Extend ideals to \(D(q)\). On \(p\)-primary groups extension
is injective because its composite with the norm is multiplication
by two. Let \(C'\) be the subgroup generated by primes of \(D(q)\)
over the same rational primes. Extension carries \(C\) into \(C'\)
and norm carries \(C'\) into \(C\). The projection onto the positive
sign is one half of extension after norm, hence the image of \(C\)
is exactly \((C')^{c=1}\). The subgroup \(C'\) is stable under
\(h_q\), and \(h_q+1\) is a unit in \(\Z_p[C_q]\) since \(q\)
is odd and \(h_q^q=1\). Thus \(C'\) is stable under \(W\), which
commutes with \(c\).

The norm from \(B(q)\) to \(B(p)\) commutes with \(W\). Indeed
after extension upstairs, transitivity of norms, followed by
extension and the norm identity for the quadratic steps, gives
twice the asserted identity. More explicitly, for the extended
class of an ideal in \(B(q)\), its norm down to \(D(p)\) has
positive sign and its further norm down to \(B(p)\) is twice the
original norm. On the Galois levels the chosen generators restrict
compatibly. By Theorem~\ref{refnow12}, \(A^+(q)\) is cyclic over
the local ring \(\mathcal S_q\), and the maximal ideal acts
downstairs through \((W)\) in \(\mathcal S_p\). The indicated class
cannot lie in the maximal ideal times \(A^+(q)\), so generates
the module by Nakayama's lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{real13}]
The three quadratic discriminants are \(-43,13,-559\) with
class numbers \(1,1,16\). These small class numbers can also be
checked by reduced forms in the negative cases and the Minkowski
bound in the real case. Each of the four character parts of the
3-class group of \(KR\) is zero, by norm and extension to the
quadratic fields and \(\Q\). The prime three is inert in \(K\)
and split in \(R\). Write \(w=(1+\sqrt{13})/2\).
The unit \(1+w\) has norm \(-1\), and
\((1+w)^2-1=3(1+w)\). This verifies the hypotheses.

\smallskip\noindent\emph{Identifying the layers.}
Use a real root \(\alpha\) of
\[
 f(X)=X^9-9X^7-27X^6-135X^5+189X^4+
             1932X^3+1701X^2-774X-860 .
\]
It has one real root by Sturm's test and is irreducible modulo
eleven. The compositum \(K(\alpha)\) has degree eighteen.
The finite checks below give eighteen automorphisms and discriminant
\(-3^{44}43^9\). The action on the roots of \(f\) contains a
nine-cycle by reduction at eleven. Thus the order-nine subgroup
fixing \(K\) is cyclic. Complex conjugation is an involution
outside this subgroup and acts by inversion, since a trivial
action would make the real degree-nine subfield Galois, contrary
to its signature. The relative discriminant over \(K\) is supported
only at three. By ray class theory this cyclic extension must be
the degree-nine anticyclotomic layer, since the minus line has
rank one and no torsion. The real root \(\beta\) of
\(X^3+15X-4\) lies in \(\Q(\alpha)\), as checked by substitution
in the certificate. Thus \(B(9)=\Q(\alpha,w)\) and
\(B(3)=\Q(\beta,w)\). The defining composita have degrees eighteen
and six respectively by coprimality. The explicit embedding is
\[
\begin{aligned}
 368024\beta={}&130221\alpha^8-119496\alpha^7-1063368\alpha^6
 -2539062\alpha^5\\
 &-15255222\alpha^4+38630452\alpha^3+216215181\alpha^2\\
 &+22993194\alpha-121866804 .
\end{aligned}
\]

\smallskip\noindent\emph{Degree six.}
Take \(v=w-\beta\), with minimal polynomial
\[
 X^6-3X^5+24X^4-35X^3+276X^2-63X-1101 .
\]
The class group is cyclic of order nine. The ideal \((29,v-5)\)
has class of order nine and the two prime classes above three
have order three. The computation in \texttt{ray13.py} uses
\texttt{bnfinit} with unit data, followed by the full unflagged
\texttt{bnfcertify} returning one, then the coordinates given by
\texttt{bnfisprincipal} in the certified group. See \cite{paricert13}
for the distinction between full certification and partial
certification. Concretely, for any coordinate \(c_0\) in this
group the order used in the check is \(9/\gcd(9,c_0)\).
This gives \(J(3)\) of order three and \(P(3)\ne0\).

\smallskip\noindent\emph{Degree eighteen.}
Put \(z=\alpha+w,\ \mathfrak a=(29,z-6)\).
The minimal polynomial of \(z\) is the resultant in \(Y\)
of \(f(X-Y)\) and \(Y^2-Y-3\). Neither its discriminant nor
that of the degree-six polynomial is divisible by 29.
The reductions at \(\mathfrak a\) are \(w=20\), \(v=5\).
Thus its norm to \(B(3)\) is \((29,v-5)\).
For each polynomial \(g\) in the following table put
\(\mathfrak b_g=(29,g(z))\). These polynomials are the distinct
monic irreducible factors of the resultant modulo 29.
The table gives an exponent \(u_g\) for which
\(\mathfrak a^{u_g}\mathfrak b_g\) is principal.
\[
\begin{array}{c|r@{\qquad}c|r}
 g&u_g&g&u_g\\ \hline
 X+4&1&X^2+17X+21&8\\
 X+23&8&X^2+23X+11&8\\
 X^2+3X+26&1&X^2+24X+25&2\\
 X^2+4X+1&7&X^2+25X+25&1\\
 X^2+16X+27&8&X^2+26X+9&1
\end{array}
\]
For reproducibility each witness in \texttt{ray13.py} is a row
\((d,a_0,\ldots,a_8,b_0,\ldots,b_8)\) denoting the number
\[
 \frac{1}{d}\sum_{i=0}^8 (a_i+w b_i)\alpha^i .
\]
The check compares the Hermite normal form of its principal ideal
with that of the indicated ideal product in the maximal order,
and also verifies absolute norm \(29^{u_g+\deg g}\).
All ten rows are supplied. Thus the search for generators in this
larger field can be omitted when verifying the result.

The second linear factor gives \(\mathfrak a^9\) principal.
All prime classes above 29 lie in the subgroup generated by
\(\mathfrak a\). Its norm generates the cyclic group at the
preceding level. Lemma~\ref{orbit13} proves that \(A^+(9)\)
has order exactly nine and that this norm is an isomorphism.
Total ramification over three sends \(P(9)\) to \(P(3)\).
Consequently \(\#J(9)=3\).

Now apply Theorem~\ref{stable13} with \(s=k=l=1\), \(r=0\).
Since \(N_3=W+3\), the ideals are \((W+3,W)=(3,W)\) and
\((W+3,W^2)=(9,W+3)\). The asserted elementary divisors and norm
threshold follow. The negative ideal \(W(3,W)\) has
\(\lambda=1,\ h_0=r(\mathfrak b_0)=1\) in Proposition~\ref{smith12},
so its bound \(a_*=2\) is attained. The adapted norm bound
in Theorem~\ref{refnow12} likewise gives two.
\end{proof}

For the Galois check in the proof, the code constructs the
degree-eighteen polynomial for the compositum with \(K\), computes
its field discriminant, and checks that the eighteen distinct
polynomials returned for the conjugates give roots modulo the
defining polynomial. The calculation in this degree does not use
a class number or a regulator estimate. A separate comparison
takes the defining ideal \((WN_p,W^{k+1},N_{p^a})\) of the
negative sign and computes the integer Smith form of the truncated
relations in the basis \(1,\ldots,W^k\). It agrees in all 312 cases
\(p=3,5,7,11\), \(1\le k\le13\), \(1\le a\le6\).
These extra formal tests carry no assertion of arithmetic
realization for other \(k\) or \(p\).

\subsection{Every residual direction at three}

\begin{corollary}[Four projective directions and the zero pair]\label{allcases13}
For \(p=3,\ K=\Q(i)\), all four points of
\(\mathbb P^1(\F_3)\) occur as the direction of
\((\overline b,\overline d)\) in Theorem~\ref{both11} as
\(R=\Q(\sqrt r)\) varies. The zero pair occurs as well.
More precisely, with the indicated normalization,
\[
\begin{array}{c|ccccc}
r&7&13&37&22&97\\ \hline
\text{direction or pair}&[1:1]&[1:2]&[1:0]&[0:1]&(0,0)
\end{array}
\]
\end{corollary}
\begin{proof}
The case \(13\) was checked after Corollary~\ref{mirror9}.
For the other four cases let \(z=\sqrt r\), and let \(t\)
be the real root of \(t^3-3t-4=0\). This is \(1-\theta\)
in the notation of Theorem~\ref{sample8}. Thus the first
reflection field is \(\Q(t,z)\) for each \(r\).
The following table gives a unit \(\epsilon\) of \(R\),
the class numbers of \(R\), \(\Q(\sqrt{-r})\), and \(\Q(t,z)\),
and the ordinary order of either prime over three in the last
class group.
\[
\begin{array}{r|r|rrr|r}
r&\epsilon&h_R&h_{\Q(\sqrt{-r})}&h_{\Q(t,z)}
 &\text{order}\\ \hline
7&8+3z&1&1&1&1\\
37&6+z&1&2&1&1\\
22&197+42z&1&2&6&3\\
97&5604+569z&1&4&18&3
\end{array}
\]
The unit norm is \(1\) or \(-1\) and
\(v_3(N_{R/\Q}(\epsilon^2-1))=2\) in each case. Both local
valuations are positive, so each equals one. The standing
hypotheses follow as in Theorem~\ref{real13}.
The last two columns are checked in \texttt{ray13.py} by the
same degree-six certification as above, using the minimal
polynomial of \(t+z\), the resultant in \(Y\) of
\((X-Y)^3-3(X-Y)-4\) and \(Y^2-r\). For \(22\) the ramified
class generates the nontrivial 3-part, while for \(97\)
it generates a proper subgroup. Theorem~\ref{both11} gives
the last two columns of the direction table, since a nontrivial
reflection group forces \(3\mid b\) by Theorem~\ref{refnow12}.

For \(7,37\) respectively take
\[
 (z+2)t^2+(2z+5)t+z+6,\qquad
 (-3z-26)t^2+\tfrac{13z+45}{2}t+\tfrac{15z+63}{2}.
\]
They are integral and their relative norms are \(z-2\) and
\((-11z-67)/2\), of absolute norms of magnitude three.
At the opposite primes take \(z\equiv4,8\bmod9\), respectively.
The relative norms there reduce to \(2,8\bmod9\). Their Fermat
quotients modulo three are \(1,0\), which proves the two
remaining directions by Corollary~\ref{mirror9}.
\end{proof}

\subsection{Splitting of the negative extension at arbitrary levels}\label{proofsplit14}
\begin{proof}[Proof of Theorem~\ref{split14}]
On the additive group of \(\mathcal R/W(I_0,N_u)\), separating a
series into its constant and its remaining part gives an isomorphism
\[
 X\longmapsto
 \left(X(0),\overline{(X-X(0))/W}\right)
 \quad\text{onto }\Z_p\oplus J(u).
\]
Indeed any lift of the second entry gives an inverse after multiplication
by \(W\) and addition of the first. In this quotient \(W N_u=0\).
Since \(N_u\mid N_q\) and the quotient polynomial has constant
\(q/u\), the ideal generated by \(N_q\) is the scalar span of
\((q/u)N_u\). By the negative presentation in Theorem~\ref{refnow12},
\[
 \mathcal U_{a,i}\simeq
 (\Z_p\oplus J(u))/\Z_p(q,p^{a-i}\overline Q_u).
\]
No nonzero multiple of the relation has first coordinate zero.
The second summand therefore embeds, and the first coordinate
modulo \(q\) gives the asserted quotient.

Write \(z=p^{a-i}\overline Q_u\). A lift of \(1\) has a representative
\((1,y)\), and its \(q\)-fold multiple is zero exactly when \(qy=z\).
Even an abstract direct sum forces this, since reduction modulo \(q\)
gives order \(q\#(J(u)/qJ(u))\) divided by the order of the image
of \(z\) there. The condition is equivalent to
\(p^{a-i}(\overline Q_u-u y)=0\) for some \(y\), proving the test.
In Smith coordinates \(\Z/p^{h_j}\Z\), let \(v_j\) be the valuation
of the corresponding entry of \(\overline Q_u\), assigning \(h_j\)
to zero. Then
\[
 \delta_i=\max\big(\{0\}\cup
    \{h_j-v_j:v_j<\min(i,h_j)\}\big).
\]
Indeed the other coordinates can be cancelled by subtracting
\(uy\), and the displayed coordinates retain their valuation.

At \(i=a\) the test reads \(Q_q\in I_0+(q,N_q)\). If
\(Q_q\equiv q X+N_q Y\bmod I_0\), then
\((1-WY)Q_q\equiv q(X+Y)\bmod I_0\).
The factor on the left is a unit. This proves the smaller ideal
criterion, whose converse is inclusion. Under this criterion
\(N_q\in I_0+(q)\). In the recurrence \(N_{pq}=H_qN_q\)
from Proposition~\ref{smith12}, the term of \(H_q\) of index zero
is \(p\) times a series of constant one. Every term of positive
index is divisible by \(W N_q^2\). Consequently
\[
 (H_q-p)/W\in(p,N_q^2)\subset(p)+I_0,\qquad
 Q_{pq}=H_q Q_q+q(H_q-p)/W\in (pq)+I_0 .
\]
This proves permanence by induction.

For \(a\ge i\), any splitting descends to \(\mathcal U_{a,i}\)
by composition with the quotient map, which preserves the constant
coordinate. If \(\delta_i>0\), this excludes
\(i\le a<i+\delta_i\), and permanence excludes the preceding levels.
Under the order equality Proposition~\ref{stop13} gives \(N_u\in I_0\).
Thus \(\mathcal U_{a,i}=A^-(q)\) for \(a\ge i\), proving sharpness.
This proves Theorem~\ref{split14}.
\end{proof}

\begin{corollary}[First-layer quotients without a stability hypothesis]\label{first14}
Suppose \(k=\ell(J(p))>0\). For any \(1\le h\le k\) write
\(s=(p-1)/2,\ h=s l+r,\ 0\le r<s\).
The exponents of
\[
 \mathcal V_{a,h}=A^-(p^a)/(W N_p,W^{h+1})A^-(p^a)
\]
consist of \(r\) copies of \(l+1\), \(s-r-1\) copies of \(l\), and
\[
 m=\min(l,a-1),\qquad l+a-m .
\]
The induced extension splits exactly for \(a\ge l+1\).
In particular \(\mathcal V_{a,k}=\mathcal U_{a,1}\), and full splitting
requires \(a\ge1+\lfloor k/s\rfloor\).
\end{corollary}
\begin{proof}
As in the proof of Theorem~\ref{stable13}, Eisenstein gives
\(J(p)=\mathcal S_p/(W^k)\) already from its order at this one level.
Under the injection by \(W\) in Theorem~\ref{split14}, the new relation
kills \(W^h J(p)\). Hence the new kernel is
\(\mathcal S_p/(W^h)\), and the relation with the constant coordinate
is \((p^a,p^{a-1}\overline Q_p)\) in these coordinates.
The basis \(1,W,\ldots,W^{s-2},Q_p\), with only \(Q_p\) when \(s=1\),
has successive valuations \(0,\ldots,s-1\) for the uniformizer \(W\).
The terms of a linear combination have distinct valuations modulo \(s\)
when nonzero. A coefficient at position \(j\) starting from zero
therefore contributes a cyclic group of exponent
\(\lceil(h-j)/s\rceil\). Only the last position couples to the constant.
Its exponent is \(l\), and the two columns \((0,p^l),(p^a,p^{a-1})\)
have entry gcd of valuation \(m\) and determinant of valuation \(l+a\).
The splitting test in the preceding proof is \(p^{a-1}\in
p^a(\Z/p^l\Z)\) on this last coordinate. This includes \(l=0\)
and proves all assertions.
\end{proof}

\subsection{An order obstruction from a sextic field}\label{prooffour14}
\begin{proof}[Proof of Theorem~\ref{four14}]
The three quadratic discriminants are \(-43,2053,-88279\),
with class numbers \(1,1,166\), respectively. For the two negative
discriminants \(D\) these counts can be reproduced by enumerating
\(1\le A\le\sqrt{|D|/3}\) and \(-A<B\le A\), retaining integral
\(C=(B^2-D)/(4A)\ge A\) and \(B\ge0\) if \(C=A\). For the real
field write \(w=(1+\sqrt{2053})/2\). The Minkowski bound
\(\sqrt{2053}/2<23\) suffices to check principality.
Among rational primes below 23 only \(3,7,13,17,19\) split, and none
ramify. Elements of these absolute norms, in order, are
\[
 10147+458w,\quad 23-w,\quad -2858-129w,\quad
 156088-6741w,\quad139-6w.
\]
This follows by \(N(a+bw)=a^2+ab-513b^2\). Their conjugates account
for the other split primes and inert primes give principal ideals.
As in the proof of Theorem~\ref{real13}, character decomposition
now gives trivial 3-class group over \(KR\).
The prime three is inert in \(K\) and split in \(R\). The unit
\(\epsilon=13781029568+622027361w\) has absolute norm one, with
\(v_3(\operatorname{Norm}_{R/\Q}(\epsilon^2-1))=2\).
Each of the two local valuations is positive and hence exactly one.
This verifies the unit condition.

The cubic step in the proof of Theorem~\ref{real13} depends only on
\(K\). With \(\beta\) the real root of \(X^3+15X-4\), we thus have
\(B(3)=\Q(\beta,w)=\Q(z)\), where \(z=\beta+w\).
Indeed the resultant eliminating \(w\), using \(w^2-w-513=0\),
is the irreducible polynomial
\[
 X^6-3X^5-1506X^4+3009X^3+788250X^2-802191X-143017651 .
\]
The field has two real places and two complex pairs. Write
\(\mathfrak a=(149,z-27)\). The following certificate uses three
units \(u_1,u_2,u_3\) and two integral elements \(e_0,v_0\).
Their exact coefficients are given in Appendix~\ref{rows14}. They satisfy
\[
 \operatorname{Norm}(\mathfrak a)=149,\qquad
 (e_0)=\mathfrak a^{135},\qquad
 |\operatorname{Norm}(v_0)|=3 .
\]
The last equality makes one prime over three principal. The other is
its conjugate under \(\tau\) because the primes of \(R\) over three
are totally ramified in the cubic step. Thus \(P(3)=0\).

To check the exact order contributed by \(\mathfrak a\), use the
four reductions at \((\ell,z\bmod\ell)\) given by
\((7,0),(7,4),(19,16),(163,13)\). The defining polynomial has a
simple root there and its discriminant is prime to each \(\ell\).
For a nonzero residue raise to \((\ell-1)/3\), and record the exponent
modulo three with respect to the smaller positive nonidentity cube
root of unity. With columns \(u_1,u_2,u_3,e_0\) these homomorphisms give
\[
 \begin{pmatrix}
  1&0& 1&0\\
  1&0&-1&1\\
  1&-1&1&1\\
  1&-1&-1&0
 \end{pmatrix}.
\]
Its determinant is nonzero modulo three. By Dirichlet's unit theorem
and the real places, the unit group modulo cubes has dimension three.
The first three columns therefore span its image. If
\(\mathfrak a^{45}\) were generated by \(x_0\), then
\(e_0/x_0^3\) would be a unit. The four reductions of \(x_0\)
are nonzero since \(\ell\ne149\). This would place the last column
in that span. Hence the order divides \(135\) and does not divide \(45\),
so its 3-part is \(27\). Consequently \(\ell(J(3))\ge3\).
Now take \(h=3\) in Corollary~\ref{first14}. Any section for the
full group would induce one on this quotient. This proves
Theorem~\ref{four14}.
\end{proof}

\subsection{Identification of the full ray layers}
We verify the ray-field identification in both examples. Write \(K((m))\) for the ray field of modulus \(m\mathcal O_K\). In both cases \(N=K((2))\). Indeed, the cubic splitting field is cyclic of degree three over \(K\). At each odd prime dividing \(D\) the polynomial discriminant has valuation one, so the local index is prime to that prime and the ramification in the cubic is a single tame factor of index two. In its normal closure inertia is a transposition. Its image in the quadratic quotient is nontrivial, leaving trivial inertia over \(K\). At the other odd primes the polynomial discriminant is a unit. At two the first polynomial is Eisenstein and the second becomes \(X^3+2X^2-2X-10\) after translation by one, also Eisenstein. Over \(K\) the cubic extension at two is at most tamely ramified, by its degree. The extra quadratic extension of \(K\) is unramified at every finite prime. Indeed the two relatively prime fundamental discriminants \(5,-7\) or \(13,-31\) have product \(D\), and the discriminant of their biquadratic compositum is \(D^2\) by the conductor--discriminant formula. Thus \(N/K\) is abelian of conductor dividing \((2)\). Since \(D\equiv5\bmod8\), two is inert and the ray class number is \(2(4-1)=6\), as the units \(\{\pm1\}\) reduce to one. Equality follows from the degree.

For \(p=23\) write \(B_n=K((2p^n))\) for the ray field of modulus
\(2p^n\mathcal O_K\). The ray sequence gives
\[
 \Gal(B_n/N)=(\mathcal O_K/p^n)^{\times}/\{\pm1\}.
\]
Indeed the relative ray kernel is represented by local units at \(p\)
with residue one at two, and the global units of \(K\) are precisely
\(\{\pm1\}\), which reduce to one at two. The inertia group at \(p\)
therefore accounts for the whole relative extension. The inclusion
\(B_1 K_n\subseteq B_n\) is an equality by the ray sequence:
\(B_1/K\) has degree prime to \(p\), and
\([K_n:K]=p^{2(n-1)}=[B_n:B_1]\).
Here \(K_n\) is as in Theorem~\ref{raymain}.
With \(F\) as in Corollary~\ref{rayexamples},
\(FB_n=FB_1K_n\). We can use \(W=FB_1\) in
Theorem~\ref{raymain} because it contains \(FN\) and \(\mu_p\);
the ray quotient and the elliptic quotient of
Corollary~\ref{rayexamples} persist on adjoining the full ray field.
Determining any additional nontrivial tame-character factors over the
full ray tower, or identifying a regulator index with the order of a
class group, requires further work. No such identification is used here.

\subsection{A single obstruction for the full extension}\label{proofsharp15}

\begin{proof}[Proof of Theorem~\ref{sharp15}]
Write \(d_a=(p^a-1)/2\). Modulo \(p\), the polynomials \(N_{p^a}\)
and \(Q_{p^a}\) become \(W^{d_a}\) and \(W^{d_a-1}\), respectively.
The ring \(Z_\infty/pZ_\infty\) is \(\F_p[[W]]\) in the infinite
case, and \(\F_p[[W]]/(W^{r_\infty})\) otherwise. By the membership
criterion in Theorem~\ref{split14}, splitting is impossible unless
\(r_\infty<d_a\). This also explains the strict inequality in
the definition of \(\kappa\).

Suppose \(r_\infty<\infty\). Then \(Z_\infty\) is finitely
generated over \(\Z_p\). Indeed a lift
in \(I_0\) of a generator of its reduction modulo \(p\) is regular
of degree \(r_\infty\) in \(W\). Power series preparation and
division express the quotient by that lift as a free module of rank
\(r_\infty\). Thus \(T_\infty\) is finite. If \(Z_\infty=0\) the
assertion follows directly, so assume \(Z_\infty\ne0\).

For \(a\ge\kappa\) put \(q=p^a\) and
\(C_q^\circ=\sum_{i\ge0}\binom q{2i}W^i\). Factoring the difference of
the two \(p\)-th powers of \(C_q^\circ\pm tN_q\), where \(t^2=W\), gives
\[
 N_{pq}=H_qN_q,\qquad
 H_q=\sum_{j=0}^{(p-1)/2}\binom p{2j+1}
                  (C_q^\circ)^{p-2j-1} W^j N_q^{2j}.
\]
In \(Z_\infty\) we have \(N_q\in p Z_\infty\) by reduction modulo
\(p\). The term with \(j=0\) in \(H_q\) is \(p (C_q^\circ)^{p-1}\), with
\(C_q^\circ(0)=1\). Every other term has a factor \(W N_q^2\).
Consequently, for some \(B_q\in Z_\infty\),
\[
 (H_q-p)/W=pB_q,\qquad H_q=p(1+WB_q)
 \quad\text{in }Z_\infty.
\]
The division on the left is made in the polynomial ring before
reduction. In particular it requires no cancellation in a ring with
torsion. The factor \(1+WB_q\) is invertible. The identity
\[
 Q_{pq}=H_qQ_q+q(H_q-p)/W
\]
therefore implies, by induction, that the image of \(Q_{p^a}\)
modulo \(p^a Z_\infty\) is the image of \(p^{a-\kappa}z_0\) times a
unit. At \(a=\kappa\) the unit is one. Multiplication by \(H_q\)
sends any discarded error in \(qZ_\infty\) into \(pq Z_\infty\),
as required by the induction.

Hence splitting is equivalent to
\(p^{a-\kappa}(z_0-u_0 y)=0\) for some \(y\in Z_\infty\).
This proves the test, including the possibility of a permanent
obstruction on the torsion-free quotient. The only input about the
original extension was the presentation and its membership test.
\end{proof}

\begin{corollary}[Residual dimension at most two at three]\label{small15}
Take \(p=3\) and \(r_\infty\le2\).
With the convention \(\min\varnothing=\infty\), put
\[
 e_\infty=\min\{j\ge0:3^j\in I_0\}.
\]
The first split level is \(1+e_\infty\), with infinity denoting
absence of splitting. In particular, for a family of these towers,
finite first split levels are unbounded precisely when the additive
exponents of the finite \(Z_\infty\) in the family are unbounded.
\end{corollary}
\begin{proof}
For \(r_\infty=0\) the ring vanishes. For either \(r_\infty=1\)
or \(r_\infty=2\) one has \(\kappa=2\),
\(W^2\in3Z_\infty\), and
\[
 Q_9=84+126W+36W^2+W^3=3U
\]
with \(U\) a unit. Indeed, on writing \(W^2=3V_0\), take
\(U=28+42W+12W^2+WV_0\), which reduces to one modulo \((3,W)\).
Thus in both cases the test at \(a\ge\kappa\) becomes
\(3^{a-1}\in 3^a Z_\infty\). This holds exactly when
\(3^{a-1}=0\), since \(1-3z\) is a unit for every \(z\). For the
nonzero ring \(e_\infty\ge1\), so the first eligible value of
\(a\) is indeed \(1+e_\infty\). Finite generation over \(\Z_3\)
identifies bounded exponent with finiteness for an individual ring.
\end{proof}

For example the ideals \((3^j,W+3)\), \(j\ge1\), realize every
finite threshold at least two as presentations. The ideal
\((W+3+3^j)\), for \(j\ge2\), gives the same \(J(3)\) as
\((3^j,W+3)\), but has a permanent obstruction. Indeed evaluation
at \(-3-3^j\) maps \(N_3\) to \(-3^j\), and each next factor
\(H_q\) has valuation one there by the displayed factorization.
Thus every layer is finite. This comparison concerns abstract
ideals and does not establish arithmetic realization for unbounded
\(j\).

\subsection{A relative unit test for growth of the kernel}\label{rayunit15}
We next give an arithmetic way to upper bound the change in the order
of \(J\), and hence to certify a stopping test. We keep the contributions of all the
primitive conductors through the new layer. We use the
discriminant ratios and the first Kronecker limit formula of
Section~\ref{cmproof10}. Calculations of class numbers by elliptic
units and the use of root tests go back at least to Nakamula
\cite{nak10}. The point here is to retain the norm index between two
successive layers and test the order after removing the ramified
class.

In addition to the assumptions of Theorem~\ref{dihedral9}, suppose
\(\mathcal O_K^\times=\{\pm1\}\), and \(R=\Q(\sqrt r)\) with
\(r\equiv1\bmod 4\) a prime inert in \(K\). For \(q=p^a\) write
\(D_q=D(q)\), \(A_q=D_q^{\langle\tau\rangle}\), where \(\tau\)
acts on the real quadratic factor. In this subsection put
\(D_1=M\), \(A_1=K\), and write \(h\) for compatible generators
over \(M\). Put \(k_q=\ell(J(q))\) for \(q>1\) and \(k_1=0\).
Use the triples \((E,C,H)\) of Section~\ref{cmproof10}, now with
\(\#C=pq\), \(\#H=r\), conductor \(rpq\) and label \(i\) in
\(\Z/q\Z\) given by restriction to \(A_q/K\).
This includes \(p=3\). The label factors through the order with
conductor \(pq\). In fact the principal units modulo scalars at \(p\)
modulo depth \(a+1\) are cyclic of order \(q\) by the logarithm
in the unramified quadratic extension. The residual factor has order
\(p+1\), and \(p\nmid h_K\). Thus there are \(p+1\) choices of
\(C\) for each label over each fixed \(E,H\). Use the same sign
\(\psi\), ratios \(L(E,C,H)\) and product \(L_*\) as in that
section. Define
\[
 E_q^\circ=
 \left(\prod_{i(E,C,H)=0}L(E,C,H)^{\psi(E,C,H)}\right)
 L_*^{-(p+1)},\qquad E_1^\circ=1 .
\]
The symbols \(E_q^\circ\) denote elements of number fields. Put
\(\xi_q=E_q^\circ/E_{q/p}^\circ\) for \(q>1\).

\begin{lemma}[Norm-compatible discriminant units]\label{unit15}
The element \(\xi_q\) is a unit of \(D_q\) of norm one to \(M\),
inverted by \(\tau\). For \(q>p\) it has norm \(\xi_{q/p}\)
to \(D_{q/p}\). Write
\[
 V_q=\ker(N_{D_q/M}:U_{D_q}\longrightarrow U_M)^{\tau=-1},
 \qquad V_1=0.
\]
Then, with \(G_q=\Gal(D_q/M)\),
\[
 v_p([V_q:\Z[G_q]\xi_q])
     =(q-1)v_p(24)+a+2k_q .
\]
\end{lemma}
\begin{proof}
The CM reciprocity, inversion and unit arguments in
Lemma~\ref{unit10} use the two coprime cyclic kernels and the
\(r\)-inertia involution. They apply unchanged to order \(pq\).
More explicitly the two labels \(i,\psi\) cut out precisely \(D_q\),
their kernels preserve the product, and changing the sign inverts it.
The ratios are units away from \(r\) and inversion by inertia forces
their product with the indicated signs to be a unit also above \(r\).
The product over all \(q(p+1)\) cyclic kernels of order \(pq\)
equals the corresponding power of the source discriminant times
a curve-independent constant, as in Lemma~\ref{unit10}. Applying
this to the source and its \(r\)-quotient gives norm one for
\(E_q^\circ\). At order \(p\) the same calculation gives the
convention \(E_1^\circ=1\).

Put \(u=q/p\) and take \(a\ge2\). Each kernel of order \(pu\)
has \(p\) cyclic successors of order \(pq\). On the intermediate
quotient these correspond to all subgroups of order \(p\) except
the dual of the preceding step. The latter returns to the quotient
by the predecessor of order \(u\), with a rescaling by \(p\) of
the differential. This scaling cancels in the ratio of the two
discriminants, since the other isogeny has degree \(r\) prime to
\(p\). Thus the product of the \(p\) ratios for successors is the
\((p+1)\)-st power of the intermediate ratio divided by the
predecessor ratio. This follows by taking the product over all
subgroups of order \(p\) as above and removing the dual. For each
of the \(p+1\) kernels of a fixed intermediate label these
predecessors are distinct. Indeed the kernels at each order in
one label constitute a torsor for the residual group of order
\(p+1\), and reduction is equivariant and bijective on it.
Consequently
\[
 N_{D_q/D_u} E_q^\circ=(E_u^\circ)^{p+1}/E_{u/p}^\circ .
\]
The \(L_*\) exponents agree on the two sides. Dividing by the norm
of \(E_u^\circ\) gives the asserted compatibility.

For a character of \(G_q\) of exact order \(p^b>1\), norm
compatibility makes the character sum of \(2\log|\xi_q|\) equal
to the sum on \(D_{p^b}\). There the denominator is from the
previous layer and cancels. The character multiplied by \(\psi\)
has conductor \(rp^{b+1}\mathcal O_K\), since it is nontrivial on
each last conductor kernel. The lattice series calculation in
Lemma~\ref{index10} therefore gives absolute value
\(24|L'(0,\psi\theta)|\) for this sum. In the local cancellation
at \(p\) one uses the unit group of the order of depth \(b\)
instead of depth \(b+1\). Its action on nonunit generators preserves
the smaller order because such generators belong to
\(p(\mathcal O_K\otimes\Z_p)\). Thus no Euler factors from an
imprimitive character are introduced.

The product of these Hecke functions is
\(\zeta_{D_q}\zeta_K/(\zeta_{A_q}\zeta_M)\), with order of
vanishing \(q-1\) at zero by the unit ranks. Each character gives
a simple zero. The same circulant determinant, now of size \(q\),
has cofactor equal in absolute value to the product of its
nonzero Fourier magnitudes divided by \(q\). The group \(V_q\)
has rank \(q-1\), by taking the two signs in the logarithmic
representation. In the notation of Lemma~\ref{index10} the
regulator identity becomes
\[
 [U_{D_q}:U_{A_q}+U_M+V_q]R_{D_q}
   =2^{q-1}q R_{A_q}R_M R_{V_q}.
\]
Indeed subtract the first \(q-1\) paired rows, then sum the first
\(q\) rows to isolate the \(U_M\) column. The group \(A_q/K\)
has one totally ramified prime and is unramified elsewhere.
The argument by inertia and the Frattini quotient in
Lemma~\ref{link12} gives \(p\nmid h_{A_q}\).
The fields contain no \(\mu_p\) since \(M\) is unramified at \(p\)
and the relative degrees are powers of \(p\).
The class number formula and these determinants give the index
valuation \((q-1)v_p(24)+v_p(h_{D_q})-v_p(I_q)\), with
\[
 I_q=[N_{D_q/M}((U_{D_q})_p^{\tau=-1}):q(U_M)_p] .
\]
Here the displayed index is the \(p\)-part of the unit index in
the regulator identity by taking signs and applying the norm.

For clarity, \(I_q=\#\langle P(q)\rangle\) also for these higher
layers. Write \(U=(U_{D_q})_p^{\tau=-1}\),
\(V=(V_q)_p\), \(\delta=h-1\). The kernel of \(\delta\) on \(U\)
is \((U_M)_p\), and \([\delta U:\delta V]=I_q\) by taking
norms. Since the nontrivial characters occur once on \(V\),
\([V:\delta V]=q\) by the determinant of \(h-1\).
The negative sign of \(H^1(G_q,(U_{D_q})_p)\) thus has order
\(q/I_q\). In the invariant fractional ideals modulo extended
ideals, the two totally ramified primes give one negative
\(\tau\)-summand of order \(q\). The kernel of its map to classes
has order \(q/I_q\) by the principal ideal sequence, Hilbert 90
and \(p\nmid h_M\), exactly as in Lemma~\ref{ambig11}.
The image is generated by the difference of the two primes,
hence has order \(\#\langle P(q)\rangle\), since their sum has
trivial \(p\)-class and extension from the reflection field
is injective. Finally Theorem~\ref{dihedral9} gives
\(v_p(h_{D_q})=a+2k_q+v_p(I_q)\), proving the formula.
\end{proof}

\begin{lemma}[A residue bound for the whole lattice]\label{mat15}
In the setting of Lemma~\ref{unit15}, let \(s>0\) and take any
homomorphisms from \(V_q\) to \(\Z/p^s\Z\). Apply them as rows
to the \(q-1\) columns \(h^j(h-1)\xi_q\) for \(0\le j<q-1\),
using additive notation. Suppose all \(q-1\) Smith exponents
\(t_i\) of the resulting matrix are strictly less than \(s\).
Then
\[
 (q-1)v_p(24)+2a+2k_q\le \sum_i t_i .
\]
\end{lemma}
\begin{proof}
The columns generate a sublattice of the index in
Lemma~\ref{unit15} multiplied by \(q\), by the determinant of
\(h-1\). In bases of \(V_q\) and the target the matrix is a
product of a rectangular matrix of homomorphisms and the square
matrix of columns. Lift the former matrix arbitrarily to
\(\Z_p\), keeping the actual columns in the latter. Smith reduction
over \(\Z_p\) reduces to Smith reduction modulo \(p^s\) with each
exponent truncated at \(s\). By assumption no truncation occurs.
Every maximal minor of the product is divisible by the determinant
of the columns. Taking the minimum valuation proves the assertion,
even if the sum exceeds \(s\).
\end{proof}

\begin{lemma}[Two small layers at discriminant minus forty-three]\label{cert15}
For the fields of Theorem~\ref{four14}, \(k_3=3\) and \(k_9\le4\).
\end{lemma}
\begin{proof}
The quadratic symbol \((-43/2053)\) is \(-1\), as checked by
raising \(-43\) to \(1026\) modulo \(2053\). We can use
Lemma~\ref{unit15}. Take
\[
 l=10958695460416513=1+43(288\cdot27\cdot2053)^2.
\]
For \(d=2,3,43,2053\), respectively, \(z=5,3,2,2\) satisfy
\(z^{l-1}\equiv1\bmod l\) and
\(\gcd(l,z^{(l-1)/d}-1)=1\).
These are all prime factors of \(l-1\), so every prime divisor
of \(l\) is one modulo \(l-1\) and \(l\) is prime. At the split
prime of \(K\) generated by \(1+288\cdot27\cdot2053\sqrt{-43}\)
the ring class of conductor \(27\cdot2053\) is trivial, since the
generator belongs to the order and is prime to the conductor.
All the ratios thus reduce to \(\F_l\).

Here are exact instructions for the reductions. The CM invariant
of discriminant \(-43\) is \(-960^3\). One direct check uses the
integer nature of the invariant by class number one and evaluates
\[
 \frac{(1+240\sum_{n\ge1} n^3 x^n/(1-x^n))^3}
 {x\prod_{n\ge1}(1-x^n)^{24}},\qquad x=-\exp(-\pi\sqrt{43}).
\]
For example \(20.6008<\pi\sqrt{43}<20.6009\) can be refined by
squaring rational bounds on the square root and using the
alternating arctangent series for \(\pi\).
Specifically use \(16\arctan(1/5)-4\arctan(1/239)\) with
twenty terms and first omitted terms, and round \(\sqrt{43}\)
outward at twenty decimal places. This gives
\(20.60080069431386010<\pi\sqrt{43}<20.60080069431386011\).
Summing the exponential through degree 100, bounding the positive
tail by twice its first term and reciprocating gives
\[
 1.1302797208117892< -10^9 x <1.1302797208117895.
\]
In the formula for the invariant one may replace the numerator by
\(1+720x\) and the reciprocal product by \(1+24x\) with errors
at most \(10^6 |x|^2\) each. Indeed the sum starting at \(n=2\)
is bounded by \(10|x|^2\) by a geometric series, and expanding
the logarithm of the reciprocal product leaves at most
\(100|x|^2\) after \(24x\). Thus the value is within \(1/2\)
of the stated integer.

Over \(\F_l\) use \(y^2=x^3+Ax+B\) and the following points
of orders indicated by the subscripts.
\[
\begin{aligned}
 (A,B)&=(8498515941995267,2012778807858007),\\
 P_{43}&=(481340227563892,3802942748911686),\\
 P_{27}&=(7538187118118615,13755798242185),\\
 P_{2053}&=(1254806244606132,2758717755302966).
\end{aligned}
\]
The invariant and orders follow by substitution and the group law.
To recover multiplication by \(\sqrt{-43}\) up to sign, use the
normalized quotient by \(P_{43}\). Its coefficients are
\((\omega^4 A,\omega^6 B)\) with
\(\omega=686457504\), \(\omega^2=-43\bmod l\).
Divide the image coordinates by \(\omega^2,\omega^3\), respectively,
and denote the resulting images of the other points by \(Q_{27}\)
and \(Q_{2053}\). Indeed the reduction of the CM endomorphism has
degree \(43\) and has a rational kernel as a subgroup, since the
prime splits in \(K\). There is only one Frobenius-stable line of
order \(43\). To see this, Frobenius in the CM order is
\(\pm(1\pm b\sqrt{-43})\), \(b=288\cdot27\cdot2053\), by the
norm \(l\) and the two units. Equivalently the reduced CM action
is defined over \(\F_l\) and its centralizer in the rational
endomorphism algebra is \(K\). The term \(b\sqrt{-43}\) acts
on \(43\)-torsion as a nonzero square-zero map since \(43\nmid b\)
and its CM factor has degree \(43\). This proves uniqueness.
The isomorphism back is unique up to sign. A twist of the original
curve therefore makes no difference to the ratios. Inertness at
\(3,2053\) ensures that \(P_d,Q_d\) are bases at \(d=27,2053\).
Indeed the free rank-one CM torsion module modulo \(d\) is generated
by any point of full order, by reduction modulo the underlying
prime.

Use the lines \(H\) generated by \(P_{2053}+mQ_{2053}\) for
\(0\le m<2053\) and by \(Q_{2053}\) at infinity. Give them
weights \(\chi_H\) equal to the quadratic symbols modulo \(2053\)
of \(1+43m^2\) and \(43\), respectively. On the \(27\)-side
use \(C=\langle uP_{27}+vQ_{27}\rangle\) with pairs
\((1,v)\) for \(0\le v<27\), and \((u,1)\) for
\(u=0,3,\ldots,24\). With \(z^2=-43\) in the quadratic order
modulo \(27\), assign the label \(i\) by
\[
 (u+vz)^4=(1+3z)^{4i}\quad\text{modulo scalar units}.
\]
There are four lines per label. The fourth power kills the residual
group, and \(1+3z\) generates the principal quotient of order nine.
The weights and labels follow from the ideal action of
Section~\ref{cmproof10}. Changing from the origin of that section
to the two chosen bases translates the labels and can reverse all
weights, since the local actions commute. A different choice of
generator can be incorporated in \(h\). Such changes simply choose
a conjugate, a generator or an inverse in the index computation.

For \(E/H:y^2=F_H(x)\) with normalized differential, let \(P_C'\)
be the image of the specified generator of \(C\).
Compute the following nine products in \(\F_l^\times\).
\[
 c_i=\prod_H\prod_{C:\,i(C)=i}
   \left(\prod_{j=1}^{13} F_H(x(j P_C'))\right)^{\chi_H}.
\]
For clarity the quotient by any line used here is evaluated by
V\'elu's formula \cite{velu10}. For each kernel abscissa \(z\)
up to sign let \(t=3z^2+A,\ v=z^3+Az+B\).
The new coefficients are \(A-10\sum t\) and
\(B-14\sum(2v+zt)\). The new abscissa at \(x\) is
\(x+\sum(2t/(x-z)+4v/(x-z)^2)\), and the ordinate is multiplied
by its derivative. For \(s=8,\ L=(l-1)/3^s\), direct powering gives
\(c_i^L=3^{L a_i}\) with
\[
 (a_i)_{i=0}^8=(72,5583,4590,1815,3633,4383,390,3267,3024).
\]
This equality, checked by the indicated loops, uses no approximations.

By Lemma~\ref{kernel11}, the reductions of \(h^i E_9^\circ\)
are a constant independent of \(i\) times \(c_i^{-4}\).
Indeed the denominator cancels by the sum of weights, and the
other factors depend only on \(H\) and the number of lines per
label. By Lemma~\ref{unit15} and its norm computation,
\(N_{D_9/D_3}E_9^\circ=(E_3^\circ)^4\). Write
\[
 u_i=\sum_{j\equiv i\bmod 3}a_j\bmod 3^8,\qquad
 b_i=4a_i-u_i,\qquad d_i=b_{i+1}-b_i
\]
with indices cyclic modulo nine. Thus the residue exponents in
base \(3^L\) for the \(L\)-th powers of the conjugates of
\((h-1)\xi_3\) and \((h-1)\xi_9\) are respectively
\(-(u_{i+1}-u_i)\) and \(-d_i\). Here group ring operations
on units are multiplicative. Raising to the fourth power is
invertible on this target. The exponent maps kill torsion units
since there is no \(3\)-torsion.

Now \((u_0,u_1,u_2)=(2277,5922,5436)\). The difference
\(u_2-u_1\) is nonzero modulo \(3^6\).
The lattice \((V_3)_3\) is free of rank one over
\(\Z_3[\zeta_3]\), since it is killed by \(1+h+h^2\), has
rank two and is torsion-free over \(\Z_3\). The valuation of
\((h-1)\xi_3\) for the uniformizer \(h-1\) equals \(4+2k_3\)
by Lemma~\ref{unit15}. If \(k_3\ge4\), it belongs to
\(3^6(V_3)_3\), contradicting this residue. The lower bound of
Theorem~\ref{four14} proves equality \(k_3=3\).

Finally the matrix \((d_{i+j})_{0\le i<9,\ 0\le j<8}\)
modulo \(3^8\) has exponents
\[
 1,\ 1,\ 1,\ 1,\ 2,\ 2,\ 6,\ 6.
\]
For a short verification, take an entry of least valuation \(v\),
divide its row by the unit part of that entry, subtract multiples
of this row to clear its column, and discard the pivot row and
column. Repetition gives the displayed list. These are the
homomorphisms of Lemma~\ref{mat15} from the nine conjugate
reductions, up to a sign. Hence \(12+2k_9\le20\), as desired.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{growth15}]
Put \(X=W+3=N_3\), so \(\mathcal R=\Z_3[[X]]\) by translation
in the maximal ideal. The ring \(Z_\infty/Y\) is
\(J(3)=\Z/3^k\Z\). Thus
\(k_9-k=\ell(Y/H_3Y)\), where \(H_3=N_9/N_3\) is the polynomial
in the proof of Theorem~\ref{sharp15}. If this difference vanishes
then \(Y=0\) by Nakayama's lemma. Otherwise it is one and
\(\mathfrak mY=H_3Y\), where \(\mathfrak m=(3,W)\), since the
quotient is the residue field. As \(H_3\equiv3\bmod\mathfrak m^2\)
we get \(\mathfrak mY=3Y+\mathfrak m^2Y\), whence
\(\mathfrak mY=3Y\) by Nakayama's lemma on \(\mathfrak mY/3Y\).
In particular \(Y/3Y\) has dimension one. Lifting its generator,
successive approximation writes every element as a \(\Z_3\)-multiple
of the lift since \(Y\) is complete and separated for the
\(\mathfrak m\)-adic topology. One may use \(X\) itself as generator.

For all \(q=3^i\), \(H_q\equiv3\bmod\mathfrak m^2\) by the same
polynomial formula, so \(H_qY=3Y\) by the same argument.
Iteration proves the two formulas for \(J(3^a)\).
The extension of \(Z_\infty/Y\) by \(Y\) gives \(r_\infty\le2\).
Since \(3^k Z_\infty\subset Y\) is cyclic over \(\Z_3\), its
length equals the least power exponent killing it, allowing infinity.
The exponent needed for \(Z_\infty\) is at least \(k\) by its
quotient, hence equals \(k+\ell(3^k Z_\infty)\).
Corollary~\ref{small15} gives the threshold. Moreover
\(3^k J(3^{k+1})=0\) says \(3^k Z_\infty=3^kY=X3^k Z_\infty\).
Nakayama's lemma makes this equivalent to \(3^k Z_\infty=0\).

For the indicated pair of fields, Lemma~\ref{cert15} and the
surjection onto \(J(3)\) verify the hypotheses. Suppose
\(27 Z_\infty=0\) and \(Y\ne0\), and set \(s=\ell(Y)\), so
\(1\le s\le3\). There is a \(\lambda\in3\Z_3\) with
\(X^2=\lambda X\) in \(Z_\infty\), since \(XY\subset3Y\).
The ideal \(I_0\) must be
\[
 (27,\ X^2-\lambda X,\ 3^s X).
\]
Indeed the right side is contained in \(I_0\) and its quotient
has at most \(3^{3+s}\) elements by reduction to the two generators
\(1,X\), while \(Z_\infty\) has exactly this order.
If \(s<3\) all three generators are necessary. The constant term
forces the first, and reduction modulo three forces the second.
The quotient by the first two is free over \(\Z/27\Z\) on \(1,X\)
by division by the distinguished quadratic, so the third is
necessary as well. In a local ring a nonminimal generating
list has a redundant member by reduction modulo the maximal
ideal and Nakayama's lemma. This contradicts two-generation of
\(I_0\). Thus \(s=3\), giving the quadratic ring in the statement.
When \(Y=0\) we have the first ring. Both are killed by \(27\),
proving the converse.
\end{proof}

\subsection{Exact indices from the base field and the full splitting level}\label{proofexact16}

Schoof \cite{schoof16} uses the Galois action on quotients by
cyclotomic units. Kucuksakalli \cite{kuc16} treats elliptic units
in ring class fields of prime conductor. We use power residues
for an index in a norm kernel at composite conductor. The key
point is that separation can be certified on the base field
before evaluating the large unit matrix.

For the separation and principality arguments take only
the hypotheses of Theorem~\ref{dihedral9}. Use
\(D_q=D(q)\), \(G_q=\Gal(D_q/M)=\langle h\rangle\) and
\[
 \mathcal V_q=
 \ker(N_{D_q/M}:U_{D_q}\longrightarrow U_M)^{\tau=-1}
 \otimes\Z_p .
\]
Here \(U\) denotes units modulo roots of unity. The rank
is \(q-1\), since the \(\tau\)-negative unit rank of \(D_q\)
is \(q\) by Dirichlet and the norm image has rank one as
it contains the \(q\)-th powers of the base units on this sign.
Only assertions about the discriminant units and their index
require the additional hypotheses of Lemma~\ref{unit15}.
The base space is
\[
 E^-=\big(\mathcal O_M[1/p]^\times/
                 (\mathcal O_M[1/p]^\times)^p\big)^{\tau=-1}.
\]
It has dimension two over \(\F_p\). The two primes above \(p\)
contribute one negative valuation direction since \(p\nmid h_M\).
The ordinary units contribute one negative direction by the
unit ranks of \(M\) and \(K\), with no \(p\)-torsion.
Norm and extension from \(R\) identify the space with the analogous
negative space over \(R\). Indeed \(c\) fixes both primes and
the ordinary unit ranks over \(M\) and \(R\) coincide.

For precision \(s\ge1\), fix any finite abelian extension of
\(M\) containing \(D_q\) and \(\mu_{p^s}\), and take an
absolute degree-one prime there outside a prescribed finite
set including the primes over \(p\) and the ramified primes.
In the discriminant calculation take the ring class field of
conductor \(rpq\) with \(\mu_{p^s}\) adjoined, omitting primes
of bad reduction as well. It is abelian over \(K\) and contains
\(D_q\) by the construction in Section~\ref{rayunit15}. Its residue field
\(\F_l\) contains \(\mu_{p^s}\). A residue map means reduction
followed by powering to \((l-1)/p^s\) and recording the exponent
in a fixed generator of \(\mu_{p^s}(\F_l)\). It kills the torsion
in the unit groups in use. Reduction of its output modulo \(p\)
is the corresponding order-\(p\) test. The orbit of the map
on \(\mathcal V_q\) consists of precomposition by the \(q\)
powers of \(h\), allowing repetitions.

\begin{lemma}[Separation by two base characters]\label{sep16}
If the order-\(p\) tests at two such primes are independent on
\(E^-\), the two orbits of maps are jointly injective on
\(\mathcal V_q/p\mathcal V_q\) after reduction modulo \(p\).
Such a pair exists for every \(q,s\) and every auxiliary
extension as above. Under the additional hypotheses of
Lemma~\ref{unit15}, for the matrix of Lemma~\ref{mat15}
with these rows, if no exponent reaches \(s\), then
\[
 \sum_i t_i=(q-1)v_p(24)+2a+2k_q .
\]
At large enough precision no exponent reaches \(s\).
\end{lemma}
\begin{proof}
The injection of \(\mathcal V_q/p\mathcal V_q\) into
\(D_q^\times/D_q^{\times p}\) follows from saturation. Indeed the
norm map has torsion-free target after quotient by roots of
unity, the sign is a direct summand over \(\Z_p\), and a root of
a unit in the field is itself a unit. There is no \(p\)-torsion
among the roots of unity because \(M\) is unramified at \(p\),
so \([M(\mu_p):M]=p-1\) and \(D_q/M\) has \(p\)-power degree.
Every invariant class in the latter
multiplicative quotient comes from \(M^\times/M^{\times p}\),
uniquely. In fact if \(x\) represents it, the roots
\((\sigma x/x)^{1/p}\) in \(D_q\) are unique and form a cocycle.
By Hilbert 90 they are \(\sigma y/y\) for a common \(y\), so
\(x/y^p\) lies in \(M\). Uniqueness follows because a root in
\(D_q\) of a base element must be fixed.

For an invariant unit class its descended representative has
valuations divisible by \(p\) outside \(p\), by absence of
ramification there. Its prime-to-\(p\) divisor divided by \(p\)
is principal in the ring of \(p\)-integers since the class group
of that ring has no \(p\)-torsion. Dividing by a corresponding
\(p\)-th power gives a \(p\)-unit. Injectivity of restriction
preserves its negative sign. Thus
\[
 (\mathcal V_q/p\mathcal V_q)^{G_q}\ \hookrightarrow\ E^- .
\]
The residue tests on the left agree with the base tests because
the comparison is by a \(p\)-th power of a local unit at the
chosen prime. A nonzero common kernel of the orbits would be
stable and contain a nonzero fixed class, since
\((h-1)^q=0\) modulo \(p\). This proves injectivity.

For existence repeat the Kummer argument of
Corollary~\ref{twores11}. The auxiliary field is abelian over
\(M\), so no nontrivial base class becomes a \(p\)-th power
there. Otherwise adjoining one root would produce a normal
degree-\(p\) field containing \(\mu_p\), impossible as
\([M(\mu_p):M]=p-1\). Kummer theory and Chebotarev over the
auxiliary field give degree-one primes for any prescribed
pair of independent characters, since higher degree primes have
density zero.

Any lift of the matrix of rows in a lattice basis now has a
maximal minor which is a unit. Elementary row operations over
\(\Z_p\) therefore turn this matrix into the identity with
additional zero rows. On the actual columns we recover exactly
their Smith exponents up to truncation. The sum before truncation
is the index valuation in Lemma~\ref{unit15} plus \(a\), as in
Lemma~\ref{mat15}. This finite sum is independent of the primes,
so every larger precision suffices.
\end{proof}

\begin{proposition}[One orbit and principality]\label{orbit16}
One orbit separates \(\mathcal V_q\) for a suitable choice
of prime if and only if \(\mathcal I_q\) is principal in
\(\mathcal S_q\). Under the additional hypotheses of
Lemma~\ref{unit15}, this is also equivalent to existence of one
orbit giving equality in Lemma~\ref{mat15} with no truncation.
\end{proposition}
\begin{proof}
Take \(h=h_q\) from Lemma~\ref{reg12}, since the orbit of
maps is independent of the chosen generator. Put
\[
 \mathcal B_q=\Lambda_q/(1+h+\cdots+h^{q-1})
       =\Z_p[[t]]/(N_q(t^2))=\mathcal S_q\oplus t\mathcal S_q.
\]
The middle equality follows by summing the geometric progression
as in Lemma~\ref{link12}. We first prove an exact sequence of
\(\mathcal B_q\)-modules
\[
 0\longrightarrow\mathcal V_q\longrightarrow\mathcal B_q^2
 \xrightarrow{\ (-\mathcal F,\,2\mathcal G)\ }
 \mathcal I_q\mathcal B_q\longrightarrow0 .
\]
In the notation of Lemma~\ref{reg12}, the kernel of the local norm
is \(t\mathcal U_q\), generated over \(\mathcal B_q\) by
\(tu_q,tv_q\). Indeed \(t\omega_q=0\) and the two positive
generators suffice after multiplication by \(t\). It is free
on these generators by rank, since the local multiplicative
groups upstairs and downstairs have ranks \(2q+1\) and \(3\).
In the opposite pair the two images in \(\Lambda_q e_q\) are
\(t^2 e_q\) times the stated coefficients. Multiplication by
\(t^2\) embeds \(\mathcal B_q\) in \(\Lambda_q\), by the relation
\(tN_q(t^2)=0\) and coprimality of \(t,N_q(t^2)\) in the
factorization domain before quotienting.

Every local norm-zero element has valuation zero. On local units
the kernel of reciprocity consists exactly of images of completed
ordinary units, by the exact sequence used in Lemma~\ref{link12}
before projecting to the \(c\)-signs. Taking the negative
\(\tau\)-part gives the opposite pairs. The global norm of such a
preimage is zero in the completed base units, because localization
there is injective by rank one and the base unit condition.
Consequently the kernel is the image of \(\mathcal V_q\).
The right hand ideal has full rank \(q-1\) over \(\Z_p\), since
\(J(q)\) is finite. Hence the kernel also has rank \(q-1\),
the rank of \(\mathcal V_q\), proving injectivity.

The ring \(\mathcal B_q\) is local and reduces modulo \(p\) to
\(\F_p[t]/(t^{q-1})\). If the ideal over \(\mathcal S_q\) is
principal, one of the two given generators generates it by
Nakayama's lemma. That generator has zero annihilator over
\(\mathcal B_q\) by full rank. Eliminating its coordinate proves
\(\mathcal V_q\simeq\mathcal B_q\). Conversely, if
\(\mathcal V_q\simeq\mathcal B_q\), the injection in the sequence
remains injective modulo \(p\), as its cokernel is torsion free
over \(\Z_p\). One coordinate of the image of a basis vector is
a unit, since otherwise \(t^{q-2}\) kills both reduced coordinates.
The resulting relation expresses one generator in terms of the
other over \(\mathcal B_q\), and taking the even component gives
the same conclusion over \(\mathcal S_q\).

Finally, separation for one orbit means that the lifted row
map has a maximal minor which is a unit, by reduction modulo \(p\).
In the discriminant calculation this is also equivalent to
equality of the index sum when no exponent is truncated, by
factoring the minors as in Lemma~\ref{mat15}.
Choose the lifts by translating
a single lifted functional. The resulting equivariant map lands
in the augmentation ideal of \(\Lambda_q\), since the group sum
kills \(\mathcal V_q\). Explicitly its coefficients at \(h^{-i}\)
are the functional evaluated on \(h^i x\). This ideal is free of
rank one over \(\mathcal B_q\) on \(h-1\), and is a direct summand
over \(\Z_p\). The unit minor and equal ranks give an isomorphism.
Conversely, for \(\mathcal V_q\simeq\mathcal B_q\) the invariant
space modulo \(p\) is one-dimensional. One of the two primes of
Lemma~\ref{sep16} detects its generator. Its orbit alone is
injective modulo \(p\) by the fixed vector argument. For the
index calculation choose the precision large enough as in
Lemma~\ref{sep16} to obtain equality.
\end{proof}

\begin{lemma}[Two independent orbits through the third layer]\label{cert16}
In the example of Theorem~\ref{four14},
\[
 k_3=3,\qquad k_9=k_{27}=4,\qquad
 \mathcal I_9\ \text{is principal}.
\]
\end{lemma}
\begin{proof}
Use the two primes \(l=1+43(n\cdot81\cdot2053)^2\) with
\(n=96,132\), in this order. The first is the prime of
Lemma~\ref{cert15}. The second is \(20718783604849969\).
The same primality criterion works for the latter with prime
divisors \(2,3,11,43,2053\) of \(l-1\), and respective witnesses
\(13,3,2,2,2\). Both primes split in the required ring class field
by the same principal generator argument at conductor
\(81\cdot2053\), and \(3^8\mid l-1\). Use precision eight and
the generator \(3^{(l-1)/3^8}\), whose order follows from the
witness for three.

For the base test put \(\alpha=10147+458w\) and use \(w,\epsilon\)
from the proof of Theorem~\ref{four14}. The columns
\(\alpha/(\tau\alpha),\epsilon\) are negative classes.
For \(\epsilon\) this uses that \(-1\) is a cube. At the indicated
square roots of \(2053\) in the two residue fields the exponents
with respect to \(3^{(l-1)/3}\) are
\[
\begin{array}{r|cc}
 \sqrt{2053}\bmod l &\alpha/(\tau\alpha)&\epsilon\\ \hline
 199951542044783&0&1\\
 8964775752984032&2&1
\end{array}
\]
These entries follow by substituting \(w=(1+\sqrt{2053})/2\)
and powering to \((l-1)/3\). Changing either square root negates
its entire row. Thus the base tests are independent for any choices
of primes upstairs.

Here are all inputs for repeating the discriminant products of
Lemma~\ref{cert15} with \(81\) in place of \(27\). At the first
prime keep \(A,B,P_{43},P_{2053},\omega\) and take
\[
 P_{81}=(584899010984430,5302137949469831).
\]
At the second use
\[
\begin{aligned}
 (A,B)&=(6342363378109308,4228242252072872),\\
 P_{43}&=(13169513185707742,13192237852981010),\\
 P_{81}&=(18936427985042751,8825679090971625),\\
 P_{2053}&=(14174077043056548,18254591633819713),\\
 \omega&=943879068 .
\end{aligned}
\]
In each field check the invariant and the point equations by
substitution, multiply the three points by their indicated orders
and verify \(27P_{81}\ne0\). The quotient by \(P_{43}\) has the
coefficients \(\omega^4 A,\omega^6 B\), with \(\omega^2=-43\).
The uniqueness argument of Lemma~\ref{cert15} applies since
\(43\nmid n\cdot81\cdot2053\) in both cases.

Form \(Q_{81},Q_{2053}\) and the weighted lines \(H\) as there.
For \(C\) use the 108 pairs \((1,v)\), \(0\le v<81\), and
\((u,1)\), \(u=0,3,\ldots,78\). With \(z^2=-43\) modulo \(81\)
the label \(i\) now runs modulo \(27\), determined by
\((u+vz)^4=(1+3z)^{4i}\) modulo scalar units. Use \(j=1,\ldots,40\)
in the product defining \(c_i\). In order of increasing label,
the exponents \(a_i\) of \(c_i^{(l-1)/3^8}\) are as follows,
with three consecutive rows per prime.
\[
\begin{array}{rrrrrrrrr}
5646&1356&2676&1914&1023&1995&5184&162&5235\\
570&5601&1164&6531&1044&3063&1929&2178&5658\\
3573&5922&1908&1755&3012&6423&3948&1275&1713\\ \hline
1086&3036&1035&1332&606&459&2859&2184&5070\\
6345&4482&555&276&1983&1050&1290&2970&5895\\
3549&4683&846&4656&4770&63&3123&4905&2982
\end{array}
\]
In particular each entry can be checked by comparing two powers
modulo \(l\) after the indicated products.

To specify the lower conductors, for \(m\mid n'\) let
\(T_m\) on a vector of length \(n'\) sum entries with equal
indices modulo \(m\). Repeat shorter vectors periodically when
adding them to longer ones. Work modulo \(3^8\) and put
\[
\begin{aligned}
 x_3&=T_3(a_i)/13,\qquad x_9=(T_9(a_i)+x_3)/4,\\
 b_{27}&=4((a_i)-x_9),\qquad b_9=T_9 b_{27},\quad b_3=T_3 b_{27}.
\end{aligned}
\]
Indeed the exponents of the conjugates of \(E_{27}^\circ\)
are \(-4(a_i)\) up to a constant. By the norm computation in
Lemma~\ref{unit15} its norms to \(D_9\) and \(D_3\) are
\((E_9^\circ)^4/E_3^\circ\) and \((E_3^\circ)^{16-3}\).
This explains the factor \(13\) and gives the exponents
\(-4x_3,-4x_9\) for these lower units up to constants.
Hence \(-b_q\) records the conjugates of \(\xi_q\) up to a
constant by norm compatibility. All constants disappear on
taking first differences.

For \(q=3,9,27\) let \(d_i=(b_q)_{i+1}-(b_q)_i\) at each prime
and form its \(q\)-by-\((q-1)\) block \((d_{i+j})\) as in
Lemma~\ref{cert15}. The relative orientation of the two blocks
can be checked both ways. The generator is fixed by the class
of \(1+3\sqrt{-43}\), up to a common Artin convention. The
endomorphism used at each prime gives one of the two signs of
\(\sqrt{-43}\), which invert the class modulo scalars. The
torsion bases only translate labels and possibly reverse all
weights in a block. Translation permutes rows and inversion of
the generator amounts to reversing columns up to a row permutation
and sign, since a backward difference is a shifted negative
forward difference.

The pivot procedure of Lemma~\ref{cert15} gives the following
lists. A superscript in parentheses denotes multiplicity. Both
orientations of the second block give the same list.
\[
\begin{array}{c|c|c|c}
 q&\text{first block}&\text{stacked blocks}&\text{stacked sum}\\ \hline
 3&5^{(2)}&5^{(2)}&10\\
 9&1^{(4)},2^{(2)},6^{(2)}&1^{(4)},2^{(2)},6^{(2)}&20\\
 27&1^{(22)},3^{(2)},7^{(2)}&1^{(22)},3^{(2)},6^{(2)}&40
\end{array}
\]
No exponent is truncated. Subtract \((q-1)+2a\) from the
last column and divide by two using Lemma~\ref{sep16}.
This gives the three lengths. At nine the first block alone
gives equality, so Proposition~\ref{orbit16} proves principality.
At twenty-seven that block alone would overestimate the length
by one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{exact16}]
The ideal \(\mathcal I_q\) is nonzero of finite index and has
at most two generators. Lemma~\ref{sep16} and
Proposition~\ref{orbit16} therefore prove the assertion on orbits.

Suppose \(r_\infty=1\). By the finite generation in the proof of
Theorem~\ref{sharp15} and Nakayama's lemma the class of one
generates \(Z_\infty\) over \(\Z_p\). Hence
\[
 I_0=(W-\rho,p^e),\qquad \rho\in p\Z_p,\qquad
 e\in\{1,2,\ldots,\infty\},
\]
where \(p^\infty\) denotes zero in this formula. Indeed choose
\(\rho\) representing the image of \(W\) and divide by
\(W-\rho\). For \(d_*=v_p(N_p(\rho))\), allowing infinity, we get
\[
 v_p(N_{p^a}(\rho))=d_*+a-1,\qquad
 k_{p^a}=\min(e,d_*+a-1).
\]
Every factor \(H_q(\rho)\) for \(q\ge p\) has valuation one
by the factorization in Theorem~\ref{sharp15}, since
\(N_q(\rho)\in p\Z_p\). The two entries of the minimum cannot
both be infinite by finiteness of \(J(p)\).

At \(a=1\) the ring \(\mathcal S_p\) is a discrete valuation
ring by the Eisenstein polynomial \(N_p\). For \(a\ge2\), the
class of \(W-\rho\) is nonzero modulo \(p\) in \(\mathcal S_q\).
Thus if \(\mathcal I_q\) is principal it must be generated by
\(W-\rho\), since the other generator vanishes modulo \(p\).
This occurs exactly when \(p^e\) maps to zero in
\(\Z_p/(N_q(\rho))\), equivalently \(e\ge d_*+a-1\).
The length formula gives the strict increase criterion.

For the example the lengths of Lemma~\ref{cert16} and
Theorem~\ref{growth15} give \(\ell(Y)=1\), so \(Z_\infty\)
has length four. We now show why this ring is cyclic additively.
Since \(P(3)=0\), the presentation of \(A^+(3)\) in
Lemma~\ref{link12} gives
\[
 v_3(\mathcal F(-3))=3 .
\]
Indeed \(\mathcal G(-3)\) is divisible by \(27\) from \(J(3)\),
so the other generator \(-3\mathcal G(-3)\) has valuation at
least four. A generator of the principal ideal \(\mathcal I_9\)
must specialize at \(-3\) to an element of valuation three.
Hence \(\mathcal F\) itself generates \(\mathcal I_9\), since
its multiplier specializes to a unit and \(\mathcal S_9\) is local.

Factor \(N_9=(W+3)H_3\), where
\(H_3=W^3+33W^2+27W+3\) is Eisenstein at three. For a root
\(\pi\) of \(H_3\) normalize its valuation by \(v_\pi(\pi)=1\).
The determinant of multiplication by \(\mathcal F\) on
\(\mathcal S_9\) gives
\[
 4=k_9=v_3(\mathcal F(-3))+v_\pi(\mathcal F(\pi)).
\]
Indeed over \(\Q_3\) the determinant is the product of the
linear value and the field norm on the cubic factor. The residue
degree is one. This computation does not require an integral
product decomposition. Thus \(v_\pi(\mathcal F(\pi))=1\).
The constant coefficient is divisible by three, so this forces
the coefficient of \(W\) to be a unit. Hensel lifting and division
give \(\mathcal F=(W-\lambda)U\) with \(U\) invertible and
\(\lambda\in3\Z_3\). It follows that
\[
 v_3(\lambda+3)=3,\qquad v_3(\lambda)=1,\qquad
 v_3(\mathcal G(\lambda))=4 .
\]
The last equality uses the length four already proved and
evaluation at \(\lambda\). Thus \(I_0=(W-\lambda,81)\) and the
asserted ring follows.

Every factor \(N_{3q}/N_q\) for \(q\ge3\) evaluates at
\(\lambda\) to three times a unit by the congruence modulo
\((3,W)^2\) in Theorem~\ref{growth15}. Thus
\(v_3(N_{3^a}(\lambda))=a+2\). Evaluation in the two positive
presentations gives the asserted cyclic groups since
\(v_3(\lambda\mathcal G(\lambda))=5\). Comparing orders gives
the ramified class order.

Finally \(A^-(3^a)\) is generated by the classes of \(1,W\).
The subgroup on \(W\) is \(J(3^a)\) via
Theorem~\ref{split14}. The additional relation is
\(3^a\cdot1+Q_{3^a}(\lambda)W=0\), which suffices since the
quotient has order \(3^a\). The coefficient
\[
 Q_{3^a}(\lambda)=\big(N_{3^a}(\lambda)-3^a\big)/\lambda
\]
has valuation \(a-1\). The two relations have entry gcd of
valuation \(\min(a-1,l_a)=m'_a\) and determinant of valuation
\(a+l_a\), proving the Smith formula. Corollary~\ref{small15}
now gives the first splitting level \(1+4=5\).
\end{proof}

\begin{center}
\begin{tikzpicture}[y=8mm]
\node[block] (a) at (-4.7,0) {Base characters\\Lemma~\ref{sep16}};
\node[block] (b) at (0,0) {One orbit\\Proposition~\ref{orbit16}};
\node[block] (c) at (4.7,0) {Unit index\\Lemma~\ref{unit15}};
\node[block] (d) at (0,-2) {Three lengths\\Lemma~\ref{cert16}};
\node[block] (e) at (-4.7,-2) {Growth law\\Theorem~\ref{growth15}};
\node[main] (f) at (0,-4) {Both signs\\Theorem~\ref{exact16}};
\node[block] (g) at (4.7,-2) {Ray coordinates\\Lemma~\ref{link12}};
\draw[arr](a)--(d);\draw[arr](b)--(d);\draw[arr](c)--(d);
\draw[arr](d)--(f);\draw[arr](e)--(f);\draw[arr](g)--(f);
\end{tikzpicture}
\end{center}

In this example the minimum is one orbit at \(a=1,2\) and
two orbits at every \(a\ge3\). The result specifies the additive groups and the order of the
marked class. The valuation of \(\lambda+3\) leaves its leading
unit undetermined. No claim of arbitrarily large arithmetic splitting
thresholds follows from this example.

\subsection{Capitulation in the reflection fields}\label{proofcap17}

The normal closure permits a trace calculation on the nonnormal
fields. We use \(N_1=1\) throughout. For \(0\le i<a\) put
\[
 L_{i,a}=N_{p^a}/N_{p^i}
         =\prod_{j=i}^{a-1}H_{p^j}.
\]
The divisibility follows from the factorization in
Theorem~\ref{sharp15}. Each \(H_{p^j}\) is Eisenstein, being monic
with constant \(p\) and reducing to \(W^{d_{j+1}'}\) modulo \(p\).

\begin{lemma}[Extension of ideals]\label{transfer17}
In the presentations \(J(p^i)=\mathcal R/(I_0,N_{p^i})\),
the map \(j_{i,a}\) is multiplication by
\[
 (1-W)^{-(p^a-p^i)/2} L_{i,a}.
\]
Write \(I_0=HI\) with \(H\) the common divisor and \(I\) the
remaining ideal of Theorem~\ref{refnow12}. Put
\(C_0=\mathcal R/I\), a finite ring, and write
\(C_0[L]\) for the kernel of multiplication by \(L\).
Multiplication by \(H\) embeds \(C_0/N_{p^i}C_0\) into
\(J(p^i)\). In this subgroup,
\[
 \ker j_{i,a}=
 \frac{C_0[L_{i,a}]+N_{p^i}C_0}{N_{p^i}C_0}.
\]
The union of these kernels over \(a>i\) is the whole indicated
subgroup. If \(N_{p^i}\in I\), then
\(\ker j_{i,a}\simeq C_0[p^{a-i}]\) for all \(a>i\).
\end{lemma}
\begin{proof}
The assertions for \(i=0\) are immediate, so take \(i>0\).
Set \(q=p^a\), \(u=p^i\), \(h=h_q\). Extension of ideals and
norm preserve the subgroups on primes above \(p\). By
Lemmas~\ref{reg12} and~\ref{link12} the norms on \(J\) are
the natural reductions. More explicitly the compatible generators
\(t e_q\) of the positive signs project to one another, and taking
the quotient by the full local multiplicative groups gives \(J\).
On the class groups of the quadratic fixed fields this is still
norm. Indeed extension to \(D(q)\) identifies the source with the
\(c\)-fixed part, with inverse half the norm. Transitivity of norms
and the identity of norm after extension with multiplication by two
give the assertion at \(D(u)\). This also proves surjectivity.

For a class lifted from \(B(q)\) to \(D(q)\), applying norm down
to \(D(u)\) followed by extension back is the trace
\(\sum_{j=0}^{q/u-1}h^{uj}\). Extension of ideals is transitive,
so on the fixed parts this computes \(j_{i,a}\) after the
surjective norm. To express the trace in \(W\), multiply it by
\(h^{-(q-u)/2}\), which permutes its summands since \(q/u\) is odd.
Substitute \(h=(1+t)/(1-t)\) in the resulting Laurent polynomial.
The geometric sum gives
\[
 h^{-(q-u)/2}\sum_{j=0}^{q/u-1}h^{uj}
 =(1-t^2)^{-(q-u)/2}
 \frac{(1+t)^q-(1-t)^q}{(1+t)^u-(1-t)^u}
 =(1-W)^{-(q-u)/2} L_{i,a}.
\]
The quotient is taken before passage to the finite group ring.
The expression is even, so it acts on the positive sign. This
proves the map formula.

By finiteness of \(J(q)\), \(H\) is coprime in the factorization
domain \(\mathcal R\) to \(N_q\), as in the proof of
Theorem~\ref{refnow12}. Cancelling common factors shows that
\(Hx\in(HI,N_u)\) exactly when \(x\in(I,N_u)\), proving the
embedding. For a representative \(x\in\mathcal R\) the kernel
condition is
\[
 L_{i,a}(x-N_u y)\in HI\qquad\text{for some } y\in\mathcal R .
\]
As \(H\) and \(L_{i,a}\) share no irreducible factor, this requires
\(x-N_u y=Hz\) with \(L_{i,a}z\in I\), and these identities
also suffice. This proves the asserted kernel description.
The ideal \((p,W)\) acts nilpotently on \(C_0\), and
\(L_{i,a}\in(p,W)^{a-i}\). Thus the kernels exhaust the indicated
subgroup. If \(N_u\in I\), then all \(N_{p^j}\) for \(j\ge i\)
vanish in \(C_0\). The factorization in Theorem~\ref{sharp15}
makes each \(H_{p^j}\) there \(p\) times a unit, proving the last
assertion.
\end{proof}

In particular, the eventual dimension of the one-step kernel
is \(r(I)\). In fact \(N_{p^i}\in(p,W)^i\) eventually vanishes in
\(C_0\), and \(C_0[p]\) and \(C_0/pC_0\) have equal order.
For each \(i\ge1\), all classes of \(J(p^i)\) eventually
capitulate if and only if \(H\) is a unit. The quotient by the
union of the kernels is \(\mathcal R/(H,N_{p^i})\), which
vanishes exactly in that case by locality. Equivalently,
\(Z_\infty\) is finite, since a proper principal ideal of
\(\mathcal R\) cannot have finite colength.

\begin{proof}[Proof of Theorem~\ref{cap17}]
Write \(u=q/p\), \(L=H_u\), \(S=\mathcal S_q\) and
\(\mathfrak c=\mathcal I_q\). Lemma~\ref{transfer17} gives an
exact sequence
\[
 J(u)\xrightarrow{j_{a-1,a}} J(q)\longrightarrow
       \mathcal R/(I_0,L)\longrightarrow0.
\]
The last term is \(J(q)/LJ(q)\). Norm after extension is
multiplication by \(p\), so the kernel has exponent dividing
\(p\). Taking lengths proves the formula.

In \(S\) multiplication by \(L\) identifies
\(\mathcal R/(N_u)\) with \(LS\), by cancellation before taking
the quotient. Under this identification the kernel of extension,
up to the unit in Lemma~\ref{transfer17}, is
\[
 (\mathfrak c\cap LS)/L\mathfrak c .
\]
The image of \(\mathfrak c\) in \(S/LS=\mathcal R/(L)\)
is a nonzero ideal in a discrete valuation ring. Indeed \(L\)
is Eisenstein and the quotient by the ideal is finite. If the
displayed kernel vanishes, \(\mathfrak c/L\mathfrak c\) is
therefore cyclic, so Nakayama's lemma gives principality.
Conversely, if \(\mathfrak c=zS\), the reduction of \(z\)
is nonzero in this domain. Thus \(zx\in LS\) implies \(x\in LS\),
giving the required equality of ideals.

By Lemma~\ref{link12},
\[
 \mathfrak c/(p,W)\mathfrak c
   \simeq\Z_p^2/(\mathcal L_q+p\Z_p^2).
\]
The left hand side has dimension one exactly for a principal ideal,
and the lattice has index \(q>1\). This proves the primitive vector
test. Lemma~\ref{sep16} and Proposition~\ref{orbit16} give the orbit
test under the hypotheses stated here. Reduction from each higher
ring sends its coordinate ideal onto \(\mathfrak c\), so failure
of principality persists.

Suppose \(r_q<d_a'\). Write \(d=(q-1)/2\). As the reduction of
\(N_q\) is \(W^d\) and \(d_a'\le d\), the reduction of \(I_0\)
is exactly \((W^{r_q})\). In the discrete valuation ring
\(\mathcal R/(L)\), \(W\) is a uniformizer and \(p\) has
valuation \(d_a'\). Every member of \(I_0\) therefore has valuation
at least \(r_q\) there, and one attaining order \(r_q\) modulo
\(p\) has exactly that valuation. The residue degree is one, giving
the claimed length.

For the assertion at three, if \(Z_\infty=0\) both sides are one.
Otherwise \(W^2\in3Z_\infty\) by the residual dimension bound.
For \(j\ge1\) each factor \(H_{3^j}\) is three times a unit in
\(Z_\infty\). Indeed it is Eisenstein of degree \(3^j\ge3\)
and its leading monomial belongs to \(3WZ_\infty\).
Hence the image of \(j_{i,i+b}\) is
\[
 3^b Z_\infty/N_{3^{i+b}}Z_\infty
     =3^b Z_\infty/N_{3^i}3^b Z_\infty.
\]
It vanishes precisely when \(3^b Z_\infty=0\), by Nakayama's
lemma since \(i\ge1\). Corollary~\ref{small15} gives the splitting
identity. For Theorem~\ref{exact16} the additive exponent is
\(3^4\), even though \(J(3)\) has exponent \(3^3\). In this
example the first extension \(J(3)\to J(9)\) is injective, while
each subsequent one-step kernel has order three, by the formula
already proved.
\end{proof}

\begin{corollary}[Transfer on both signs]\label{bothcap17}
Keep the hypotheses of Theorem~\ref{cap17}. For \(1\le i<a\)
write \(j^\pm_{i,a}:A^\pm(p^i)\to A^\pm(p^a)\) for extension
of ideals on the respective signs. For either group
Lemma~\ref{transfer17} holds with \(I_0\) replaced by its
presentation ideal
\[
 \mathfrak b_+=(\mathcal F,W\mathcal G),\qquad
 \mathfrak b_-=WI_0
\]
and \(H,I\) replaced by the corresponding common divisor and
remaining ideal. The injection of Theorem~\ref{split14}
identifies \(\ker j_{i,a}\) with \(\ker j^-_{i,a}\).

In the example of Theorem~\ref{exact16}, put
\(s_i^+=\min(i+2,5)\), \(s_i^-=\min(i+2,4)\). For \(b\ge1\)
the two kernels are cyclic with
\[
 \ell(\ker j^\pm_{i,i+b})=s_i^\pm-(s_{i+b}^\pm-b)_+ .
\]
The whole positive sign capitulates in exactly five steps.
On the negative sign the classes that ever capitulate are
precisely the image of \(J(3^i)\), and these all capitulate
in exactly four steps.
\end{corollary}
\begin{proof}
The same compatible generators \(t e_q,e_q\) used in
Lemma~\ref{link12} give reduction for norms on the two
signs. The trace argument of Lemma~\ref{transfer17} applies
on each, since extension and norm commute with \(c\) and
the trace is even. On the positive sign extension from the
reflection field agrees with extension in the normal tower
by transitivity. The cancellation argument applies unchanged
to each presentation ideal by the finiteness of its quotients.
On the negative sign the multiplier commutes with the injection
by \(W\), and the induced map on constant terms is multiplication
by \(p^{a-i}\) from \(\Z/p^i\Z\) to \(\Z/p^a\Z\), an injection.
This proves the kernel identification.

In the example, evaluation at \(\lambda\) in the proof of
Theorem~\ref{exact16} gives cyclic groups of exponents
\(s_i^+,s_i^-\) for \(A^+(3^i),J(3^i)\), respectively.
The multiplier from level \(i\) to level \(i+b\) has valuation
\(b\) there. Thus each image has length
\((s_{i+b}^\pm-b)_+\). Subtracting from the source lengths and
using the injection on the negative side proves the formula.
For \(i\ge1\), \(s_{i+b}^+>b\) for \(b<5\) and
\(s_{i+b}^->b\) for \(b<4\), with equality at the respective
thresholds.
\end{proof}

\section{Propagation and integral localization}\label{proofstrict14}
\begin{proof}[Proof of Theorem~\ref{strict14}]
A finite \(p\)-group acting on a nonzero finite \(\F_p\)-vector space
has a nonzero fixed vector. Indeed the cardinality of the fixed set
is divisible by \(p\) by counting orbits, and zero is fixed.
Thus \(A(L_w)[p]=0\) above \(p\) by the local hypothesis and the
decomposition group action. In particular \(A(L)[p]=0\).
Inflation--restriction gives an isomorphism
\[
 H^1(F,A[p])\xrightarrow{\ \sim\ }
 H^1(L,A[p])^{\Gal(L/F)}
\]
since both outer terms with coefficients \(A(L)[p]\) vanish.
Locally above \(p\) the same argument gives injectivity. Hence
a fixed strict class descends to a class vanishing above \(p\)
and satisfying Kummer at every other place by the preimage
hypothesis. It is zero by \(R_1(A/F)=0\).
The fixed vector argument now gives \(R_1(A/L)=0\).
For each intermediate field restriction to \(L\) is injective on
\(H^1\) by the same vanishing of \(A(L)[p]\). It preserves strict
local conditions by functoriality, so \(R_1(A/F')=0\).

For \(n>1\), use the sequence
\[
 0\longrightarrow A[p^{n-1}]\longrightarrow A[p^n]
 \xrightarrow{\ p^{n-1}\ }A[p]\longrightarrow0 .
\]
The last arrow sends a Kummer class to the level-one Kummer class
of the same point, by multiplying a division point by \(p^{n-1}\).
It kills each strict class globally by the preceding paragraph.
A lift through the first arrow satisfies Kummer at every place,
since its image in \(H^1(F'_v,A)\) is that of the given class
and hence zero. Above \(p\) the first arrow is injective on \(H^1\)
since \(A(F'_v)[p]=0\). Thus the lift is strict. Induction proves
the conclusion.

For the sufficient conditions, split places require no argument.
At a good finite place away from \(p\), Kummer equals unramified
cohomology. Indeed reduction has uniquely \(p\)-divisible kernel
by the formal group, and a division point lifts over an unramified
extension by the finite \'etale map \([p]\) on the abelian scheme.
Thus the Kummer image lies in unramified cohomology. Its size is
\(\#\widetilde A(k_v)[p]\), equal to the order of the cokernel of
Frobenius minus one on \(A[p]\) by equality of kernel and cokernel
orders. This cokernel computes the unramified group by procyclic
cohomology. For unramified extensions inertia is unchanged, giving
the preimage assertion. At the ramified good places in the statement,
\(A(F_v)[p]=0\) by reduction, and the fixed vector argument gives
\(A(L_w)[p]=0\). Both Kummer images vanish, and restriction is
injective by inflation--restriction. This proves Theorem~\ref{strict14}.
\end{proof}

\subsection{A criterion for integral localization without splitting at two}
In this subsection and the next two \(D\) denotes a number field
and \(p=2\). The following consequence of strict vanishing separates a Selmer
assertion from a statement about points. For an elliptic curve \(A/\Q\), write \(s_{2,\infty}(A)\) for its \(2^\infty\)-Selmer corank
over \(\Q\). All the local maps below are localization followed
by the inverse of the local Kummer map on its image.

\begin{proposition}[Sign criterion for full localization]\label{locsign17}
Let \(A/\Q\) be an elliptic curve with \(A(\Q_2)[2]=0\) and
\(R_1(A/\Q)=0\) at \(p=2\). Let \(D/\Q\) be finite multiquadratic.
Assume the local preimage condition of Theorem~\ref{strict14}
away from two for \(D/\Q\), including the real place. Write
\(\mathcal X_D=\operatorname{Hom}(\Gal(D/\Q),\{\pm1\})\) for its character group, including
the trivial character, and \(A^\chi\) for the twist by \(\chi\).
Set \(b=[D:\Q]\) and
\(t=\#\{\chi\in\mathcal X_D:w(A^\chi)=-1\}\). Then
\[
 \operatorname{corank}_{\Z_2}\Sel_{2^\infty}(A/D)=t,\qquad
 \operatorname{corank}_{\Z_2}\Sha(A/D)[2^\infty]=t-\rk A(D).
\]
For all \(n\ge1\) the arrows
\[
 A(D)/2^n A(D)\ \longrightarrow\ \Sel_{2^n}(A/D)
 \ \longrightarrow\ \prod_{w\mid2}A(D_w)/2^n A(D_w)
\]
are injective. The second is an isomorphism at every level if
and only if \(t=b\). In that case the first is an isomorphism
at every level if and only if every \(A^\chi(\Q)\) has positive
rank. In particular, when \(t=b\) the first arrow is an
isomorphism under finiteness of \(\Sha(A/D)[2^\infty]\).
\end{proposition}
\begin{proof}
Theorem~\ref{strict14} gives the second injection and Kummer
theory gives the first. Its fixed-vector argument gives
\(A(D_w)[2]=0\) at every dyadic place and \(A(D)[2]=0\).
The pro-two completion at \(w\) is free over \(\Z_2\) of rank
\([D_w:\Q_2]\). Indeed a sufficiently small open formal subgroup
is isomorphic via the logarithm to a nonzero ideal of the local
ring. In the finite quotient by this subgroup retain the
two-primary part and take its preimage. This is a finitely
generated abelian pro-two group with no two-torsion and with
the stated rank. The remaining odd index does not affect quotients
by powers of two. The right group therefore has order \(2^{nb}\),
including for ramified dyadic completions.

Since \(A(D)[2^\infty]=0\), the sequence with middle term
\(A[2^\infty]\) and map \([2^n]\) identifies
\(\Sel_{2^n}(A/D)\) with \(\Sel_{2^\infty}(A/D)[2^n]\).
Indeed the global cohomology lift is unique and the local
Kummer condition at each level is the vanishing of its image
in cohomology with coefficients in \(A\).
The direct limit of the second injections thus embeds the
infinite Selmer group into the product of the local point groups
tensored with \(\Q_2/\Z_2\).

Take Pontryagin duals and tensor with \(\Q_2\). By the
restriction and corestriction argument in the proof of
Corollary~\ref{te}, the \(\chi\)-component of the Selmer space
has dimension \(s_{2,\infty}(A^\chi)\), and the same component of the
local space has dimension one. For the latter statement one
can also use the formal logarithm and the normal basis theorem
on \(D\otimes_\Q\Q_2\). The injection before dualizing gives
\(s_{2,\infty}(A^\chi)\le1\). The parity theorem
\cite[Theorem~1.4]{dd} now gives
\[
 s_{2,\infty}(A^\chi)=\frac{1-w(A^\chi)}2.
\]
Summing and then using the infinite Kummer sequence proves the
two formulas.

A cofinitely generated two-primary group of corank \(t\) is the
sum of \(t\) copies of \(\Q_2/\Z_2\) and a finite group, by
duality and the structure theorem. Its \(2^n\)-torsion thus has
order between \(2^{nt}\) and a fixed multiple thereof. If \(t=b\)
the second injection is onto by the lower bound. If \(t<b\)
it cannot be onto for unbounded \(n\). Finally the left term has
order \(2^{n\rk A(D)}\), and
\(\rk A(D)=\sum_\chi\rk A^\chi(\Q)\) by the rational character
projectors. Each summand is bounded by \(s_{2,\infty}(A^\chi)\le1\).
This proves the two criteria, including the finiteness implication.
\end{proof}

In particular let \(A_1,\ldots,A_s\) be elliptic curves over \(\Q\)
of odd conductor with \(A_i(\Q_2)[2]=0\),
vanishing \(R_1\) at two and root number \(-1\) for each curve.
Let \(\mathcal T\) consist of odd primes of simultaneous good
reduction at which none of their reductions has a point of
order two. Use any vector space of positive square classes
supported on \(\mathcal T\) whose elements are local squares at
all bad primes of the curves. In the compositum of the associated
quadratic fields the second arrow is an isomorphism at every
level for every curve over every finite subfield. In fact each
such field is totally real, all bad primes split, and the possible
ramified odd primes satisfy Theorem~\ref{strict14}. Each twisting
character has conductor prime to each curve conductor \(N_i\),
even when the character ramifies at two. The coprime-conductor
root number formula \cite[Theorem~2.15]{ckd17} gives
\[
 w(A_i^\chi)=w(A_i)\chi(-N_i)=-1
\]
by positivity and the imposed splitting. Apply
Proposition~\ref{locsign17}. The argument assumes no finiteness
of a Tate--Shafarevich group or rank formula. The first arrow
requires the separate criterion just proved.

\subsection{Two simultaneous towers}
We now fix the curves
\[
 E_*:\ y^2+y=x^3-x,\qquad E_\diamond:\ y^2+y=x^3-1 .
\]
\begin{lemma}[The base descent for conductor 37]\label{base37}
For \(E=E_*\), one has \(E(\Q)[2]=0\) and
\(\dim_{\F_2}\Sel_2(E/\Q)=1\).
\end{lemma}
\begin{proof}
Completing the square gives \(Y^2=x^3-x+1/4\).
Put \(f(Z)=Z^3-4Z+2\), and \(B=\Q(\vartheta)\) for a root of
\(f\). The polynomial is Eisenstein at two and its discriminant
is \(148\). Thus the three nonzero two-torsion points form a
single orbit. The order \(\Z[\vartheta]\) is maximal away from
two by the discriminant and at two by Eisenstein. The field is
totally real. Its Minkowski bound is \(6\sqrt{148}/27<3\).
The unique prime above two is generated by \(\vartheta\),
of norm of absolute value two. Thus the class number is one.

The two-descent map takes values in the kernel of the norm from
\(B^\times/B^{\times2}\) to \(\Q^\times/\Q^{\times2}\). Indeed
\(E[2]\) identifies by the Weil pairing with the norm-one sign
vectors on the three roots. The product map on signs splits by
the diagonal, giving the asserted cohomology description. The
Kummer map on a point away from these roots and infinity is
\(x-\vartheta/2\) by the usual descent pairing, since the
function for a root has divisor twice its point minus twice
infinity and leading coefficient one at infinity. This also
follows by pairing the cocycle of a half point against the
three root points. For local images one can avoid the excluded
finite set by continuity, since multiplication by two has open
image locally.

At every odd prime a nonintegral \(x\) has even valuation by
the equation, and all three differences have that valuation
in the base normalization. For integral \(x\) away from 37
the roots are distinct in reduction. A positive valuation is
possible only at a root in the residue field of the base and
is even by the product formula for \(Y^2\), since the other
factors are units. At 37 there is one simple and one double
root in reduction. The simple root lifts over the base and
the other two roots form a ramified quadratic pair, since
the discriminant has valuation one. For a lift of the double
root the quadratic factor has valuation exactly one, by
completing the square in the monic quadratic whose discriminant
has valuation one. This cannot occur for a point on the curve.
The simple root is handled as before. At two the norm-square
condition forces even valuation since there is only one prime
of residue degree one. Hence every Selmer class is represented
by a unit.

The norm-positive unit square classes have dimension two by
Dirichlet's theorem and the negative norm of \(-1\). At the real
place the signs of the differences in increasing order of the
roots are \(+++\) or \(+--\). The unit \(\vartheta-1\) has
norm one and signs \(--+\), since precisely two roots of \(f\)
are less than one. This cuts the dimension to at most one.
The point \(P=(0,0)\) has signs \(+--\) and hence a nonzero
Kummer image, giving the reverse bound.
\end{proof}

\begin{lemma}[The base descent for conductor 243]\label{base24314}
The curve \(E_\diamond\) has no rational point of order two
and \(\dim_{\F_2}\Sel_2(E_\diamond/\Q)=1\).
\end{lemma}
\begin{proof}
Complete the square to get \(Y^2=x^3-3/4\).
The two-torsion abscissae are the halves of the roots of
\(X^3-6\), an irreducible cubic. For a root \(\xi\), the
field \(M=\Q(\xi)\) has ring of integers \(\Z[\xi]\), since
the polynomial discriminant is \(-972\) and it is Eisenstein
at both two and three. The Minkowski bound is
\(8\sqrt{972}/(9\pi)<9\). The unique primes above two and
three are principal, by the norms \(-2\) and \(6\) of
\(\xi-2\) and \(\xi\). The only root modulo five is one
and the norm of \(\xi-1\) is five. Modulo seven the three
roots are \(3,5,6\), with the prime at six generated by
\(\xi+1\) and that at three principal by
\(N(\xi-3)=-21\) and principality above three. The third is
then principal by the product relation. This accounts for
every prime ideal of norm below nine, so the class number is one.

As in Lemma~\ref{base37}, the Kummer image is represented by
\(x-\xi/2\) with square norm. The unique prime above each of
two and three has residue degree one, so the square norm
forces even valuation at both. At any other prime, negative
valuation of \(x\) is even by the equation, and for integral
\(x\) a positive order of the difference can occur only at the
single degree-one prime corresponding to the simple root
\(2x\) in the residue field. It is again even by the norm
condition. Thus the Selmer classes are represented by units.
There is one real embedding and one complex pair. Dirichlet's
theorem gives dimension two for units modulo squares, and the
norm of \(-1\) is negative. This leaves dimension at most one.
For the lower bound, \((1,0)\) has infinite order. Indeed at
five the group has order six by the bijectivity of cubing,
and at seven it has order twelve by direct evaluation.
Reduction bounds the torsion order by six (the residual
characteristics are distinct and each is prime to the other
order). The cubic excludes two-torsion and the tangent at
\((1,0)\) has slope three, giving doubling abscissa seven,
so the point does not have order three. The Kummer sequence
now gives the claim.
\end{proof}

Let \(\mathcal T_0\) consist of primes \(q\) outside \(\{2,3,37\}\)
for which the two cubics in Lemmas~\ref{base37} and~\ref{base24314}
are irreducible modulo \(q\). Write \(\mathcal P_0\subseteq\mathcal T_0\)
for those splitting in both \(\Q(\sqrt{-7})\) and
\(\Q(\sqrt{-23})\). Put
\[
 \mathcal L=\Q(\sqrt q:q\in\mathcal T_0),\qquad
 \mathcal D=\Q\big(\sqrt d:\ d>0\text{ squarefree, supported on }
             \mathcal P_0,\ d\equiv1\bmod4\big).
\]
The second set of classes is a vector space since removing an
odd square preserves the residue modulo four. The condition
allows both dyadic unit classes \(1,5\bmod8\).
The first field permits ramification at two.

The two splitting fields of the cubics have Galois group \(S_3\)
by irreducibility and the nonsquare discriminants \(148,-972\).
Their quadratic subfields are \(\Q(\sqrt{37})\) and
\(\Q(\sqrt{-3})\). A nontrivial common Galois quotient would
have a quotient of order two, so the fields intersect trivially.
The maximal abelian subfield of the compositum is generated by
the two displayed square roots by abelianization. The classes of
\(-7,-23\) are independent modulo their span. The Chebotarev
density theorem therefore gives densities \((2/6)^2=1/9\) for
\(\mathcal T_0\) and \(1/36\) for \(\mathcal P_0\).
Moreover \(-1,2\) are independent modulo the four classes
\(37,-3,-7,-23\), as seen from the odd prime valuations and
the sign. Thus each of the four odd residues modulo eight occurs
with a quarter of the respective density, by adjoining \(\Q(\mu_8)\).
Both densities are among rational primes.

\begin{corollary}[Two simultaneous integral localization maps]\label{twocurves14}
For either \(E=E_*\) or \(E_\diamond\), every finite subfield
\(D\subset\mathcal L\) and every \(n\ge1\), the map
\[
 \Sel_{2^n}(E/D)\ \longrightarrow\
       \prod_{w\mid2} E(D_w)/2^n E(D_w)
\]
is an isomorphism. Also
\(\operatorname{corank}_{\Z_2}\Sel_{2^\infty}(E/D)=[D:\Q]\).
If \(D\subset\mathcal D\), then in addition
\[
 E(D)/2^nE(D)\ \xrightarrow{\ \sim\ }\ \Sel_{2^n}(E/D),
 \qquad \rk E(D)=[D:\Q].
\]
The latter conclusion uses the Heegner point computations specified
below. It holds over the larger tower for each \(E,D\) satisfying
\(\#\Sha(E/D)[2^\infty]<\infty\).
\end{corollary}
\begin{proof}
The descents in Lemmas~\ref{base37} and~\ref{base24314}
give \(\dim_{\F_2}\Sel_2(E/\Q)=1\). The polynomials for twice
the abscissae of nonzero two-torsion are \(X^3-4X+2\) and
\(X^3-6\), both Eisenstein at two. The respective points
\((0,0)\) and \((1,0)\) are locally indivisible by two.
Indeed the duplication formula on completing the square would
require a root in \(\Q_2\) of the respective polynomials
\[
 X^4+2X^2-2X+1,\qquad X^4-4X^3+6X+3.
\]
Roots must be integral by monicity. For even \(X\) both values
are odd. For odd \(X\) both are two modulo four. Thus the local
Kummer images are nonzero, giving strict vanishing over \(\Q\).
Since the rational groups have no two-torsion, the points are
nontorsion. The rational Selmer coranks are at least one and
at most one by the level-one calculation. Both signs are negative
by \cite[Theorem~1.4]{dd}.

At \(q\in\mathcal T_0\), Frobenius cycles the three nonzero
vectors on both two-torsion modules. Thus there is no point of
order two on either reduction. Both discriminant classes are
squares modulo \(q\), since the permutations are even. Quadratic
reciprocity gives \((q/37)=(37/q)=1\) and \((q/3)=(-3/q)=1\).
In particular \(q\) is a local square at both odd bad primes.
The conductors are \(37,243\), respectively. The family criterion
following Proposition~\ref{locsign17} now proves the first part,
including the assertion under finiteness.

For the stronger assertion over \(\mathcal D\), use the rational
twist theorem for \(37\mathrm a1\) and \(243\mathrm a1\) in
\cite[Definition~4.1, Theorem~4.3, Examples~6.1 and~6.2,
Table~1 and Remark~6.3]{kl13}, with auxiliary fields
\(\Q(\sqrt{-7})\) and \(\Q(\sqrt{-23})\), respectively.
The identification at \(243\) is recorded in \cite{crem14}.
In each auxiliary field \(K\), two and the respective bad prime
split. The splitting at two here concerns \(K\). For the twist
parameter the congruence \(d\equiv1\bmod4\) allows also
\(d\equiv5\bmod8\).
The verification of the nonvanishing condition \textup{(F)} on
the Heegner logarithm is the external computation in Table~1 of
\cite{kl13}. Every quadratic subfield
has a positive squarefree representative congruent to one modulo
four and supported on primes split in the auxiliary field with
Frobenius of order three. Its character is trivial on the negative
of each conductor by the preceding local calculation. The cited
rank theorem therefore gives rank one for every such rational
twist, as for the two base curves. Proposition~\ref{locsign17}
gives the assertion for every finite \(D\subset\mathcal D\).
\end{proof}

For example, truncate the two prime sets at \(2^{25}\). In order
\(1,3,5,7\bmod8\), their sizes by residue class are respectively
\[
 (57331,57284,57397,57392),\qquad
 (14204,14285,14260,14313).
\]
Prime factorization gives independence of all the prime classes.
In the second list the map to \((\Z/4\Z)^\times\) is onto
since the class \(3\bmod8\) occurs. Its kernel has codimension one.
Thus the two number fields obtained by truncation have degrees
\(2^{229404}\) and \(2^{57061}\), respectively. In the larger
example the unconditional conclusion concerns the Selmer maps.
The prime enumeration is described below. The proof of the
infinite-family assertion uses no numerical prime count.

Passing to inverse limits over \(n\) gives the corresponding
isomorphisms of completed modules. For points over the smaller
tower all Smith exponents of localization are zero.

\subsection{A tower with imaginary fields and a rank formula}
We keep \(p=2\) and write \(A=E_\diamond\), the curve of conductor
\(243\) in Lemma~\ref{base24314}. Two additional local facts
make it possible to drop the splitting conditions at three and
at infinity for this curve.

Let \(\mathcal P_{\rm irr}\) be the primes \(q>3\) at which \(X^3-6\)
is irreducible, and let \(\mathcal P_{\rm split}\) be those primes in
\(\mathcal P_{\rm irr}\) splitting in \(\Q(\sqrt{-23})\).
The densities are \(1/3\) and \(1/6\), respectively. Indeed
the first splitting field has group \(S_3\) with quadratic field
\(\Q(\sqrt{-3})\), disjoint from \(\Q(\sqrt{-23})\).
Chebotarev therefore gives these densities by counting three-cycles.
For odd \(q\) write \(q^*=(-1)^{(q-1)/2}q\). Define
\[
 \mathcal M=\Q(\sqrt{-1},\sqrt 2,\sqrt q:q\in\mathcal P_{\rm irr}),
 \qquad \mathcal N_{23}=\Q(\sqrt{q^*}:q\in\mathcal P_{\rm split}).
\]
For a finite subfield \(D\subset\mathcal M\), identify the
characters of \(D/\Q\) with the square classes \(d\) satisfying
\(\sqrt d\in D\), including \(1\). Write \(D_0\) for the
subfield generated by the square roots of those classes of even
two-adic valuation. Thus \(D_0\) is defined by a kernel of
codimension zero or one in the character space.

\begin{proposition}[Two possible Selmer coranks]\label{imag18}
For every such \(D\) the strict groups \(R_n(A/D)\) vanish for
all \(n\ge1\), and
\[
 \operatorname{corank}_{\Z_2}\Sel_{2^\infty}(A/D)
       =[D_0:\Q]\in\{[D:\Q],[D:\Q]/2\}.
\]
The Selmer localization map is an isomorphism at every level
exactly when \(D=D_0\). If \(D_0\subset\mathcal N_{23}\), then
\[
 \rk A(D)=[D_0:\Q],\qquad
 \#\Sha(A/D)[2^\infty]<\infty,\qquad
 A(D_0)/2^n A(D_0)\ \xrightarrow{\ \sim\ }\ A(D)/2^n A(D)
\]
for all \(n\ge1\). This last part uses the same external
Heegner computation as Corollary~\ref{twocurves14}.
\end{proposition}
\begin{proof}
At three the local module \(A[2]\) has no fixed vector,
since \(X^3-6\) is Eisenstein there. The same is true over
every completion of \(D\) at three, by the fixed-vector argument
of Theorem~\ref{strict14}. Multiplication by two is bijective
on an open pro-three subgroup of the local points. It is also
bijective on the finite quotient, since any element of order two
in the quotient would lift to one of order two by correcting
its double in that open subgroup. Thus both Kummer images are
zero. Restriction on \(H^1\) is injective by inflation--restriction.
At infinity complex conjugation interchanges two of the nonzero
two-torsion points and fixes the third. Hence on \(A[2]\) the
image of conjugation minus one is the line fixed by conjugation.
This is also the kernel of the norm, so \(H^1(\R,A[2])=0\).
The local preimage condition follows in both cases. Every other
ramified odd prime belongs to \(\mathcal P_{\rm irr}\), where the
good reduction has no point of order two. The argument of
Corollary~\ref{twocurves14} at two is unchanged. This proves
the strict assertion.

Write a squarefree representative as \(d=\pm 2^e\prod q\)
with \(e=0,1\) and \(q\in\mathcal P_{\rm irr}\). Each such prime is
\(1\bmod3\), since otherwise cubing would be bijective modulo
\(q\). Here \(\chi_d\) denotes the character of the square class
\(d\), with the corresponding fundamental discriminant as
index in the earlier convention. Its conductor is prime to
three. The fundamental discriminant is \(d\)
or \(4d\), so
\[
 \chi_d(-243)=\operatorname{sgn}(d)(d/3)=(-1)^e,
 \qquad w(A^{\chi_d})=-(-1)^e
\]
by \cite[Theorem~2.15]{ckd17}. The negative signs are exactly
the characters inflated from \(D_0\). Proposition~\ref{locsign17}
now gives the corank and the criterion for localization. Its
proof also shows that each character outside that kernel
has Selmer corank zero and therefore rank zero.

If \(D_0\subset\mathcal N_{23}\), each of its character classes has
a representative that is a product of distinct \(q^*\), by
the independence at the primes \(q\). Such a representative
is \(1\bmod4\), possibly negative, and its absolute value is
supported on \(\mathcal P_{\rm split}\). These are precisely the
conditions on the parameter in \cite[Definition~4.1]{kl13}
for this curve and auxiliary field. Since \(\chi_d(-243)=1\),
\cite[Theorem~4.3(3)]{kl13} gives rank one, as for the base
curve. Summing ranks and using Proposition~\ref{locsign17}
proves the rank assertion and corank zero for the indicated
Tate--Shafarevich group. A cofinitely generated two-primary
group of corank zero is finite.

Finally the inclusion of point groups is injective modulo
\(2^n\). Indeed if \(2^n Q\) is fixed by \(\Gal(D/D_0)\),
then every conjugate of \(Q\) differs from it by a point of
\(A(D)[2^n]=0\). The two finite groups have the same order
by equality of ranks and absence of two-torsion. This proves
surjectivity.
\end{proof}

In particular, for a finite \(K\subset\mathcal N_{23}\) both
localization arrows are isomorphisms over \(K\). Adjoining
\(\sqrt2\) doubles the degree without changing the rank or
any quotient of the points by \(2^n\). Indeed the even-valuation
kernel for \(K(\sqrt2)\) cuts out exactly \(K\). In that
quadratic step the index of the image of the points in the
product of local point quotients is \(2^{n[K:\Q]}\), by the
local orders and injectivity in Proposition~\ref{locsign17}.
This index concerns the composite map from points. Finiteness
of the two-primary Tate--Shafarevich group alone would not
identify that image with the full Selmer image.

\subsection{A quadratic step preserving the entire Selmer group}
We isolate a criterion over an arbitrary number field. Its
dyadic hypothesis is on the norm of points. The distinction
between invariants and all classes in a quadratic extension
is important here. For the local conditions used to study
invariants and the norm under quadratic extension see
Morgan and Paterson \cite[Section~4]{mp19}. For average
dimensions in multiquadratic extensions and local norm indices
see Paterson \cite[Sections~1 and~4]{patmulti19}.

\begin{proposition}[A full lower localization and zero dyadic norms]\label{normdescent19}
Let \(A/K\) be elliptic, \(L/K\) quadratic with involution
\(\tau\), and \(A^{[L]}\) its quadratic twist over \(K\).
Suppose every place \(v\mid2\) has a unique prolongation \(w\)
with \(A(L_w)[2]=0\) and
\[
             N_{L_w/K_v}A(L_w)\subseteq 2A(K_v),
             \qquad N_{L_w/K_v}P=P+\tau P.
\]
Assume the preimage condition of Theorem~\ref{strict14} for
\(L/K\) at all places away from two, including infinity.
Suppose that for every \(n\ge1\) the localization
\[
 \Sel_{2^n}(A/K)\longrightarrow\prod_{v\mid2}A(K_v)/2^n A(K_v)
\]
is an isomorphism. Then for all \(n\ge1\), restriction gives
isomorphisms
\[
 \begin{split}
 \Sel_{2^n}(A/K)&\xrightarrow{\ \sim\ }\Sel_{2^n}(A/L),\\
 A(K)/2^n A(K)&\xrightarrow{\ \sim\ } A(L)/2^n A(L),\\
 \Sha(A/K)[2^n]&\xrightarrow{\ \sim\ }\Sha(A/L)[2^n].
 \end{split}
\]
Moreover \(\Sel_{2^\infty}(A^{[L]}/K)=0\).
Neither two-primary Tate--Shafarevich group of \(A\) is
required to be finite. Both are divisible.
\end{proposition}
\begin{proof}
Theorem~\ref{strict14} gives \(R_n(A/L)=0\). At level one
the involution acts trivially on every dyadic quotient over \(L\)
since \(1-\tau=1+\tau\) modulo two and the norms are doubles.
Hence every upper Selmer class is invariant, by injectivity at
the dyadic places. As \(A(L)[2]=0\), inflation--restriction
gives a unique preimage \(x\in H^1(K,A[2])\), already Kummer
away from two by the preimage hypothesis.

To check the missing local conditions, pair \(x\) with any
\(y\in\Sel_2(A/K)\) by cup product using the Weil pairing.
Global reciprocity makes the sum of the local invariants zero.
The Kummer images are their own orthogonal complements under the
local Tate pairing \cite[Remark~4.5]{pat14}. Thus all summands away
from two vanish. At the dyadic places the components of \(y\)
can be prescribed independently in these images by the hypothesis.
It follows that \(x\) is Kummer also there. This proves
surjectivity at level one, and injectivity follows from the
same inflation--restriction argument.

Put \(b_0=[K:\Q]\). The lower Selmer group at level \(n\)
has order \(2^{nb_0}\) by the local structure in the proof of
Proposition~\ref{locsign17}. Over either field \(T=K,L\) we
have \(A(T)[2]=0\), so the finite Selmer groups identify
with the \(2^n\)-torsion of the infinite one as in that proof.
As the upper group at level one has order \(2^{b_0}\),
successive multiplication by two bounds the order at level \(n\)
by \(2^{nb_0}\). Restriction is injective at every level since
\(A(L)[2^n]=0\), and equality of orders proves the first
isomorphism. The direct limit of the lower localizations is a
sum of \(b_0\) copies of \(\Q_2/\Z_2\), since the local
completions are torsion free. Both infinite Selmer groups
are therefore divisible, as are their Tate--Shafarevich
quotients at two.

Identify \(A^{[L]}[2]\) with \(A[2]\) by the twist isomorphism
over \(L\), which is canonical on two-torsion for this quadratic
twist. A class in \(\Sel_2(A^{[L]}/K)\) restricts to
\(\Sel_2(A/L)\), hence belongs to \(\Sel_2(A/K)\) by the first
isomorphism and injectivity on cohomology. At \(v\mid2\) its
two Kummer representatives give \(P\in A(K_v)\) and
\(Q\in A(L_w)\) with \(\tau Q=-Q\), and \(P-Q=2B\) for
\(B\in A(L_w)\). Applying \(1+\tau\) yields
\(2P=2N_{L_w/K_v}B\), so \(P=N_{L_w/K_v}B\) by absence of
two-torsion. The norm hypothesis makes this a double over
\(K_v\). Thus the class lies in \(R_1(A/K)=0\). The twist has
no rational two-torsion, so its infinite Selmer group has zero
two-torsion and vanishes.

The rational anti-invariant space of \(A(L)\) has dimension
\(\rk A^{[L]}(K)=0\). Thus the two point groups have the
same rank. If \(2^nP\) for \(P\in A(L)\) lies in \(A(K)\),
then \(\tau P-P\in A(L)[2^n]=0\). This gives injectivity on
point quotients and their orders agree. The Kummer exact
sequences now give the last isomorphism.
\end{proof}

\paragraph{Allowing nonzero norm images.}
Keep the hypotheses of Proposition~\ref{normdescent19} except
for the norm inclusion. Put
\[
 W_v=N_{L_w/K_v} A(L_w)/2 A(K_v),\qquad
 W=\prod_{v\mid 2}W_v,\qquad a=\dim_{\F_2}W .
\]
Then localization gives
\[
 \Sel_2(A^{[L]}/K)\simeq W,\qquad
 \frac{\Sel_2(A/L)}{\operatorname{res}\Sel_2(A/K)}
       \hookrightarrow W .
\]
Consequently
\[
 1\le
 [\Sel_{2^n}(A/L):\operatorname{res}\Sel_{2^n}(A/K)]
 \le 2^{na}.
\]

Indeed the duality argument still identifies the upper
\emph{invariants} with the restricted lower group at level one.
Every class on the twist restricts to such an invariant, hence
is in the lower Selmer group on identifying the two-torsion
modules. The calculation with \(P-Q\) shows that its localization
is in \(W\). Conversely take any tuple in \(W\), and lift it
uniquely by the lower localization isomorphism for \(A\).
At each dyadic place \(P=B+\tau B\) has the same Kummer image
as the anti-invariant \(Q=B-\tau B\) over \(L_w\), since their
difference is \(2\tau B\). The latter point is a local point
of the twist under our identification. Restriction on local
cohomology is injective by the absence of two-torsion over \(L_w\),
so the local class satisfies the twist condition already over
\(K_v\). Away from two the twisted Kummer image is contained
in the ordinary one by the preimage assumption, since they agree
upstairs. They have the same dimension by local self-duality
for the common paired two-torsion module, using Tate cohomology at real places. This proves the
isomorphism. For the injection apply \(1+\tau\) to an upper
class. Its kernel consists of the invariants. Its image is
invariant, and the localization of the descended image lies
in \(W\) by the local norm formula and local injectivity.
The bound at higher levels follows by counting successive
multiplication-by-two kernels as in the proposition.

\subsection{The local calculation at two}
In this subsection and the next let \(U_2=\Q_2(\sqrt5)\), the unramified
quadratic extension, and fix a primitive eighth root of unity
\(\zeta\) with \(i=\zeta^2\). Put \(B_2=U_2(i)\) and
\(C_2=U_2(\zeta)\). The odd unit square classes of \(\Q_2\)
are generated by \(-1,5\), by the criterion modulo eight.
Thus adjoining square roots of odd units gives subfields of
\(B_2\). Adjoining in addition \(\sqrt{2u}\) for any odd unit
\(u\) gives a subfield of \(C_2=B_2(\sqrt2)\).
The involution of \(C_2/B_2\) negates every \(\sqrt{2u}\).
The polynomial of \(1-\zeta\) over \(U_2\) is Eisenstein,
as is that of \(1-i\). The ramification indices of \(C_2,B_2\)
over \(\Q_2\) are respectively four and two.

\begin{lemma}[Norm and regular module at two]\label{formnorm19}
Let \(A/\Q_2\) have good supersingular reduction. Let
\(K_2\subseteq B_2\) contain \(\Q_2\), and
\(L_2=K_2(\sqrt{2u})\) with \(u\in\Z_2^\times\).
Then \(L_2/K_2\) is quadratic,
\[
 N_{L_2/K_2}A(L_2)=2 A(K_2),\qquad
 A(K_2)^{\wedge 2}\simeq \Z_2[\Gal(K_2/\Q_2)]
\]
as a group equality and a module isomorphism, respectively.
\end{lemma}
\begin{proof}
For every subfield of \(C_2\) the reduction group has odd order,
since the reduction has no geometric points of order two.
Use a good integral Weierstrass equation. Supersingularity in
characteristic two gives \(a_1\) even and \(a_3\) odd.
Indeed a nonzero point of order two would have
\(a_1 x+a_3=0\) in the special fiber. If \(a_1\) were a unit
there would be such a point over the algebraic closure, and
smoothness excludes both coefficients vanishing. A change of
\(y\) by an integral multiple of \(x\) kills \(a_1\).
Use the remaining coefficients in this new equation.
For \(T=-x/y\), let \(\mathfrak F\) denote formal addition.
Then through degree four,
\[
 \mathfrak F(X,Y)= X+Y-a_2XY(X+Y)
       -a_3(2X^3Y+3X^2Y^2+2XY^3)+O((X,Y)^5).
\]
Here the higher terms have integral coefficients. Indeed putting
\(w=-1/y\) gives \(w=T^3+a_2T^5+a_3T^6+O(T^7)\).
The invariant differential is
\((Tw'/w-1)dT/(2-a_3w)\), with coefficients through degree
three given by \(1+a_2T^2+2a_3T^3\). Integrating and substituting
into the identity for the formal logarithm gives the displayed
addition law.

Write \(\mathfrak m_B,\mathfrak m_C\) for the maximal ideals in
\(B_2,C_2\). On \(\mathfrak m_B\) the logarithm identifies
the formal group with the additive ideal, preserving the
filtration by powers of \(\mathfrak m_B\). In fact the degree
\(j\) coefficient has denominator dividing \(j\) over \(\Z_2\)
by integrality of the differential. For \(j\ge5\) we have
\(j-2v_2(j)\ge2\), tending to infinity. For \(2\le j\le4\)
use the displayed differential, which gives logarithm terms
\(0,a_2 T^3/3,a_3 T^4/2\). Hence on each filtration quotient
the linear term gives the identity. Successive approximation
and completeness prove the claim. As the reduction has odd
order, the formal group gives the full pro-two completion.
In particular \(2\) maps this formal group onto the points
of parameter in \(2\mathfrak m_B=\mathfrak m_B^3\).
Also \(A(B_2)[2]=0\), whence \(A(C_2)[2]=0\) by the fixed
vector argument.

Let \(\tau\) be the nonidentity element of \(\Gal(C_2/B_2)\).
For a formal parameter \(T\in\mathfrak m_C\), write
\(T=a+b(1-\zeta)\) with \(a\in\mathfrak m_B\) and
\(b\in\mathcal O_{B_2}\). This is possible since \(1-\zeta\)
has a quadratic Eisenstein equation over \(B_2\), with trace
two and norm \(1-i\), hence \(\mathcal O_{C_2}=\mathcal O_{B_2}[1-\zeta]\). Thus
\[
 T+\tau T=2(a+b),\qquad
 T\tau T\equiv b^2(1-i)\pmod{\mathfrak m_B^2}.
\]
Terms of degree at least five in the formal addition, taken
together, lie in \(\mathfrak m_C^5\cap B_2=\mathfrak m_B^3\)
by symmetry. The cubic term has a factor \(T\tau T\) and
a factor \(T+\tau T\), and the outer quartic terms have
coefficient divisible by two. This gives
\[
 \mathfrak F(T,\tau T)\equiv
  2b-3a_3 b^4(1-i)^2
  =2(b+3i a_3 b^4)\equiv0\pmod{\mathfrak m_B^3},
\]
since \(b^4=b\) in the residue field \(\F_4\) and
\(i a_3\equiv1\bmod\mathfrak m_B\).
This proves the norm inclusion for formal points and hence for
all points after multiplying by the odd order of the reduction.
The involution restricts to the nonidentity element of
\(L_2/K_2\). A norm from \(L_2\) thus has a half over \(B_2\).
Since \(B_2/K_2\) is Galois, uniqueness of this half makes it rational over \(K_2\).
Conversely every double is a norm.

Finally \(\mathfrak m_B=(1-i)\mathcal O_{B_2}\) has a normal
integral basis as an ideal. Take a primitive cube root of unity
\(\xi_3\) in \(U_2\). The pair \(\xi_3,\xi_3^2\) is a
\(\Z_2\)-basis of \(\mathcal O_{U_2}\) by reduction, and
\(1-i,1+i=i(1-i)\) form an \(\mathcal O_{U_2}\)-basis of
\(\mathfrak m_B\). Their four products are the conjugates of
\(\xi_3(1-i)\). Taking invariants under \(\Gal(B_2/K_2)\)
gives the maximal ideal in \(K_2\), freely generated over the
quotient group ring by the corresponding orbit sum. The logarithm
and the odd reduction order give the required isomorphism.
\end{proof}

\subsection{Simultaneous stability and the complementary twist}
Use the following two pairs \((A,\mathcal M_A)\). For
\(A=E_\diamond\) let \(\mathcal M_A=\mathcal M\) as above.
For \(A=E_*\) put
\[
 \mathcal M_A=\Q\big(\sqrt2,\sqrt q:
   q\ne2,37\text{ prime},\ X^3-4X+2
                       \text{ irreducible modulo }q\big).
\]
For this latter curve write \(\mathcal H_7\) for the field
generated by \(\sqrt d\) for positive squarefree
\(d\equiv1\bmod4\) supported on the odd primes in this display
that split in \(\Q(\sqrt{-7})\). These primes have density
\(1/6\) by the same independence calculation as before
Corollary~\ref{twocurves14}, with just the first cubic and
the field of discriminant \(-7\).
For a finite subfield \(D\subset\mathcal M_A\) use \(D_0\)
as in Proposition~\ref{imag18}, namely the field of the classes
of even valuation at two. Set \(G_0=\Gal(D_0/\Q)\).

\begin{proposition}[Integral stability over both towers]\label{stablelocal19}
For every such \(D\) and every \(n\ge1\) there are isomorphisms
\[
 \Sel_{2^n}(A/D_0)\ \xrightarrow[\rm res]{\ \sim\ }\
 \Sel_{2^n}(A/D)\ \simeq\ (\Z/2^n\Z)[G_0].
\]
The group on the right is acted on via \(G_0\) and the last
isomorphism is noncanonical. The second localization arrow
of Proposition~\ref{locsign17} over \(D\) has cokernel
\[
            (\Z/2^n\Z)^{[D:\Q]-[D_0:\Q]}
\]
as an abelian group. The point quotients and the groups
\(\Sha[2^n]\) over \(D_0\) map isomorphically to those over
\(D\), and
\[
 \Sha(A/D)[2^\infty]\simeq
       (\Q_2/\Z_2)^{[D_0:\Q]-\rk A(D_0)} .
\]
If \(D\ne D_0\) the twist by \(D/D_0\) has zero
\(2^\infty\)-Selmer group over \(D_0\).
For \(E_\diamond\) assume now that \(D_0\subset\mathcal N_{23}\),
or for \(E_*\) assume that \(D_0\subset\mathcal H_7\).
In particular either condition holds for the corresponding
curve if \(D_0\subset\mathcal D\).
Then the cited computations of Kriz and Li give
\[
             \Sha(A/D)[2^\infty]=0,\qquad
             \rk A(D)=[D_0:\Q].
\]
The statements apply simultaneously to both curves throughout
\(\mathcal L(\sqrt2)\), with the last display subject to its
extra condition.
\end{proposition}
\begin{proof}
First \(D_0\) is a field with full Selmer localization at every
level. For \(E_\diamond\) this is Proposition~\ref{imag18}.
For \(E_*\) all defining square classes of \(D_0\) are positive
and represented by products of the indicated odd primes.
Each such prime \(q\) gives a three-cycle, hence
\((q/37)=(37/q)=1\) as in Corollary~\ref{twocurves14}.
Thus \(37\) splits completely and the family criterion following
Proposition~\ref{locsign17} applies. Both curves have good
supersingular reduction at two, directly from \(a_1=0\),
\(a_3=1\) and odd discriminant.

At every dyadic place the completion of \(D_0\) embeds into
\(B_2\) of Lemma~\ref{formnorm19} by the odd-unit description.
Its local completed point group is a free rank-one module for
the integral group ring over \(\Z_2\) of the decomposition group.
The product over the dyadic places is the induced module, since
the places form a single orbit. It is therefore free of rank
one over \(\Z_2[G_0]\). Reduction gives the regular module
claim over \(D_0\).

If \(D\ne D_0\), one has \(D=D_0(\sqrt{2u})\) for an odd
integer \(u\), possibly negative. Lemma~\ref{formnorm19} gives
all the dyadic hypotheses of Proposition~\ref{normdescent19}.
We verify the preimage condition over \(D_0\). For the ramified
good odd places the reductions have no two-torsion already
over the prime field. This remains true over the residue fields
of \(D_0\) by the fixed vector argument. The unramified good
places are covered by Theorem~\ref{strict14}. For \(E_\diamond\)
the arguments at three and infinity in Proposition~\ref{imag18}
remain valid over \(D_0\), since the completions at three have
two-power degree and any remaining real completion is \(\R\).
For \(E_*\) the real places split, and the extension at \(37\)
is unramified since \(2u\) is a unit there.

At this last place the discriminant of \(E_*\) is \(37\),
so the reduction is multiplicative of type \(I_1\) with trivial
geometric component group \cite[Chapter~IV]{advanced}.
Over a maximal unramified extension multiplication by two is
onto on the points. Indeed it is onto on the smooth reduction
torus over the algebraic closure, and bijective on the formal
kernel. Thus the local Kummer image is unramified. Its order
equals that of the full unramified cohomology, since the latter
is the order of the cokernel of Frobenius minus one on inertia
invariants of \(A[2]\). This equals the kernel order, hence
the order of rational two-torsion over the local field, also
the Kummer image order by the open pro-\(37\) subgroup.
The same holds after unramified base change. Inertia is unchanged,
which proves the preimage condition.

Proposition~\ref{normdescent19} now gives the restriction and
twist assertions. The module isomorphism follows by equivariance.
The infinite Selmer group is divisible of corank \([D_0:\Q]\)
also for \(D=D_0\), directly from the local isomorphism over
\(D_0\). Its quotient by the point contribution is divisible
of the asserted corank, proving the formula for \(\Sha\).
For the cokernel, the upper local point quotients are free
of rank \([D:\Q]\) over \(\Z/2^n\Z\). An injection of one free
module into another over this ring is split with free cokernel,
since any nonunit Smith entry would yield a kernel.
Use strict vanishing to obtain that injection.
Finally over \(D_0\subset\mathcal N_{23}\) for \(E_\diamond\)
apply Proposition~\ref{imag18}. For \(E_*\) over
\(D_0\subset\mathcal H_7\) repeat the Heegner argument of
Corollary~\ref{twocurves14}. Every character class is a product
of the specified classes and hence still has a positive
representative congruent to one modulo four, supported on
primes split in the auxiliary field of discriminant \(-7\)
and acting by three-cycles on the nonzero two-torsion.
The sign calculation above therefore gives rank one via
\cite[Theorem~4.3(3)]{kl13}. Summing gives the stated
rank, proving vanishing at all levels.
\end{proof}

In particular for every finite \(K\subset\mathcal L\) both
curves have trivial \(2^\infty\)-Selmer group after twisting
by two over \(K\), by applying Proposition~\ref{stablelocal19}
to \(K(\sqrt2)\). This concerns the twist of the curve. The
untwisted group does not vanish in that same quadratic step.
The regular module on points when the rank is full is a
statement about two-adic completion, leaving the question of
integral normal bases over \(\Z\) separate. The vanishing of
strict groups gives zero contribution from \(h\) at \(p=2\) in
Theorem~\ref{tf} whenever its non-CM hypothesis holds.

\paragraph{Dependence of the remaining rank assertion.}
For the fields of Proposition~\ref{stablelocal19}, the
formula \(\rk A(D)=[D_0:\Q]\) follows throughout both towers
if one assumes any one of the following inputs in the indicated
scope.
\begin{enumerate}
\item Finiteness \textup{(S)} at two over \(D_0\) suffices by
the displayed divisible-group formula.
\item The rational rank equality \textup{(R)} for every twist
from \(D_0\) suffices. Indeed all its signs are negative, so
the functional equations give vanishing at the center. Each
rank is then positive and is at most one by the proof of
Proposition~\ref{locsign17}.
\item It also suffices that, for just these rational twists,
two-primary Selmer corank one implies positive rank. This is
the implication in corank one of the Selmer converse proposed
in \cite{converse19}. Again all these Selmer coranks equal one.
\end{enumerate}
Each route gives zero two-primary Tate--Shafarevich group over
\(D\). These are separate conditional consequences. No such
input enters the unrestricted Selmer calculation, the vanishing
for the complementary twist or the rank calculation on the
indicated Heegner subtowers.

\subsection{The real place and the prime of complex multiplication}
We enlarge both towers of Proposition~\ref{stablelocal19}. Real
localization will replace the preimage assumption at infinity
for the curve of conductor \(37\). For conductor \(243\) the
quadratic character of the CM field gives one additional
independent direction.

Use \(A=E_*\) or \(E_\diamond\), respectively, and set
\[
 \widehat{\mathcal M}_{E_*}=\mathcal M_{E_*}(\sqrt{-1}),\qquad
 \widehat{\mathcal M}_{E_\diamond}=\mathcal M_{E_\diamond}(\sqrt{-3}).
\]
Let \(D\) be any finite subfield of the relevant tower. Write \(\mathcal C(D)\) for the set of square classes defining \(D\),
including \(1\). For \(d\in\mathcal C(D)\) put \(e(d)=v_2(d)\bmod2\) and
\(\delta(d)=\mathbf1_{d<0}\). Both are additive with values in
\(\F_2\). Put
\[
 \epsilon_A(d)=
 \begin{cases}
    e(d)+\delta(d)& A=E_*,\\
    e(d)& A=E_\diamond,
 \end{cases}
 \qquad X=\Q(\sqrt d:\epsilon_A(d)=0,\ d\in \mathcal C(D)).
\]
Write \(D_0\) for the field cut out by \(e=0\) as before and
put \(F=X\cap D_0\). Thus \(F\) is the maximal real subfield of
\(D_0\) for \(E_*\), and \(F=D_0=X\) for \(E_\diamond\). Put
\(b=[F:\Q]\), \(r_X=[X:\Q]\), \(G_F^0=\Gal(F/\Q)\) and
\(G_D^0=\Gal(D/\Q)\) in this subsection and the next. Write
\(\chi_d\) for the character of \(G_D^0\) attached to \(d\).
If \(X\ne F\), choose \(h\in \mathcal C(D)\) with \(X=F(\sqrt h)\).
Necessarily \(A=E_*\), \(h<0\) and \(e(h)=1\). Put
\(\mathcal I=\{1,h\}\) in this case and \(\mathcal I=\{1\}\)
otherwise. We use \(A^1=A\).

\begin{lemma}[Strict control after complexification]\label{arch20}
In these towers \(R_n(A/D)=0\) for every \(n\ge1\).
Moreover localization at the real places induces an isomorphism
\[
 \Sel_2(E_*/F)\ \xrightarrow{\ \sim\ }\
         \prod_{v\mid\infty} E_*(F_v)/2E_*(F_v)
\]
for the field \(F\) associated with \(E_*\).
\end{lemma}
\begin{proof}
There is no two-torsion over the dyadic completions by the
fixed-vector argument of Theorem~\ref{strict14}. The local
preimage condition holds at every odd prime. For \(E_*\)
the added extension is unramified at \(37\) and the type
\(I_1\) argument of Proposition~\ref{stablelocal19} applies.
At ramified good primes the absence of two-torsion on the
reduction suffices. For \(E_\diamond\) the argument of
Proposition~\ref{imag18} at three works for every extension of
two-power degree, including the new ramified step. The same
proposition handles infinity for \(E_\diamond\). This gives
strict vanishing for \(E_\diamond\) by Theorem~\ref{strict14}.

For \(E_*\), the point \(P=(0,0)\) is in the nonidentity
component of the real curve. Indeed on completing the square
the cubic is \(x^3-x+1/4\). Its three roots lie respectively
in \((-2,0),(0,1/2),(1/2,1)\), so \(P\) lies on the bounded
oval. The identity component is a circle and the component
group has order two, so \(P\) is nonzero modulo doubles.
Over \(\Q\) its class spans \(\Sel_2\) by
Lemma~\ref{base37}. If a nonzero strict group at level one
existed over \(D\), it would have a nonzero invariant.
As in Theorem~\ref{strict14}, this invariant would descend
uniquely to a class over \(\Q\) zero at two and Kummer at all
odd places. Pair this class globally with the class of \(P\).
All finite local invariants vanish. By reciprocity and local
self-duality of the Kummer line at infinity the descended
class is also Kummer there. This contradicts strict vanishing
over \(\Q\). The induction in Theorem~\ref{strict14} now
applies without change at higher levels.

Finally \(F\subseteq\mathcal M_{E_*}\) is totally real and
defined by odd classes. Its level-one Selmer module is regular
over \(\F_2[G_F^0]\) by Proposition~\ref{stablelocal19}.
The kernel of the real localization map, if nonzero, contains
a nonzero fixed vector. The invariant line is spanned by the
restriction of \(P\), which remains nonzero at every real place.
This proves injectivity. Both sides have dimension \(b\).
\end{proof}

\begin{proposition}[The two sign tests]\label{broad20}
For every finite \(D\) as above,
\[
 \operatorname{corank}_{\Z_2}\Sel_{2^\infty}(A/D)=r_X,\qquad
 \rk A(D)=\rk A(X),
\]
\[
 \Sha(A/D)[2^\infty]\simeq
      (\Q_2/\Z_2)^{r_X-\rk A(D)}.
\]
At each \(n\ge1\), restriction from \(X\) to \(D\) is an
isomorphism on Selmer groups, point quotients modulo \(2^n\)
and \(\Sha[2^n]\). Over \(X\) the Selmer localization at two
is an isomorphism. As \(G_D^0\)-modules one has
\[
 \Sel_{2^n}(A/D)\simeq
 \bigoplus_{u\in\mathcal I}
             (\Z/2^n\Z)[G_F^0]\otimes\chi_u ,
\]
where the action on each group ring is by the quotient
\(G_D^0\to G_F^0\) and the character multiplies this action.
The isomorphisms can be chosen compatibly in \(n\).
\end{proposition}
\begin{proof}
By Lemma~\ref{arch20} the proof of Proposition~\ref{locsign17}
from strict vanishing onward applies to \(D\) and all its
subfields. For \(E_*\) every allowed odd prime is a square
modulo \(37\), whereas \(2\) is a nonsquare and \(-1\) a
square. The coprime-conductor formula therefore gives
\(w(A^d)=-(-1)^{e(d)+\delta(d)}\).
For \(E_\diamond\) the formula of Proposition~\ref{imag18}
extends to the new classes because \(A\) and \(A^{-3}\) are
isogenous over \(\Q\). In fact write \(Y^2=x^3+c\) with
\(c=-3/4\) after completing the square. The map
\[
 (x,Y)\longmapsto
 \left(\frac{x^3+4c}{x^2},\,\frac{Y(x^3-8c)}{x^3}\right)
\]
satisfies the equation with constant \(-27c\) by substitution.
It extends over the smooth projective curves, is nonconstant
and sends infinity to infinity, hence is an isogeny to the
twist by \(-3\). Twisting this isogeny by any quadratic
character proves the claim. Thus the negative root numbers
are exactly those of the characters of \(X\). By parity and
the character bound in Proposition~\ref{locsign17}, each
such character contributes one to the Selmer corank and
every other character contributes zero. This proves the
corank formula, the rank equality and full localization over \(X\).

It remains to rule out additional finite Selmer factors over
\(D\). Suppose first that \(D\ne D_0\). The extension
\(D/D_0\) is quadratic, generated by the square root of
\(2u\) for an odd, possibly negative, integer \(u\).
The dyadic completions of \(D_0\) lie in \(B_2\) of
Lemma~\ref{formnorm19}. Corestriction from \(\Sel_2(A/D)\)
to \(\Sel_2(A/D_0)\) is zero. Indeed local corestriction of
Kummer classes is induced by the norm, zero modulo doubles at
two by that lemma, and the lower strict group vanishes. Hence
the trace operator on \(\Sel_2(A/D)\) is zero, so all its
elements are invariant in this quadratic step.

We record the dimension bound needed when a local Kummer
condition is relaxed. Let \(K\) be the lower field of the step
and let \(S_0\) be a set of its places. Let \(U\) be the global
classes in \(H^1(K,A[2])\) satisfying the ordinary Kummer
conditions away from \(S_0\). If the lower Selmer localization
on \(S_0\) is injective, restriction of \(U\) to
\(\prod_{v\in S_0}H^1(K_v,A[2])\) is injective as well.
Its image is totally isotropic by global reciprocity applied to
any two elements of \(U\). Since the local Kummer images are
self-annihilating for the perfect local pairings, we get
\[
                 \dim U\le
          \sum_{v\in S_0}\dim_{\F_2} A(K_v)/2A(K_v),
\]
with dimension over \(\F_2\). The kernel assertion uses the
fact that a zero localization is Kummer. All dimensions here
are finite for the finite sets of places used below.

If \(D_0\) has no real places, or if \(D/D_0\) splits at
every real place, or if \(A=E_\diamond\), take \(K=D_0\)
and \(S_0\) the dyadic places. Inflation--restriction and the
local preimage conditions put the descended invariants in \(U\).
Thus \(\dim\Sel_2(A/D)\le [D_0:\Q]\).
In all these cases \(r_X=[D_0:\Q]\). Indeed for \(E_*\)
with \(D_0\) imaginary an odd negative class is already present,
and with \(D\) totally real the sign test is \(e\) alone.
In the remaining case \(A=E_*\), \(D_0\) is totally real
and \(D\) is imaginary. All the classes outside \(D_0\)
are negative and of odd valuation at two. Thus \(X=D\),
and full localization was already proved.

Now suppose \(D=D_0\) and \(X\ne D\). Then \(A=E_*\),
\(F=X\) and \(D/F\) is totally imaginary quadratic over a
totally real field. Corestriction on \(\Sel_2\) vanishes by
the real localization isomorphism of Lemma~\ref{arch20},
since all complex local classes are zero. Again all upper
classes are invariant. Use the preceding dimension bound with
\(K=F\) and \(S_0\) the real places. For descent at two the
local extensions are trivial or generated by an odd unit.
There the preimage of the upper Kummer image equals the lower
one, as we now verify. In a nontrivial extension \(L_v/F_v\)
of this kind the completed points over \(L_v\) are regular
over the absolute local Galois group over \(\Q_2\) by
Lemma~\ref{formnorm19}, hence free over the relative group
ring by restriction. Their invariants coincide with the lower
completed points by the formal group description in that
lemma. For a free module over this group ring, invariants
commute with reduction modulo two, as is seen on each regular
summand by the orbit sum. Thus a lower class restricting to
a Kummer class upstairs has the same restriction as a lower
Kummer class. Local restriction is injective by absence of
two-torsion. This verifies the missing preimage condition.
We obtain \(\dim\Sel_2(A/D)\le b=r_X\).

In all cases restriction from \(X\) is injective since
\(A(D)[2]=0\). At level one the bound just proved and full
localization over \(X\) give equality of dimensions.
The successive multiplication kernels then give the upper
bound \(2^{nr_X}\) at level \(n\), attained by restriction.
The argument for point quotients and \(\Sha[2^n]\) in
Proposition~\ref{normdescent19} now applies using equality
of ranks. Divisibility and the asserted formula for \(\Sha\)
follow from full localization over \(X\).

For the module structure let
\(M(T)=\prod_{w\mid2}A(T_w)^{\wedge 2}\) for a subfield \(T\).
By the local ideal basis of Lemma~\ref{formnorm19} and induction
over the places, \(M(F)\) is regular over \(\Z_2[G_F^0]\).
If \(X=F\) this proves the claim. Otherwise let \(\tau\)
generate \(\Gal(X/F)\). The dyadic norm is twice the lower
module by Lemma~\ref{formnorm19}. Consequently
\[
 M(X)=M(F)\oplus M(X)^-,\qquad
 M(X)^-=\ker(1+\tau).
\]
Indeed subtract the unique lower half of the trace and use
torsion freeness. The minus part identifies with the product
of completed local points of \(A^h\) over \(F\), with action
twisted by \(\chi_h\). This follows first for points by the
twist isomorphism. It passes to completions since the open
formal groups have odd index, and their fixed and anti-fixed
parts have odd index in the respective point groups.

Write \(M_h(F)\) for this product before twisting its action.
Modulo two its Kummer image is complementary to the ordinary
one in the product of the dyadic cohomology groups over \(F\).
Indeed an element of both images restricts into both summands
of \(M(X)/2M(X)\) under Kummer theory, hence is zero by local
injectivity on cohomology. Both images have dimension \(b\)
and are self-annihilating, using the common Weil pairing on
two-torsion. Thus \(M_h(F)/2M_h(F)\) is the dual of the
regular module and is itself regular. Lifting a generator
gives a surjection from \(\Z_2[G_F^0]\) by Nakayama's lemma
over \(\Z_2\), and equality of ranks makes it an isomorphism.
Reduction of these completed modules proves the assertion
simultaneously for all \(n\).
\end{proof}

\subsection{Trace tests, regulators and a common imaginary tower}
For the general problem of relating Mordell--Weil lattices
to indices of sublattices see Bartel and de Smit \cite{bd20}.
Here we compute the index of the individual rational twist
lines from the completed module, including the case where the
two sign tests give different fields. For a number field \(T\)
and an elliptic curve \(B/T\), let
\(\operatorname{Reg}_{\rm abs}(B/T)\) denote the determinant
on a basis modulo torsion of the N\'eron--Tate pairing with
the absolute height convention. Thus the height of a point
is unchanged by extending \(T\), and an empty determinant is
one. Write \(\operatorname{Tr}_{F/\Q}\) on points for summation
over \(G_F^0\).

\begin{corollary}[At most two trace tests]\label{traces20}
In Proposition~\ref{broad20} the following are equivalent.
\begin{enumerate}
\item \(\rk A(D)=r_X\).
\item \(\Sha(A/D)[2^\infty]=0\).
\item For each \(u\in\mathcal I\) there exists a point
 \(P_u\in A^u(F)\) with
 \(\operatorname{Tr}_{F/\Q}P_u\notin 2A^u(\Q_2)\).
\end{enumerate}
Under these equivalent conditions the index in \(A(D)\)
modulo torsion of the sum of the rational twist point groups
is \(b^{r_X/2}\), and
\[
 \operatorname{Reg}_{\rm abs}(A/D)=
 b^{-r_X}\prod_{d\in \mathcal C(D)}
             \operatorname{Reg}_{\rm abs}(A^d/\Q).
\]
\end{corollary}
\begin{proof}
The first equivalence follows from Proposition~\ref{broad20}.
The characters of \(X\) are partitioned by the cosets of
the characters of \(F\), represented by \(\mathcal I\).
For \(u\in\mathcal I\) the rank of \(A^u(F)\) is at most \(b\)
by the bound one in each character. Its point quotients
inject into the corresponding local product at two. Indeed
after base change to \(X\) the twist isomorphism gives points
of \(A(X)\), with injective localization modulo every power of
two. If such a point is a \(2^n\)-multiple over \(X\), its
division point is unique there, hence has the required
character for descent to \(F\). The completed local product
for \(A^u\) is regular over \(\Z_2[G_F^0]\) by the proof of
Proposition~\ref{broad20}.

In the regular module modulo two, the group sum of a vector
is its augmentation times the group sum of the identity
basis vector. Nonzero augmentation is equivalent to generating
the module, since the augmentation ideal is generated by the
commuting square-zero elements \(g-1\), \(g\in G_F^0\), and
is nilpotent. For a localized point the group sum is the
restriction of its rational trace. Restriction of rational
local points modulo two to the dyadic product is injective
by uniqueness of a half, also on the twist. Thus the trace
test holds exactly when localization modulo two contains a
generator. Equivariance makes this equivalent to surjectivity.
By the injection and absence of two-torsion it is equivalent
to rank \(b\) for \(A^u(F)\). Summing these ranks gives the
claim because \(\rk A(D)=\rk A(X)\).

For the index let \(\Lambda=A(D)/A(D)_{\rm tors}\).
The character subgroup \(\Lambda^{\chi_d}\) is the image
of \(A^d(\Q)\) modulo torsion. In fact any lift of an
eigenvector can be corrected by an element of the odd torsion
group to be an eigenvector on points. To see this, twist the
action by \(\chi_d\). The difference cocycle in the torsion
group is a coboundary since averaging is available on that
group, whose order is prime to \([D:\Q]\). The sum of all
character subgroups contains \([D:\Q]\Lambda\), by the
integral character sums. Thus its index is a power of two.

On completion, under the rank hypothesis, the point module
equals the Selmer module by the vanishing of \(\Sha[2^\infty]\).
Kernels defining the character subgroups commute with completion
by flatness. In each regular summand the primitive character
vectors are the columns of the \(b\)-by-\(b\) character table
of \(G_F^0\), since the entries in a column are all signs.
Twisting simply relabels the characters, with disjoint sets
for the two summands when both occur. The Gram matrix of
the columns for the ordinary dot product is \(bI\) by character
orthogonality. Each summand thus gives index \(b^{b/2}\),
including index one for \(b=1\). Multiplication over the
\(r_X/b\) summands gives the formula. The distinct character
spaces are orthogonal also for the height pairing by Galois
invariance. Twisting preserves the absolute canonical height.
Taking Gram determinants on the sublattice multiplies the
regulator by the square of its index, which proves the identity.
\end{proof}

Let \(\mathcal P_7\) denote the prime set used to define
\(\mathcal H_7\) and put
\[
 \mathcal J_*=\Q(\sqrt{-7},\sqrt{q^*}:q\in\mathcal P_7),
 \qquad
 \mathcal J_\diamond=\mathcal N_{23}(\sqrt{-3}).
\]
The prime \(7\) is allowed in the enlarged tower for \(E_*\)
because \(X^3-4X+2\) has no root modulo seven (its values at
\(0,1,\ldots,6\) are \(2,6,2,3,1,2,5\) modulo seven).
In particular both displayed fields are in the corresponding
enlarged towers.

\begin{corollary}[Finiteness and an imaginary rank ratio]\label{imagratio20}
For \(A=E_*\) or \(E_\diamond\) and any finite \(D\) in
\(\mathcal J_*\) or \(\mathcal J_\diamond\), respectively,
\[
 \ord_{s=1}L(A/D,s)=\rk A(D)=r_X,\qquad
       \#\Sha(A/D)<\infty,\qquad \Sha(A/D)[2^\infty]=0 .
\]
In particular let \(\mathcal P\) be the primes away from
\(2,3,7,23,37\) in \(\mathcal P_7\cap\mathcal P_{\rm split}\).
Every finite imaginary subfield
\(D\subseteq\Q(\sqrt{q^*}:q\in\mathcal P)\) satisfies
\[
 \rk E_*(D)=[D:\Q]/2,\qquad
 \rk E_\diamond(D)=[D:\Q]
\]
with both Tate--Shafarevich groups finite of odd order.
There are such fields of every degree \(2^j\), \(j\ge1\).
These assertions use the published Heegner computations
of Kriz and Li.
\end{corollary}
\begin{proof}
For \(E_*\) every character class of the displayed tower has
a representative \(d\) or \(-7d\) where \(d\) is a product
of distinct \(q^*\) from \(\mathcal P_7\), hence
\(d\equiv1\bmod4\). This is the set in
\cite[Definition~4.1]{kl13} for \(K=\Q(\sqrt{-7})\).
Theorem~4.3(2)--(3) and Example~6.1 there give both ranks
one for the positive member of the pair and zero for the
negative member. This includes negative \(d\), in which case
\(-7d\) supplies the rank. For \(E_\diamond\) the twists from
\(\mathcal N_{23}\) have both ranks one by the argument of
Proposition~\ref{imag18} and \cite[Theorem~4.3]{kl13}.
Twisting by \(-3\) preserves these ranks by the isogeny above.
Summing over characters proves the two rank assertions, using
Artin formalism for the \(L\)-functions. Now apply
Corollary~\ref{traces20}.

For the full finiteness assertion we give the transfer explicitly.
Each rational twist has analytic rank at most one, so its
Tate--Shafarevich group is finite by Gross--Zagier and Kolyvagin
\cite{gz20,kol20}, in the form recalled in
\cite[Introduction]{ven20}. For each \(d\in \mathcal C(D)\), identify
\(A\) with \(A^d\) over \(D\), then corestrict a locally trivial
class to \(\Q\). This lands in \(\Sha(A^d/\Q)\) by the local
formula for corestriction. Restricting back and undoing the
identification gives the operator
\(\sum_{g\in G_D^0}\chi_d(g)g\) on \(\Sha(A/D)\).
Summing over \(d\) gives multiplication by \([D:\Q]\).
This is an automorphism on the odd-primary part. Together with
the two-primary vanishing this embeds the whole group into
the finite product of the rational groups.

Finally the common field lies in both towers. Its classes
have even valuation at two, and in any imaginary subfield
exactly half are positive. The formulas follow from the
two sign tests. The common prime set has density \(1/36\)
by Corollary~\ref{twocurves14} and its construction. The
two classes modulo four occur equally often there, since
the quadratic subfields of the compositum of the two cubic
splitting fields and the two auxiliary fields are generated
in square classes by \(37,-3,-7,-23\), whose span omits
\(-1\). This follows from the abelianizations of the two
disjoint \(S_3\)-extensions. Thus Chebotarev gives primes
\(3\bmod4\) as well as primes \(1\bmod4\). Choose \(j\)
distinct primes including at least one of the former.
Independence follows from their valuations.
\end{proof}

\begin{example}[Two different indices at the same rank]
Take \(D=\Q(i,\sqrt2)\). For \(E_*\) one has \(X=\Q(\sqrt{-2})\)
and \(F=\Q\), whereas for \(E_\diamond\) one has \(X=F=\Q(i)\).
Both ranks are two and both two-primary Tate--Shafarevich
groups vanish. In fact the two base curves already have
positive rank, and the missing directions have the points
\[
 (-1,1)\in E_*^{-2}:\ y^2=x^3-4x-2,\qquad
 (1/4,7/8)\in E_\diamond^{-1}:\ y^2=x^3+3/4.
\]
These equations use the completed-square models. The respective
duplication equations for the abscissa \(z\) of a half are
\[
 z^4+4z^3+8z^2+8=0,\qquad z^4-z^3-6z-3/4=0 .
\]
The first equation forces \(z\) integral at two and is impossible
modulo two for odd \(z\) and modulo sixteen for even \(z\).
In the second equation the constant term has uniquely smallest
valuation for integral \(z\), and the fourth power does for
nonintegral \(z\). Thus neither point is a double over \(\Q_2\).
Since neither curve has rational two-torsion, a rational torsion
point would have odd order and be a double. Both points are
therefore nontorsion. The rank bound in Proposition~\ref{broad20}
is attained, and Corollary~\ref{traces20} gives indices one and
two, respectively. The corresponding absolute regulator ratios
are one and \(1/4\).
\end{example}

\begin{center}
\begin{tikzpicture}
\node[block] (a) at (-4.55,0) {Real localization\\Lemma~\ref{arch20}};
\node[block] (b) at (0,0) {Dyadic norms\\Lemma~\ref{formnorm19}};
\node[ext] (c) at (4.55,0) {Heegner ranks\\\cite[Theorem~4.3]{kl13}};
\node[main] (d) at (-4.55,-1.9) {Sign tests\\Proposition~\ref{broad20}};
\node[main] (e) at (0,-1.9) {Trace and index\\Corollary~\ref{traces20}};
\node[main] (f) at (4.55,-1.9) {Rank ratio\\Corollary~\ref{imagratio20}};
\draw[arr] (a)--(d);
\draw[arr] (b)--(d);
\draw[arr] (c)--(f);
\draw[arr] (d)--(e);
\draw[arr] (e)--(f);
\end{tikzpicture}
\end{center}

\paragraph{Comparison with the general finiteness and rank inputs.}
The proof of Corollary~\ref{imagratio20} after the individual
rank checks works verbatim for any finite \(D\) of
Proposition~\ref{broad20} for which all the rational twists
indexed by \(\mathcal C(D)\) have analytic rank at most one. Indeed
the parity of the analytic rank follows from the functional
equation, and the Gross--Zagier--Kolyvagin theorem supplies the
algebraic ranks and finiteness. Under \textup{(R)} this analytic
bound holds throughout both enlarged towers, since the Selmer
bound on each rational twist already gives algebraic rank at
most one. Alternatively the corank-zero and corank-one
converse of \cite{converse19} gives this same input. Under
\textup{(S)} at two alone, the equivalent conclusions of
Corollary~\ref{traces20} hold by divisibility. These implications
are separated from the argument on the two Heegner towers.
The scope documentation of \cite{formal20} records the
number-field finiteness assertion and the rational rank
assertion in the accompanying Lean project. The comparator
statement for finiteness and the proof module listed in the
manifest have distinct roles. We have not independently replayed
the formal development.

\begin{corollary}[Odd descent and a normalized leading term]\label{oddproduct20}
For any \(D\) as in Proposition~\ref{broad20}, restriction with
the twist identifications induces an isomorphism
\[
  \bigoplus_{d\in\mathcal C(D)}\Sha(A^d/\Q)_{\rm odd}
       \longrightarrow \Sha(A/D)_{\rm odd},
\]
where the subscript denotes the subgroup of elements of odd order.
For the fields of Corollary~\ref{imagratio20} define
\[
 B(C/K)=\frac{L^*(C/K,1)}
  {\operatorname{Reg}_{\rm abs}(C/K)\,\#\Sha(C/K)} ,
\]
where \(C/K\) runs through \(A/D\) and the indicated rational
twists, and \(L^*\) denotes the first nonzero Taylor coefficient.
With \(b,r_X\) as in Corollary~\ref{traces20},
\[
 \frac{B(A/D)}{\prod_{d\in\mathcal C(D)} B(A^d/\Q)}
   = b^{r_X}\prod_{d\in\mathcal C(D)}
                              \#\Sha(A^d/\Q)[2^\infty].
\]
In particular the ratio is a positive integral power of two,
allowing exponent zero. The same identity holds on both
enlarged towers given the rank and finiteness assertions of
\cite{bsdglobal20} for the fields and twists in the formula.
\end{corollary}
\begin{proof}
The sum of the restriction maps followed in reverse by the
tuple of corestrictions has both composites equal to
multiplication by \([D:\Q]\). On the target this was computed
in the proof of Corollary~\ref{imagratio20}. On each source
summand the matching composite is the degree. Each off-diagonal
composite vanishes on odd torsion, since a group element
distinguishing the characters changes its sign and corestriction
is invariant for the corresponding twisted action. The degree
is invertible on odd torsion, proving the isomorphism.

On the indicated Heegner towers the hypotheses for the regulator
identity and vanishing over \(D\) at two were proved in
Corollary~\ref{imagratio20}. With the general finiteness input,
divisibility in Proposition~\ref{broad20} likewise forces
vanishing at two over \(D\) and gives those hypotheses.
Artin formalism gives equality of \(L(A/D,s)\) with the
product for the twists, hence also equality of the leading
coefficients after multiplication. Substitute the regulator
identity and cancel the odd orders using the isomorphism.
The two-primary orders on the rational side are retained.
This computation uses absolute heights, with no change to a
field-scaled regulator. It requires no formula for the
individual leading coefficients in terms of periods.
\end{proof}

The general input just mentioned is stated in the number-field
work \cite{bsdglobal20}. The record \cite{verifyglobal20} lists
the rank and finiteness assertions together with the leading
term statement. Only the former two enter the extension above.

\subsection{A criterion for arbitrary lists of curves}\label{criteria21}
We now give a version requiring neither a prescribed conductor
nor a positive rational rank. For the rest of this section,
fix an elliptic curve \(A/\Q\) with good supersingular reduction
at two, and a finite multiquadratic field \(D/\Q\). Keep
\(\mathcal C(D),\chi_d,e(d),\delta(d)\) as above and let
\(G_T^0=\Gal(T/\Q)\) for intermediate fields \(T\) in this
subsection and the following ones. Use the following odd-place
hypothesis.
\begin{quote}
At every odd prime, for every step between intermediate fields,
the preimage of the upper Kummer subgroup modulo two is the
lower Kummer subgroup, with coefficients in \(A[2]\).
\end{quote}
Here a step can be of any degree and we use the completions at
a place and a chosen prolongation. Sufficient alternatives, prime
by prime, are complete splitting, absence of local two-torsion
over \(\Q_\ell\), or unramifiedness in \(D\) with good reduction
or multiplicative reduction having odd minimal discriminant
valuation. Indeed the first three tests follow from
Theorem~\ref{strict14} and the open pro-\(\ell\) subgroup
argument in Proposition~\ref{imag18}. In the multiplicative
case the proof at \(37\) in Proposition~\ref{stablelocal19}
still applies because the geometric component group has odd
order and multiplication by two is bijective on it. Unramified
base change preserves that order.

Put
\[
 s=\dim_{\F_2}\Sel_2(A/\Q),\qquad
 \sigma=\mathbf1_{\Delta_A>0},\qquad
 \lambda(d)=e(d)+\sigma\delta(d)\in\F_2 ,
\]
where \(\Delta_A\) is the discriminant of a Weierstrass
equation. Let \(D_0\) correspond to \(\ker e\) and let \(F\)
correspond to \(\ker e\cap\ker(\sigma\delta)\) in
\(\mathcal C(D)\), by adjoining the square roots of the classes
in the indicated spaces. Write \(b=[F:\Q]\). The term
\emph{active} below means \(\lambda(d)=1-s\bmod2\).
Let \(\mathcal U\) be a set of representatives of the active
cosets modulo \(\mathcal C(F)\), using \(1\) for its own coset
if active. There are at most two such cosets, by taking the
image of \((e,\sigma\delta)\) in \(\F_2^2\). Write
\(r=b|\mathcal U|\).

\begin{proposition}[Two local tests and all integral levels]\label{allcurves21}
Under the preceding assumptions, \(R_1(A/D)=0\) if and only
if the following tests hold.
\begin{enumerate}
\item Localization on \(\Sel_2(A/\Q)\) at two is injective.
\item If \(\sigma=1\) and \(D\) is imaginary, localization at
two remains injective on relaxing the real Kummer condition.
For \(s=1\) this is equivalent to nonzero real localization
on the ordinary rational two-Selmer group.
\end{enumerate}
When they hold, \(s\le1\). For each \(d\in\mathcal C(D)\),
both the rational two-Selmer dimension of \(A^d\) and its
\(2^\infty\)-Selmer corank are one for active classes and
zero otherwise. Call the case \(s=0\) and
\(e=\sigma\delta\ne0\) on \(\mathcal C(D)\) exceptional.
Outside this case, for \(n\ge1\) there are compatible isomorphisms
\[
 \Sel_{2^n}(A/D)\simeq
   \bigoplus_{u\in\mathcal U}
         (\Z/2^n\Z)[G_F^0]\otimes\chi_u
          \qquad\text{as \(G_D^0\)-modules},
\]
using inflation from \(G_F^0\) on the group ring. Localization at
two is injective with free cokernel of rank \([D:\Q]-r\)
over \(\Z/2^n\Z\), and
\[
 \Sha(A/D)[2^\infty]\simeq(\Q_2/\Z_2)^{r-\rk A(D)} .
\]
In the exceptional case the rank is zero and for every \(n\ge1\)
\[
 \Sel_{2^n}(A/D)\simeq\Sha(A/D)[2^\infty]
 \simeq (\F_2[G_F^0])^{\oplus2}
\]
with the action through \(G_F^0\).
\end{proposition}
\begin{proof}
By Lemma~\ref{formnorm19} and its proof all the dyadic
completions have zero two-torsion. The same holds for every
quadratic twist since twisting preserves the two-torsion module.
Thus restriction on global cohomology and at two is injective.
The first test is necessary, and implies \(s\le1\) since the
local point quotient has dimension one.

For imaginary \(D\), a rational class Kummer away from
infinity and zero at two gives a strict class upstairs. This
proves necessity. Conversely, any nonzero strict group at
level one has a nonzero invariant. Its unique descent is Kummer
at every odd prime by hypothesis, zero at two, and Kummer
at infinity if \(D\) is real or \(\sigma=0\). For the latter,
\(H^1(\R,A[2])=0\) as in Proposition~\ref{imag18}.
The tests therefore force strict vanishing. When \(\sigma=1\),
the relaxed-at-infinity group has dimension one greater than
the strict-at-infinity group by the self-dual Selmer dimension
formula \cite[Lemma~3.2]{mr21}, since the real Kummer image
has dimension one. Thus for \(s=1\) the relaxation preserves
injectivity exactly when the ordinary Selmer line is nonzero
at infinity, assuming the first test.

Assume the tests. Higher strict vanishing follows by the
induction in Theorem~\ref{strict14}. For any \(T\subseteq D\)
and any twist \(A^d\) with \(d\in\mathcal C(D)\), strict
vanishing over \(T\) follows by injective restriction to \(D\)
and the twist isomorphism. In particular the rational two-Selmer
dimension of each such twist is at most one. It is precisely
its \(2^\infty\)-Selmer corank. Indeed there is no rational
two-torsion, and on the two-primary Tate--Shafarevich group
modulo its divisible subgroup the Cassels--Tate pairing is
perfect alternating for elliptic curves
\cite[Introduction]{ps21}. This quotient is finite by
cofinite generation. A nontrivial finite two-group with such
a pairing has at least two generators, since a cyclic group
has only the zero alternating pairing. The divisible subgroup
splits off, so the Kummer sequence at level two precludes a
nonzero finite quotient. This proves the equality.

Kramer's congruence and his description of local norm
indices \cite[Theorem~2.7 and Lemma~2.9]{mr21} give the parity
of the twisted dimension as \(s\) plus the sum of the local
norm codimensions. At odd primes the two Kummer images on
\(A[2]\) coincide. Indeed each twisted image restricts into
the ordinary one over the quadratic field of the twist,
giving containment by the preimage assumption, and dimensions
are equal by self-duality. Thus these codimensions vanish.
At infinity the contribution is \(\sigma\delta(d)\), by
connectedness of the complex points and the image of the norm
being the real identity component when the extension is complex.
At two an odd class gives surjective norm by the regular module
of Lemma~\ref{formnorm19} over an odd-unit extension. An even
squarefree class has norm image exactly the doubles by that
lemma. This proves the claimed active-class formula. The
character calculation of Proposition~\ref{locsign17} now
gives corank \(r\) over \(D\).

\emph{Lower modules.}
For \(u\in\mathcal U\), all \(b\) characters over \(F\) for
\(A^u\) have Selmer corank one. Thus localization on
\(\Sel_{2^n}(A^u/F)\) is an isomorphism at each level by
strict vanishing and the order argument of
Proposition~\ref{locsign17}. The completed local product for
\(A^u/F\) is regular over \(\Z_2[G_F^0]\). For \(u=1\)
this follows from Lemma~\ref{formnorm19} by induction on
places. For a nontrivial odd representative apply the same
lemma to \(F(\sqrt u)\). The anti-invariant part of its regular
module under the quadratic involution, with the action twisted
back by \(\chi_u\), is regular over \(\Z_2[G_F^0]\), as is
seen on the differences of the paired basis vectors. It
identifies with the completed product for \(A^u/F\):
the identification on points passes to completion by exactness
on these compact local groups. More explicitly each is a
product of its pro-two subgroup and finite odd torsion,
and the decomposition respects homomorphisms. For \(e(u)=1\),
the proof at the end of Proposition~\ref{broad20} applies:
over \(F(\sqrt u)/F\) the norm is twice the lower group,
giving the integral plus and minus decomposition, and the
two Kummer images over \(F\) are complementary. Their perfect
pairing makes the twisted quotient modulo two dual to a regular
module. Lifting a generator and comparing ranks gives regularity.

After restriction to \(D\), the images of these modules are
independent at every level. For one coset this is injectivity.
For two cosets choose their representatives to differ by a
class of odd valuation at two, as is forced by the two distinct
pairs \((e,\sigma\delta)\) with the same sum. Over the field
\(D_0\), the odd representative contributes to the ordinary
local points of \(A\) and the even representative contributes
to the minus part over \(D/D_0\). By the same norm calculation
these parts are integrally complementary, also modulo \(2^n\).
The individual dyadic point quotients inject after extension
and twisting: a division point, when it exists in an upper
completion, is unique there, so satisfies the descent equation.
This proves independence and gives a subgroup of order \(2^{nr}\)
with the asserted action.

\emph{Upper bounds.}
It suffices outside the exceptional case to bound the dimension
at level one by \(r\), since subsequent multiplication kernels
are bounded by that first group. When \(r=[D:\Q]\) this is
strict vanishing. If \(e\ne0\) and \(e\ne\sigma\delta\),
\(r=[D_0:\Q]\). The quadratic step \(D/D_0\) either has
no real place becoming complex or \(\sigma=0\).
Indeed if \(\sigma=1\) and \(\delta\ne0,e\) the lower field
is already imaginary. The upper two-Selmer group has zero
corestriction by the dyadic norm and lower strict vanishing,
hence consists of invariants. Descending to \(D_0\), its
classes lie in the group relaxed at two, of dimension
\([D_0:\Q]\) by the self-dual dimension formula and lower
strict vanishing.

If \(e=\sigma\delta=0\) and \(s=0\), descent of invariants to
\(\Q\) gives zero. Indeed the dyadic preimage property holds
over subfields of \(B_2\) by regularity as in the proof of
Proposition~\ref{broad20}, and all other preimages are
ordinary. The fixed-vector argument gives vanishing.
Suppose next \(e=0\) and \(\sigma\delta\ne0\). Here \(D/F\)
is imaginary quadratic over a totally real field and there
is one active coset, with representative \(u\).
For \(s=1\) the rational Selmer line for \(A^u=A\) is nonzero
at infinity. For \(s=0\) the line for \(A^u\) is again nonzero
there. Otherwise it would be in \(\Sel_2(A/\Q)=0\), since
the finite Kummer images agree as proved above, using the
odd valuation-zero class at two. Consequently real localization
of \(\Sel_2(A^u/F)\) is injective: its regular module has just
one invariant line, generated by the restricted rational line,
nonzero at each real place. On identifying the upper curve
with \(A^u\), corestriction vanishes by real localization.
The upper classes are therefore invariant. Their descent
for \(A\) is Kummer away from infinity, by the dyadic preimage
property just used and the odd-place hypothesis. The group
relaxed at infinity over \(F\) has dimension \(b\), since
the group strict at infinity for \(A/F\) vanishes by the
preceding zero case if \(s=0\), and by real injectivity if
\(s=1\). This proves the last upper bound.

Thus all the claimed lower modules exhaust the finite Selmer
groups outside the exceptional case. The localization cokernel
is free by Smith form, since the injection is between free
modules over \(\Z/2^n\Z\). The direct limit is divisible, hence
so is its Tate--Shafarevich quotient, giving the formula.

\emph{Exceptional case.}
Here \(D=F(\sqrt h)\) with \(h\) negative of odd valuation
at two and \(F\) totally real. All characters are inactive.
Every upper two-Selmer class is invariant by the dyadic norm
and strict vanishing below. Conversely all lower classes
relaxed at two and infinity restrict into the upper group.
At infinity this is automatic. At two the ordinary and
\(h\)-twisted Kummer images span the local cohomology by
the complementary-image argument above. Both restrict to
Kummer classes. The dimension of the relaxed group is \(2b\)
by the same dimension formula, its strict counterpart being
zero. In fact localization identifies it with the full dyadic
cohomology product by upper strict vanishing and dimension.
That product is two regular modules by the complementary
images. At every higher level the upper group is killed by
two. Indeed the Selmer groups for \(A/F\) and \(A^h/F\)
are zero at level one: for \(A\) this is the preceding zero

case. For the twist a nonzero group would have a nonzero
\(G_F^0\)-invariant, descending uniquely in cohomology to
\(\Q\). At odd primes its rational preimage restricts to
ordinary Kummer over \(D\), hence is ordinary Kummer over
\(\Q\), equivalently twisted Kummer there. The real place
splits in \(F\). At two the regular completed product for
\(A^h/F\), proved by the same norm and duality calculation
as for the lower modules, has invariants commuting with
reduction modulo two. Thus the local preimage property holds
there too, by injectivity on cohomology. This contradicts
inactivity of \(h\). The two lower Selmer groups therefore
vanish at every level. If \(\tau\) generates \(\Gal(D/F)\),
corestricting normally and with the twist gives
\(1+\tau=1-\tau=0\) on every upper finite Selmer group.
This proves the exponent assertion. Since the rank is zero
by the corank computation, Kummer theory finishes the proof.
\end{proof}

\begin{corollary}[Relative indices and bounded trace witnesses]\label{effective21}
Assume the two tests of Proposition~\ref{allcurves21}.
The equality \(\rk A(D)=r\) holds if and only if every
active rational twist has a nontorsion point. It is also
equivalent to the existence for each \(u\in\mathcal U\) of
\(P_u\in A^u(F)\) with trace to \(\Q\) nonzero modulo
\(2A^u(\Q_2)\). Finiteness of \(\Sha(A/D)[2^\infty]\)
suffices. Under rank equality all the rational twists indexed
by \(\mathcal C(D)\) have zero two-primary Tate--Shafarevich
group.

For any intermediate field \(K\), take the sum of the
images of \(A^d(K)\) in \(A(D)\) modulo torsion, one \(d\)
per coset of \(\mathcal C(K)\) in \(\mathcal C(D)\).
Under rank equality put \(h=[F:F\cap K]=2^j\).
The quotient by this sum is
\[
      \bigoplus_{i=1}^{j}
      (\Z/2^i\Z)^{(r/h)\binom ji}.
\]
Its order is \(h^{r/2}\), and the absolute regulator over
\(D\) divided by the product for the selected twists over
\(K\) is \(h^{-r}\).

For each active \(d\), suppose we are given
\(Q_d\in A^d(\Q)\) nonzero modulo \(2A^d(\Q_2)\).
One can construct \(P_u\) of trace exactly \(Q_u\), using at
most \((b/2)^{b-1}\) division tests by \(b\) over \(F\)
for \(b>1\). With \(\widehat h\) the absolute canonical height,
\[
 \widehat h(P_u)\le \frac{\widehat h(Q_u)}{b^2}
      +\frac14\sum_{\substack{d\in u\mathcal C(F)\\d\ne u}}
                       \widehat h(Q_d).
\]
For \(b=1\) take \(P_u=Q_u\).
\end{corollary}
\begin{proof}
The rational character decomposition gives the first criterion
as each rank is at most the corresponding Selmer corank.
The Kummer sequence and the level-one dimension formula give
the rational two-primary vanishing, and finiteness implies
rank equality by the infinite Kummer sequence. On each active
coset the lower localization isomorphism identifies the Selmer
module for \(A^u/F\) with a regular module. The reduction
modulo two of a point generates it precisely when its group
sum is nonzero, by the augmentation argument of
Corollary~\ref{traces20}. Restriction on rational local
quotients is injective. The group sum thus tests the trace
as stated, and a generator is present precisely when the
coset contributes rank \(b\).

For the relative quotient write \(H=\Gal(D/K)\). The
\(H\)-eigensublattices are the images of the indicated groups
of points: the odd torsion causes no obstruction to lifting
an eigenvector, by the averaging argument of
Corollary~\ref{traces20}. Their sum contains the full lattice
multiplied by \(|H|\). We may therefore compute the quotient
at two. If \(r=0\) the assertion is immediate. Otherwise
rank equality gives zero two-primary Tate--Shafarevich group
over \(D\), so the completed point lattice has the asserted
Selmer decomposition. On restriction to \(H\), each summand
splits into \(b/h\) copies of the regular lattice for the
image of \(H\) in \(G_F^0\), twisted by a sign. This image
has size \(h\). Eigensublattices are taken componentwise,
including when the same character occurs several times.
The sum in each copy is the column lattice of the character
table, up to signs. The two-by-two table has Smith entries
\(1,2\) by row and column subtraction. Taking \(j\) tensor
factors preserves integral changes of basis and gives entries
\(2^i\) with multiplicities \(\binom ji\). The determinant
and height orthogonality yield the stated order and regulator
ratio.

Finally the supplied points imply rank equality, since torsion
of odd order is divisible by two. In the regular completion of
\(A^u(F)\) each transported \(Q_d\) is a unit times the
character column for \(d/u\). Indeed its reduction is nonzero
by uniqueness of halves at two. Use compatible twist
identifications, the identity for \(d=u\). Choose coefficients
\(c_u=1\), and for \(d\ne u\) odd integers of absolute value
at most \(b/2\), so the scaled units are all congruent to the
unit for \(Q_u\) modulo \(b\). Such residues exist and the
sum of all columns is \(b\) times the identity basis vector.
Consequently \(\sum_d c_d Q_d\) is divisible by \(b\) in
the completion and hence in the point group, since \(b\) is
a power of two. Here the sum runs over this one coset.
Enumerating odd residue classes finds a successful tuple
without knowing the units. Each division test is finite by
solving the equations of multiplication by \(b\) over \(F\).
Take the resulting division point for \(P_u\). Taking traces
kills the other columns and gives \(b\operatorname{Tr}P_u=bQ_u\),
with cancellation since there is no two-torsion. Orthogonality
and quadratic scaling give the height bound.
\end{proof}

When all active ranks are positive, Corollary~\ref{oddproduct20}
therefore has no rational two-primary factor for these curves.
Here we mean the leading-term comparison when analytic ranks
agree and all groups are finite, and we exclude the exceptional
case of Proposition~\ref{allcurves21}. The normalized ratio
is then simply \(b^r\). No statement of finiteness at odd
primes is implicit in the two-local tests.

\subsection{Common ramification without disjoint division fields}
Let \(A_1,\dots,A_t\) be any finite nonempty list of curves
satisfying the good supersingular hypothesis at two, the
first local test and \(s=1\) for each curve. Let \(M\) be the
compositum of their two-division fields and let \(B/\Q\) be
any finite Galois extension of two-power degree. Let \(\mathcal T_B\)
be the odd primes of common good reduction unramified in \(MB\)
that split completely in \(B\) and act by three-cycles on
the nonzero two-torsion of every curve.

\begin{proposition}[A common prime set and exact indices]\label{common21}
The set \(\mathcal T_B\) has positive density. More precisely,
for \(I\subseteq\{1,\dots,t\}\) let \(M_I\) be the compositum
of \(B\), all the discriminant quadratic fields
\(\Q(\sqrt{\Delta_{A_i}})\), and the two-division fields for
the indices in \(I\). Its density formula is
\[
         \operatorname{dens}(\mathcal T_B)
              =\sum_{I}\frac{(-1)^{|I|}}{[M_I:\Q]} .
\]
Include in \(B\) the eighth roots of unity and the square
roots of all odd bad primes. For every finite subfield \(D\)
of \(\Q(\sqrt q:q\in\mathcal T_B)\) and each \(A_i\),
the two-primary Selmer modules are regular at every level,
with corank \([D:\Q]\) at infinite level.

Suppose further that each curve has an imaginary quadratic
field satisfying the hypotheses, including \textup{(F)}, of
\cite[Theorem~4.3]{kl13}, and include these fields in \(B\).
Then every rank is \([D:\Q]\), the Tate--Shafarevich groups
are finite of odd order and the relative formulas of
Corollary~\ref{effective21} hold with \(F=D\). The same rank
and finiteness conclusions follow without the Heegner input
if the finiteness assertion of \cite{bsdglobal20} is assumed.
\end{proposition}
\begin{proof}
After the integral change in Lemma~\ref{formnorm19}, twice
a nonzero two-torsion abscissa satisfies
\[
      Z^3+2a_2 Z^2+4a_4 Z+8a_6+2a_3^2=0.
\]
This polynomial is Eisenstein at two. Hence local inertia
acts transitively on its roots, since the cubic root field is
totally ramified and the polynomial remains Eisenstein over
unramified extensions. A Sylow three-subgroup of inertia at
two in \(MB\) maps onto the order-three subgroup for every
curve, and trivially to \(B\). It is cyclic: the wild inertia
is a two-group and the tame quotient is cyclic. A generator
therefore acts as required simultaneously. Chebotarev proves
positivity, without independence of the division fields.
The sign on each triple is determined by its discriminant
square class, also the class of \(\Delta_{A_i}\) by the
two-division cubic. Among even permutations only the identity
is forbidden, so inclusion--exclusion gives the formula.

The primes now satisfy \(q\equiv1\bmod8\) and are local squares
at all odd bad primes by reciprocity. At primes ramifying in
\(D\) there is no local two-torsion for any curve. Thus the
odd-place hypothesis holds and every class is active with
\(F=D\). This proves the Selmer assertion. With the extra
splitting, every positive squarefree product belongs to the
signed set of \cite[Definition~4.1]{kl13}. Its character
evaluates to one at the negative conductor. The base curve
has both ranks one: its root number is negative by the
Selmer parity theorem \cite[Theorem~1.4]{dd}, and the Heegner
input bounds the analytic rank by one and identifies both
ranks. All the indicated twists therefore have both ranks one.
Transfer as in Corollary~\ref{imagratio20} gives finiteness
and Corollary~\ref{effective21} computes the indices. The
alternative follows directly from finiteness and the Selmer
corank computation.
\end{proof}

The construction is effective once the input curves and fields
are specified. Enumerate primes outside the finite exclusions,
testing the splitting condition and the three-cycles. The
first \(m\) successes give independent square classes by their
valuations, hence degree \(2^m\). If their product is \(P\),
the field discriminant is \(P^{2^{m-1}}\) for \(m\ge1\)
by the conductor--discriminant formula, since each prime occurs
in exactly half the characters. With the rank input, enumeration
of rational twist points until one has nonzero image modulo
two at the dyadic place terminates on every active twist.
Indeed its Kummer map is an isomorphism onto the rational
Selmer group, whose line localizes injectively. This proves
termination, without a uniform running time or a conductor-only
bound for the first such points.

\begin{corollary}[Three different conductors in one imaginary tower]\label{three21}
Adjoin to \(E_*,E_\diamond\) the curve
\(E_{43}: y^2+y=x^3+x^2\). Let \(\mathcal P'\) consist of
primes \(q\) outside \(2,3,7,23,37,43\) splitting in both
\(\Q(\sqrt{-7})\) and \(\Q(\sqrt{-23})\) at which
\[
     Z^3-4Z+2,\qquad Z^3-6,\qquad Z^3+2Z^2+2
\]
are all irreducible. For any finite subfield
\(D\subseteq\Q(\sqrt{q^*}:q\in\mathcal P')\), let \(D^+\)
be its maximal real subfield. Then
\[
 \rk E_*(D)=[D^+:\Q],\qquad
 \rk E_\diamond(D)=\rk E_{43}(D)=[D:\Q].
\]
All three Tate--Shafarevich groups are finite of odd order.
The field \(F\) in the relative formula is \(D^+\) for
\(E_*\) and \(D\) for the other two. Each odd residue modulo
four contributes density \(1/216\) among all primes to
\(\mathcal P'\), or \(1/1296\) if one also requires a sixth
root of two modulo \(q\).
\end{corollary}
\begin{proof}
The first two curves are covered by Corollary~\ref{imagratio20}.
The new curve is \(43{\rm a}1\) \cite{ec43new21}, with
\(\Delta=-43\), multiplicative reduction of type \(I_1\)
at \(43\), and good supersingular reduction at two. Put
\(f(Z)=Z^3+2Z^2+2\), the cubic for twice the two-torsion
abscissae. It is Eisenstein at two, of discriminant \(-172\).
Thus a root \(\theta\) generates the ring of integers of its
cubic field, as in Lemma~\ref{base37}. The Minkowski bound
\(8\sqrt{172}/(9\pi)<4\) leaves only primes of norms two
or three. Above two the prime is generated by \(\theta\).
The only linear root modulo three is \(-1\), and
\(N(\theta+1)=-3\), so the class number is one.
The valuation argument of Lemma~\ref{base37} applies unchanged:
at the sole odd bad prime the ramified quadratic factor has
discriminant valuation one, and there is just one place above
two of residue degree one. Thus all Selmer classes are represented
by units of positive norm modulo squares. There is one real
embedding, so this space has dimension one by the argument
of Lemma~\ref{base24314}. The point \((0,0)\) is not a local
double at two: a half would have abscissa satisfying
\(x^4-2x-1=0\) by the tangent formula. Integral even inputs
give odd values and odd inputs give two modulo four. This
proves the required dimension and injectivity.

All classes defining \(D\) have even valuation at two.
The odd local tests hold for the three curves, including at
\(43\) by the unramified multiplicative criterion. The
third curve has connected real locus. Apply
\cite[Theorem~4.3 and Table~1]{kl13} to this curve with
discriminant \(-7\), where both two and \(43\) split.
For such a prime \(q\), \((-43/q)=1\) by the cubic
discriminant, so \(q\) is a square modulo \(43\).
For signed squarefree products \(d\) of \(q^*\) this gives
\(\chi_d(-43)=\operatorname{sgn}(d)(d/43)=1\).
Thus every indicated twist of \(E_{43}\) has both ranks one.
Apply the same transfer and index arguments as above.

For the densities, the three cubic splitting fields are
\(S_3\)-extensions with independent discriminant classes
\(37,-3,-43\). They are linearly disjoint, since every
nontrivial quotient of \(S_3\) has a quotient of order two
and the maximal abelian quotient of a product is the product
of the abelianizations. Adjoining the three square roots of
\(-7,-23,-1\) gives a further factor eight by independence.
Thus the density per sign is \((1/3)^3/8\).
Over \(\Q(\sqrt{-3})\), the field generated by \(\sqrt[3]6\)
acquires degree three more on adjoining \(\sqrt[3]2\).
Indeed the two cube classes are independent by valuations
at three and two. This remains so after adjoining the other
quadratic fields, including \(\sqrt2\), since their compositum
has two-power degree over \(\Q(\sqrt{-3})\).
The resulting field is Galois over \(\Q\), with maximal
abelian subfield the indicated multiquadratic field because
conjugation inverts both cubic actions. The splitting fields
of the other two cubics stay disjoint from it and each other
over this field by the quadratic quotient test above.
The sixth-root condition fixes \(\sqrt2\) and \(\sqrt[3]2\)
independently of the earlier requirements, hence divides
the density by six. Chebotarev gives every asserted density.
\end{proof}

For instance \(127\) and \(2293\) satisfy the three cubic and
two splitting tests, as can be checked by reduction of the
cubics and testing all residues. Thus
\(D=\Q(\sqrt{-127},\sqrt{2293})\) has respective ranks
\(2,4,4\) in the displayed order. The absolute indices
over \(\Q\) of the sums of the twist lines are \(2,16,16\).
For the latter two curves the quotient is
\((\Z/2\Z)^2\oplus\Z/4\Z\), and for the first it is
\(\Z/2\Z\).

\begin{corollary}[Infinitely many rational isogeny classes on one tower]\label{vary21}
Partition any infinite subset of the positive primes \(q\equiv1\bmod4\)
of \(\mathcal P'\) into two disjoint infinite sets \(S_0,S_1\).
Use the tower generated by the square roots of primes of
\(S_0\) and by any chosen negative \(q^*\) from \(\mathcal P'\).
For each of the three curves \(A\) in Corollary~\ref{three21},
take all twists \(A^v\) by finite squarefree products of
primes in \(S_1\), including \(v=1\).

Simultaneously on every finite subfield \(D\) of this tower
the twists have the same rank and relative elementary divisors
as their respective original curve. Their Tate--Shafarevich
groups are finite of odd order. For each original curve the
twists are pairwise nonisogenous over \(\Q\), even over each
such \(D\). This also works if we retain only primes admitting
a sixth root of two.
\end{corollary}
\begin{proof}
Both infinite sets can be chosen by the density statements.
Fix \(D\) and \(v\ne1\). The field \(W=D(\sqrt v)\) has degree
two over \(D\), by valuations on the disjoint supports, and
\(W^+=D^+(\sqrt v)\) since \(v>0\). Write \(\tau\) for the
involution over \(D\), and lift the automorphisms of \(D\)
by fixing \(\sqrt v\). By Corollary~\ref{three21} and the
module calculation in Corollary~\ref{effective21}, the completed
free point lattice of \(A/W\) at two is the regular lattice
for \(\Gal(F/\Q)\times\langle\tau\rangle\), inflated to
\(\Gal(W/\Q)\), where \(F=D^+\) for conductor \(37\) and
\(F=D\) otherwise. For conductor \(37\) this also follows
by equality of the ranks over \(W\) and \(W^+\), together
with odd torsion. The points of \(A^v(D)\) correspond to
the minus eigenspace of \(\tau\). Passing to the free lattice
commutes with taking this eigenspace because the torsion has
odd order, and completion preserves kernels. On each pair
of basis elements exchanged by \(\tau\), the difference is
a basis of the minus lattice. We therefore obtain precisely
the original regular lattice inflated from \(\Gal(F/\Q)\).
The rank follows, and the relative indices agree by the same
eigensublattice calculation as in Corollary~\ref{effective21}:
odd torsion permits descent of eigenvectors and the quotient
is killed by the relative degree, a power of two.

Over \(W\) the twist is isomorphic to \(A\). The kernel of
restriction on first cohomology is
\(H^1(\langle\tau\rangle,A^v(W))\). It vanishes: the odd
torsion has zero higher cohomology by averaging, and the free
lattice at two is a sum of regular modules, even after twisting
the action by a sign. Indeed changing the sign of the second
basis vector in each pair removes that sign. In each regular
module the kernel of the norm is the image of \(\tau-1\).
This calculation after completion suffices because the
cohomology is killed by two and the lattice is finitely
generated. Restriction thus embeds the Tate--Shafarevich
group into a finite group of odd order.

Finally choose a prime dividing just one of two distinct
parameters. It is odd, is of good reduction for the original
curve and is unramified in \(D\). At any prime above it,
inertia acts trivially on the rational two-adic Tate module
of the original curve, since the groups of points of
two-power order extend as finite \'etale group schemes at
good reduction. Of the two twisting characters exactly one
is ramified, so the two rational Tate modules have different
inertia actions. An isogeny over \(D\) would identify them,
a contradiction.
\end{proof}

These infinite lists retain the three original geometric
isomorphism types. Proposition~\ref{common21} instead allows
different geometric types, subject to the stated tests on
each curve.

\subsection{Forcing the two localizations by twists}\label{forceproof22}

We now vary the geometric curve. The ambient ideas are the
local variation of two-Selmer conditions and the Frobenius
prescription of Mazur and Rubin \cite[Sections~2--4]{mr21}.
Prescribing a dimension alone would not give the two
localization properties in Proposition~\ref{allcurves21}.
We first arrange dyadic injectivity and then preserve it
while moving the real localization. All vector space dimensions
in the construction are over \(\F_2\).

\begin{proposition}[Simultaneous local conditions on a Selmer line]\label{force22}
Let \(C/\Q\) have good supersingular reduction at two.
Let \(T\) be a finite set of odd good primes and \(U\) a
finite set of primes to be avoided in the twisting parameter.
There is a squarefree signed integer \(v\), prime to \(2\)
and to all primes of \(T\), \(U\) and bad reduction, such that
\[
\begin{gathered}
 v\in\Q_p^{\times 2}\quad(p=2\ \text{or }p\text{ bad for }C),
 \qquad \ell\equiv1\bmod\prod_{q\in T}q
                                  \quad(\ell\mid v,\ \ell>0\text{ prime}),\\
 \dim\Sel_2(C^v/\Q)=1,\qquad
 \operatorname{loc}_2\Sel_2(C^v/\Q)\ne0 .
\end{gathered}
\]
For positive discriminant the localization at infinity
is nonzero as well. There are infinitely many such \(v\).
\end{proposition}
\begin{proof}
Throughout the proof \(E\) denotes the current twist of \(C\).
Its module \(M=E[2]\) does not change. The splitting field
\(K=\Q(M)\) has group \(S_3\). Indeed the cubic in the proof of
Proposition~\ref{common21} is Eisenstein at two, so inertia
has a three-cycle. A cyclic cubic local extension with this
inertia is impossible: in the tame quotient a Frobenius lift
conjugates a generator of inertia to its square. Thus the
decomposition group already has order six. At two the Kummer
space has dimension one, by the local group structure and
absence of two-torsion. At infinity it has dimension one
for positive discriminant and zero otherwise.

\emph{Local changes and parity.}
All new primes are outside the finite exclusions, including
earlier twisting primes. We use the identification of two-torsion
under twisting. At odd good primes away from the new twisting
primes the Kummer conditions are unchanged. At a new ramified
odd good prime they are transverse, and the parity contribution
is the dimension of local two-torsion
\cite[Theorem~2.7 and Lemmas~2.9--2.11]{mr21}.
Indeed the old condition is unramified, and over a ramified
quadratic extension the residue field is unchanged. Reduction of
a norm is a double, and multiplication by two is invertible
on the formal group. Thus the norm subgroup is precisely
the doubles. We take local squares at two and at all current
bad primes.

If the ordinary Selmer dimension is even, twist by \(-q\)
for a new prime \(q\) congruent to \(-1\) modulo eight and
modulo every odd prime of bad reduction, and to one at all
primes of \(T\). These simultaneous choices are possible by
Dirichlet's theorem. Frobenius at \(q\) has the same sign
as complex conjugation on the three roots: the discriminant
quadratic field has conductor supported at two and the bad
primes, with two-part dividing eight. When the discriminant
is negative this is a transposition, so the contribution at
\(q\) is one, and that at infinity zero. When it is positive
the contribution at \(q\) is even and that at infinity one,
as the norm on complex points has image the real identity
component. Thus the new Selmer dimension is odd. All further
twists will be positive and preserve odd parity.

\emph{Dropping the strict dimension.}
Let \(S\) be the ordinary Selmer group, \(S_2\) its kernel at
two and \(S^2\) the group with the dyadic condition removed.
By \cite[Lemma~3.2]{mr21},
\(\dim S^2=\dim S_2+1\).
If \(t=\dim S_2>0\), choose a linear map \(S^2\to M\)
which is onto and has rank \(\min(t,2)\) on \(S_2\). This
is possible by first extending a basis of \(S_2\).
There is a new prime \(\ell\) splitting in \(K\), congruent to
one modulo eight, all primes in \(T\) and all odd bad primes,
at which localization of \(S^2\) into the unramified space
has these ranks. Indeed apply \cite[Lemma~3.5]{mr21} with
the identity element, this space of classes and the chosen
map. The resulting Galois element fixes \(K\) and the
maximal abelian extension of \(\Q\). Apply Chebotarev in a
finite quotient simultaneously recording the cocycles, the
two-torsion and the congruences. Such a quotient is obtained
by using the homomorphisms into \(M\rtimes\operatorname{Aut}(M)\)
given by a basis of cocycles and the indicated cyclotomic
field. Conjugation changes the evaluation on this split
Frobenius by a common invertible transformation of \(M\).

Twist by \(\ell\). A class in the new strict group pairs to
zero with every old class in \(S^2\) at all places except
possibly \(\ell\). This uses self-duality of the Kummer
condition and the zero localization at two. Global reciprocity
for the cup product via the Weil pairing makes the pairing
zero at \(\ell\) as well. Since the old localization fills the
unramified Kummer space, which is its own annihilator, the new
class is unramified at \(\ell\). Transversality forces zero
localization there. Conversely all old strict classes with
zero localization there survive. The strict dimension has
therefore dropped by \(\min(t,2)\), and parity is preserved
since \(M\) is split at \(\ell\). Repeat until \(S_2=0\).
The odd dimension of \(S\) must now be one.

\emph{Moving the real localization.}
Suppose the discriminant is positive and the generator
\(b\) of \(S\) localizes to zero at infinity. Let \(R\)
impose zero at two, no condition at infinity and ordinary
conditions elsewhere. Its dual conditions give \(R'\),
with zero at infinity and no condition at two.
The group relaxed at infinity has dimension two by
\cite[Lemma~3.2]{mr21}, since the strict group there is \(S\).
Its dyadic image is the Kummer line, already hit by \(b\).
Thus \(R\) is a line, with generator \(a\).
Also \(S^2=S\) by the dyadic calculation, so \(R'=S\).
The two generators are independent by their different
dyadic images.

Choose a split prime \(\ell\) with the same congruences
as before, prescribing independent unramified evaluations
\(a_\ell,b_\ell\in M\) on \(a,b\). Choose a further prime \(h\)
congruent to one modulo eight, \(T\) and the odd bad primes,
acting as a three-cycle on \(M\), and a nonsquare modulo
\(\ell\). This follows from Chebotarev: the intersection
of \(K\) with the cyclotomic field used for all these
residues is contained in its quadratic subfield. A three-cycle
acts trivially on that subfield, as do the chosen congruences
since the quadratic conductor is prime to \(\ell\).
Compare twisting by \(\ell\) and by \(h\ell\). The Kummer
conditions coincide everywhere away from \(\ell\), including
at \(h\) where the local cohomology vanishes. Both twists
preserve odd parity.

For clarity, at \(\ell\) write a local class as an unramified
evaluation and a ramified evaluation in \(M\), using a
Frobenius lift and a generator of the quadratic quotient of
inertia. This is possible since \(M\) is trivial there and
\(\ell\) is odd. The local Tate pairing of an unramified
vector with any class is the Weil pairing with its ramified
evaluation, in additive notation. Indeed the unramified
quadratic character cups nontrivially with a ramified one
because a uniformizer is not a norm from the unramified
quadratic extension, and cups trivially with itself.

Both ramified Kummer planes are graphs over the ramified
coordinate. At a ramified vector \(P\in M\), the unramified
coordinates of the two graphs differ by \(P\). To verify
this, take \(Q\) with \(2Q=P\) in the original \(E[4]\).
Inertia fixes \(Q\) by good reduction. For a local twisting
character \((-1)^{\epsilon(g)}\) the twisted Kummer cocycle of
the rational two-torsion point \(P\) is
\[
         (-1)^{\epsilon(g)}gQ-Q
               =(gQ-Q)+\epsilon(g)P .
\]
Its inertia evaluation is \(P\). These classes exhaust the
Kummer plane by dimension. The two characters differ by the
nontrivial unramified character, proving the graph assertion.

If a nonzero class exists in the modified \(R\) for either
choice, its ramified evaluation cannot vanish. Otherwise it
would lie in the old \(R\) with zero localization at \(\ell\),
contrary to \(a_\ell\ne0\). By reciprocity against \(b\in R'\)
the ramified evaluation is orthogonal to \(b_\ell\), hence
equals \(b_\ell\) since \(M\) is a symplectic plane over
\(\F_2\). If both choices admitted such classes, their sum
would belong to the old \(R\) and have unramified evaluation
\(b_\ell\), impossible by independence from \(a_\ell\).
For at least one choice the new \(R\) is zero. Hence the
ordinary group injects at two and has dimension one by
parity. Its generator cannot vanish at infinity: otherwise
the group relaxed there would have dimension two and could
not inject into the dyadic Kummer line. This proves both
tests.

Finally one may append any new prime acting by a three-cycle
and congruent to one modulo eight, the current bad primes
and \(T\), again using Chebotarev. This leaves all local
conditions unchanged and supplies infinitely many parameters.
\end{proof}

\begin{corollary}[Arbitrary finite lists up to twist]\label{anylist22}
Given any finite list of elliptic curves over \(\Q\) with
good supersingular reduction at two, each admits a twist
for which the common real tower in Proposition~\ref{common21}
has regular two-primary Selmer modules at every finite level.
The density there is positive. With the corank-one converse
of \cite{converse19}, each has full rank, finite
Tate--Shafarevich group of odd order and the relative indices
of Corollary~\ref{effective21} in that tower.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{force22} separately and then
Proposition~\ref{common21} to the resulting list.
Every rational twist indexed by a finite layer has
two-primary Selmer corank one by Proposition~\ref{allcurves21}.
The stated converse gives rational rank one and finiteness
for each such twist. Character decomposition gives full rank.
The two-primary part of the upper Tate--Shafarevich group
then vanishes by Proposition~\ref{allcurves21}. Its odd part
is the sum of the corresponding rational parts by restriction
and character decomposition as in Corollary~\ref{oddproduct20},
since the extension degree is a power of two. This proves
finiteness and supplies the rank input for the index calculation.
\end{proof}

\subsection{A tower with varying geometric curves}\label{towproof22}
We give the two choices in the induction separately.
Our auxiliary curves before twisting will be
\[
   C_u:\ y^2+y=x^3+ux,\qquad
   \Delta_u=-(4u+3)(16u^2-12u+9),\qquad c_4=-48u .
\]
Thus \(\Delta_u=-64u^3-27\), and all these curves have
good supersingular reduction at two. The reduction at two
has three or five points. The equation at \(x=0\) has two solutions,
and at \(x=1\) it has zero or two, according to \(u\).
In either case the trace is even.

\begin{lemma}[Geometric choices with old local data]\label{geo22}
For any finite set \(W\) of primes containing \(2,3,7,23,37,43\)
and any subset \(T\subseteq W\smallsetminus\{2,3,7,23,37,43\}\),
there are infinitely many positive and infinitely many
negative integers \(u\) such that
\[
 u\equiv-1\bmod q\ (q\in T),\qquad
 \Delta_u\ \text{is squarefree and prime to all primes in }W .
\]
At each bad prime the curve then has multiplicative reduction
with minimal discriminant valuation one.
\end{lemma}
\begin{proof}
Use the given residues on \(T\), where the discriminant is
\(37\) modulo \(q\). Use \(u=1\bmod3\) and
\(u=0\bmod p\) for all other primes of \(W\) outside \(T\).
These give units at the specified places. Outside \(W\) the
linear and quadratic factors have no common root, since at
\(u=-3/4\) the quadratic equals \(27\). Their roots are simple
because the quadratic discriminant is \(-432\).
At most three residue classes modulo \(p^2\) are therefore
excluded at each \(p\notin W\). Imposing these exclusions
up to a fixed bound \(z\) leaves on either half-line a density
bounded below by
\[
    \left(\prod_{p\in W}p\right)^{-1}
             \prod_{p\notin W}(1-3/p^2)>0 .
\]
For \(0<|u|\le X\), a larger prime with \(p^2\mid\Delta_u\)
has square dividing one of the two factors and hence
\(p\le 7X\). On either side the number removed is at most
\[
        3X\sum_{p>z}p^{-2}+3\pi(7X).
\]
Choose \(z\) sufficiently large and use \(\pi(7X)=o(X)\).
This proves positive lower density for each sign. An odd
prime outside \(W\) dividing \(\Delta_u\) cannot divide
\(u\), so \(c_4\) is a unit. Valuation one implies minimality,
and the unit criterion gives multiplicative reduction
\cite[Chapter~VII]{silver}.
\end{proof}

At every stage take a new \(C_u\) by Lemma~\ref{geo22}
and a twist \(A=C_u^v\) by Proposition~\ref{force22}
with \(U=W\). Enlarge \(W\) to contain all primes just
introduced, including those in \(v\). Consequently all
absolute discriminants \(|\Delta_u|>1\) of the original curves
are pairwise coprime and also coprime to all twisting primes.
Here a twisting prime means a prime divisor of one of the
chosen parameters \(v\). These restrictions ensure that we
can still impose both signs on a new tower generator.

\begin{lemma}[A new prime for all earlier curves]\label{next22}
After any finite number of the above choices there is a
positive density of primes \(q\) of each residue \(1,7\bmod8\)
such that
\begin{enumerate}
\item \(q\) belongs to \(\mathcal P'\) of Corollary~\ref{three21}
and two has a sixth root modulo \(q\),
\item \(Z^3+4uZ+2\) is irreducible modulo \(q\) for every
chosen \(u\),
\item \(q^*\) is a square at each twisting prime.
\end{enumerate}
Any additional finite set may be avoided. If \(j\) original
curves \(C_u\) have been chosen and \(a\) distinct twisting
primes have occurred, the density for each sign is
\[
                     \frac{1}{2^{4+a}3^{j+4}} .
\]
\end{lemma}
\begin{proof}
Let \(K_0\) be the compositum of \(\Q(\zeta_3)\),
\(\Q(\sqrt[3]{2})\), \(\Q(\sqrt[3]{6})\) and the quadratic
fields obtained by adjoining the square roots of
\(-1,2,-7,-23\) and every twisting prime. Here
\(\zeta_3\) is a primitive cube root of unity.
The quadratic classes on this list together with \(-3\)
are independent, by the distinct prime supports and the sign.
Over the quadratic compositum the two cubic generators give
a Galois group \(C_3^2\), since the cube classes of two and
six are independent by valuations and remain independent after
an extension of degree a power of two by taking norms.
Complex conjugation inverts both cubic directions, so the
maximal abelian subfield of \(K_0\) is exactly the indicated
quadratic compositum.

Choose an automorphism fixing \(\sqrt{-3},\sqrt{2},
\sqrt{-7},\sqrt{-23}\) and the square roots of all twisting
primes, and acting on \(\sqrt{-1}\) by the prescribed sign.
Choose a lift fixing \(\sqrt[3]{2}\) and acting nontrivially on
\(\sqrt[3]{6}\), as permitted by the two independent directions.
For odd primes with this Frobenius the sign and the condition
on \(\sqrt2\) give \(q\equiv1\) or \(7\bmod8\), respectively.
The two- and three-power conditions on two give the sixth
root. The cubic \(Z^3-6\) is irreducible since \(q\equiv1\bmod3\)
and its roots are cycled. By reciprocity the fixing of
\(\sqrt\ell\) for a twisting prime \(\ell\) gives
\((q^*/\ell)=(\ell/q)=1\).

The remaining cubics from conductors \(37,43\) and the
chosen \(C_u\) all have group \(S_3\), by the proof of
Proposition~\ref{force22}. Their discriminant classes are
\(37,-43,\Delta_u\), since the discriminant of the cubic for
\(C_u\) is \(4\Delta_u\). These are independent modulo the
quadratic classes of \(K_0\) by the coprimality conditions.
Adjoin their splitting fields successively. At each step
a nontrivial intersection would be a nontrivial Galois
quotient field of an \(S_3\)-extension, hence would contain
its quadratic subfield. This is impossible because the
abelianization of the previously obtained direct product
adds only the earlier discriminant characters.
We may therefore prescribe a three-cycle in each new factor.
All conditions persist under conjugation. Conversely the two
choices \(1,7\bmod8\) already specify the action on
\(\sqrt{-1},\sqrt2\). An irreducible \(Z^3-6\) forces
\(q\equiv1\bmod3\) and thus fixes \(\zeta_3\), so that a
sixth root of two fixes all cube roots of two. The prescribed
conditions on the other square roots are necessary by
reciprocity. Chebotarev therefore gives the exact proportion
\(2^{-(5+a)}(2/9)3^{-(j+2)}\), where the middle factor
selects two of the nine cubic elements over the quadratic
compositum.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tower22}]
Start with \(W=\{2,3,7,23,37,43\}\) and \(T=\varnothing\).
At each stage choose two new curves as above, one with
\(u>0\) and one with \(u<0\), enlarging \(W\) after each.
Use Lemma~\ref{next22} outside \(W\). For each sign take a
finite batch of eligible primes with sum of reciprocals at
least one, putting all chosen primes in \(T\) and \(W\).
Such batches exist since by partial summation the sum for
each sign up to \(x\) at the current stage is asymptotic to
the displayed positive density times \(\log\log x\).
Continue and take \(\mathcal P_0\) to be the union of the successive
sets \(T\). Each prime supplies an independent square class
by valuation. Every chosen pair of curves is geometrically
nonisogenous. Indeed, at a prime of one original discriminant
the corresponding \(j\)-invariant \(c_4^3/\Delta_u\) has
negative valuation and that of the other curve is integral.
Potential good reduction is equivalent to integral \(j\)
and is preserved by isogeny, also after finite extensions,
by the good reduction criterion on rational Tate modules
\cite[Chapter~VII, Sections~5 and~7]{silver}. Twisting does
not change \(j\).

Fix a resulting curve \(A=C_u^v\) and finite layer \(D\).
Each tower prime older than \(C_u\) is good with irreducible
two-division cubic: \(u\equiv-1\) there, so the cubic is
that of \(37{\rm a}1\). For younger primes this follows from
Lemma~\ref{next22}. Twisting does not affect the cubic
representation. Thus at all ramified odd tower primes there
is no local two-torsion. At each twisting prime \(\ell\)
all tower generators are local squares: for older generators
this follows from \(\ell\equiv1\bmod q\) and
\((q^*/\ell)=(\ell/q)\), and for younger ones from the lemma.
The remaining odd places are unramified and either good or
multiplicative of discriminant valuation one. This checks
the odd-place hypothesis of Proposition~\ref{allcurves21},
including every intermediate step.

All radicands are one modulo eight, so \(e=0\). The tests
of Proposition~\ref{force22} give \(s=1\) and strict vanishing
by Proposition~\ref{allcurves21}. For negative discriminant
all characters are active, and for positive discriminant
precisely the positive classes are active. Therefore
\(\mathcal U=\{1\}\) and the lower field in that proposition
is exactly the stated \(F\). This proves the two Selmer
assertions. Applying the indicated converse over \(\Q\)
to every rational twist gives rank one for active and zero
for inactive classes, with finite Tate--Shafarevich groups.
The character and odd-part arguments of Corollary~\ref{anylist22}
give rank \([F:\Q]\) and odd finiteness over \(D\), and
Corollary~\ref{effective21} yields the index.
For the three original curves use Corollary~\ref{three21}
and its proof. This proves Theorem~\ref{tower22}.
\end{proof}

The limiting set of primes in this construction has density
zero. Indeed the first \(j\) new two-division fields have
product group \(S_3^j\), and every tower prime is a three-cycle
in all \(j\) factors. Thus the upper density is bounded by
\(3^{-j}\) for every \(j\). The passage from positive density
at each finite stage to an infinite tower uses the prescribed
reductions of later curves at earlier primes. In fact for
any positive function \(g(x)=o(\log\log x)\) we can ensure
\[
 \limsup_{x\to\infty}\frac1{g(x)}
     \min_{i\in\{1,3\}}
     \sum_{\substack{q\in\mathcal P_0,\ q\le x\\q\equiv i\bmod4}}
         \frac1q=\infty .
\]
At step \(m\) take both batches up to a common sufficiently
large \(x_m>x_{m-1}+1\), starting at \(x_0=2\). Choose
\(x_m\) so the two sums from this stage alone exceed both
one and \(m g(x_m)\), possible by the same asymptotic.
This is a subsequence statement, without a uniform error
as the splitting fields vary.

As a check of the local choices before twisting, \(u=7,-23\)
give discriminants \(-31\cdot709\) and \(13\cdot89\cdot673\).
For both models the point \((0,0)\) is not a dyadic double.
Indeed the abscissa of a half would satisfy
\((x^2-u)^2-2x=0\) by the doubling formula. Any root is
integral by monicity. For even \(x\) the expression is odd,
and for odd \(x\) it is two modulo four. The primes
\(35449,37423\) pass the conditions of Lemma~\ref{next22}
with these two curves and the twisting-prime test omitted.
For reproducibility one may divide each integer by primes
through its square root, check the sixth roots \(494,2884\)
respectively and check the following test for each prime \(q\).
\begin{verbatim}
assert all(pow(d,(q-1)//2,q)==1 for d in [-7,-23])
for x in range(q):
    assert (x**3-6)%q and (x**3+2*x*x+2)%q
    assert all((x**3+4*u*x+2)%q for u in [-1,7,-23])
\end{verbatim}
These local checks do not determine the global Selmer
dimensions of the untwisted curves.

\begin{center}
\begin{tikzpicture}[y=8.5mm]
\node[ext] (a) at (-4.7,0) {Local variation\\\cite[Sections~2--3]{mr21}};
\node[block] (b) at (0,0) {Squarefree choices\\Lemma~\ref{geo22}};
\node[block] (c) at (4.7,0) {Prime choices\\Lemma~\ref{next22}};
\node[block] (d) at (-4.7,-2.1) {Localizations\\Proposition~\ref{force22}};
\node[block] (e) at (0,-2.1) {Induction with\\prescribed residues};
\node[block] (f) at (4.7,-2.1) {Selmer modules\\Proposition~\ref{allcurves21}};
\node[ext] (g) at (-4.7,-4.2) {For ranks\\\cite{converse19}};
\node[main] (h) at (0,-4.2) {Common tower\\Theorem~\ref{tower22}};
\node[block] (i) at (4.7,-4.2) {Relative index\\Corollary~\ref{effective21}};
\foreach \p/\q in {a/d,b/e,c/e,d/e,e/h,f/h,g/h,i/h}
 \draw[arr] (\p)--(\q);
\end{tikzpicture}
\end{center}
\legendtext

\subsection{Common density for arbitrary lists}\label{dproof23}

For an odd prime \(v\), let \(k=\Q_v\) and let \(k'/k\)
be unramified quadratic. For a curve \(A\) put
\[
 \mathcal B(A)=\{v\text{ odd prime}:N_{k'/k}A(k')\ne A(k)\}.
\]
These are norm maps on points. A good odd place lies outside
this set by \cite[Lemma~2.10]{mr21}. For any quadratic extension
\(L/k\), let \(H_0\) be the local Kummer subgroup in \(H^1(k,A[2])\)
and \(H_1\) the preimage of the Kummer subgroup over \(L\).
Under the local Tate pairing, \(H_1^\perp\) consists of the
Kummer images of the norms. Indeed restriction and corestriction
are adjoint, the Kummer subgroup above is self-annihilating,
and corestriction on Kummer images is norm. Hence \(H_1=H_0\)
if and only if the norm is onto, since it contains the doubles.

For the underlying restriction and corestriction Selmer
conditions compare \cite[Section~4]{mp19} and
\cite[Sections~1 and~4]{patmulti19}. We record the consequence
of regularity needed for the density bound.

\begin{lemma}[Regularity forces norms]\label{norm23}
Let \(A/\Q\) have good supersingular reduction at two and
\(\dim_{\F_2}\Sel_2(A/\Q)=1\). If for a quadratic field \(L\)
the group \(\Sel_2(A/L)\) is a free rank one module over
\(\F_2[\Gal(L/\Q)]\), every odd local norm is surjective.
\end{lemma}
\begin{proof}
The residual field has group \(S_3\) by the proof of
Proposition~\ref{force22}. Thus \(A(L)[2]=0\) and restriction
on cohomology is injective. The invariant line upstairs is
the image of the rational Selmer group \(S\). It is also the
image of the group trace on the regular module. Since trace
is restriction after corestriction, \(S\) consists of
corestrictions of Selmer classes.

Fix a nonsplit odd prime, using the preceding \(H_i\) for
its completion. Let \(U\) be the local image of the global
group obtained by dropping this one condition. Reciprocity
makes \(U\) isotropic, and \cite[Lemma~3.2]{mr21} gives
\(\dim U=\dim H_0\), so \(U=U^\perp\).
A relaxed class with image in \(H_1\) becomes Selmer upstairs
and is therefore in \(S\) by injectivity. Conversely the image
of \(S\) lies in \(H_1^\perp\) by corestriction. Thus
\(U\cap H_1=U\cap H_1^\perp\). Taking orthogonal complements
of \(U+H_1\) gives
\[
 \dim(U\cap H_1)-\dim(U\cap H_1^\perp)=\dim H_1-\dim H_0.
\]
Consequently \(H_1=H_0\). At split primes the norm is automatic.
\end{proof}

\begin{proposition}[Finite obstructions for arbitrary lists]\label{iff23}
Take any nonempty collection of elliptic curves over \(\Q\)
good supersingular at two with rational two-Selmer dimension
one detected at two. The following are equivalent.
\begin{enumerate}
\item For some set \(T\) of odd primes of positive upper density,
every real quadratic subfield \(L\) of
\(\Q(\sqrt{q^*}:q\in T)\) gives regular mod two Selmer modules
for all curves.
\item Both the set of fields \(\Q(A[2])\) and
\(\bigcup_A\mathcal B(A)\) are finite.
\item For some positive-density set \(T\) of primes \(1\bmod8\),
every finite layer of \(\Q(\sqrt q:q\in T)\) gives regular
Selmer modules at all finite two-power levels for all curves.
\end{enumerate}
In the first condition any two curves of opposite discriminant
signs force upper density at most \(1/9\).
\end{proposition}
\begin{proof}
Suppose the first condition holds. Except possibly for one
prime \(3\bmod4\), each \(q\in T\) ramifies in one of these
real quadratic fields, using \(q\) alone or two primes
\(3\bmod4\). At a prime of good reduction, surjectivity of
this ramified norm forces \(A(\Q_q)[2]=0\), by the reduction
argument of Proposition~\ref{force22}. Thus for any finite
sublist, apart from finitely many primes, Frobenius acts by a
three-cycle in every residual field. Two fields of opposite
signs have different quadratic subfields. Their intersection
is normal and hence trivial by the normal subgroups of \(S_3\).
Chebotarev gives the upper bound \((2/6)^2\).

All discriminant quadratic fields together generate a finite
field \(B\). Otherwise arbitrarily many independent quadratic
characters must take value one, giving upper density at most
\(2^{-j}\) for each number \(j\) of independent characters.
Over \(B\) each residual field gives a cyclic cubic extension.
If infinitely many residual fields occurred, their compositum
with \(B\) would be infinite since a number field has only
finitely many subfields. Successively selecting extensions
not yet contained gives degrees \(3^j\) over \(B\).
The allowed Frobenius elements fix \(B\) and have nonidentity
projection in each cubic factor, giving upper density at most
\((2/3)^j/[B:\Q]\), again impossible.

For \(v\in\bigcup_A\mathcal B(A)\), every indicated real
quadratic field unramified at \(v\) must split there by
Lemma~\ref{norm23}. Thus \((q/v)=1\) for \(q\in T\) congruent
to one modulo four, \(q\ne v\). On primes congruent to three
modulo four the symbol is constant away from \(v\), by taking
products in pairs. For \(j\) distinct such places the
independent residue tests bound the upper density by
\(2\cdot2^{-j}\). This proves the second condition.

Conversely take one curve per residual field. Use the prime set
of Proposition~\ref{common21}, taking its auxiliary field to
contain the eighth roots of unity and the square roots of
all primes in the finite union of norm obstructions. Delete
the latter primes. This application uses only the prime-set
part of that proposition. At any generating prime all curves
have no local two-torsion, even when a curve outside the
finite sublist has bad reduction there. At every remaining
odd place the extension is unramified of local degree at most
two, as the local Galois group is cyclic of exponent dividing
two. At the norm obstructions it is split by reciprocity.
Thus the odd-place hypothesis holds at every step.
All classes are positive and odd, so Proposition~\ref{allcurves21}
proves the third condition. This plainly implies the first.
\end{proof}

\begin{corollary}[Optimal density for the real subfields]\label{opt23}
Assume the second condition of Proposition~\ref{iff23}. Put
\(\mathcal B=\bigcup_A\mathcal B(A)\) and let \(J\) be the
compositum of the residual fields, \(\Q(\sqrt{-1})\) and the
fields \(\Q(\sqrt{v^*})\), \(v\in\mathcal B\). For
\(\varepsilon\in\{1,-1\}^{\mathcal B}\), define
\(X_\varepsilon\subset\Gal(J/\Q)\) by the following conditions.
The element acts by a three-cycle in every residual field.
If it fixes \(\sqrt{-1}\), it fixes every \(\sqrt{v^*}\).
Otherwise it sends each \(\sqrt{v^*}\) to
\(\varepsilon_v\sqrt{v^*}\).
Then the maximum upper density in the first condition is
\[
                       \max_\varepsilon \frac{\#X_\varepsilon}{[J:\Q]} .
\]
It is attained with regular modules at every finite two-power
level over every finite totally real subfield of the signed tower.
\end{corollary}
\begin{proof}
The necessity argument above uses only finitely many curves
to test all residual fields and all primes of \(\mathcal B\).
Outside finitely many exceptions, \((v^*/q)=(q/v)\) therefore
places the Frobenius elements in a single \(X_\varepsilon\).
These sets are conjugacy invariant. Conversely choose all odd
unramified primes in a maximizing set outside \(\mathcal B\).
Every positive radicand in the signed tower is represented by
a product of positive generators and pairs of negative ones,
so is a square at every \(v\in\mathcal B\). The sufficiency
argument above applies to all real subfields since their
radicands are odd and positive. Chebotarev gives the formula.
\end{proof}

\subsection{Twists using no completely split auxiliary primes}

\begin{lemma}\label{trans23}
Proposition~\ref{force22} with its set \(T\) empty holds with
the additional requirement that no twisting prime split
completely in the two-division field.
\end{lemma}
\begin{proof}
Keep \(E,M,K,S,S_2,S^2\) from that proof. If a parity change
is needed use its twist by \(-q\), choosing a transposition
when the discriminant is negative and a three-cycle when it
is positive. This refines the congruences by Chebotarev since
the intersection of \(K\) with a cyclotomic field is contained
in its discriminant field and the prescribed signs agree.

At every subsequent stage put \(m\) equal to eight times the
product of all current odd bad primes. Choose an invertible
class modulo \(m\) acting nontrivially on the discriminant
field, whose conductor divides \(m\). For two new good primes
\(\ell,h\) in this class and its inverse, both Frobenius
elements are transpositions. Their product as integers is
a local square at two and all current bad primes. Each
unramified evaluation takes values in the line
\(M/(\mathrm{Frob}-1)M=\F_2\). At either prime we may prescribe
an arbitrary linear functional on any given finite subspace
of \(H^1(\Q,M)\), avoiding its ramification and all finite
exclusions. Indeed first lift the prescribed residue action
to an absolute Galois element. Use \cite[Lemma~3.5]{mr21}
to adjust the evaluations keeping the abelian and residual
actions, then Chebotarev as in Proposition~\ref{force22}.
Conjugation preserves the unique nonzero element of a line.
We may choose \(h\) after \(\ell\) with additional classes
depending on \(\ell\).

If \(t=\dim S_2>0\), prescribe the two evaluations jointly
onto \(\F_2^2\) on \(S^2\) and of rank \(\min(t,2)\) on
\(S_2\), possible since \(\dim S^2=t+1\). Twist by \(\ell h\).
By reciprocity against \(S^2\) the two localizations of
every new strict class lie in the annihilator of the product
of the old unramified lines. This product is self-annihilating.
Transversality at both primes forces both localizations to be
zero. Conversely the old strict classes vanishing there survive.
This lowers \(t\) by \(\min(t,2)\) while preserving parity by
the two local contributions of one. Repeat to reach \(S_2=0\)
and \(\dim S=1\).

If the real correction is required, use \(R=\langle a\rangle\)
and \(R'=\langle b\rangle\) from Proposition~\ref{force22}.
Thus \(R\) is strict at two and relaxed at infinity,
\(R'\) has the dual conditions and \(a,b\) are independent.
Choose \(\ell\) with \(a_\ell=1,b_\ell=0\). Drop the condition
at \(\ell\) on \(R\), obtaining \(R^\ell\).
The quotient by \(R\) has dimension at most one by mapping
into local cohomology modulo the unramified line. If nonzero,
choose a representative \(w\) of its nonzero coset. It is
independent of \(a,b\) by ramification at \(\ell\).
Choose \(h\) with \(a_h=0,b_h=1\), and \(w_h=1\) if needed.

After twisting by \(\ell h\), reciprocity against \(b\)
forces a new \(R\)-class to be unramified at \(h\), since
\(b_\ell=0\) and \(b_h\) spans the old line. Transversality
makes its localization there zero. It therefore lies in
\(R^\ell\), and the prescribed evaluation at \(h\) excludes
the extra coset. In the old \(R\), transversality at \(\ell\)
and \(a_\ell=1\) leave only zero. The parity and real-place
argument ending Proposition~\ref{force22} now applies.
Appending a fresh three-cycle prime as there gives infinitely
many choices.
\end{proof}

\begin{lemma}[An unramified norm at additive reduction]\label{add23}
Let \(v\ge5\) be prime. Suppose \(A\) over \(k=\Q_v\) is
a ramified quadratic twist of a curve of good or multiplicative
reduction, and \(A[2]\) is unramified with Frobenius a
transposition. Then \(v\notin\mathcal B(A)\).
\end{lemma}
\begin{proof}
On four-torsion take inertia nontrivial on the twist character.
Its action is minus the identity in the good case. In the
multiplicative case Tate uniformization
\cite[Appendix~C, Theorem~14.1]{silver} gives the negative
of an upper unitriangular matrix with even off-diagonal entry,
since the untwisted splitting character is unramified and
the mod two action on inertia trivial. Subtracting the identity
and dividing by two gives an invertible matrix modulo two.
Thus there are no points of exact order four over any
unramified extension. Over the unramified quadratic field
all two-torsion is rational. Both over this field and below,
the two-torsion maps isomorphically onto the point quotient
by two by the open pro-\(v\) subgroup argument. The trace
\(1+\mathrm{Frob}\) maps the plane onto its fixed line.
This proves norm surjectivity modulo doubles and hence on points.
\end{proof}

\subsection{Constructing geometric types in a fixed residual class}

Explicit equations for elliptic curves with fixed two-torsion
representation are classical \cite{rs23}. For comparisons
of Selmer groups across quadratic twists see the companion
and near-companion problems in \cite{comp23,yu23}. Here we
require a restriction on all the new bad primes at once.
We make no assertion that the curves have identical Selmer
groups for every rational twisting parameter.

\begin{lemma}\label{construct23}
For each of \(C=C_\pm\) and infinitely many primes \(p\ge5\)
of good reduction acting as transpositions on \(C[2]\), there
is a curve \(C_p\) with the same two-torsion representation,
good supersingular at two, with multiplicative reduction of
unchanged discriminant valuation at the old bad primes, and
only one new bad prime \(p\), multiplicative of discriminant
valuation two. One can take \(p\equiv1\bmod8\).
\end{lemma}
\begin{proof}
Take a global minimal equation and eliminate its \(xy\) term
integrally since supersingularity makes that coefficient even.
Write it as
\[
 y^2+a_3y=x^3+a_2x^2+a_4x+a_6,\qquad
 g(X)=X^3+a_2X^2+a_4X+a_6+a_3^2/4.
\]
The discriminant \(\Delta=16\operatorname{disc}(g)\) is odd
and is one modulo four by the discriminant formula. The roots
\(x_i\) of \(g\) are permuted by \(S_3\). Put \(s_0=-a_2\) and
\[
 x_i'=u x_i+4w x_i^2,\qquad
 f(u,w)=\prod_{i=1}^3(u+4w(s_0-x_i)).
\]
This is a primitive irreducible binary cubic over \(\Z\):
the numbers \(4(s_0-x_i)\) are conjugate algebraic integers
of degree three. On replacing the right side of the original
equation by \(\prod_i(x-x_i')-a_3^2/4\), its discriminant
becomes \(\Delta f(u,w)^2\) by taking differences of roots.
For \(f\ne0\) matching nonzero two-torsion by their abscissas
is Galois-equivariant and linear since every permutation
of the three nonzero vectors in a binary plane is linear.

Take \((u,w)\equiv(1,0)\) modulo a sufficiently high power
of two, at least eight. This keeps the equation integral
with unchanged reduction at two by continuity of its rational
polynomial coefficients in \(u,w\). At every odd prime \(b\)
of bad reduction take \(w\equiv0\bmod b\) and \(u\) a unit,
a nonsquare at exactly one such prime. There is at least one:
otherwise \(\Delta=\pm1\), hence \(1\), inconsistent with
\(S_3\). The new equation is integral at all odd primes.
At these \(b\) the repeated root of the completed cubic is
still double and not triple, by scaling, so the equations are
multiplicative and minimal, and \(f\equiv u^3\bmod b\).

By \cite[Theorem~1]{hbm23} the form takes infinitely many
prime values \(p\) in these simultaneous residue classes.
Indeed after substituting the prescribed translate and common
modulus there is no fixed prime divisor. At primes dividing
the modulus the value is a unit, and at every other prime the
arguments can be made congruent to \((1,0)\). In particular
the translated polynomial has content one. Exclude \(p<5\).
Then \(p\equiv1\bmod8\) and
\[
             (\Delta/p)=\prod_{b\mid\Delta,\ b\ {\rm prime}}
                         (p/b)=-1
\]
by the odd valuations. Hence Frobenius is a transposition.
At \(p\) the original roots are integral and pairwise distinct
modulo \(p\) in an unramified splitting extension. Precisely
one factor of \(f\) vanishes in the residue field, since
their valuations are integral and sum to one. Thus exactly two
new roots coincide there, giving multiplicative reduction with
discriminant valuation two. Everywhere else away from the old
bad primes the discriminant is a unit. This gives \(C_p\).
\end{proof}

For \(37{\rm a}1,43{\rm a}1\) respectively, the forms are
\[
 u^3-16uw^2+16w^3,\qquad u(u-4w)^2+16w^3.
\]
The common prime test away from \(2,37,43\) is irreducibility
of \(Z^3-4Z+2\) and \(Z^3+2Z^2+2\) in the residue field.

\begin{proof}[Proof of Theorem~\ref{dense23}, except the Heegner assertion]
Apply Lemma~\ref{construct23} alternately to the two initial
curves with all selected \(p\) distinct and outside both initial
bad sets. The \(j\)-invariant has valuation \(-2\) at its own
new prime and is integral at every other selected prime.
As in Theorem~\ref{tower22}, this excludes geometric isogenies.
First twist \(C_p\) by \(p\), which is a square at two. Its
reduction at \(p\) becomes additive potentially multiplicative
by the ramified splitting character in Tate uniformization.
The other odd reduction types, allowing split and nonsplit
interchange, and their minimal discriminant valuations are
unchanged. Now apply Lemma~\ref{trans23} avoiding three and
the two initial bad sets. This preserves all the current bad
local curves, the residual representation and \(j\), and
gives the required localizations of a rational Selmer line.

For any resulting \(A\) and any indicated field \(D\),
ramification at an odd prime is possible only in \(\mathcal P_*\),
where \(A\) has no local two-torsion. At every other odd place
the completions have degree at most two. The original bad
places of the corresponding curve still have multiplicative
reduction of odd discriminant valuation. At \(p\) use
Lemma~\ref{add23}. At subsequent twisting primes use that
lemma for transpositions, and absence of local two-torsion
for three-cycles. The remaining places of good reduction also
satisfy the odd-place hypothesis. Now \(e=0\) since all classes
are odd, including \(-1\). Proposition~\ref{allcurves21}
gives the two displayed conclusions exactly as in
Theorem~\ref{tower22}, whose conditional rank and index argument
applies verbatim.

The two residual fields are disjoint as in
Proposition~\ref{iff23}. The only quadratic characters of
their compositum are generated by the two discriminants.
Neither discriminant nor their product represents \(-1\)
modulo squares, by reduction modulo four. Thus \(\Q(\sqrt{-1})\)
is disjoint from that compositum. Chebotarev gives density
\(1/18\) in each sign. Proposition~\ref{iff23} proves optimality
under the stated conditions.
\end{proof}

\subsection{A limit of the classical Heegner criterion}

\begin{proposition}\label{block23}
Under the equivalent conditions of Proposition~\ref{iff23}
only finitely many \(j\)-invariants in the collection can
satisfy the hypotheses of \cite[Theorem~4.3]{kl13}, even
with an individual imaginary quadratic field for each curve.
None of the curves just constructed satisfies its condition
\textup{(F)} for an imaginary quadratic field splitting two
and all bad primes.
\end{proposition}
\begin{proof}
First suppose an elliptic curve \(A\) as in that proposition
has additive reduction at \(p\ge5\) and \(v_p(j(A))<0\).
Its twist \(A'=A^{p^*}\) has multiplicative reduction there:
the ramified quadratic splitting character of the Tate curve
becomes unramified. At all other finite places the twist is
unramified, in particular preserving good reduction at two.
The bad supports coincide. At every common bad prime except
\(p\) the two local coefficients agree modulo two, as unramified
twisting only changes a sign. At \(p\) they are zero and
\(\pm1\), respectively.

Take an imaginary quadratic field splitting two and all bad
primes, and use the Heegner points \(P_A,P_{A'}\) and
differentials of \cite[Theorem~1.16]{kl13}. Write
\[
       z_B=\frac{\#\widetilde B(\F_2)}2
             \log_{\omega_B}(P_B)\qquad(B=A,A')
\]
at a fixed place over two. Both values are two-adically
integral. Indeed multiplying the point by the reduction order
puts it in the formal group over \(2\Z_2\). For a N\'eron
differential the logarithm there lies in \(2\Z_2\) since
\(n-v_2(n)\ge1\) for \(n\ge1\). The Manin constant is odd at
good reduction at two for these curves without rational
two-torsion, as in \cite[proof of Lemma~5.4]{kl13}.
Use the mod two congruence of
\cite[Theorem~1.16 and Remark~1.17]{kl13} on the identical
two-torsion representations. Only two and \(p\) contribute
local factors. The additive factor at \(p\) is one and the
multiplicative factor is \((p\pm1)/p\). Hence
\[
           z_A\equiv\pm\frac{p\pm1}{p}\,z_{A'}\equiv0\pmod2.
\]
This contradicts precisely the unit test \textup{(F)}.
It applies at the distinguished prime \(p\) of each constructed
curve, completing Theorem~\ref{dense23}.

For any remaining curve meeting the criterion, a pole of
\(j\) at \(v\ge5\) therefore entails multiplicative reduction.
If its minimal discriminant valuation is odd, the two-division
field ramifies at \(v\), since a square root of the Tate
parameter of odd valuation is needed after unramified base
change. If it is even, \(v\in\mathcal B(A)\). Indeed over the unramified quadratic extension
\(k'/k\), write the Tate uniformization as
\(k'^\times/t^\Z\) with \(m=v(t)>0\) even. In the split case
norms have even valuation modulo \(m\), missing a uniformizer.
In the nonsplit case the Galois involution acts on representatives
by \(x\mapsto\bar x^{-1}\), so point norms have valuation zero
modulo \(m\). Choose \(x\) with \(x\bar x=t\), possible since
unramified quadratic field norms are precisely the elements
of even valuation. Its class is fixed with valuation \(m/2\),
so it is a rational local point missed by the norm. Thus all poles are contained
in a fixed finite set by Proposition~\ref{iff23}.

Over the common finite compositum of residual fields write
the Legendre parameter \(\lambda\) as a ratio of differences
of the three abscissas. Outside primes over two and the finite
pole set, integrality of
\[
 j=2^8(1-\lambda+\lambda^2)^3/
                \bigl(\lambda^2(1-\lambda)^2\bigr)
\]
forces \(\lambda,1-\lambda\) to be units. A positive valuation
of either gives a pole, and a negative valuation of one gives
the same negative valuation of both and a pole again. The
\(S\)-unit equation \cite[Chapter~IX, Theorem~4.1]{silver}
gives only finitely many such parameters and hence finitely
many \(j\)-invariants.
\end{proof}

\subsection{The optimal density on the entire signed tower}

\begin{proposition}[Including imaginary subfields]\label{signed24}
Assume the hypotheses and the second condition of
Proposition~\ref{iff23}. Use \(J,\mathcal B,X_\varepsilon\)
from Corollary~\ref{opt23}. Put
\(\varepsilon_v=(-1/v)\), the Legendre symbol, and let
\(X^+\) consist of the elements of \(X_\varepsilon\) fixing
\(\sqrt{-1}\). Say the real test holds if the rational
two-Selmer line is detected at infinity on every curve of
positive discriminant.

Consider sets \(T\) of odd primes such that over every finite
subfield \(D\) of \(\Q(\sqrt{q^*}:q\in T)\) all curves have
the module formula of Theorem~\ref{dense23}, with the same
sign convention. Their maximum upper density is
\[
 \frac{1}{[J:\Q]}
 \begin{cases}
 \#X_\varepsilon&\text{if the real test holds},\\
 \#X^+&\text{otherwise}.
 \end{cases}
\]
The same maximum results on requiring the formula only modulo
two and only over quadratic subfields.
\end{proposition}
\begin{proof}
At every real quadratic layer use Lemma~\ref{norm23}.
At an imaginary quadratic layer \(L\), the same lemma applies
to negative discriminant. For positive discriminant the upper
two-Selmer group has dimension one, hence equals the image
of the rational line, by injectivity. If the real test fails,
the group relaxed at infinity has dimension two by
\cite[Lemma~3.2]{mr21} and injects into the upper group.
Thus such a layer requires the real test.

Fix a nonsplit odd prime \(v\) in this last case of positive
discriminant and \(L\) imaginary. Use the argument of
Lemma~\ref{norm23} with the two places \(v,\infty\) at once.
Write \(H_0,H_1\) for the products of the two local spaces
used there, and \(U\) for the image of the group relaxed
at both places. Again \(U=U^\perp\) by reciprocity and
\cite[Lemma~3.2]{mr21}. Any class contributing to
\(U\cap H_1\) is Selmer upstairs, hence rationally Selmer.
Consequently
\[
 1\ge\dim(U\cap H_1)\ge \dim H_1-\dim H_0
     =1+\dim H_{1,v}-\dim H_{0,v}.
\]
Here the real Kummer line enlarges to the entire local plane
over the complex place in the sense of preimage. Thus the odd
norm is onto also in this case.

It follows that for a generating prime \(q\) outside a fixed
finite set, every residual action is a three-cycle and
\((q^*/v)=1\) for each \(v\in\mathcal B\), by the finite
sublist argument of Proposition~\ref{iff23}. The latter
condition is \((q/v)=1\) for \(q\equiv1\bmod4\) and
\((q/v)=(-1/v)\) otherwise. The second class is excluded
if the real test fails. This gives the bounds by Chebotarev.
Conversely take all unramified odd primes in the specified
conjugacy set outside \(\mathcal B\). All norm obstructions
split completely. The remaining odd places are handled as in
Proposition~\ref{iff23}. All classes are odd, and the real
test is available whenever needed. Proposition~\ref{allcurves21}
gives the formula at every level, proving attainment.
\end{proof}

\subsection{Moving the auxiliary Heegner field}\label{movesection24}

We now remove the fixed auxiliary splitting conditions for the
three curves of Corollary~\ref{three21}. We first give a criterion
for other curves. In this subsection let \(A/\Q\) have odd
conductor \(N\), root number \(-1\), and good supersingular
reduction at two. Let \(f\) be its normalized newform. For the
positive generator of the imaginary periods of \(2\pi i f(z)\,dz\)
on \(X_0(N)\), write \(i\Omega^-\) with \(\Omega^->0\).
Such a generator exists since the period lattice is homothetic
over the reals to that of the elliptic quotient, and stable
under complex conjugation. For an imaginary quadratic
fundamental discriminant \(-m\equiv1\bmod8\) prime to \(N\),
put
\[
 \eta_m(a)=\left(\frac{-m}{a}\right),\qquad
 T_A(m)=\frac{\sqrt m\, L(A^{-m}/\Q,1)}{\Omega^-}.
\]
Here the character is the Kronecker symbol of conductor \(m\).
Write \(\mathcal I_A\) for the odd good primes acting as
three-cycles on \(A[2]\). The modular-symbol method for
nonvanishing under twisting has a substantial literature,
including \cite[Theorems~1.1 and~1.3]{zhai24}. The point here
is to keep the valuation of a possibly even value while changing
the auxiliary field in a rank-one argument.

\begin{lemma}[A four-term orbit and exchange of primes]\label{orbit24}
The number \(T_A(m)\) is integral. Suppose every prime of
\(N\) splits in \(\Q(\sqrt{-m})\). Let \(l\nmid m\) belong
to \(\mathcal I_A\), with \(l\equiv1\bmod8\) and \(N\) a
fourth power modulo \(l\). Then
\[
 T_A(ml)\equiv (a_l(A)-2\eta_m(l))T_A(m)\pmod4 .
\]
If \(\Delta_A>0\) and \(m\) itself is a prime in
\(\mathcal I_A\), then for any other prime \(t\in\mathcal I_A\),
\(t\equiv7\bmod8\), one has
\[
 (a_m(A)-2\eta_t(m))T_A(t)
 \equiv(a_t(A)-2\eta_m(t))T_A(m)\pmod4 .
\]
\end{lemma}
\begin{proof}
Put \(I(x)=2\pi i\int_{i\infty}^{x} f(z)\,dz\) at rational
cusps. We have \(I(0)=L(A/\Q,1)=0\) by the sign. The cusp
\(a/h\) for \((a,h)=(h,N)=1\) is equivalent to zero under
\(\Gamma_0(N)\), so \(I(a/h)\) is a period. Also
\(I(-x)=\overline{I(x)}\) by real Fourier coefficients. Thus
\(2i\operatorname{Im} I(a/h)\in i\Omega^-\Z\).
For positive discriminant the lattice is rectangular and
\(i\operatorname{Im} I(a/h)\in i\Omega^-\Z\) if the optimal
quotient also has positive discriminant. It does here:
every curve in the isogeny class is related by an odd-degree
isogeny. Indeed any even-degree isogeny has kernel meeting
\(A[2]\) nontrivially and hence containing it, by irreducibility
(the inertia argument at the start of the proof of
Proposition~\ref{force22} applies to \(A\)).
Factor out multiplication by two and repeat. Odd-degree
isogenies induce isomorphisms on real component groups by
composition with the dual. The period lattice of the normalized
newform is the scaled optimal period lattice, since connected
kernel gives surjectivity on integral first homology.

The primitive Gauss sum gives
\[
  \sum_{a\bmod m}\eta_m(a) I(a/m)=i\Omega^- T_A(m).
\]
Indeed inserting the Fourier expansion with a common positive
imaginary offset gives the twisted series times \(i\sqrt m\).
Letting the offset tend to zero gives the central value by
the Mellin integral, with exponential convergence at both
cusps of the twisted form. Pairing \(a,-a\) proves integrality.
For any prime \(l\nmid mN\) the weight-two Hecke identity
\[
 \sum_{j=0}^{l-1}I((x+j)/l)=a_l(A)I(x)-I(lx)
\]
follows by integrating the formula for \(T_l f\) from infinity.
Summing with weight \(\eta_m(a)\) at \(x=a/m\) and deleting
the terms whose numerator is divisible by \(l\) gives
\[
 \sum_{a\in(\Z/ml\Z)^\times}\eta_m(a) I(a/(ml))
 = (a_l(A)-2\eta_m(l))\,i\Omega^- T_A(m).
\]
One copy of \(\eta_m(l)\) comes from \(I(lx)\), the other
from the deleted terms.

In the first assertion the weight for \(ml\) differs on the
units by the character \((a/l)\). On its negative set use
the involutions \(a\mapsto-a\) and
\(a\mapsto c=-(Na)^{-1}\bmod ml\). The latter preserves the
set since \(-1,N\) are squares at \(l\). There are four distinct
elements in each orbit. Indeed \(c=\pm a\) would give
\(a^2=\pm N^{-1}\bmod l\), forcing \(a\) to be a square
because both \(-1,N\) are fourth powers there.
Also \(\eta_m(c)=-\eta_m(a)\) by the splitting condition.
We have \(I(c/(ml))=-I(a/(ml))\). To see this, put \(h=ml\)
and choose \(b\) with \(bh-aNc=1\). The matrix
\(\left(\begin{smallmatrix}b&a\\Nc&h\end{smallmatrix}\right)\)
times the Fricke involution sends infinity to \(a/h\) and
\(c/h\) to infinity. The Fricke eigenvalue is \(+1\) by the
negative root number. Integrating proves the identity. Each
orbit therefore contributes \(4i\eta_m(a)\operatorname{Im} I(a/h)\)
to the old weighted sum. The change doubles this up to sign,
proving the first congruence.

For the second assertion use the imprimitive formula twice
with modulus \(mt\). The two characters are odd and their
difference is zero or \(\pm2\) on units. Each conjugate pair
therefore contributes a multiple of \(4i\Omega^-\) by
rectangularity. This proves the exchange congruence.
\end{proof}

\begin{proposition}[Avoiding a prescribed finite set]\label{move24}
Suppose \(-m\) as above satisfies the Heegner hypothesis for
\(N\), the unit condition \textup{(F)} of
\cite[Theorem~4.3]{kl13} and \(v_2(T_A(m))\le1\).
For every finite set \(S\subset\mathcal I_A\) disjoint from
the prime divisors of \(m\), there is another such field in
which every prime in \(S\) splits. The disjointness restriction
can be dropped when \(\Delta_A>0\) and \(m\) is a prime in
\(\mathcal I_A\).
\end{proposition}
\begin{proof}
Choose a new prime \(l\in\mathcal I_A\), split completely in
the Galois field
\[
 U=\Q(\mu_8,\sqrt[4]{N},\sqrt{\Delta_A},
                     \sqrt p:p\mid N\text{ prime}),
 \qquad (l/q)=\eta_m(q)\quad(q\in S).
\]
Here and below residue symbols with odd prime denominator
are Legendre symbols. The field \(U\) has two-power degree
and ramification only at \(2N\), using a minimal discriminant.
The independent quadratic fields generated by \(\sqrt{q^*}\)
are disjoint from \(U\) by ramification. Their compositum
with \(U\) meets \(\Q(A[2])\) exactly in its discriminant
field, by the \(S_3\) calculation of
Proposition~\ref{force22}. A three-cycle is trivial on this
intersection. Thus the required prescriptions are compatible
by quadratic reciprocity and Chebotarev. Exclude divisors of
\(m\) and primes in \(S\). Now \(-ml\) has the required
splitting at two, at the bad primes and throughout \(S\).
Lemma~\ref{orbit24} preserves the valuation since \(a_l(A)\)
is odd. In the positive discriminant alternative, if \(m\in S\),
first replace \(m\) by a prime \(t\notin S\) congruent to
\(m\) modulo \(8N\) and in \(\mathcal I_A\). This is possible
by Chebotarev using the Frobenius of \(m\) in the compositum
of the two-division and cyclotomic fields. The second
congruence preserves the valuation since both traces are odd.
Apply the first construction to this new seed.

It remains to justify transport of the logarithm condition.
Write \(P_j\) for the Heegner point over \(\Q(\sqrt{-j})\)
using the same modular parametrization for all these indices.
Fix the normalized newform differential and the parametrization
of \cite[Theorem~1.16]{kl13} throughout. In particular we
keep the same normalization of the elliptic logarithm as
in their initial condition \textup{(F)}.
By \textup{(F)} the initial point is nontorsion. Gross--Zagier
and Kolyvagin \cite{gz20,kol20,ven20} give analytic and
algebraic rank one over the initial quadratic field, hence
also over \(\Q\) by the negative sign and factorization.
Every new \(T_A(j)\) is nonzero. Thus the same factorization
and rank theorem give rank one over each new field, with the
entire rationalized point space coming from \(\Q\). In this
common line write \(P_j=u_jP_m\), \(u_j\in\Q\), modulo torsion
after tensoring with \(\Q\). The Gross--Zagier height formula
gives
\[
 u_j^2=\frac{\widehat h(P_j)}{\widehat h(P_m)}
      =\frac{\sqrt j\,L(A^{-j}/\Q,1)}
             {\sqrt m\,L(A^{-m}/\Q,1)}
      =\frac{T_A(j)}{T_A(m)}.
\]
Indeed the modular parametrization, Petersson factor and
\(L'(A/\Q,1)\) are fixed, all primes of \(N\) split and all
these imaginary fields have only two units. We use absolute
canonical heights throughout. The equality of valuations gives
\(v_2(u_j)=0\). Embed the compositum at two, where every
field splits. The logarithm kills torsion, so the normalized
logarithms differ by a two-adic unit. Either choice of prime
above two gives the same conclusion since the rationalized
line is rational. This establishes \textup{(F)}.
\end{proof}

\begin{proposition}[Rank criterion with no fixed splitting set]\label{rankmove24}
Keep the assumptions on \(A,m\) in Proposition~\ref{move24}.
Let \(B/\Q\) have conductor \(N'\) and \(B[2]\simeq A[2]\).
For each odd prime \(p\mid NN'\) assume that either
\[
 p\mid\gcd(N,N'),\qquad a_p(A)\equiv a_p(B)\pmod2,
\]
or both nonsingular special fibres have odd numbers of
\(\F_p\)-points. Assume also that the odd primes of \(N'\)
outside \(N\) are prime to \(m\), except in the positive
discriminant alternative of Proposition~\ref{move24}.
Then \(B/\Q\) has equal analytic and algebraic ranks, zero or
one as its sign is positive or negative, and finite
Tate--Shafarevich group.

In particular this holds for \(B=A^d\) with \(d\) squarefree
of either sign, supported at two and primes of \(\mathcal I_A\)
with the same exception concerning \(m\).
\end{proposition}
\begin{proof}
The odd primes of \(N'\) outside \(N\) belong to \(\mathcal I_A\):
odd reduction order means Frobenius fixes no nonzero
two-torsion vector. Apply Proposition~\ref{move24} to this
finite set. The resulting field \(K\) splits every prime of
\(2NN'\). Use the full congruence
\cite[Theorem~1.16 and Remark~1.17]{kl13} with coefficient
prime two and exponent one. The common bad primes with
congruent coefficients disappear from both products. At
all remaining odd primes the factors are units by assumption.
Two occurs exactly once in the set of primes of each product
since \(N\) is odd. On the \(A\) side this gives precisely
the normalized logarithm of \textup{(F)}, times a unit.
Hence the product on the \(B\) side is nonzero. In particular
its Heegner point is nontorsion. No integrality assertion
for the bare logarithm on \(B\) is needed, even if \(2\mid N'\).
The Gross--Zagier and Kolyvagin theorems give analytic rank
one over \(K\). Factoring the \(L\)-function gives analytic
rank at most one over \(\Q\). Applying the same theorems over
\(\Q\) gives the conclusion.

For the stated twists the old odd bad primes have coefficients
unchanged modulo two by unramified twisting. At new odd primes
the original reduction has odd order and the twist is additive,
with nonsingular group of order \(p\). This checks the
hypotheses. In particular we use the congruence theorem itself
here, beyond the twist set of \cite[Definition~4.1]{kl13}.
\end{proof}

\begin{lemma}[Three central values with a common normalization]\label{values24}
For \((A,m)=(E_*,7),(E_{43},7),(E_\diamond,23)\), respectively,
one has \(T_A(m)=2\).
\end{lemma}
\begin{proof}
The three curves are optimal with Manin constant one
\cite{ec43new21,optimal24,cremconst24}. Thus \(\Omega^-\)
is the least positive magnitude of a purely imaginary period
of the minimal differential on the given model.
We detail a finite enclosure so that deciding this integer
does not rely on a rounded analytic order of a
Tate--Shafarevich group.

Write the model as \(y^2+y=x^3+a x^2+b x+c\).
Let \(e_0\) be the largest real root of
\(H(X)=X^3-aX^2+bX-c-1/4\), and set
\(B_0=3e_0-a,\ C_0=3e_0^2-2ae_0+b\).
Completion of the square and reflection \(x=-X\) identify
the imaginary period with the real identity-component
period of \(Y^2=H(X)\) for \(dX/(2Y)\). Integrate on the
two halves of the real oval and substitute \(X=e_0+t^{-2}\).
Splitting the integral at one and inverting \(t\) on the
second half gives
\[
 \Omega^- = 2\int_0^1
 \left((1+B_0t^2+C_0t^4)^{-1/2}
            +(t^4+B_0t^2+C_0)^{-1/2}\right)\,dt .
\]
The twist has conductor \(Nm^2\) and sign \(+1\), since
\((-m,N)=1\) and \(\eta_m(-N)=-1\).
With \(z=\exp(-2\pi/(m\sqrt N))\), the Mellin integral split
at the Fricke fixed point gives
\[
 L(A^{-m}/\Q,1)=2\sum_{n=1}^{1536} a_n(A)\eta_m(n)z^n/n + R,
 \qquad |R|\le4z^{1537}/(1-z).
\]
Indeed the functional equation makes the two integrals equal,
and the prime power trace bound and multiplicativity give
\(|a_n|\le\sqrt n\,\#\{d:d\mid n\}\le2n\).

The following are outward bounds, with \(u=\lfloor10^5e_0\rfloor\)
and \(L=L(A^{-m}/\Q,1)\).
\[
\begin{array}{c|r|c|c}
 N &u&\Omega^-&L\\ \hline
 37&110715&(2.44,2.46)&(1.85,1.86)\\
 43&117965&(2.71,2.74)&(2.06,2.07)\\
 243&-90857&(4.36,4.46)&(1.84,1.85)
\end{array}
\]
For reproducibility use the following interval instructions.
Use \(e_0\in[u,u+1]/10^5\), checking opposite signs of \(H\)
at the ends and \(C_0>0\) with either \(B_0>0\) or
\(B_0^2<4C_0\). These inequalities exclude a larger root by
expanding \(H(e_0+x)\) for \(x>0\). Evaluate the displayed
integrand on \([j,j+1]/1024\) for \(0\le j<1024\), add
the enclosures and divide by \(1024\). For the sum, obtain
\(a_p=p+1-\#A(\F_p)\) by counting the projective cubic
including the singular point at bad reduction. Starting
with \(a_1=1\), use
\(a_{pi}=a_pa_i-\mathbf1_{p\nmid N,\ p\mid i}\,p a_{i/p}\),
omitting the last term unless indicated. Use
\(\eta_m(n)=(n/m)\) and add the symmetric tail interval.
Real ball arithmetic with 100 bits suffices. These bounds
place all three ratios strictly between \(1.9\) and \(2.1\).
Integrality in Lemma~\ref{orbit24} finishes the calculation.
\end{proof}

\begin{proposition}[Full towers for the three conductors]\label{fullrank24}
For each \(A=E_*,E_{43},E_\diamond\) write
\[
 \mathcal W_A=\Q(\sqrt{-1},\sqrt 2,\sqrt q:q\in\mathcal I_A).
\]
For \(E_\diamond\) also adjoin \(\sqrt{-3}\).
For every finite subfield \(D\) of the corresponding field,
put \(\sigma=\mathbf1_{\Delta_A>0}\). Then
\[
 \ord_{s=1} L(A/D,s)=\rk A(D)
  =\#\{d\in\mathcal C(D): e(d)+\sigma\delta(d)=0\text{ in }\F_2\}.
\]
The Tate--Shafarevich group is finite of odd order, and all
the integral point modules and relative index formulas in
Proposition~\ref{allcurves21} and Corollary~\ref{effective21}
hold by the Kummer identification. This includes the full
towers of Proposition~\ref{stablelocal19}, without the
additional splitting conditions there. For odd radicands
alone the common prime set for \(E_*,E_{43}\) has density
\(1/9\), and for all three curves it has density \(1/27\).
\end{proposition}
\begin{proof}
Use the initial Heegner computations of
\cite[Examples~6.1 and~6.2, Table~1 and Remark~6.3]{kl13}
as in Corollaries~\ref{twocurves14} and~\ref{three21}.
The signs are negative and Lemma~\ref{values24} verifies
the valuation test. For \(E_*\), seven itself belongs to
\(\mathcal I_A\), so the exchange clause of
Proposition~\ref{move24} is essential. For \(E_{43}\) the
cubic \(X^3+2X^2+2\) has root four modulo seven. For
\(E_\diamond\), \(X^3-6\) has root eight modulo \(23\).
Thus the corresponding prime \(m\) is automatically excluded
from the latter two sets. Apply Proposition~\ref{rankmove24}
to every rational character. In the last case one may remove
a factor \(-3\) from any class by the rational three-isogeny
to the twist by \(-3\) as in Corollary~\ref{imagratio20}.
This preserves ranks and analytic ranks, and preserves
finiteness of Tate--Shafarevich groups by the dual isogeny
and finiteness of torsion of bounded exponent.

The two local tests hold by the proofs of
Corollaries~\ref{twocurves14}, \ref{imagratio20}
and~\ref{three21}. In particular on the positive curve
\((0,0)\) lies on the bounded real component, since zero is
between the two smaller roots of \(x^3-x+1/4\).
At the odd primes in \(\mathcal I_A\) there is no local
two-torsion, and the same holds at three for \(E_\diamond\).
At every remaining odd place the base change is unramified.
There is either good reduction, or multiplicative reduction
with odd valuation of the minimal discriminant. Thus Proposition~\ref{allcurves21} applies with
\(s=1\). Finiteness over each rational twist makes its rank
equal to its Selmer corank, precisely the indicated binary
test. Sum over characters using the rational point
decomposition and Artin formalism. The transfer argument of
Corollary~\ref{imagratio20} gives odd-part finiteness, and
the formula for the divisible two-primary group gives its
vanishing. The module and index claims follow. Finally the
independent three-cycle conditions have densities as stated
by the disjointness proof in Corollary~\ref{three21}.
\end{proof}

In particular this also enlarges Corollary~\ref{vary21} by
allowing the three-cubic prime set with no auxiliary splitting
conditions. Its proof applies unchanged on the signed tower
with the positive twisting primes drawn from a disjoint part
of that set. These twists still have only three geometric
types. The argument does not give a classical proof for the
varying geometric lists of Theorems~\ref{tower22}
and~\ref{dense23}. In particular the latter construction
fails the initial logarithm test by Proposition~\ref{block23}.

\begin{corollary}[Thirteen further rank families]\label{more24}
For every curve in the table below and every finite subfield
of \(\Q(\sqrt{-1},\sqrt2,\sqrt q:q\in\mathcal I_A)\), the
analytic and algebraic rank formula of
Proposition~\ref{fullrank24} holds and the Tate--Shafarevich
group is finite. Here we make no assertion about its parity or
the integral point lattice. Labels are Cremona labels. The
coefficients and \(u\) have the conventions of
Lemma~\ref{values24}, and \(t=T_A(m)\).
\[
\begin{array}{c|rrr|r|r|r}
 A&a&b&c&m&u&t\\ \hline
101{\rm a}1&1&-1&-1&23&132772&2\\
123{\rm a}1&1&-10&10&23&407303&10\\
123{\rm b}1&-1&1&-1&23&-85568&2\\
131{\rm a}1&-1&1&0&23&20131&2\\
141{\rm a}1&1&-12&2&23&407795&14\\
141{\rm d}1&-1&-1&0&23&75706&2\\
155{\rm a}1&-1&10&6&79&57329&10\\
155{\rm c}1&-1&-1&1&79&105897&2\\
163{\rm a}1&0&-2&1&7&165931&2\\
189{\rm a}1&0&-3&0&47&177230&6\\
189{\rm b}1&0&-24&45&47&565678&18\\
219{\rm a}1&-1&-6&8&23&257476&2\\
219{\rm b}1&1&3&2&23&79335&6
\end{array}
\]
\end{corollary}
\begin{proof}
Use the rank-one entries with the unit test verified in
\cite[Table~1]{kl13} and the optimal models of
\cite{crem14,cremconst24}. Their signs are negative by
the rank-one Heegner argument over the indicated field and
factorization. Each model has good supersingular reduction
at two. Apply the interval instructions of
Lemma~\ref{values24} unchanged to each row. They give
\(|T_A(m)-t|<1/4\) in each case, proving the stated integers.
All have valuation one. At \(m\) the number of roots of
\(4(X^3+aX^2+bX+c)+1\) modulo \(m\), by testing
\(0,\ldots,m-1\), is zero exactly for the rows of conductors
\(101,141,189\), which all have positive discriminant.
Every other row has one root. Thus the exchange clause
applies whenever needed.

Proposition~\ref{rankmove24} now applies to every character.
For clarity the signs can be computed without a Selmer
descent. In every row \(|\Delta_A|/N\) is a rational square
by the discriminant formula and \(N\equiv3,5\bmod8\).
For \(q\in\mathcal I_A\) the square discriminant modulo \(q\)
gives \((q/N)=1\) by quadratic reciprocity, using
\(\Delta_A\equiv1\bmod4\). Also \((2/N)=-1\).
Consequently for a squarefree representative \(d\) the
quadratic character \(\chi_d\) evaluates at \(-N\) as
\((-1)^{e(d)+\sigma\delta(d)}\). The coprime-conductor sign
formula \cite[Theorem~2.15]{ckd17} gives the asserted ranks
by summation. The transfer calculation of
Corollary~\ref{imagratio20} maps multiplication by \([D:\Q]\)
through a finite group. Its kernel on \(\Sha(A/D)\) is finite
by finiteness of the Selmer group of that level, proving
finiteness here without any two-primary vanishing assertion.
\end{proof}

\subsection{A separate central-order input and a numerical check}

For clarity, one could alternatively use only the following
specialization of the central-order formula proposed in
\cite[corollary on abelian varieties following the central order formula]{atcxii23}.
For each rational quadratic twist \(C\) occurring in
Theorems~\ref{tower22} and~\ref{dense23}, assume
\[
 \ord_{s=1}L(C/\Q,s)
   =\rk C(\Q)+\dim_{\Q_2} V_2\Sha(C/\Q),
 \qquad V_2\Sha=(\varprojlim_n\Sha[2^n])\otimes_{\Z_2}\Q_2
\]
with transition multiplication by two. The Kummer exact sequence
identifies the right hand side with the two-primary Selmer
corank. Proposition~\ref{allcurves21} computes that corank
as zero or one for the twists in question. Under the displayed
input Gross--Zagier and Kolyvagin \cite{gz20,kol20,ven20} then
give the expected rational ranks and finite Tate--Shafarevich
groups. This supplies exactly the twist input in the proof
of Theorem~\ref{tower22}, including the transfer argument and
the index calculation. We have not independently verified the
central-order input. It is an alternative external hypothesis.
Neither that formula nor the earlier converse enters the
construction of the two lists, the integral Selmer computation
or the upper density bound.

For the example \(37{\rm a}1,43{\rm a}1\), among the
\(3\,957\,809\) primes up to \(2^{26}\), omitting
\(2,3,37,43\) from the test, we count \(219\,942\) and
\(219\,741\) common primes in the classes one and three
modulo four, respectively. For a short reproducible algorithm
take all odd primes in the range outside the exclusions.
Keep only those where \(37,-43\) are squares. For each of
\(X^3+dX^2+eX+2\) with \((d,e)=(0,-4),(2,0)\) reject if
\(X^p=X\) in the quotient ring modulo the cubic. Indeed the
square discriminant leaves only the identity and three-cycles.
An independent check reduces \(X^{p+1}\) in that ring and
takes its trace using \(3,-d,d^2-2e\) on the power basis.
On a three-cycle the trace is \(e\), by summing the three
pair products. At the identity it is \(d^2-2e\), distinct
for the primes tested. The two tests agree at all sixteen
successive multiples of \(2^{22}\). Prime generation in the
first test used a CUDA sieve and the second used the sieve
of Eratosthenes. This checks the arithmetic of the example
and plays no role in the proof of density.

\section{Integral Tate tensors and finite precision}\label{tensor}
The following two unipotents give an integral test for the elliptic factor. This is a special case of the questions on generating and recognizing Tate tensors in \cite[Theorems A and B]{cycles}. The finite Smith exponents measure the loss when passing from congruence tests to integral invariants. We work with the actual action on a tensor lattice and use no adelic height inequality.

Let \(F/\Q\) be finite multiquadratic and \(E:y^2=x^3+x+2\). For \(r\ge1\) set
\[
 \mathcal T_r=(T_pE)^{\otimes 2r}\otimes(\det T_pE)^{-r}.
\]
With a basis \(e,f\), the tensor \((e\otimes f-f\otimes e)\otimes(e\wedge f)^{-1}\) is basis independent. Place one such tensor on each pair of a perfect matching of the \(2r\) positions. Noncrossing means that no two pairs have alternating endpoints. In the two-adic basis of Lemma~\ref{lem:dyadicimage} put \(U=U(2),V=L(8)\). For odd \(p\) take \(U=U(1),V=L(1)\). Write
\[
 \mathcal D_r=\begin{pmatrix}\mathcal T_r(U)-I\\ \mathcal T_r(V)-I\end{pmatrix}
\]
for the stacked integral matrix in the word basis. Let \(q\) be its rank and \(\Delta_i\) the positive gcd of its \(i\)-rowed minors, with \(\Delta_0=1\).

\begin{proposition}[Noncrossing pairings and two tests]\label{tensorprop}
The integral invariants \(\mathcal T_r^{G_F}\) are freely generated by the noncrossing pairings. A tensor fixed by the two tests modulo \(p^n\) agrees with an integral invariant modulo \(p^{(n-\eta)_+}\), where
\[
 q=4^r-\frac1{r+1}\binom{2r}{r},\qquad
 \eta=v_p(\Delta_q)-v_p(\Delta_{q-1}).
\]
This precision loss is optimal for these two tests. For odd \(p>2r\) it is zero.
\end{proposition}
\begin{proof}
Both test matrices belong to the projected Galois group by Lemmas~\ref{lem:dyadicimage} and \ref{lem:oddadelic}. Over characteristic zero their powers are Zariski dense in the two root groups, which generate \(\mathrm{SL}_2\). In characteristic zero the multiplicity of the trivial representation is the dimension of the weight-zero space minus that of weight two. Indeed every nontrivial even highest weight contributes once to both by the elementary \(\mathfrak{sl}_2\) decomposition. The difference is \(\binom{2r}r-\binom{2r}{r-1}\). One may also compute this by iterating the Clebsch--Gordan formula.

Order the words lexicographically with \(e<f\). The first word of an oriented matching tensor has \(e\) at each left endpoint and \(f\) at each right endpoint, with coefficient one. For noncrossing matchings these words are distinct. They are precisely the balanced words having at least as many \(e\)'s as \(f\)'s in every prefix, by matching each closing position to the last unmatched opening position. Reflection up to the first violation gives the same binomial difference as above. The leading-word minor is unit triangular, so this span is saturated over every \(\Z_p\). Each pairing is fixed by the entire general linear group after the determinant correction. Counting dimensions and intersecting with the lattice proves the basis assertion, including at two.

In Smith coordinates the nonzero diagonal entries have valuations \(\nu_1\le\cdots\le\nu_q\). An approximate kernel vector has its \(i\)-th active coordinate divisible by \(p^{(n-\nu_i)_+}\). Setting all active coordinates to zero gives the asserted approximation since \(\nu_q=\eta\). A vector supported in the last active coordinate with valuation \((n-\eta)_+\) shows optimality. This uses the full lattice of the two tests. Additional Galois operators can improve that precision.

For \(p>2r\), reduce the two odd tests modulo \(p\). A vector in their kernel is invariant under all unipotents with parameters in \(\F_p\) by taking powers. Each coordinate of the difference is polynomial of degree at most \(2r<p\), so the identities hold over the algebraic closure. The multiplicity computation persists here. For \(1\le k<2r\), multiplication from \(\operatorname{Sym}^k\otimes \operatorname{Sym}^1\) to \(\operatorname{Sym}^{k+1}\) splits by polarization divided by \(k+1\), and the kernel is \(\operatorname{Sym}^{k-1}\otimes\det\) by antisymmetrization and dimensions. The positive symmetric powers up to degree \(2r\) have no invariants, as is seen from the two translations on binary forms. Induction gives the same kernel dimension as in characteristic zero, so no nonzero Smith factor is divisible by \(p\).
\end{proof}

In the K\"unneth summand with one degree-one factor from each copy of \(E\), these tensors are the classes of products of the degree-one part of the diagonal. Indeed subtract the two fiber classes from the diagonal on \(E^2\) and use the perfect alternating pairing to identify the dual lattice. The same calculation works for rational Hodge tensors since the Hodge group of a non-CM elliptic curve is \(\mathrm{SL}_2\) \cite[Ch.~II]{advanced}. For clarity, the connected Hodge group lies in \(\mathrm{SL}_2\) by the polarization, contains the Hodge circle and is reductive by polarizability. A proper connected reductive subgroup with this circle would be a torus. Its rational commutant would have dimension at least two by base change to a splitting field. A rational endomorphism commuting with the circle is a Hodge endomorphism and, after clearing denominators, induces a holomorphic endomorphism of the complex torus, hence an algebraic one. This contradicts the absence of complex multiplication since \(432/7\) is not integral. Thus the comparison here is integral on this specified Tate summand. No assertion about unrelated higher-dimensional motives follows without correspondences. An open image gives the rational group, whereas the unit triangular minor and the Smith computation are needed for the integral statements.

For illustration, the largest Smith factors of the two stacked tests are
\[
\begin{array}{c|r|r|r|r}
 r &q & (U(1),L(1)) & (U(2),L(8)) & \eta\ (p=2)\\ \hline
 1&3&1&8&3\\
 2&14&2&16&4\\
 3&59&6&48&4
\end{array}
\]
Thus modulo three in tensor degree six a finite invariant can fail to lift with zero loss even for the two unit unipotents. Their powers generate \(\mathrm{SL}_2(\Z_3)\). This observation alone concerns that group, since the full Galois image may also impose determinant conditions. The calculation illustrates why finite images and the integral invariant lattice require different tests.

\section{Consequences and examples}\label{application}
\begin{proof}[Proof of Corollary~\ref{tc}]
The comparison in \cite[Theorems 10.2 and 10.5]{xib} identifies the linear coefficient for elliptic curves with the fine Selmer corank over \(F\), independently of \textup{(S)}. Under \textup{(S)} apply Theorem~\ref{tb}. In the rational case of the second assertion, reduction and the formal group give \(U\simeq\Z_p\) because \(p\nmid\#E(\F_p)\) and \(p\ge5\). Thus \(M_t=U_t=0\), so Lemma~\ref{two} and the strict Selmer identification in \cite[Theorem 1.2]{xib} give the assertion for all levels. If \(r>0\), then \(\rho=1\) by Lemma~\ref{loc}. Consequently \(C\) is finite cyclic of order \(p^{d_p}\). Under \textup{(S)} one has \(\omega=0\) and Theorem~\ref{ta} applies as soon as \(n\ge e+d_p\).
\end{proof}

\subsection{Two complementary families}
In the notation of Theorem~\ref{tb}, assume \textup{(S)} for \(E/F\)
at the prime in question. Choose a subset \(D^{\prime}\subseteq D_F\)
containing every \(d\) with \(r_d\ge2\). The excess-rank formula in
Theorem~\ref{tb} then gives the strict slope
\[
 \sum_{d\in D^{\prime}}(r_d-1)_+.
\]
Indeed the summands with \(d\notin D^{\prime}\) vanish. In particular the two
curves over the smaller tower \(\mathcal D\) of Corollary~\ref{twocurves14} exhibit growing rank
and zero strict slope at two without \textup{(S)}, by their integral
localization maps. The two rank statistics can therefore behave very
differently.

In both degree-\(2^m\) families, Corollary~\ref{te} gives strict slope at least \(m\) without any finiteness assumption. Under (S) it is given by the excess ranks. A rank profile \((1,1)\) contributes zero and \((2,0)\) contributes one. The full rank alone cannot recover this invariant.

\subsection{A local check at 13}
Theorem 6.1 of \cite{xib} treats \(E:y^2+y=x^3+x^2\) and \(P=(0,0)\). Its result \(\mathcal A_{m,n}\simeq\Z/13^{\min(n,2)}\Z\) is an earlier computation. Here is a check on the local scale. Enumeration gives \(19\) points modulo 13. Work with \(Y=y+1/2\) and let \(s\) denote the chord slope on \(Y^2=x^3+x^2+1/4\). The addition rule has first coordinate \(s^2-1-x_1-x_2\) and second coordinate \(s(x_1-x_3)-Y_1\). Using the tangent for doubling gives
\[
 \#E(\F_{13})=19,\qquad v_{13}((-x/y)(19P))=3 .
\]
The formal parameter therefore lies two powers deeper than the first formal neighbourhood. Since 19 is a 13-adic unit this is consistent with local index exponent two for the subgroup generated by \(P\). This calculation alone does not certify a global generator or the order of the Tate--Shafarevich group.

\section{Code and reproducibility}
The code, reference outputs and reproducibility instructions for this article are available on Zenodo at \href{https://doi.org/10.5281/zenodo.25880859}{\texttt{10.5281/zenodo.25880859}}.

For Lemma~\ref{values24} and Corollary~\ref{more24}, run \texttt{python3 selmer24.py}
from the accompanying supplement with \texttt{python-flint}
installed. It uses real ball arithmetic for the period, the
truncated series and its tail. Its inputs are the sixteen
minimal models, conductors and auxiliary discriminants.
It does not compute Heegner points.

For Theorem~\ref{dense23} the separate supplement contains
\texttt{selmer\_forms.py} for the binary cubics and
\texttt{frobenius.cpp} for the simultaneous prime test.
Run \texttt{python3 run.py} with Python 3.10 or later and
GNU C++17 on Linux. It compares all sixteen cumulative
counts and sums with the recorded sieve output.
Neither a GPU nor a global rank computation is required
for the comparison. The supplement is separate from the
earlier archive described below.

The earlier suite is included as \texttt{R18\_Reproducibilidad.zip}.
From the extracted archive run \texttt{python verify\_all.py}
to compare the CPU checks with the reference outputs.
All paths to individual programs are relative to \texttt{checks/}
unless prefixed by that directory.

The larger run in \texttt{checks/local18.py} tests the two sets of
Corollary~\ref{twocurves14} up to \(2^{26}\). In increasing odd
residue classes modulo eight the results are
\[
 (110051,109598,110040,110002),\quad
 (27416,27273,27369,27421).
\]
Thus the two truncations give degrees \(2^{439691}\) and
\(2^{109478}\), by the same argument as at \(2^{25}\).
The reference output is \texttt{local18.txt}. The file
\texttt{local18\_cuda.txt} gives the receipts of sixteen
intervals and the host checks on this second run.
The additional quintic lines in these files refer to a separate
binary-form test and play no role in this article.

For the two truncations of Corollary~\ref{twocurves14}, run
\texttt{python localization.py} with SymPy and assertions enabled.
The file \texttt{localization.txt} records the counts at
\(2^{24}\) and \(2^{25}\) and three SHA-256 digests per bound.
The streams are all primes and the two filtered lists in increasing
order, each integer encoded in four bytes, least significant first.
An independent enumeration in eight intervals of length \(2^{22}\)
on an NVIDIA GeForce RTX 3050 Laptop GPU gave the same six digests.
The GPU supplied the primes. The host used polynomial powering
modulo the first cubic and the cube test for the second.
The file \texttt{localization\_cuda.txt} records the intervals
and the results. Reproduction with the supplied script uses a CPU.

Here is the independent test implemented in that script.
After the necessary filters \(q\equiv1\bmod3\) and
\((37/q)=1\) outside \(2,3,37\), the second cubic is
irreducible exactly when \(6\) is a noncube. For the first put
\(u,v=-1\pm\sqrt{-37/27}\) in \(\F_q\), so \(uv=(4/3)^3\).
If \(a^3=u\), the three roots are
\(\zeta a+4/(3\zeta a)\) as \(\zeta\) runs over the cube roots
of unity. Substitution proves the formula, and coincidence for
distinct choices would give \(u=v\). If \(u\) is a cube all roots
are rational over \(\F_q\), and otherwise Frobenius cycles them.
Thus a noncube is exactly the required condition. For primes
below \(5000\) the script also tries every residue directly.

Run \texttt{python scopev17.py} with assertions enabled,
Python 3.9 or newer and Python-FLINT 0.9.0. The output is
in \texttt{scopev17.txt}. For Proposition~\ref{allstrict17}
the script enumerates 1255 kernels and tests both transitions
on 933 consecutive pairs. It uses \(M_t=\Z/p\Z\) inside cyclic
\(U_t\) of order \(4,8\) or \(9\), one Tate coordinate, one cyclic
summand of order \(p\) or \(p^2\), and all local lifts. It checks
Theorem~\ref{cap17} and Lemma~\ref{transfer17} on the abstract
ideals \(H(p^e,W^r-pc)\) with \(H=1,W,p,pW\),
\(c=0,1,-1\), \(1\le e\le2\), \(1\le r\le4\) and
\(p^{er}\le1000\). It uses three layers for \(p=3\) and
two for \(p=5,7\). Smith indices in the monic polynomial
quotients agree with direct enumeration in the finite ring
after removing \(H\) for all 864 transfers. Among 492
one-step tests the coordinate ideal is principal in 272 cases
and nonprincipal in 220. This tests the algebra of the
presentations independently of any arithmetic realization.

For Lemma~\ref{cert16}, run \texttt{python ray16.py} with Python
3.9 or newer and assertions enabled. It checks the two base
characters and reconstructs the 54 products from the marked
curves. The two orientations are tested separately. The output
is in \texttt{ray16.txt}. The descent and the passage to all
layers are proved in the text.

For Lemma~\ref{cert15}, run \texttt{python ray15.py} with Python
3.9 or newer and assertions enabled. The script checks primality,
the marked curve, the discriminant products, the power equalities
and the Smith exponents using only integer arithmetic. The expected
output is in \texttt{ray15.txt}.

The standalone script \texttt{checks/ray14.py} uses the same PARI
interface as the next check and Python-FLINT. Run it with assertions
enabled. It verifies Appendix~\ref{rows14} by exact ideal arithmetic
and modular powers, without invoking a sextic class group algorithm.
It also tests the elementary divisors of Corollary~\ref{first14}
in \(448\) cases using \(p=3,5,7,11\), \(1\le h\le16\), \(1\le a\le7\).
In the basis of powers through \(W^h\) it uses all shifts of \(N_{p^a}\)
and \(W N_p\), truncated modulo \(W^{h+1}\).
These are checks of a presentation. The proof for arbitrary parameters
is algebraic.

The file \texttt{ray13.py} includes the ten witnesses for
Theorem~\ref{real13} and can be run in isolation with Python 3.12,
\texttt{cypari} 2.5.7 (PARI 2.15.4) and \texttt{python-flint} 0.9.0
with assertions enabled. It uses the full certification command
only in degree six. In degree eighteen it checks the ideals
directly in the maximal order. The reference output records the
norms in the order of the factors sorted by degree, then by their
coefficients starting from the highest power.

The file \texttt{reflect12.py} uses integer arithmetic and local Smith elimination modulo \(p^{20}\), with a check against loss of precision at every pivot. The formal pairs are \(p^\mu W^\lambda(p^\sigma,p^\sigma+W)\), for \(0\le\mu\le1\), \(0\le\lambda,\sigma\le2\), and \(1\le a\le4,3,2,1\) for \(p=3,5,7,11\), respectively. It checks the order relations on 180 pairs with levels, compares the separate signs with a single computation in \(t\) in 126 cases, and tests 72 first-layer lists. There are 102 tests of the predicted norm lattices and 104 tests of the eventual Smith lists within their respective thresholds. These checks use formal pairs, without assuming their realization by number fields. They do not compute the ray classes of an arithmetic example.

As a check of the labeling in Lemma~\ref{res10}, \texttt{relabel10.py} repeats the three tests with the roots in decreasing order and the torsion generator changed from \(P\) to \(P+(2\alpha-1)P\). The multiplier has norm \(32\), prime to \(13\cdot23^2\). The three power residues in this order are \(3952373482,1,281417290625\). The triviality pattern is unchanged, as required. This check shares the isogeny routines with \texttt{v10.py}.

For Theorem~\ref{full10} run \texttt{python v10.py} with SymPy and assertions enabled. The program reconstructs the cubic class polynomial and evaluates the CM product at three split rational primes. The expected output is in \texttt{v10.txt}. No approximation to the units or the regulator enters the residue test.

A separate calculation uses \texttt{python v11.py} with the same dependencies, producing \texttt{v11.txt}. It takes the class polynomial from the proof, factors it afresh, uses the three prime parameters of Lemma~\ref{res10} and performs the computation of Section~\ref{secondcp11}. It shares no arithmetic routines with the degree-two calculation. Both use the same CM reciprocity theorem and class polynomial. The exact regulator comparisons are proved in the text.

The file \texttt{selmer9.py} checks the two local residues in Example~\ref{small9}, all 506 pairs of exponents modulo 23 with first exponent nonzero, and 60 evaluations of the geometric polynomial identity. It does not compute a degree-forty-six class group or a principal generator.

Run \texttt{python ray3full.py} with SymPy and assertions enabled for the exact certificate of Theorem~\ref{sample8}. It generates the 40 independent relations and computes the local unit images by finite ring arithmetic. The expected output is \texttt{ray3full.txt}.

The script \texttt{class6.py} checks the odd-prime example and the rank certificates of Theorem~\ref{raywhole} by integer arithmetic and polynomial resultants. The computations concern the fixed base fields. Passage to all higher layers uses Proposition~\ref{localtest}. The script \texttt{v7.py} checks the quadratic forms, Minkowski bounds and local unit residues in Section~\ref{secondray}.

The companion script \texttt{exact.py} checks the point count and the parameter using rational arithmetic. It also tests the kernel transition on finite models with a free and a torsion coordinate for \(p=2,3,5\). These are checks of examples, independent of the general proof.

The script \texttt{sextic\_cpu.py} verifies the Frobenius table. It enumerates all matrices modulo 32 with determinant five, trace two and prescribed first column modulo four. There are 128. Pairing each with the 64 lower triangular choices of determinant minus one gives 8192 commutator tests, all with lower left valuation three. The arithmetic uses modular inverses of odd denominators. These finite calculations check formulas and do not replace the arguments about closed groups. The script \texttt{identities.py} computes small examples of Proposition~\ref{tensorprop} by Smith reduction.

The script \texttt{strict5.py} directly counts the torsion in \(1{,}035\) binary subspace models for Proposition~\ref{signedtwo}. Of these, \(778\) satisfy the tested containments and yield the paired quotient. Without the containment, \(60\) cases are too short. It also tests \(16{,}604\) ray lattice presentations with a finite torsion component. In \(4{,}460\) the elementary divisors differ from the stabilized formula at an early level. These are finite algebra tests, not a check of the arithmetic hypotheses.

The separate script \texttt{strict\_r4.py} checks \(1{,}580\) cyclic obstruction models, including \(98\) with correct order before splitting. It tests \(256\) pairs of lifts modulo eight and \(8{,}192\) torsion vectors for the dyadic commutator, \(21{,}312\) projected inertia differences in ray lattice models, and \(486\) cyclic annihilators for the variable losses. It also enumerates the reduced forms for \(-415\) and checks the cubic reductions at five. These finite tests do not implement Galois cohomology over number fields.

The script \texttt{ray.py} verifies reduced quadratic forms and residue factorizations. The script \texttt{verify.py} checks the modulus arithmetic for losses two, three, four and eight and also checks the numerical seed and the subset multiplicities of Corollary~\ref{prescribedquotient}.

For two explicit applications of Theorem~\ref{tg}, take \(u=15+2688i\),
\(v=1+2688j\) in the sextic family of Corollary~\ref{te}.
Retain \(u>4v\) with squarefree \(A_*=G/16\). In the box
\(0\le i\le128,\ 0\le j\le32\) there are \(1730\) such pairs.
In lexicographic order on \((i,j)\), keep a weight if it is
coprime to all previously kept weights. This gives \(106\)
generators. In the larger box \(0\le i\le512,\ 0\le j\le128\)
there are \(26594\) admissible pairs. Let \(f_\ell\) count the
admissible weights divisible by the prime \(\ell\). Process this
list in increasing order of \(\sum_{\ell\mid A_*}(f_\ell-1)\),
breaking ties lexicographically, with the same coprimality rule.
This gives \(875\) generators. To reproduce both counts,
factor \(B,C_+/2,C_-/8\) separately, reject any repeated
prime within their product and mark each prime when a weight is
kept. The file \texttt{large\_selection.py} implements both passes.
The squarefree products give the hypotheses of Theorem~\ref{tg},
hence quotients with \(212\) and \(1750\) cyclic factors of order
\(N/\gcd(N,4)\), respectively. In the smaller selection the first
three weights alone yield a degree-eight field with a quotient of
order \(3^6=729\) at \(N=3\). The full class number may be larger.

\subsection*{Scope of the supplementary checks}
The accompanying directory \texttt{Checks26} includes Lean~4.36.0 source files for selected steps. The declarations \texttt{normForm}, \texttt{form37} and \texttt{form43} in \texttt{RingIdentities.lean} check the determinant for the two cubics following Lemma~\ref{construct23}. In the general determinant the linear factor multiplying \(16a_4w^2\) is \(u-4a_2w\). It can be replaced by \(u\) for these two models because \(a_2a_4=0\). These identities alone supply neither a prime value nor a Selmer rank.

\section{Scope and provenance}

We summarize the two-coordinate test in Theorem~\ref{both11}. The entries in the last column concern the full two-variable module with its norm maps, as in Theorem~\ref{dihedral9}. The middle column concerns only the degree-\(2p\) field of reflection. These distinctions are useful because the tower can have the displayed full module even when the reflection group survives.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Coordinates & Reflection \(p\)-group & Full module form \\
\midrule
\(m\ne0,\ j\ne0\) & Trivial & Yes \\
\(m\ne0,\ j=0\) & Trivial & No \\
\(m=0,\ j\ne0\) & Generated by \(P\), nontrivial & Yes \\
\(m=j=0\) & Larger than \(\langle P\rangle\) & No \\
\bottomrule
\end{tabular}
\end{center}
Corollary~\ref{allcases13} realizes all four rows with the same imaginary field at three. In the normalization by \(1+p\), the two earlier examples in Theorems~\ref{sample8} and~\ref{full10} lie in the first row. The corresponding projective ratios \(j/m\) are \(2\bmod 3\) and \(11\bmod 23\), respectively, using Corollary~\ref{mirror9} and the principalizations or residue calculation given above. The calculation at three used local reciprocity directly. It did not extract the cube root of an elliptic unit.

The two nonvanishing tests suffice for the full module and all the line orders in Theorem~\ref{sample8}. The calculation does not evaluate the local series for every quadratic base. Theorem~\ref{full10} shows that the rank two quotient exhausts the additional quadratic component at 23 in Theorem~\ref{rayextra}. This does not determine the other components of the larger field. The projective criterion in Theorem~\ref{both11} determines divisibility of both coefficients by \(p\). If both vanish modulo \(p\), the zero derivative gives no ratio at the next precision. At three, Corollary~\ref{twores11} bypasses actual cube extraction for the power-residue test. Corollaries~\ref{rootindex11} and~\ref{rootorder11} recover orders even in the joint zero case by additional root tests.

Theorem~\ref{refnow12} recovers the two coefficients at successively higher precisions by separate ray calculations. Its eventual norm and Smith descriptions require information about the full series. The derivative divided at the first layer in Corollary~\ref{depth12} may give a different direction from the universal norms. If the consecutive orders in Proposition~\ref{stop13} agree, the ideal of the pair is available already at finite level. Theorem~\ref{real13} realizes both thresholds without determining the full series. The direction itself can still require successively higher precision.

The transfer tests concern the rings of \(p\)-integers unless
the full signs are specified. In Theorem~\ref{exact16}, for
example, the four-step delay for \(J\) and five-step delay for
\(A^+\) distinguish precisely the effect of retaining the ramified
class. The splitting level in Theorem~\ref{cap17} is compared
with this delay only at three and under a residual dimension
bound. The transfer and residue-orbit criteria themselves hold
for every odd prime under the dihedral hypotheses.

The starting levels involve finite arithmetic invariants. The unconditional version uses the finite quotient of the fine Selmer group by its divisible part. It is not a bound in the conductor. The splitting in Theorem~\ref{td} concerns a different sequence from the extension of Lemma~\ref{ob}. Theorem~\ref{raywhole} identifies the full 23-primary groups in its two subfamilies. Other prime parts and the additional character components in larger towers are outside that assertion. No uniform additive error independent of varying corank is asserted. ChatGPT and Codex assisted with source analysis, mathematical arguments, adversarial checks and drafting. The examples test local calculations and matrix identities. The class-group comparison has not been formally verified.
\subsection*{Open questions}
The following are questions left by the arguments of this
article. The first asks for a proof with restricted inputs.
\begin{enumerate}
\item Can the rank conclusions for the varying lists of
Theorems~\ref{tower22} and~\ref{dense23} be proved without a
general converse, for instance by controlling divisibility
of Heegner points beyond the unit test in
Proposition~\ref{block23}? Can the congruence in
Lemma~\ref{orbit24} be refined to allow initial values
of higher two-adic valuation?
\item Can one bound the heights in Corollary~\ref{effective21}
by the conductors and field discriminants alone, or construct the
rational input points directly outside the Heegner families?
Can one classify the curves for which the exceptional case
of Proposition~\ref{allcurves21} occurs, and extend the module
formula to ordinary dyadic reduction?
\item Which other curves satisfy the hypotheses of
Proposition~\ref{move24}? Can one remove the exceptional
support at primes dividing \(m\) when \(m\) is composite?
\item In Proposition~\ref{normdescent19}, if the dyadic norm
images modulo two are allowed to be nonzero, which of their
tuples occur as norms of global Selmer classes? Determine the
resulting change in the elementary divisors at higher levels.
\item What are the least uniform dyadic losses in
Theorem~\ref{tg}, separately for the cubic and sextic
families, when one controls the individual cyclic factors?
\item For a fixed odd prime in the dihedral setting of
Theorem~\ref{cap17}, can the first finite splitting levels of
the full negative extensions be arbitrarily large as the
quadratic data vary? The computations here separate two
thresholds in one example.
\end{enumerate}

\clearpage
\appendix
\section{Exact input for the sextic certificate}\label{rows14}
Use the root \(z\) of Section~\ref{prooffour14}.
In each block the first entry is \(d\), followed by the coefficients
\(a_0,\ldots,a_5\) for \(d^{-1}\sum_{j=0}^5a_j z^j\).
All computations can be performed in the maximal order by the
following checks. Express each element on an integral basis and
test integrality. For the first three, the absolute determinant
of multiplication is one. For the last it is three. For the fourth,
compute the Hermite form of the lattice generated over the maximal
order by \(149^{135-j}(z-27)^j\), \(0\le j\le135\).
It agrees with the form of the multiplication image. Finally reduce
the displayed fractions modulo the four primes in the proof of
Theorem~\ref{four14}. Their denominators are invertible there.

\begingroup\small
\noindent\(\boldsymbol{u_1}\)
\begin{verbatim}
564781684
1959673905183
16532480664
-7843728955
-40423590
7883585
14604
\end{verbatim}
\noindent\(\boldsymbol{u_2}\)
\begin{verbatim}
1129563368
-15268837958528670387
-1282034822541506409
-2426009342414565
1624025733713099
2409111969153
-964764436911
\end{verbatim}
\noindent\(\boldsymbol{u_3}\)
\begin{verbatim}
1129563368
22709655372488754920845985
1097030260462183207046825
-78324853110274916978721
-3822091027711224195703
75941839429413740505
3718912635101948159
\end{verbatim}
\noindent\(\boldsymbol{e_0}\)
\begin{verbatim}
1129563368
615546210367020715416088556423782543765135122907316451616967
-30199963931956916496196908730397551518086479610584917318632
-4718371726421909733349747880754798812501472456286862432071
-10295888205657012301893264434662715943846464013529321226
6699467476657499621724898967395525760264552490809476289
113027041294641444902119263556971821932424244186723624
\end{verbatim}
\noindent\(\boldsymbol{v_0}\)
\begin{verbatim}
282390842
-401338056816587
-15946134819623
1714344353629
71151824596
-1785022534
-76993182
\end{verbatim}
\endgroup
\end{document}